\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,mathrsfs}
\usepackage{microtype}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}

\newcommand{\papertitle}{Ground-State Phases, Optical Drude Weight,\\[0.14em]
  and the Zero-Magnetization Plateau\\[0.14em]
  in the Square-Lattice Spin-\(1/2\) XXZ Model}
\newcommand{\pdfpapertitle}{Ground-State Phases, Optical Drude Weight, and the Zero-Magnetization Plateau in the Square-Lattice Spin-1/2 XXZ Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Interacting hard-core bosons on the square lattice: ground-state phases, optical Drude weight, and the zero-magnetization plateau},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.55\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.22\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.45\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{cmpen}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{cmpen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.85\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{9.5mm}%
    \setlength{\rightmargin}{9.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.06}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.8\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Torus}{\mathbb T}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac12}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ev}[2]{\langle #1\rangle_{#2}}
\newcommand{\TI}{\mathcal T}
\newcommand{\Min}{\mathcal M}
\newcommand{\Ext}{\mathcal E}
\newcommand{\Gr}{\mathcal G}
\newcommand{\Bulk}{\mathcal B}
\newcommand{\Sym}{\mathcal S}
\newcommand{\Plane}{\mathcal P}
\newcommand{\Ord}{\mathcal O}
\newcommand{\Reg}{\mathcal U}
\newcommand{\Closed}{\mathcal C}
\newcommand{\Per}{\mathcal M_L^{\rm per}}
\newcommand{\Opt}{\operatorname{Opt}}
\newcommand{\Gap}{\operatorname{Gap}}
\newcommand{\HS}{\mathcal H_{\square}}
\newcommand{\law}{\operatorname{Prob}}

\newcommand{\cond}{\rho_0}
\newcommand{\bz}{b_z}
\newcommand{\rn}{r_N}
\newcommand{\hc}{h_c}
\newcommand{\csq}{C_\square}
\newcommand{\muc}{\mu_c}
\newcommand{\Phat}{\widehat P}
\newcommand{\Wsp}{W_{\rm sp}}
\newcommand{\Wtm}{W_{\rm tm}}
\newcommand{\excess}{\mathcal D_L}
\newcommand{\lineid}[1]{\texttt{\detokenize{#1}}}
\definecolor{planeink}{HTML}{006354}
\definecolor{axisink}{HTML}{91411F}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.4pt}{19.5pt}\selectfont\papertitle\par}
  \vspace{0.8\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.16\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.22\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
We rigorously analyze the infinite-volume ground-state phase structure of hard-core bosons on the square lattice with Hamiltonian \(H = -t\sum_{\langle i,j\rangle}(b_i^\dagger b_j + b_j^\dagger b_i) + K\sum_{\langle i,j\rangle} n_i n_j - \mu\sum_i n_i\) (\(t>0\)), equivalently the spin-\(1/2\) XXZ model (\(S_i^z = n_i - \half\)) across the \((\Delta,h)\) plane with exchange \(J=2t\), anisotropy \(\Delta=K/J\), and longitudinal field \(h=\mu-2K\). Throughout the open easy plane \(\abs\Delta<1\) and on the nonzero-field isotropic face \(\Delta=1, h\ne 0\), all translation-invariant ground states agree on all particle-number-conserving observables and are statistical mixtures over a single \(U(1)\) phase orbit; in terms of the maximal transverse polarization \(M = \sup_\omega\langle b_0+b_0^\dagger\rangle\), this orbit collapses to a unique ground state when \(M=0\) and forms a circle of pure phases with unique mixture law when \(M>0\). Wherever \(M>0\) on this classification domain, orthogonal (\(S^y\)) spin correlations in the \(x\)-polarized pure state at lattice distance or imaginary time \(s\) obey \(O(\exp[-10^{-5}\{\log(\ee+s)\}^{3/5}])\) and every ground state has strictly positive isotropic volume-first optical Drude weight \(D_a>0\); this superfluid regime forms an open two-dimensional phase containing neighborhoods of the entire nonsaturated XY line (\(\Delta=0\)), the repulsive zero-field segment (\(0\le\Delta<1, h=0\), where Bose--Einstein condensate density \(\cond = \lim_{x\to\infty}\langle b_0^\dagger b_x\rangle \ge 1/1000\) and \(D_a \ge t/1000\)), and a one-sided neighborhood \(1-\varepsilon<\Delta<1, \abs{h}/J<\varepsilon\) (with positivity extending to \(\Delta=1, 0<\abs{h}/J<\varepsilon\)). At the isotropic Heisenberg point \(\Delta=1, h=0\), the sum of \(\cond\) and the checkerboard order \(\bz = \lim_{x\to\infty}(-1)^{x_1+x_2}\langle S_0^z S_x^z\rangle\) equals the squared radius \(\cond+\bz=\rn^2\ge 81/10000\) of an \(\mathbb S^2\) sphere of degenerate infinite-volume N\'eel states, whose statistical mixtures uniquely exhaust all periodic ground states. Throughout the easy axis \(\Delta>1\), every zero-field translation-invariant ground state satisfies \(\bz\ge 1/2000\) and \(\cond=0\); an incompressible zero-magnetization (\(m_z=0\), half-filling \(\rho=1/2\)) checkerboard plateau opens with positive half-width \(\hc>0\), closes within \(cd\le\hc/J\le 39\sqrt d\) as \(d=\Delta-1\downarrow 0\) for a uniform constant \(c>0\), and its lower edge \(\muc=2K-\hc\) satisfies \(\muc/t\to\csq\in(1.273432,1.4241659)\) as \(K/t\to\infty\), strictly above the one-dimensional stripe value \(4/\pi\). All 132 public theorems are proved in full and verified by the standard Lean~4.36.0 kernel.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}
The two-dimensional spin-\(1/2\) XXZ antiferromagnet on the square lattice,
equivalently a system of hard-core bosons with hopping \(t>0\),
nearest-neighbor interaction \(K\), and chemical potential \(\mu\), is a central
zero-temperature benchmark of quantum many-body theory. For \(K\ge0\) at
particle--hole symmetry the reflection estimates of Section~\ref{sec:center} control both
transverse and staggered order. A longitudinal field \(h=\mu-2K\ne0\)
breaks this symmetry. In the strong-repulsion limit \(K/t\to\infty\),
nearest-neighbor exclusion leads to the quantum hard-square model.
In this paper we unify
three core features of the \((\Delta,h)\) phase diagram (with exchange \(J=2t\)
and anisotropy \(\Delta=K/J\); Figure~\ref{fig:loci}): continuous-anisotropy
order across the entire repulsive zero-field line \(\Delta\in[0,\infty)\)
including the isotropic point \(\Delta=1\), a two-dimensional open superfluid
phase with strictly positive volume-first optical Drude weight extending away
from \(h=0\), and the full easy-axis zero-magnetization checkerboard plateau
tracked both down to \(\Delta\downarrow 1\) and up to the hard-square limit
\(\csq>4/\pi\). Along the zero-field line \(h=0\), the same two order-parameter
intensities switch sharply across \(\Delta=1\) for every one-cell minimizer: the
repulsive easy plane \(0\le\Delta<1\) carries uniform floors
\(\cond\ge 1/1000\) and \(D_a\ge t/1000\) with \(\bz=0\), the isotropic point
\(\Delta=1\) fixes only the \emph{sum} \(\cond+\bz=\rn^2\ge 81/10000\) on an
\(\mathbb S^2\) sphere of N\'eel states, and the easy axis \(\Delta>1\) carries
\(\bz\ge 1/2000\) with \(\cond=0\) and opens an incompressible plateau of
positive half-width \(\hc>0\).

\begin{figure}[t]
\centering
\definecolor{satfill}{HTML}{E7E1D6}
\definecolor{planefill}{HTML}{EEF8F2}
\definecolor{sfcore}{HTML}{008F6B}
\definecolor{plateaucore}{HTML}{C95E33}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]

\draw[subgray!75,line width=.65pt] (1.172,9.67) -- (1.172,9.77) -- (3.30,9.77) -- (3.30,9.67);
\node[above=1pt,anchor=south west,font=\scriptsize\bfseries,text=subgray,inner xsep=0pt] at (1.15,9.77)
  {Attractive (\(\Delta\le -1\))};
\draw[planeink!75,line width=.65pt] (3.40,9.67) -- (3.40,9.77) -- (9.90,9.77) -- (9.90,9.67);
\node[above=1pt,font=\scriptsize\bfseries,text=planeink] at (6.65,9.77)
  {Easy plane (\(-1<\Delta<1\))};
\draw[axisink!75,line width=.65pt] (10.00,9.67) -- (10.00,9.77) -- (15.032,9.77) -- (15.032,9.67);
\node[above=1pt,font=\scriptsize\bfseries,text=axisink] at (12.516,9.77)
  {Easy axis (\(\Delta>1\))};

\begin{scope}
  \clip (1.172,3.080) rectangle (15.032,9.560);
  \begin{scope}
    \clip (9.95,3.080) rectangle (15.032,9.560);
    \foreach \x in {3.3,3.72,...,15.2} {
      \draw[subgray!16,line width=.38pt] (\x,3.00) -- ++(6.7,6.7);
    }
  \end{scope}

  \begin{scope}[shift={(6.65,6.32)},x=3.30cm,y=0.72cm]
    \fill[satfill] (-1.66,4.50) -- (1.25,4.50) -- (-1,0) -- (1.25,-4.50) -- (-1.66,-4.50) -- cycle;

    \fill[planefill] (-1,0) -- (1,4) -- (1,-4) -- cycle;

    \begin{scope}
      \clip (-1,0) -- (1,4) -- (1,-4) -- cycle;
      \foreach \s in {1.00,0.92,0.84,0.76,0.68,0.60,0.52,0.44,0.36,0.28,0.20,0.12} {
        \pgfmathsetmacro{\w}{0.17*\s}
        \pgfmathsetmacro{\h}{0.46*\s}
        \pgfmathsetmacro{\rx}{0.26*\s}
        \pgfmathsetmacro{\ry}{0.88*\s}
        \fill[sfcore,fill opacity=0.044]
          (0,2)
          .. controls ({\w*0.85},1.76) and (\w,1.20) .. (\w,\h)
          -- ({1-\rx},\h)
          .. controls ({1-\rx*0.45},\h) and (1,{\ry*0.72}) .. (1,\ry)
          -- (1,{-\ry})
          .. controls (1,{-\ry*0.72}) and ({1-\rx*0.45},{-\h}) .. ({1-\rx},{-\h})
          -- (\w,{-\h})
          .. controls (\w,-1.20) and ({\w*0.85},-1.76) .. (0,-2)
          .. controls ({-\w*0.85},-1.76) and ({-\w},-1.15) .. ({-\w},0)
          .. controls ({-\w},1.15) and ({-\w*0.85},1.76) .. (0,2) -- cycle;
      }
    \end{scope}

    \begin{scope}
      \clip (1,-4.50) -- (1.25,-4.50) -- (2.54,-4.50) -- (2.54,4.50) -- (1.25,4.50) -- (1,4.50) -- cycle;
      \foreach \s in {1.00,0.92,0.84,0.76,0.68,0.60,0.52,0.44,0.36,0.28,0.20,0.12} {
        \pgfmathsetmacro{\ya}{1.02*\s}
        \pgfmathsetmacro{\yb}{2.52*\s}
        \pgfmathsetmacro{\yc}{4.20*\s}
        \fill[white,fill opacity=0.14]
          (1,0) .. controls (1.16,\ya) and (1.72,\yb) .. (2.54,\yc)
          -- (2.54,{-\yc})
          .. controls (1.72,{-\yb}) and (1.16,{-\ya}) .. (1,0) -- cycle;
        \fill[plateaucore,fill opacity=0.036]
          (1,0) .. controls (1.16,\ya) and (1.72,\yb) .. (2.54,\yc)
          -- (2.54,{-\yc})
          .. controls (1.72,{-\yb}) and (1.16,{-\ya}) .. (1,0) -- cycle;
      }
    \end{scope}

    \draw[subgray!50,densely dotted,line width=.65pt] (-1,0) -- (0,0);
    \draw[subgray!25,dotted,line width=.55pt] (0,-4.5) -- (0,-2);
    \draw[subgray!25,dotted,line width=.55pt] (0,2) -- (0,4.5);

    \draw[subgray!90,densely dashed,line width=.95pt]
      (-1,0) -- (1.25,4.50);
    \draw[subgray!90,densely dashed,line width=.95pt]
      (-1,0) -- (1.25,-4.50);
    \path (0,2) -- node[pos=0.50,sloped,above=2pt,font=\scriptsize,text=subgray]
      {\(u=+2(1+\Delta)\)} (1,4);
    \path (0,-2) -- node[pos=0.50,sloped,below=2pt,font=\scriptsize,text=subgray]
      {\(u=-2(1+\Delta)\)} (1,-4);

    \draw[subgray!90,line width=1.15pt] (-1.66,0) -- (-1,0);
    \fill[subgray!90] (-1,0) circle (2.0pt);

    \draw[linknavy!80,line width=1.15pt] (1,-4.5) -- (1,-0.22);
    \draw[linknavy!80,line width=1.15pt] (1,0.22) -- (1,4.5);

    \draw[planeink,line width=2.5pt] (0,-2) -- (0,2);
    \draw[planeink,fill=white,line width=1.15pt] (0,2) circle (2.8pt);
    \draw[planeink,fill=white,line width=1.15pt] (0,-2) circle (2.8pt);

    \draw[planeink,line width=2.5pt] (0,0) -- (1,0);

    \draw[axisink,line width=2.5pt,->] (1.06,0) -- (2.46,0);

    \fill[white] (1,0) circle (5.2pt);
    \fill[linknavy] (1,0) circle (3.5pt);

    \node[text=subgray,font=\scriptsize,align=left,anchor=west] at (-1.10,3.30)
      {\textbf{Saturated full} (\(\rho=1\))\\[-1pt]all sites occupied};

    \node[text=subgray,font=\scriptsize,align=left,anchor=west] at (-1.10,-3.30)
      {\textbf{Saturated empty} (\(\rho=0\))\\[-1pt]all sites empty};

    \node[text=subgray,font=\scriptsize,align=center] at (-1.33,0.62)
      {First-order\\[-1pt]jump};
    \node[text=subgray,font=\scriptsize] at (-1.33,-0.46)
      {\(\rho: 0\leftrightarrow 1\)};

    \node[text=subgray!90,font=\scriptsize\itshape] at (-0.44,0.28)
      {half filling};
    \node[text=subgray!90,font=\scriptsize\itshape] at (-0.44,-0.30)
      {(\(u=0\))};

    \node[text=planeink,font=\scriptsize,align=left,anchor=west] at (0.14,1.82)
      {\textbf{XY} \& \textbf{open \(\Ord\)}\\[-1pt]\(\cond>0,\ D_a>0\)};
    \draw[planeink,->,line width=.6pt] (0.12,1.74) -- (0.04,1.52);

    \node[text=planeink,font=\scriptsize\bfseries] at (0.50,0.44)
      {Easy-plane BEC};
    \node[text=planeink,font=\scriptsize,align=center] at (0.50,-0.74)
      {\(\cond\ge 1/1000,\ \bz=0\)\\[-1pt]\(D_a\ge t/1000\)};

    \node[text=subgray,font=\scriptsize,align=center] at (0.54,-1.92)
      {\(U(1)\) classified\\[-1pt]\textit{(\(M>0\) open)}};

    \node[text=linknavy!90,font=\scriptsize,align=left,anchor=west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=2pt,rounded corners=1.5pt]
      at (1.14,3.88)
      {Isotropic line\\[-1pt]\(\Delta=1,\ u\ne 0\ (\in\Reg)\)};
    \draw[linknavy!75,->,line width=.55pt] (1.11,3.92) -- (1.02,3.92);

    \node[text=subgray!90,font=\scriptsize\itshape,align=center,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=2.2pt,rounded corners=1.5pt]
      at (1.44,2.98)
      {Unproved\\[-1pt](doping \& edge open)};

    \node[text=axisink,font=\scriptsize,align=center] at (1.92,0.62)
      {\textbf{\(m_z=0\) plateau}\\[-1pt]\(\rho=1/2,\ \abs u<\hc/J\)};
    \node[text=axisink,font=\scriptsize,align=center] at (1.92,-0.66)
      {\(\bz\ge 1/2000,\ \cond=0\)\\[-1pt]\textit{at \(u=0\)}};

    \node[text=linknavy,font=\scriptsize,align=left,anchor=west,
          fill=white,fill opacity=0.90,text opacity=1,inner sep=2.2pt,rounded corners=1.5pt]
      at (1.28,-3.84)
      {\textbf{N\'eel sphere \(\mathbb S^2\)} at \((1,0)\)\\[-1pt]\(\cond+\bz=\rn^2\ge 81/10000\)};
    \draw[linknavy,->,line width=.65pt] (1.18,-3.36) -- (1.03,-0.24);
  \end{scope}

  \begin{scope}[shift={(2.32,8.52)}]
    \draw[subgray!45,thin] (0,0) grid[step=0.34] (0.34,0.34);
    \foreach \ix in {0,0.34} \foreach \iy in {0,0.34}
      \fill[subgray!85] (\ix,\iy) circle (2.2pt);
  \end{scope}

  \begin{scope}[shift={(2.32,3.76)}]
    \draw[subgray!45,thin] (0,0) grid[step=0.34] (0.34,0.34);
    \foreach \ix in {0,0.34} \foreach \iy in {0,0.34}
      \draw[subgray!85,fill=white,line width=.75pt] (\ix,\iy) circle (2.2pt);
  \end{scope}

  \begin{scope}[shift={(8.30,7.03)}]
    \draw[planeink!80,line width=.7pt] (0,0) ellipse (0.28 and 0.13);
    \draw[planeink,->,line width=.75pt] (0,0) -- (0.22,0.08);
    \fill[planeink] (0,0) circle (1.0pt);
  \end{scope}

  \begin{scope}[shift={(12.83,7.38)}]
    \draw[axisink!45,thin] (0,0) grid[step=0.32] (0.32,0.32);
    \fill[axisink] (0,0.32) circle (2.1pt);
    \fill[axisink] (0.32,0) circle (2.1pt);
    \draw[axisink,fill=white,line width=.75pt] (0,0) circle (2.1pt);
    \draw[axisink,fill=white,line width=.75pt] (0.32,0.32) circle (2.1pt);
  \end{scope}

  \begin{scope}[shift={(10.46,3.55)}]
    \fill[white] (0,0) circle (0.27);
    \fill[linknavy!10] (0,0) circle (0.24);
    \draw[linknavy!80,line width=.7pt] (0,0) circle (0.24);
    \draw[linknavy!45,densely dashed,line width=.5pt] (-0.24,0) arc (180:360:0.24 and 0.08);
    \draw[linknavy!35,line width=.45pt] (0.24,0) arc (0:180:0.24 and 0.08);
    \draw[linknavy,->,line width=.75pt] (0,0) -- (0.14,0.17);
  \end{scope}
\end{scope}

\draw[subgray!70,line width=.65pt] (1.172,3.080) rectangle (15.032,9.560);

\foreach \xd/\xl in {-1/-1, 0/0, 1/1, 2/2} {
  \draw[subgray!75,line width=.6pt] ({6.65+3.30*\xd},3.080) -- ({6.65+3.30*\xd},2.965);
  \node[below=1.5pt,font=\scriptsize] at ({6.65+3.30*\xd},2.965) {\(\xl\)};
}
\node[font=\footnotesize] at (8.10,2.30) {Anisotropy \(\Delta=K/J\)};

\foreach \yu/\yl in {-4/-4, -2/-2, 0/0, 2/2, 4/4} {
  \draw[subgray!75,line width=.6pt] (1.172,{6.32+0.72*\yu}) -- (1.057,{6.32+0.72*\yu});
  \node[left=1.5pt,font=\scriptsize] at (1.057,{6.32+0.72*\yu}) {\(\yl\)};
}
\node[rotate=90,font=\footnotesize] at (0.36,6.32) {Longitudinal field \(u=(\mu-2K)/J\)};

\draw[subgray!55,line width=.6pt] (0.42,1.94) -- (15.032,1.94);
\draw[subgray!55,line width=.6pt] (0.42,0.06) -- (15.032,0.06);

\foreach \s in {1.0,0.75,0.50,0.25} {
  \fill[sfcore,fill opacity=0.11] (0.42,{1.62-0.18*\s}) rectangle (0.82,{1.62+0.18*\s});
}
\draw[planeink,line width=2.2pt] (0.42,1.62) -- (0.82,1.62);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (0.94,1.62)
  {\textbf{\textcolor{planeink}{Open superfluid \(\Ord\)}}: Thms.~\ref{res:xy}, \ref{res:intervals}, \ref{res:corner}};

\foreach \s in {1.0,0.75,0.50,0.25} {
  \fill[plateaucore,fill opacity=0.10] (7.78,{1.62-0.18*\s}) rectangle (8.18,{1.62+0.18*\s});
}
\draw[axisink,line width=2.0pt,->] (7.78,1.62) -- (8.18,1.62);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (8.30,1.62)
  {\textbf{\textcolor{axisink}{\(m_z=0\) plateau}} (edge open; Thms.~\ref{res:exact}, \ref{res:positive-width})};

\draw[subgray!22,thin] (0.42,1.31) -- (15.032,1.31);

\fill[linknavy] (0.62,1.00) circle (3.1pt);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (0.94,1.00)
  {\textbf{\textcolor{linknavy}{Isotropic \((1,0)\)}}: \(\mathbb S^2\) N\'eel sphere (Thms.~\ref{res:sphere}, \ref{res:radius})};

\fill[planefill] (7.78,0.85) rectangle (8.05,1.15);
\draw[planeink!55,thin] (7.78,0.85) rectangle (8.05,1.15);
\draw[linknavy!80,line width=1.1pt] (8.13,0.81) -- (8.13,1.19);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (8.30,1.00)
  {\textbf{Classified \(\Reg\)}: \(U(1)\) law, \(M>0\) open (Thms.~\ref{res:agreement}, \ref{res:circle})};

\draw[subgray!22,thin] (0.42,0.69) -- (15.032,0.69);

\fill[satfill] (0.44,0.22) rectangle (0.71,0.52);
\draw[subgray!45,thin] (0.44,0.22) rectangle (0.71,0.52);
\draw[subgray!90,densely dashed,line width=.95pt] (0.79,0.18) -- (0.79,0.56);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (0.94,0.37)
  {\textbf{Saturated}: \(u\ne 0,\ \abs u\ge 2(1+\Delta)\) (Prop.~\ref{res:band})};

\begin{scope}
  \clip (7.78,0.22) rectangle (8.06,0.52);
  \foreach \k in {7.50,7.62,...,8.16} {
    \draw[subgray!30,line width=.4pt] (\k,0.18) -- ++(0.38,0.38);
  }
\end{scope}
\draw[subgray!45,thin] (7.78,0.22) rectangle (8.06,0.52);
\node[anchor=west,font=\scriptsize,inner sep=0pt] at (8.30,0.37)
  {\textbf{Unproved}: doping phases \& plateau edge open};
\end{tikzpicture}
\caption{Certified ground-state structure at \(t>0\) in dimensionless coordinates
\(\Delta=K/(2t)\) and \(u=(\mu-2K)/(2t)\), with order parameters \(\cond\) (XY
condensate) and \(\bz\) (checkerboard), defined by the window
infima~\eqref{eq:windows}. Crisp strokes mark exact proved loci: warm
sand and dashed lines mark saturation (\(u\ne 0\), \(\abs u\ge 2(1+\Delta)\)),
bold strokes mark the XY slice (excluding \((0,\pm 2)\)), easy-plane BEC, and
easy-axis center, and the dot at \((1,0)\) carries the \(\mathbb S^2\)
N\'eel-sphere law. Feathered fades mark proved 2D extent with unproved
boundaries: vivid emerald marks the open superfluid phase \(\Ord\) inside the
pale-mint \(U(1)\)-classified plane \(\Reg\), and warm terracotta marks the
incompressible \(m_z=0\) (\(\rho=1/2\)) plateau (\(\hc>0\) for all \(\Delta>1\),
asymptotic slope \(2\) by Theorem~\ref{res:moving}), fading into the hatched
unproved region.}
\label{fig:loci}
\end{figure}

Three mathematical questions govern what survives when one varies the state, the
longitudinal field \(h=\mu-2K\), or the order of limits:
\begin{enumerate}
\item \emph{Classification of ground states.} Which infinite-volume states
minimize the energy density without preselecting a particle-number sector or
imposing symmetry breaking, and how can a symmetric mixture with zero one-point
amplitude \(\alpha=\omega(b_0)=0\) exhibit the same condensate density \(\cond\)
as a maximally polarized phase?
\item \emph{Long-range order and optical transport.} How do the condensate
density \(\cond\), the maximal real one-point polarization \(M\), and the
nested volume-first optical Drude weight \(D_a\) (defined by sending all integer
torus sides \(L\to\infty\) at fixed imaginary frequency \(\nu>0\) before taking
\(\nu\downarrow 0\)) relate across the easy plane, on the nonzero-field isotropic
boundary, and at the half-filled repulsive center?
\item \emph{Incompressibility and strong repulsion.} What is the energetic cost
of moving away from half filling on the easy axis, how does the plateau
half-width \(\hc\) (defined directly from the infinite-volume grand-canonical
pressure) vanish as \(\Delta\downarrow 1\), and what variational constant
governs its lower edge \(\muc=2K-\hc\) in the hard-square limit \(K/t\to\infty\)?
\end{enumerate}

The contact between easy-plane superfluidity and easy-axis checkerboard order at
\(\Delta=1, u=h/J=0\) makes it essential to keep the state, the observable, and
the order of limits explicit throughout. In particular, on the classification
domain \(\Reg\) (the open easy plane \(\abs\Delta<1\) together with the
nonzero-field isotropic boundary \(\Delta=1, u\ne 0\)), the implication from
transverse order to strictly positive optical Drude weight is proved
conditionally on \(M>0\); establishing \(M>0\) on concrete parameter sets is a
separate step, essential even on the nonzero-field isotropic face. Likewise, at
the isotropic center \(p_N=(t,2t,4t)\), the common lower bound applies only to
\(\cond+\bz\) rather than to either intensity individually, and no common
positive optical Drude weight is claimed there.

\subsection{Relation to earlier work}
Dyson, Lieb, and Simon~\cite{dls} proved low-temperature order for classes
of quantum spin systems in dimensions at least three. Fr\"ohlich, Israel,
Lieb, and Simon~\cite{fils} developed the reflection-positivity framework
for infrared and chessboard bounds. In two dimensions Neves and
Perez~\cite{np} obtained ground-state order for the isotropic Heisenberg
antiferromagnet with \(S\ge3/2\). Kennedy, Lieb, and Shastry proved
spin-\(1/2\) N\'eel order on the cubic lattice~\cite{kls-af} and
ground-state order for the hypercubic XY model in every dimension greater
than one for all spins~\cite{kls-xy}.

For the spin-\(1/2\) square-lattice XXZ model, Kubo and Kishi~\cite{kk},
Ozeki, Nishimori, and Tomita~\cite{ont}, and Nishimori and
Ozeki~\cite{no} established order in ranges away from isotropy.
Wischmann and M\"uller-Hartmann~\cite{wm} obtained
\(0\le\Delta\le0.22\) and \(\Delta\ge1.47\).
W.-L.~You~\cite{you} reported bounds for \(0\le\Delta\le0.30\) and
\(\Delta\ge1.52\). At isotropy, Sandvik~\cite{sandvik} extrapolated the
sublattice magnetization from quantum Monte Carlo data, and
L\"ow~\cite{loew} combined such data with the Kennedy--Lieb--Shastry
inequalities. Caci et al.~\cite{caci} compared quantum Monte Carlo and
continuous similarity transformations from the Ising limit to isotropy.

Chadha et al.~\cite{chadha} combined weighted structure-factor inequalities,
a bootstrap for local correlations, and a certified variational energy
bound. Their Fig.~1 reports positive bounds on a grid in \([0,2]\)
including \(\Delta=1\). Their End Matter explains how a residual estimate
extends a certificate to a neighborhood of its grid point.
Section~\ref{sec:coverage} here verifies degree-six inequalities on 18
closed intervals spanning \([0.445,1.2]\) and joins them to estimates
on both outer ranges.

Long-range order in a symmetric finite-volume ground state also raises the
question of which infinite-volume states break the symmetry.
One construction uses superpositions of low-lying states, as in
the work of Koma and Tasaki~\cite{koma} and its extension by
Tasaki~\cite{tasaki}. Here we determine the
mixture law for every one-cell minimizer on \(\Reg\) and every periodic
minimizer at \(p_N\).

The companion square-lattice XY study~\cite{xy} treats all densities
\(0<\rho<1\) at \(K=0\), including the optical limit. The registry entry
\lineid{PALOMAR-2026-12-19-000307} applies solely to that work.
We give the XY proofs and finite-matrix constructions within this
development; no theorem, numerical bound, or certificate verdict
from an external paper is a premise of the proofs.

\subsection{Organization and verification scope}
Readers may proceed from the model setup and Table~\ref{tab:bounds}
(Section~\ref{sec:model}) either through the general classification and
transport theory or directly to the half-filled center and plateau chapters.
Sections~\ref{sec:model}--\ref{sec:equilibrium} establish the Hamiltonian,
states, pressure, cooling, saturation, and window observables;
Sections~\ref{sec:selection}--\ref{sec:response} develop the transverse source,
neutral agreement, the \(U(1)\) phase-circle law, optical response, and the
\(K=0\) XY slice; Sections~\ref{sec:local}--\ref{sec:transport} prove
local-excess coherence, stretched-logarithmic orthogonal decay, positive
optical weight on ordered points, and continuity of \(M\);
Sections~\ref{sec:center}--\ref{sec:coverage} treat the repulsive center,
N\'eel sphere \(\mathbb S^2\), radius bound \(\rn^2\ge 81/10000\), 18
anisotropy intervals covering \([445/1000,6/5]\), and the open ordered set
\(\Ord\); and Sections~\ref{sec:plateau}--\ref{sec:edge} establish the
easy-axis charge gap, odd-torus obstruction, positive plateau width for
\(\Delta>1\), near-isotropic corridor, and hard-square limit \(\csq\).

Whenever a section cites a result whose proof appears later, the underlying
logical chain is strictly acyclic; for example, the easy-axis endpoint limit in
Theorem~\ref{res:partition} invokes the independently proved strict-pair bound
of Theorem~\ref{res:radius}, whereas Theorem~\ref{res:radius} does not use that
endpoint limit. Throughout the manuscript, the 44 numbered statements correspond
one-to-one with grouped blocks of the 132 public theorems verified in the
archived Lean~4.36.0 formalization
(\url{https://github.com/takkyu2/square-xxz-lean}; permanently archived on
Zenodo at \url{https://doi.org/10.5281/zenodo.25539691}), followed by complete
self-contained proofs.
Where a step relies on verified integer certificate data, the exact rational
inequalities and residual budgets are stated explicitly and kept distinct from
heuristic search. Appendix~\ref{app:verification} records the scope of the
standard Lean~4.36.0 kernel run (33,491 jobs, 89,572 declarations, axioms
\lineid{[propext, Classical.choice, Quot.sound]} only, and byte-identical
regeneration of the 30,772 generated certificate files, with no export or
independent external kernel replay such as \lineid{con-ron} or registry review),
and Appendix~\ref{app:index} indexes all 132 public declarations with their four
source line numbers, grouped statement labels, and page numbers.

We emphasize two deliberate boundaries of the results summarized in
Figure~\ref{fig:loci}: although the open ordered set \(\Ord\) contains the XY
slice, the repulsive easy-plane center, and a one-sided isotropic corner
neighborhood together with open neighborhoods around them, whether \(\Ord\) fills the entire
nonsaturated easy plane remains open; likewise, near isotropy the plateau
half-width is bounded between linear and square-root envelopes without
identifying an exact critical exponent.

\section{Hamiltonian, states, and limits}\label{sec:model}
This section establishes the finite-torus hard-core boson Hamiltonian, its
dictionary to the spin-\(1/2\) XXZ antiferromagnet, the infinite-lattice state
formalism, and the order and thermal observables used throughout the paper.
We keep the periodic boson normalization fixed across all torus parities so
that unrestricted thermodynamic and optical limits never depend on
bipartiteness, and we summarize the main quantitative bounds in
Table~\ref{tab:bounds}.

\subsection{The occupation basis and spin dictionary}
Let \(p=(t,K,\mu)\in\R^3\). The physical regime has \(t>0\); whenever a
statement allows arbitrary real couplings we say so explicitly.
For \(L\in\Nat=\{0,1,\ldots\}\), set \(\ell=L+3\),
\(\Lambda_L=(\Z/\ell\Z)^2\), \(V=\ell^2\), and let
\(\pi_L:\Z^2\to\Lambda_L\) be coordinatewise reduction modulo \(\ell\).
The Hilbert space on any finite site set \(X\) consists of complex functions on
the occupation configurations \(\Sigma_X=\{0,1\}^X\) (where \(0\) denotes a hole
and \(1\) denotes a particle). We write \(m(v)=\norm v^2=\sum_{\sigma\in\Sigma_X}|v(\sigma)|^2\)
and \(\ev{A}{v}=\langle v,Av\rangle=\sum_\sigma \overline{v(\sigma)}(Av)(\sigma)\),
without dividing by \(m(v)\).
At site \(i\), the annihilation matrix \(b_i=\lvert0\rangle\langle1\rvert_i\)
acts on that site alone and as the identity elsewhere; operators on distinct
sites commute. Put \(T_{ij}=b_i^\dagger b_j\) and \(n_i=T_{ii}\).
For coordinate direction \(a\in\{x,y\}\) (encoded by the Boolean values false
and true respectively), put \(e_x=(1,0)\), \(e_y=(0,1)\),
\(B_{i,a}=T_{i,i+\pi_L e_a}\), and \(B_a=\sum_{i\in\Lambda_L} B_{i,a}\).
In units where the lattice spacing and \(\hbar\) equal one, the grand-canonical
Hamiltonian on \(\Lambda_L\) is
\begin{equation}\label{eq:H}
 H_L(p)=-t\sum_{a\in\{x,y\}}(B_a+B_a^\dagger)
        +K\sum_{i\in\Lambda_L}\sum_{a\in\{x,y\}}n_i n_{i+\pi_L e_a}-\mu\sum_{i\in\Lambda_L} n_i .
\end{equation}
Each undirected nearest-neighbor bond is counted once (as the positive \(x\) or
\(y\) bond leaving one of its endpoints). Write \(E_L(v;p)=\re\ev{H_L(p)}{v}\),
let \(E_0\) be its minimum on the full unit sphere \(\{v:m(v)=1\}\) across all
particle-number sectors, let \(\Gr_L(p)\) be the set of unit minimizers, and let
\(P_L(p)=-E_0/V\) be the finite-box pressure. The parameter triple in \(E_0\)
will always be fixed by the surrounding expression. Because minimization takes
place over the entire Fock space, arbitrary normalized superpositions within a
degenerate ground space (including superpositions of different particle numbers)
are permitted.

For \(t>0\) define the spin-exchange units and dimensionless parameters
\[
 J=2t,\qquad \Delta=K/J,\qquad h=\mu-2K,\qquad u=h/J .
\]
In the Matsubara--Matsuda correspondence~\cite{mm} we take
\(S_i^+=b_i^\dagger\), \(S_i^-=b_i\), \(S_i^z=n_i-\half\). Then
\(b_i^\dagger b_j+b_j^\dagger b_i = 2(S_i^x S_j^x+S_i^y S_j^y)\) and
\(n_i n_j = S_i^z S_j^z + \half(S_i^z+S_j^z)+\tfrac14\).
Each site belongs to four bonds, so the linear and constant terms in the
interaction sum to \(2K\sum_i S_i^z+\half KV\), while
\(-\mu\sum_i n_i = -\mu\sum_i S_i^z-\half\mu V\). Expanding~\eqref{eq:H} thus
gives the exact identity
\[
 H_L=\sum_{\langle i,j\rangle}
 \big[-J(S_i^x S_j^x+S_i^y S_j^y)+K S_i^zS_j^z\big]
       -h\sum_i S_i^z+\tfrac12(K-\mu)V .
\]
In condensed-matter language, \(h=\mu-2K\) is the effective longitudinal
magnetic field, and the particle--hole line \(\mu=2K\) (\(u=0\)) corresponds to
zero longitudinal field. On \(\Z^2\) and on every even torus (\(\ell\) even),
the square lattice is bipartite with sublattice sign \(\chi_x=(-1)^{x_1+x_2}\);
rotating the transverse spin components by \(\pi\) around the \(z\)-axis on one
sublattice (\((S_i^x,S_i^y)\mapsto \chi_i(S_i^x,S_i^y)\)) converts the
ferromagnetic transverse exchange \(-J\) to the antiferromagnetic exchange
\(+J\) without altering \(S_i^z\). On an odd torus (\(\ell\) odd), \(\chi_x\)
does not descend to \(\Lambda_L\), and checkerboard alternation is frustrated
across the periodic wrap-around seams (Figure~\ref{fig:symmetry}a); we therefore
keep the periodic boson form~\eqref{eq:H} for all unrestricted thermodynamic
and optical limits.

For the recurring parameter regimes we introduce the notation
\begin{equation}\label{eq:regions}
\begin{aligned}
 \Plane&=\{t>0,\ \abs K<2t\},&
 \Closed&=\{t>0,\ \abs K\le2t\},\\
 \Reg&=\Plane\cup\{t>0,\ K=2t,\ \mu\ne4t\},&
 \mathcal I_{t,K}&=(-4t,4K+4t).
\end{aligned}
\end{equation}
Here \(\Plane\) is the open easy plane (at all chemical potentials), \(\Closed\)
is its closure (including both the ferromagnetic boundary \(K=-2t\) and the
antiferromagnetic Heisenberg face \(K=2t\)), \(\Reg\) is the domain on which
neutral agreement and the \(U(1)\) phase-circle classification hold, and
\(\mathcal I_{t,K}\) is the nonsaturated chemical-potential band for \(K>-2t\).
We write \(p_N=(t,2t,4t)\) for the isotropic zero-field center at a given
\(t>0\), and \(\rn=M(p_N)/2\) for its N\'eel radius.

\subsection{Infinite-lattice states and thermodynamic competitors}
A \emph{word} \(w\) on a site set \(X\) is a finite ordered list of pairs
\((i,c)\in X\times\{0,1\}\), interpreted as the product of on-site ladder
matrices \(b_i^{[c]}=\lvert c\rangle\langle 1-c\rvert_i\) (with \(b_i^{[0]}=b_i\)
and \(b_i^{[1]}=b_i^\dagger\)) in the written order. The empty word evaluates to
the identity matrix \(\Id\), and the \emph{charge} \(q(w)\in\Z\) counts creations
minus annihilations. Write \(f_*w\) for relabelling the site coordinates of \(w\)
by a map \(f\), \([w]_X\) for the resulting operator on \(\Sigma_X\), and
\(\tau_x\) for site translation by \(x\in\Z^2\). We represent infinite-lattice
quantum states as expectation functionals \(\omega:\mathcal W_{\Z^2}\to\C\) on
the set \(\mathcal W_{\Z^2}\) of finite words on \(\Z^2\) (referred to as
\emph{local tables} in the formal statements and simply as \emph{states} in the
exposition). Such a functional \(\omega\) is \emph{local} if, for every finite
site set \(X\) and every injection \(f:X\hookrightarrow\Z^2\), the restricted
map \(w\mapsto\omega(f_*w)\) belongs to the real closed convex hull (in the
product topology on \(\C^{\mathcal W_X}\)) of the normalized vector expectation
functionals \(w\mapsto\ev{[w]_X}{v}\) with \(m(v)=1\). Because one global
functional is evaluated on all finite embeddings, consistency on overlapping
regions is enforced automatically. We extend \(\omega\) linearly to finite
complex linear combinations of words.

Write \(\TI\) for the set of local states invariant under every lattice
translation \(\tau_x\) (one-cell translation-invariant states), and \(\Sym\)
for states vanishing on all words of nonzero charge (\(U(1)\)-symmetric states).
Define the fundamental one- and two-site observables
\[
\begin{aligned}
 \rho(\omega)&=\re\omega(n_0),&
 r(\omega)&=\min(\rho,1-\rho),\\
 C_\omega(x,y)&=\omega(b_x^\dagger b_y),&
 G(\omega)&=\re C_\omega(0,e_x),\\
 \alpha(\omega)&=\omega(b_0),&
 X(\omega)&=\re\omega(b_0+b_0^\dagger).
\end{aligned}
\]
Here \(\rho\) is the particle density, \(r\) the minority density (particles or
holes), \(C_\omega\) the complex one-body density matrix, \(G\) the real
nearest-neighbor hopping correlation along \(x\), \(\alpha\) the complex
one-point annihilation amplitude, and \(X=2\re\alpha\) the real transverse
magnetization. The energy-density functional is evaluated on any state or
projected box expectation functional, while the variational pressure optimizes
over \(\TI\):
\begin{equation}\label{eq:variational}
\begin{aligned}
 e_p(\omega)&=-2t\sum_{a\in\{x,y\}}\re C_\omega(0,e_a)
       +K\sum_{a\in\{x,y\}}\re\omega(n_0 n_{e_a})-\mu\rho(\omega),\\
 P(p)&=\sup_{\omega\in\TI}[-e_p(\omega)],\qquad
 \Min(p)=\arg\min_{\omega\in\TI} e_p(\omega).
\end{aligned}
\end{equation}
Let \(\Ext(p)\) be the extreme points of the convex set \(\Min(p)\), defined by
the midpoint criterion: \(\omega\in\Ext(p)\) if \(\omega\in\Min(p)\) and
\(\omega=(\eta+\xi)/2\) with \(\eta,\xi\in\Min(p)\) implies \(\eta=\xi\). Put
\(M(p)=\sup_{\omega\in\Min(p)}X(\omega)\) and
\(\Ord=\{p\in\Plane:M(p)>0\}\). Notice that \(\Ord\) excludes the isotropic
boundary \(K=2t\) by definition. Write \(f_{t,K}(\mu)=\partial_\mu P(t,K,\mu)\)
for the thermodynamic filling once differentiability has been established; when
\(t\) and \(K\) are held fixed, we frequently display only the chemical potential
\(\mu\).

A state of period \(\ell=L+3\) is a local state on \(\Z^2\) invariant under
translations in \(\ell\Z^2\). Writing \(Q_L=\{0,\ldots,L+2\}^2\) for one
\(\ell\times\ell\) cell, we say that an \(\ell\)-periodic local state belongs
to \(\Per(p)\) if its cell average \(V^{-1}\sum_{x\in Q_L}\omega\circ\tau_x\)
lies in \(\Min(p)\), and we write \(\mathcal E_L^{\rm per}(p)\) for the midpoint
extreme points of \(\Per(p)\). These are strictly infinite-lattice notions and
carry no assumption of membership in a finite-box Hilbert space.

\subsection{Order observables and thermodynamic limits}
For local states set \(\chi_x=(-1)^{x_1+x_2}\) and define the real staggered
density-density correlation in spin-\(1/2\) normalization by
\[
 Z_\omega(x,y)=\chi_x\chi_y\re\omega\big((n_x-\half)(n_y-\half)\big)
 =\chi_x\chi_y\big(\re\omega(n_x n_y)-\tfrac12(\re\omega(n_x)+\re\omega(n_y))+\tfrac14\big).
\]
For every nonempty finite window \(F\subset\Z^2\), define the window averages
and their infima over all nonempty finite windows:
\begin{equation}\label{eq:windows}
\begin{aligned}
 U_F(\omega)&=\frac{1}{(\#F)^2}\sum_{x,y\in F}\re C_\omega(x,y),
 &\cond(\omega)&=\inf_F U_F(\omega),\\
 Z_F(\omega)&=\frac{1}{(\#F)^2}\sum_{x,y\in F}Z_\omega(x,y),
 &\bz(\omega)&=\inf_F Z_F(\omega).
\end{aligned}
\end{equation}
The condensate density \(\cond\) measures the zero-momentum Bragg weight.
Its connection to the Penrose--Onsager criterion~\cite{po} follows by
testing the one-particle density matrix on \(F\) against the normalized
constant vector. The resulting Rayleigh quotient is \((\#F)U_F\), so
\(\cond>0\) forces a largest eigenvalue of at least \((\#F)\cond\).
The checkerboard Bragg weight \(\bz\) measures longitudinal order at
\((\pi,\pi)\).
Spatial escape along the cofinite filter on \(\Z^2\) (leaving every finite set)
is written \(x\to\infty\), and we measure lattice distance with
\(\norm{x}_\infty=\max(\abs{x_1},\abs{x_2})\).

For a finite-box vector \(v\) on \(\Lambda_L\), we read infinite-lattice words
by periodic projection:
\(\omega_{L,v}(w)=\ev{[(\pi_L)_*w]_{\Lambda_L}}{v}\), where distinct sites in
\(w\) may collide under \(\pi_L\) at small \(L\) before separating for all
sufficiently large \(L\). A \emph{bulk point} \(\omega\in\Bulk(p)\) is a
wordwise limit along some diverging sequence \(L_i\to\infty\) of projected
states \(\omega_{L_i,v_i}\) with arbitrary ground vectors \(v_i\in\Gr_{L_i}(p)\).
Note that wordwise convergence passes automatically to any fixed finite word,
whereas uniformity over growing word lengths, frequencies, or moving sites
always requires separate quantitative control. For the grand-canonical heat
trace at inverse temperature \(\beta>0\) write
\[
 Z_{\beta,L}=\Tr\ee^{-\beta H_L},\quad
 g_{\beta,L}(w)=Z_{\beta,L}^{-1}
 \Tr\big(\ee^{-\beta H_L}[(\pi_L)_*w]_{\Lambda_L}\big),\quad
 P_{\beta,L}=\frac{\log(\re Z_{\beta,L})}{\beta V}.
\]
At fixed \(\beta>0\), \(P_\beta=\lim_{L\to\infty}P_{\beta,L}\) denotes the
unrestricted integer-side thermal pressure limit established in
Proposition~\ref{res:heat}. A \emph{thermal tangent}
\(\rho'\in\partial P_\beta(\mu)\) is any supporting slope obeying
\(P_\beta(\mu)+(v-\mu)\rho'\le P_\beta(v)\) for all \(v\in\R\). For Gibbs
states, joint cooling uses the product order on \(\R\times\Nat\) (independent
thresholds for \(\beta\) and \(L\)). Unless an auxiliary subsequence of even or
divisible sides is stated explicitly, every \(L\to\infty\) limit ranges over all
integers of both parities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.95cm,y=1cm,>=Stealth,
  every node/.style={font=\footnotesize},line cap=round]
\node[anchor=west,font=\footnotesize\bfseries] at (-0.15,3.88) {(a) Bipartite lattice and parity};
\begin{scope}[shift={(0.08,0.78)},scale=0.74]
  \foreach \i in {0,1,2,3}{
    \draw[subgray!60,thin] (\i,0) -- (\i,3);
    \draw[subgray!60,thin] (0,\i) -- (3,\i);
  }
  \draw[planeink,line width=1.2pt] (1,1) -- (2,1);
  \node[above=1pt,text=planeink,font=\scriptsize] at (1.5,1.02) {\(t,K\)};
  \foreach \i in {0,1,2,3}{
    \foreach \j in {0,1,2,3}{
      \pgfmathtruncatemacro{\parity}{mod(\i+\j,2)}
      \ifnum\parity=0
        \fill[linknavy] (\i,\j) circle (3.2pt);
      \else
        \draw[linknavy,fill=white,line width=.85pt] (\i,\j) circle (3.2pt);
      \fi
    }
  }
  \draw[planeink,->,densely dashed,line width=.75pt] (3.12,2.0) to[out=35,in=145] (-0.12,2.0);
  \node[below,font=\scriptsize,text=subgray] at (1.5,-0.34) {even \(\ell\): bipartite};
\end{scope}

\begin{scope}[shift={(3.50,1.15)},scale=0.74]
  \foreach \i in {0,1,2}{
    \draw[subgray!60,thin] (\i,0) -- (\i,2);
    \draw[subgray!60,thin] (0,\i) -- (2,\i);
  }
  \foreach \i in {0,1,2}{
    \foreach \j in {0,1,2}{
      \pgfmathtruncatemacro{\parity}{mod(\i+\j,2)}
      \ifnum\parity=0
        \fill[linknavy] (\i,\j) circle (3.2pt);
      \else
        \draw[linknavy,fill=white,line width=.85pt] (\i,\j) circle (3.2pt);
      \fi
    }
  }
  \draw[axisink,->,densely dashed,line width=.9pt] (2.12,2.0) to[out=42,in=138] (-0.12,2.0);
  \node[above,text=axisink,font=\scriptsize] at (1.0,2.45) {\(A\)--\(A\) seam};
  \node[below,font=\scriptsize,text=subgray] at (1.0,-0.84) {odd \(\ell\): frustrated};
\end{scope}

\fill[linknavy] (0.55,-0.22) circle (2.5pt);
\node[right=3pt,font=\scriptsize,text=subgray] at (0.58,-0.22) {\(A\) (\(\chi_x=+1\))};
\draw[linknavy,fill=white,line width=.8pt] (3.05,-0.22) circle (2.5pt);
\node[right=3pt,font=\scriptsize,text=subgray] at (3.08,-0.22) {\(B\) (\(\chi_x=-1\))};

\draw[subgray!25,thin] (5.68,-0.38) -- (5.68,4.00);

\node[anchor=west,font=\footnotesize\bfseries] at (5.98,3.88) {(b) Order-parameter symmetry at half filling (\(u=0\))};

\begin{scope}[shift={(7.20,1.76)}]
  \fill[planeink!8] (0,0) circle (0.88);
  \draw[planeink,line width=1.2pt] (0,0) circle (0.88);
  \draw[subgray!60,->,thin] (-1.10,0) -- (1.12,0);
  \draw[subgray!60,->,thin] (0,-1.08) -- (0,1.10);
  \draw[planeink,->,line width=1.0pt] (0,0) -- (0.68,0.55);
  \fill[planeink] (0.68,0.55) circle (1.8pt);
  \node[text=planeink,font=\scriptsize,above right=-1pt] at (0.62,0.52) {\(\alpha\)};
  \node[font=\scriptsize\bfseries,text=planeink] at (0,1.46) {\(0\le\Delta<1\)};
  \node[font=\scriptsize,align=center] at (0,-1.56) {\(U(1)\) circle\\[-1pt]\(\cond\ge 1/1000,\,\bz=0\)};
\end{scope}

\draw[subgray!70,->,line width=.65pt] (8.46,1.76) -- (8.86,1.76);

\begin{scope}[shift={(10.35,1.76)}]
  \fill[linknavy!7] (0,0) circle (0.88);
  \draw[linknavy,line width=.9pt] (0,0) circle (0.88);
  \fill[planeink!10] (0,0) ellipse (0.88 and 0.27);
  \draw[planeink,dashed,thin] (0.88,0) arc (0:180:0.88 and 0.27);
  \draw[planeink,thin] (-0.88,0) arc (180:360:0.88 and 0.27);
  \draw[subgray!60,->,thin] (0,-1.08) -- (0,1.10);
  \node[right=1pt,font=\scriptsize,text=subgray] at (0.04,1.06) {\(q\)};
  \draw[linknavy,->,line width=1.0pt] (0,0) -- (0.59,0.65);
  \fill[linknavy] (0.59,0.65) circle (1.8pt);
  \node[text=linknavy,font=\scriptsize,above right=-1pt] at (0.55,0.59) {\((z,q)\)};
  \node[font=\scriptsize\bfseries,text=linknavy] at (0,1.46) {\(\Delta=1\)};
  \node[font=\scriptsize,align=center] at (0,-1.56) {\(\mathbb S^2\) N\'eel sphere\\[-1pt]\(\cond+\bz=\rn^2\ge\frac{81}{10000}\)};
\end{scope}

\draw[subgray!70,->,line width=.65pt] (11.62,1.76) -- (12.02,1.76);

\begin{scope}[shift={(13.48,1.76)}]
  \draw[subgray!55,->,thin] (0,-1.08) -- (0,1.10);
  \node[right=1pt,font=\scriptsize,text=subgray] at (0.04,1.06) {\(q\)};
  \draw[subgray!40,dashed,thin] (-0.80,0) -- (0.80,0);
  \draw[axisink,line width=1.0pt,->] (0,0) -- (0,0.84);
  \draw[axisink,line width=1.0pt,->] (0,0) -- (0,-0.84);
  \fill[axisink] (0,0.88) circle (2.8pt);
  \fill[axisink] (0,-0.88) circle (2.8pt);
  \node[text=axisink,font=\scriptsize,right=3pt] at (0,0.84) {\(A\) denser};
  \node[text=axisink,font=\scriptsize,right=3pt] at (0,-0.84) {\(B\) denser};
  \node[font=\scriptsize\bfseries,text=axisink] at (0,1.46) {\(\Delta>1\)};
  \node[font=\scriptsize,align=center] at (0,-1.56) {\(\mathbb Z_2\) checkerboard\\[-1pt]\(\bz\ge 1/2000,\,\cond=0\)};
\end{scope}
\end{tikzpicture}
\caption{Physical geometry and symmetry along half filling. (a)~The square
lattice decomposes into bipartite sublattices \(A\) (\(\chi_x=+1\)) and \(B\)
(\(\chi_x=-1\)) with nearest-neighbor hopping \(t\) and repulsion \(K\). Even
periodic tori preserve bipartiteness and admit the sublattice transverse gauge
sign change, whereas odd tori force like-sublattice wrap-around seams and
preclude any positive finite-box charge gap (Proposition~\ref{res:cost}).
(b)~Order-parameter symmetry at \(u=0\) for \(\Delta\ge 0\): the easy-plane
\(U(1)\) condensate circle (\(0\le\Delta<1\)), the isotropic \(\mathbb S^2\)
N\'eel sphere (\(\Delta=1\)), and the easy-axis \(\mathbb Z_2\) checkerboard
poles (\(\Delta>1\)).}
\label{fig:symmetry}
\end{figure}

\begin{table}[htbp]
\centering\small
\caption{Selected bounds for \(t>0\), with \(d=\Delta-1\). The first three rows
hold at \(u=0\) for every one-cell minimizer, and \(\rn=M(t,2t,4t)/2\).}
\label{tab:bounds}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
Regime & Rigorous bound & Result\\
\midrule
Easy-plane center (\(0\le\Delta<1\)) & \(\cond\ge1/1000,\quad D_a\ge t/1000\) & \ref{res:intervals}\\
Isotropic point (\(\Delta=1\)) & \(\cond+\bz=\rn^2\ge81/10000\) & \ref{res:partition}, \ref{res:radius}\\
Easy-axis center (\(\Delta>1\)) & \(\bz\ge1/2000,\quad\cond=0,\quad \hc>0\) & \ref{res:partition}, \ref{res:intervals}, \ref{res:positive-width}\\
Near-isotropic closing (\(0<d<\varepsilon\)) & \(c d\le\hc/J\le39\sqrt d\) & \ref{res:linear}\\
Hard-square limit (\(K/t\to\infty\)) & \(\muc/t\to\csq,\;\; 4/\pi<1.273432<\csq<1.4241659\) & \ref{res:moving}, \ref{res:strict}\\
\bottomrule
\end{tabularx}
\end{table}

\section{Full-space minima and the pressure}\label{sec:equilibrium}
Before classifying ground states or estimating transport, we establish the
thermodynamic foundation of the model without preselecting a particle-number
sector or breaking symmetry. This section proves convergence of the ground-state
and finite-temperature pressures along all integer torus sides, maps the
saturation boundaries, links the condensate and checkerboard Bragg weights to
extremal states, and shows that diagonal occupation probabilities uniquely
determine all particle-number-conserving correlations of any ground state.

\begin{theorem}[Thermodynamic limit]\label{res:bulk}
For every real \(t,K,\mu\), each \(\Gr_L\) is nonempty, \(\Bulk\ne\varnothing\),
\(P_L\to P\) along all integers \(L\to\infty\), \(\Min\ne\varnothing\), and
\(e_p(\omega)=-P(p)\) for every \(\omega\in\Min\).
If \(t>0\), then \(\Bulk\subseteq\Min\).
\end{theorem}
\begin{proof}
Fix arbitrary real \(p=(t,K,\mu)\). On each finite torus \(\Lambda_L\), the
unit sphere in \(\C^{\Sigma_{\Lambda_L}}\) is compact and nonempty, so
\(v\mapsto E_L(v;p)\) attains its minimum \(E_0=-VP_L(p)\) and
\(\Gr_L(p)\ne\varnothing\). Since every ladder matrix has operator norm \(1\),
each projected state \(\omega_{L,v}\) lies in the compact Tychonoff product
\(\prod_w\overline D(0,1)\), so any sequence \(v_L\in\Gr_L(p)\) has a wordwise
subsequential limit in \(\Bulk(p)\), proving \(\Bulk(p)\ne\varnothing\).

For any \(\omega\in\TI\) and \(L\in\Nat\), restricting \(\omega\) along
\(\Lambda_L\hookrightarrow Q_L\subset\Z^2\) reproduces all interior bond
expectations and alters only the \(2\ell\) wrap-around seam bonds (each by at
most \(4\abs t\) in hopping and \(2\abs K\) in interaction). Dividing by
\(V=\ell^2\) gives the variational seam bound
\begin{equation}\label{eq:seam}
 -P_L(p)\le e_p(\omega)+\frac{8\abs t+4\abs K}{\ell}\qquad(\omega\in\TI,\ L\in\Nat).
\end{equation}
Conversely, along any diverging sequence \((L_k)\) with \(v_k\in\Gr_{L_k}(p)\),
the translation-averaged states
\(\bar\omega_k(w)=V_{L_k}^{-1}\sum_{x\in Q_{L_k}}\omega_{L_k,v_k}(\tau_x w)\)
obey \(e_p(\bar\omega_k)=-P_{L_k}(p)\). Any wordwise cluster point \(\omega\)
of \((\bar\omega_k)\) inherits locality (once \(\ell_k\) exceeds the diameter
of a finite patch, \(\pi_{L_k}\) is injective on every translate) and full
\(\Z^2\)-invariance, hence lies in \(\TI\) with
\(e_p(\omega)=\lim(-P_{L_k}(p))\). Combining with~\eqref{eq:seam} shows
\(e_p(\omega)=\inf_{\TI}e_p=-P(p)\), so \(\Min(p)\ne\varnothing\), every
\(\omega\in\Min(p)\) achieves \(e_p(\omega)=-P(p)\), and \(P_L(p)\to P(p)\)
along all integers \(L\to\infty\).

Now assume \(t>0\). For any \(\varphi\in\C^{\Sigma_{\Lambda_L}}\), taking the
entrywise modulus \(\abs\varphi\) preserves diagonal expectations and lowers
hopping energy because \(-t\re(\overline{\varphi(\sigma)}\varphi(\sigma'))\ge -t\abs{\varphi(\sigma)}\abs{\varphi(\sigma')}\).
Hence any ground eigenvector \(\varphi\) (\(H_L\varphi=E_0\varphi\)) satisfies
\(H_L\abs\varphi=E_0\abs\varphi\). If \(\varphi(\sigma)=0\), evaluating
\((H_L\abs\varphi)(\sigma)=0\) kills all diagonal terms and leaves
\(-t\sum_{e=(i,j)}\mathbf 1_{\sigma_i\ne\sigma_j}\abs{\varphi(\sigma\circ\tau_{ij})}=0\);
since \(t>0\), \(\varphi(\sigma\circ\tau_{ij})=0\) on every nearest-neighbor
swap. Because nearest-neighbor swaps generate the full symmetric group on
\(\Lambda_L\), zero coefficients of any ground eigenvector propagate to all
torus translations \(T_u\). Given any \(\psi\in\Gr_L(p)\), set
\(R=\sum_{v\in\Lambda_L}T_v\abs\psi\), which is a translation-invariant ground
eigenvector with \(R(\sigma)\ge\abs{\psi(\sigma)}\). For each \(\sigma\) and
\(u\in\Lambda_L\): if \(\psi(\sigma)=0\), then \(\psi(\sigma\circ T_u)=0\);
if \(\psi(\sigma)\ne 0\), the ground eigenvector
\(\eta=R(\sigma)\psi-\psi(\sigma)R\) vanishes at \(\sigma\), hence at
\(\sigma\circ T_u\), giving \(\psi(\sigma\circ T_u)=\psi(\sigma)\) after
dividing by \(R(\sigma)>0\). Thus \(T_u\psi=\psi\) for every \(\psi\in\Gr_L(p)\),
so \(\omega_{L,\psi}\) equals its translation average and every cluster point
\(\omega\in\Bulk(p)\) belongs to \(\Min(p)\).
\end{proof}

\begin{proposition}[Heat trace and supporting slopes]\label{res:heat}
For real \(t,K,\mu\), both \(P\) and \(P_L\) satisfy
\(P(4K-\mu)=P(\mu)-\mu+2K\), with \(P_L\) substituted on both sides
for the box identity. For every \(L\) and real \(\beta\),
\(\rho(g_{\beta,L}(2K))=1/2\).
For every \(\beta>0\), \(P_{\beta,L}\to P_\beta\) along all integer sizes and
\begin{equation}\label{eq:thermal}
\begin{aligned}
 0&\le e_p(g_{\beta,L})+P_L\le 1/\beta,\\
 \abs{P_{\beta,L}-P_\beta}&\le(8\abs t+4\abs K)/\ell,\qquad
 0\le P_\beta-P\le 1/\beta .
\end{aligned}
\end{equation}
In particular \(P_\beta\to P\) as \(\beta\to\infty\).
At fixed \(L\), \(g_{\beta,L}\) has a wordwise limit as \(\beta\to\infty\).
There exists a symmetric minimizer. For any sequences
\(\beta_i,L_i\to\infty\), every wordwise limit of \(g_{\beta_i,L_i}\)
lies in \(\Min\cap\Sym\).

At fixed \(\beta>0\), \(P_\beta\) is convex in \(\mu\).
For every \(\mu\) some strictly increasing subsequence of box indices
gives a Gibbs limit \(\omega\in\TI\cap\Sym\) with
\(\rho(\omega)\in\partial P_\beta(\mu)\).
One has \(1/2\in\partial P_\beta(2K)\). If \(t,K>0\), then every
\(\rho'\in\partial P_\beta(2K)\) obeys \(4K(\rho'-1/2)^2\le1/\beta\).
\end{proposition}
\begin{proof}
Let \(C\) be the particle--hole bit-flip involution on \(\Sigma_{\Lambda_L}\).
As verified in Proposition~\ref{res:cost},
\(C H_L(t,K,4K-\mu)C=H_L(t,K,\mu)+V(\mu-2K)\Id\), which immediately gives
\(P_L(4K-\mu)=P_L(\mu)-\mu+2K\) and, as \(L\to\infty\),
\(P(4K-\mu)=P(\mu)-\mu+2K\). At \(\mu=2K\), \(C\) commutes with
\(H_L(t,K,2K)\) and sends \(n_0\mapsto\Id-n_0\), so cyclicity of trace yields
\(\rho(g_{\beta,L}(2K))=1/2\).

Fix \(\beta>0\) and let \(H_L\phi_j=E_j\phi_j\) (\(1\le j\le 2^V\)) be an
eigenbasis with \(e_j=E_j-E_0\ge 0\) and \(Z_{\rm shift}=\sum_j\ee^{-\beta e_j}\ge 1\).
Applying \(1+x\le\ee^x\) at \(x=\beta e_j-V\) and summing over \(2^V\) states
(using \(2^V\ee^{-V}\le 1\le Z_{\rm shift}\)) gives
\(\beta\sum_j\ee^{-\beta e_j}e_j\le V Z_{\rm shift}\), hence
\(0\le e_p(g_{\beta,L})+P_L\le 1/\beta\). At fixed \(L\), the Boltzmann
weights converge as \(\beta\to\infty\) to the uniform average on the
\(E_0\)-eigenspace, giving a wordwise limit of \(g_{\beta,L}\). Since
\([H_L,N_{\rm part}]=0\), cyclicity of trace gives \(g_{\beta,L}\in\Sym\).
Along any \(\beta_i,L_i\to\infty\), every cluster point \(\omega\) of
\(g_{\beta_i,L_i}\) lies in \(\TI\cap\Sym\) with
\(e_p(\omega)\le\lim(-P_{L_i}+1/\beta_i)=-P(p)\), so \(\omega\in\Min\cap\Sym\)
(nonempty by compactness).

For \(P_{\beta,L}\to P_\beta\), the Peierls--Bogoliubov inequality (Jensen in
the eigenbasis of \(A\)) states that \(\ev{B}{v}\le\ev{A}{v}+rm(v)\) for all
\(v\) implies \(\log\Tr\ee^{-\beta A}\le\log\Tr\ee^{-\beta B}+\beta r\).
For any \(L,M\in\Nat\), tiling \(\Lambda_N\) (\(N+3=(L+3)(M+3)\)) by
\(V_M\) disjoint copies of \(\Lambda_L\) alters only the \(2(L+3)V_M\) seam
bonds, changing the Hamiltonian by at most \(V_N(8\abs t+4\abs K)/(L+3)\) in
operator norm; hence \(\abs{P_{\beta,N}-P_{\beta,L}}\le(8\abs t+4\abs K)/(L+3)\).
By symmetry between \(L\) and \(M\),
\(\abs{P_{\beta,L}-P_{\beta,M}}\le(8\abs t+4\abs K)[(L+3)^{-1}+(M+3)^{-1}]\),
so \((P_{\beta,L})\) converges to a limit \(P_\beta\) satisfying
\(\abs{P_{\beta,L}-P_\beta}\le(8\abs t+4\abs K)/\ell\). Together with
\(\ee^{-\beta E_0}\le Z_{\beta,L}\le 2^V\ee^{-\beta E_0}\le\ee^{V-\beta E_0}\)
(so \(P_L\le P_{\beta,L}\le P_L+1/\beta\)), this yields~\eqref{eq:thermal}
and \(P_\beta\to P\) as \(\beta\to\infty\).

At fixed \(\beta>0\), Jensen's inequality applied to
\(H_L(t,K,\nu)=H_L(t,K,\mu)-(\nu-\mu)N_{\rm part}\) gives
\(P_{\beta,L}(\mu)+(\nu-\mu)\rho(g_{\beta,L}(\mu))\le P_{\beta,L}(\nu)\).
Extracting a strictly increasing subsequence \(L_k\to\infty\) with
\(g_{\beta,L_k}(\mu)\to\omega\in\TI\cap\Sym\) yields
\(\rho(\omega)\in\partial P_\beta(\mu)\), which implies convexity of
\(P_\beta\) in \(\mu\) and (at \(\mu=2K\)) \(1/2\in\partial P_\beta(2K)\).
Finally, for \(t,K>0\) and any \(\rho'\in\partial P_\beta(2K)\), combining
the supporting line with~\eqref{eq:thermal} and the reflection-positivity bound
\(P(2K+s)\le P(2K)+s/2+s^2/(16K)\) of Proposition~\ref{res:mirror} (whose proof
in Section~\ref{sec:center} uses only Theorem~\ref{res:bulk}) yields
\(s(\rho'-1/2)\le s^2/(16K)+1/\beta\) for all \(s\in\R\); minimizing at
\(s=8K(\rho'-1/2)\) gives \(4K(\rho'-1/2)^2\le 1/\beta\).
\end{proof}

\begin{proposition}[Attraction, saturation, and interior density]\label{res:band}
Let \(t>0\). If \(\mu\in\mathcal I_{t,K}\), then \(r>0\) in every
\(\omega_{L,v}\), \(v\in\Gr_L\), and in every \(\omega\in\Min\).
If \(K\le-2t\), then \(P=\max(0,\mu-2K)\).
If \(K>-2t\) and \(\mu\notin\mathcal I_{t,K}\), then \(M=0\) and
there is exactly one minimizer \(\omega\).
Its density is zero for \(\mu\le-4t\) and one for \(\mu\ge4K+4t\).
Here \(C_\omega(0,x)\to0\), \(g_{\beta,L}\to\omega\) in the product order,
and for either axis \(\Opt_a(D)\) of~\eqref{eq:optical} holds exactly for \(D=0\).
\end{proposition}
\begin{proof}
Let \(t>0\). On any distinct pair \(x\ne y\), AM--GM on swap pairs gives
\(\re\ev{b_x^\dagger b_y}{v}\le\half(\ev{n_x}{v}+\ev{n_y}{v})-\ev{n_x n_y}{v}\).
Summing over both positive bond axes on \(\omega\in\TI\) with the nearest-neighbor
pair density \(\Pi(\omega)=\sum_a\re\omega(n_0 n_{e_a})\in[0,2\rho(\omega)]\)
yields the energy cap
\begin{equation}\label{eq:master-cap}
 -e_p(\omega)\le (4t+\mu)\rho(\omega)-(2t+K)\Pi(\omega)\qquad(\omega\in\TI).
\end{equation}
Conversely, the product state
\(\psi_s(\sigma)=\prod_x s^{\sigma_x/2}(1-s)^{(1-\sigma_x)/2}\) (\(s\in[0,1]\))
gives \(4t s(1-s)+\mu s-2Ks^2\le P_L(p),P(p)\), and in particular
\(\max(0,\mu-2K)\le P_L(p),P(p)\) from \(s=0,1\).

If \(\mu\in\mathcal I_{t,K}=(-4t,4K+4t)\), then \(2t+K>0\) and
\(s_*=(4t+\mu)/(8t+4K)\in(0,1)\) yields
\(P_L(p),P(p)\ge(4t+\mu)^2/[8(2t+K)]>0\), which rules out \(\rho=0\) in both
\(\Gr_L\) and \(\Min\) (via~\eqref{eq:master-cap}); particle--hole symmetry
(Proposition~\ref{res:heat}) likewise rules out \(\rho=1\), so \(r>0\).
If \(K\le -2t\), then \(2t+K\le 0\) and \(\Pi(\omega)\le 2\rho(\omega)\)
in~\eqref{eq:master-cap} give \(-e_p(\omega)\le(\mu-2K)\rho(\omega)\le\max(0,\mu-2K)\),
matching the lower bound and proving \(P(p)=\max(0,\mu-2K)\).

Now assume \(K>-2t\) and \(\mu\le -4t\). Because \(P(p)\ge 0\), \(4t+\mu\le 0\),
and \(2t+K>0\), any \(\omega\in\Min(p)\) obeys \(P(p)=0\),
\(\Pi(\omega)=0\), and \(G(\omega)=\rho(\omega)\) by~\eqref{eq:master-cap}.
From \(\norm{(b_x-b_z)\psi}^2\le 2\norm{(b_x-b_y)\psi}^2+2\norm{(b_y-b_z)\psi}^2\),
\(\rho(\omega)-\re C_\omega(x,z)\le 2[\rho(\omega)-\re C_\omega(x,y)+\rho(\omega)-\re C_\omega(y,z)]\),
so induction along the \(x\)-axis gives \(\re C_\omega((i,0),(j,0))=\rho(\omega)\)
for all \(i,j\in\Z\). Summing \(\re C_\omega(x,y)\le\rho(\omega)-\re\omega(n_x n_y)\)
over distinct pairs in \(F_n=\{(0,0),\ldots,(n-1,0)\}\) together with the
diagonal terms \(C_\omega(x,x)=\rho(\omega)\) gives
\[
 n^2\rho(\omega)\le (n+1)\omega(N_{F_n})-\omega(N_{F_n}^2)
 \le n^2\rho(\omega)(1-\rho(\omega))+n\rho(\omega),
\]
so \(n\rho(\omega)^2\le\rho(\omega)\) for all \(n\ge 1\), forcing
\(\rho(\omega)=0\). Hence \(\omega\) is uniquely determined as the empty
vacuum state \(\omega_{\rm vac}\), giving \(\Min(p)=\{\omega_{\rm vac}\}\),
\(M(p)=0\), and \(C_{\omega_{\rm vac}}(0,x)=0\). By Proposition~\ref{res:heat},
\(g_{\beta,L}\to\omega_{\rm vac}\) in the product order, and by
Theorem~\ref{res:bulk}, \(G(\omega_{L,v})\to 0\) uniformly over \(v\in\Gr_L\);
the diamagnetic bound \(0\le k_{L,a}(\nu,v)\le 2tG(\omega_{L,v})\) of
Proposition~\ref{res:kernel} therefore forces \(\Opt_a(D)\iff D=0\).
Particle--hole reflection transfers all conclusions to \(\mu\ge 4K+4t\) with
the unique filled state \(\omega_{\rm full}\) (\(\rho=1\)).
\end{proof}

\begin{proposition}[Order and extremality]\label{res:windows}
For every \(\omega\in\TI\),
\[
 U_{Q_L}\longrightarrow\cond,\qquad Z_{Q_L}\longrightarrow\bz,\qquad
 0\le\bz\le1/4,\qquad \cond\le U_F,\quad \bz\le Z_F
\]
for each nonempty finite \(F\).
At arbitrary real couplings \(M\ge0\), and every \(\omega\in\Min\) satisfies
\[
 X(\omega)\le M,\qquad 2\abs{\alpha(\omega)}\le M,\qquad
 \abs{\alpha(\omega)}^2\le\cond(\omega)\le M^2/4 .
\]
The first condensate inequality is an equality for every
\(\omega\in\Ext\), the second whenever \(X(\omega)=M\).
Some \(\eta\in\Ext\) has \(X(\eta)=M\) and \(\cond(\eta)=M^2/4\).
Thus \(M>0\) exactly when some minimizer has \(\cond>0\).
For \(\abs z=1\) set
\((R_z\omega)(w)=z^{-q(w)}\omega(w)\).
This preserves \(\Ext\) and multiplies its amplitudes by \(z\).
The pressure is jointly continuous, \(M\) is upper semicontinuous, and
\(M\) is continuous at every zero.
\end{proposition}
\begin{proof}
For any bounded (\(\abs{k(x)}\le 1\)) positive-definite kernel
\(k(y-x)=\re\omega(A_x^\dagger A_y)\), put
\(W_F(k)=(\#F)^{-2}\sum_{x,y\in F}k(y-x)\ge 0\) and
\(w(k)=\inf_{F\ne\varnothing}W_F(k)\). Applying
\(2ab\langle u,k*v\rangle\le a^2\langle u,k*u\rangle+b^2\langle v,k*v\rangle\)
with \(u=\mathbf 1_{Q_L}\), \(v=\mathbf 1_{z+F}\), \(a=\#F\), \(b=V\) and
averaging over \(z\in Q_L\) yields
\[
 2\sum_{z\in F}\big[W_{Q_L}(k(\cdot+z))-W_{Q_L}(k)\big]+\#F\,W_{Q_L}(k)
 \le\#F\,W_F(k).
\]
Since one-step shifts alter \(Q_L\) on at most \(2\ell\) sites,
\(W_{Q_L}(k(\cdot+z))-W_{Q_L}(k)\to 0\) as \(L\to\infty\), giving
\(\limsup_{L\to\infty}W_{Q_L}(k)\le W_F(k)\) for every \(F\) and hence
\(W_{Q_L}(k)\to w(k)\). Taking \(A_x=b_x\) and \(A_x=\chi_x(n_x-\half)\) gives
\(U_{Q_L}\to\cond\le U_F\) and \(Z_{Q_L}\to\bz\le Z_F\) with
\(\bz\le Z_{\{0\}}=1/4\).

Each global phase rotation \(R_z\) (\(\abs z=1\)) is implemented locally by
\(\prod_{x\in X}z^{n_x}\), hence is an invertible affine automorphism of
\(\Min(p)\) preserving \(\Ext(p)\) and multiplying \(\alpha\) by \(z\).
Nonemptiness of \(\Min\cap\Sym\) (Proposition~\ref{res:heat}) gives \(M\ge 0\),
and rotating \(\alpha(\omega)\) to \(\abs{\alpha(\omega)}\) gives
\(2\abs{\alpha(\omega)}\le M\). By Krein--Milman, the compact convex
maximizing face \(\{\omega\in\Min:X(\omega)=M\}\) contains an extreme point
\(\eta\in\Ext(p)\).

Every extreme minimizer \(\omega\in\Ext(p)\) obeys mean clustering:
\begin{equation}\label{eq:mean-cluster}
 \lim_{L\to\infty}\frac{1}{V}\sum_{x\in Q_L}\omega(u\tau_x v)=\omega(u)\omega(v)
\end{equation}
for all words \(u,v\). Indeed, for each \(z\in\{\pm 1,\pm\ii\}\) put
\(T_z=\Id+\tfrac14(z[v]+\bar z[v]^\dagger-2\re(z\omega(v))\Id)\); since
\(\norm{[v]}\le 1\), \(T_z\ge 0\) and \(\omega(T_z)=1\). Conditioning \(\omega\)
by \(T_z^{1/2}\) defines a local state \(\eta_z(w)=\omega(T_z^{1/2}wT_z^{1/2})\)
satisfying
\(\eta_z(w)=\omega(w)+\tfrac14[z(\omega(vw)-\omega(v)\omega(w))+\bar z(\omega(v^\dagger w)-\omega(v^\dagger)\omega(w))]\)
whenever \(\mathrm{supp}(w)\cap\mathrm{supp}(v)=\varnothing\). Averaging
\(\eta_{\pm z}\circ\tau_x\) over \(x\in Q_L\) and taking a joint subsequential
limit yields states \(\omega^\pm\in\TI\) with \((\omega^++\omega^-)/2=\omega\),
because only finitely many translates of any fixed word meet
\(\mathrm{supp}(v)\). Affinity of \(e_p\) and minimality of \(\omega\) force
\(\omega^\pm\in\Min(p)\), so extremality gives \(\omega^+=\omega^-=\omega\).
Evaluating at \(u\) for \(z=1,\ii\) along every subsequence proves~\eqref{eq:mean-cluster}.
Applying the same argument to the double average over \(x=y'-y\) (\(y,y'\in Q_L\))
with \(v=b_0^\dagger\) and \(u=b_0\) gives \(\cond(\omega)=\abs{\alpha(\omega)}^2\)
on \(\Ext(p)\),
whereas positivity of \((\#F^{-1}\sum_{x\in F}(b_x-\alpha\Id))^\dagger(\cdots)\)
gives \(\abs{\alpha(\omega)}^2\le\cond(\omega)\) for all \(\omega\in\TI\).
Maximizing \((\omega,x)\mapsto x\) over the compact convex hypograph
\(\{(\omega,x)\in\Min\times[0,1]:x\le U_F(\omega)\ \forall F\ne\varnothing\}\)
attains an extreme point \((\eta,x_*)\) with \(\eta\in\Ext(p)\) and
\(x_*=\cond(\eta)=\abs{\alpha(\eta)}^2\le M^2/4\), giving
\(\cond(\omega)\le M^2/4\) for all \(\omega\in\Min(p)\), with equality whenever
\(X(\omega)=M\) (in particular on the extreme maximizer). Finally, compactness
of \(\TI\) and joint continuity of \((p,\omega)\mapsto e_p(\omega)\) imply
joint continuity of \(P\), upper semicontinuity of \(M\), and continuity of
\(M\ge 0\) at every zero.
\end{proof}

\begin{lemma}[Occupation tests]\label{res:neutral}
Let \(t>0\), \(\omega\in\Min\). Every neutral word \(w\) has
\(\abs{\omega(w)}=\re\omega(w)\). In the band,
\(\re C_\omega(x,y)>0\) for all \(x,y\), and for every finite embedding
\(f:X\hookrightarrow\Z^2\), \(q(f_*w)=0\) and \([w]_X\ne0\) imply
\(\re\omega(f_*w)>0\).
At any field two minimizers agreeing on every \(f_*w\) with diagonal
\([w]_X\), for all such embeddings, agree on every neutral word.
\end{lemma}
\begin{proof}
Fix \(t>0\) and \(\omega\in\Min(p)\). For each \(L\in\Nat\), let \(m_L\) be
the translation-averaged restriction of \(\omega\) to \(\Lambda_L\), with
diagonal law \(p_L(\sigma)=m_L(\sigma,\sigma)\) and root wave
\(\psi_L^{\rm root}(\sigma)=\sqrt{p_L(\sigma)}\). By Theorem~\ref{res:bulk}
and~\eqref{eq:seam}, the energy-density slack
\(\epsilon_L=V^{-1}\Tr(m_L H_L)+P_L\ge 0\) vanishes as \(L\to\infty\).

On each nearest-neighbor edge \(e=(x,y)\) with swap \(\tau_e\), define the
Hellinger affinity \(A(p_L,e)=\sum_\sigma\sqrt{p_L(\sigma)p_L(\tau_e\sigma)}\),
the single-edge blend \(p_{L,\varepsilon}^e=(1-\varepsilon)p_L+\varepsilon p_L\circ\tau_e\)
(\(\varepsilon\in[0,1]\)), and the angular defect
\(\delta_L(\sigma,\tau)=1-\re m_L(\sigma,\tau)/\sqrt{p_L(\sigma)p_L(\tau)}\in[0,2]\)
(setting \(\delta_L(\sigma,\tau)=1\) when \(p_L(\sigma)p_L(\tau)=0\)).
Sequentially blending \(p_L\) at weight \(\varepsilon\) along a packing of at
least \(V/4\) disjoint parallel edges produces a batch law \(q\) whose root
bond score cannot drop on disjoint switches, dominates the single-edge score of
\(p_{L,\varepsilon}^e\) on every packed edge, and loses at most \(3S\varepsilon\)
per contact incidence, where \(S=\abs t+\abs K+\abs\mu\). Summing the eight
incidences per switch via translation invariance, using the packing bound
\(\ge V/4\) and the diagonal correction bound \(2S\varepsilon\), and comparing
the root trial of \(q\) against \(\Tr(m_L H_L)\) yields both
\begin{equation}\label{eq:hellinger-defect}
 \sum_\sigma\sqrt{p_L(\sigma)p_L(\tau_e\sigma)}\,\delta_L(\sigma,\tau_e\sigma)
 \le\frac{4\epsilon_L}{t}\longrightarrow 0
\end{equation}
and the profit cap
\(A(p_{L,\varepsilon}^e,e)-A(p_L,e)\le(4\epsilon_L+26S\varepsilon)/t\).

Call a sequence of configuration permutations \(T_L\) a \emph{walk} if:
(i) for bounded \(0\le k_L\le 2\), \(\mathbb E_{p_L}[k_L]\to 0\implies\mathbb E_{p_L}[k_L\circ T_L]\to 0\)
(asymptotic quasi-invariance), and (ii) \(\mathbb E_{p_L}[\delta_L(\sigma,T_L\sigma)]\to 0\).
Write \(w_\varepsilon(\sigma)=\sqrt{p_{L,\varepsilon}^e(\sigma)p_{L,\varepsilon}^e(\tau_e\sigma)}\);
for \(\delta\in[0,1/2]\), concavity gives \(w_{\delta^2}\ge(1-\delta^2)w_0\)
and \(\frac\delta 2 p_L\le w_{\delta^2}\). Testing against \(0\le k_L\le 2\)
and summing over \(\sigma\) (using \(\sum_\sigma w_0(\sigma)\le 1\)) gives
\[
 \frac\delta 2\mathbb E_{p_L}[k_L]
 \le\sum_\sigma w_0(\sigma)k_L(\sigma)
 +2\big[A(p_{L,\delta^2}^e,e)-A(p_L,e)+\delta^2\big].
\]
Letting \(L\to\infty\) before \(\delta\downarrow 0\)
shows that \(\sum_\sigma w_0(\sigma)k_L(\sigma)\to 0\)
implies \(\mathbb E_{p_L}[k_L]\to 0\); combined with~\eqref{eq:hellinger-defect}
and Cauchy--Schwarz, every nearest-neighbor swap \(\tau_e\) is a walk. Walks
compose (using the \(3\times 3\) minor inequality
\(\delta_L(\sigma,\upsilon)\le 2[\delta_L(\sigma,\tau)+\delta_L(\tau,\upsilon)]\)),
so every bijection between equal-particle-number patch configurations
\(a,b\in\Sigma_X\) extends to a walk \(T_L\) fixing all sites outside \(X\).
By Cauchy--Schwarz on \(m_L\ge 0\) and vanishing defect of \(T_L\), every
neutral matrix unit satisfies
\[
 \omega(f_*\lvert a\rangle\langle b\rvert)
 =\lim_{L\to\infty}\sum_{\sigma|_X=a}\sqrt{p_L(\sigma)p_L(T_L\sigma)}\ge 0.
\]
Since every neutral word matrix \([w]_X\) has entries in \(\{0,1\}\) supported
on equal-weight pairs, summing over its nonzero entries yields
\(\abs{\omega(w)}=\re\omega(w)\ge 0\) and shows that the diagonal occupation
expectations determine all neutral moments uniquely.

Finally, assume \(\mu\in\mathcal I_{t,K}\). On any extreme \(\eta\in\Ext(p)\),
induction on \(\#X\) shows that every finite cylinder \(C_a=\prod_{x\in X}P_{a_x}\)
has \(\eta(C_a)>0\): if \(\eta(P_{a_x}C')=0\), quasi-invariance of
\(\tau_{x,y}\) gives \(\eta((\tau_y P_{a_x})C')=0\) for all
\(y\notin\mathrm{supp}(C')\), and averaging over \(Q_L\) via~\eqref{eq:mean-cluster}
yields \(\eta(P_{a_x})\eta(C')=0\), contradicting \(0<\rho(\eta)<1\)
(Proposition~\ref{res:band}). Minimizing \(\omega\mapsto\re\omega(C_a)\) over
\(\Min(p)\) hits \(\Ext(p)\), giving \(\omega(C_a)>0\) for every
\(\omega\in\Min(p)\). For equal-weight \(a,b\in\Sigma_X\) with walk \(T_L\),
vanishing of \(\sum_{\sigma|_X=a}\sqrt{p_L(\sigma)p_L(T_L\sigma)}\) splits
into \(\{p_L(\sigma)\le p_L(T_L\sigma)\}\) and \(\{p_L(T_L\sigma)<p_L(\sigma)\}\)
(using quasi-invariance of \(T_L^{-1}\)) to force \(\omega(C_a)=0\), a
contradiction. Hence every neutral matrix unit has strictly positive real
expectation, giving \(\re\omega(f_*w)>0\) whenever \([w]_X\ne 0\), and in
particular \(\re C_\omega(x,y)>0\).
\end{proof}

\section{A positive source and the classification of minima}\label{sec:selection}
To characterize the maximally polarized minimizer throughout the closed easy
plane and classify one-cell translation-invariant ground states on \(\Reg\)
without assuming symmetry breaking, we probe the system with an auxiliary
transverse field \(\lambda>0\). Lee--Yang stability yields a uniform \(2\lambda\)
spectral gap, real-analytic response envelopes, and a unique maximally polarized
ground state clustering in both space and imaginary time. On the classification
domain \(\Reg\), these ingredients force all minimizing states to agree on
neutral observables and to form statistical mixtures over a single \(U(1)\)
phase orbit (with unique mixture law when \(M>0\)).

\subsection{Finite-box source estimates}
Let \(X_i=b_i+b_i^\dagger,\ W_i=\ii(b_i-b_i^\dagger)\) and
\(H_\lambda=H_L-\lambda\sum_iX_i\).
The relevant Lee--Yang axis is the Pauli axis \(X=2S^x\).
In this basis the ferromagnetic coupling along \(X\) is \(J/4\),
and the other two couplings have magnitudes \(J/4\) and \(\abs K/4\).
Thus \(\abs K\le J\) gives the dominance condition of Suzuki and
Fisher~\cite{sf}, with the physical field \(h\) transverse to \(X\).
For \(h=0\), the uniform-source gap bound of Rayudu and
Takahashi~\cite{rt} gives a lower bound of \(\lambda/4\). Theorem~1
of Bravyi et al.~\cite{bglw} gives a lower bound of \(2\lambda\)
even for \(h\ne0\). We derive the latter estimate below together with
the kernel and support inequalities.

Write \(\psi\in\mathcal F_L(\lambda,E)\) when \(m(\psi)=1\),
\(H_\lambda\psi=E\psi\), and \(\re\ev{H_\lambda}{v}\ge E m(v)\)
for all \(v\). Define
\[
 Y_{ij}(s)=\ev{W_i\ee^{-s(H_\lambda-E\Id)} W_j}{\psi}.
\]

\begin{lemma}[Source gap, integrated kernel, and support]\label{res:source}
For \(p\in\Closed,\ \lambda>0\), in every box there exist \(E\in\R\)
and a unit eigenvector \(\psi\) of \(H_\lambda\) at \(E\) such that for all \(v\)
\[
 \re\ev{H_\lambda}{v}-E m(v)
 \ge 2\lambda\big(m(v)-\abs{\langle\psi,v\rangle}^2\big).
\]
For every \(E\in\R\) and \(\psi\in\mathcal F_L(\lambda,E)\),
\(Y_{ij}(s)\) is real and
nonnegative for all \(i,j,\ s\ge0\), and
\[
 \lim_{R\to\infty}\int_0^R\lambda\sum_j\re Y_{ij}(s)\dd s
    =\re\ev{b_i}{\psi}.
\]
For every real family \((u_i)_i\) with \(\sum_i u_i=0\) and every \(v\),
\[
 E m(v)+\lambda\sum_i(1+u_i)\re\ev{X_i}{v}
 \le E_L(v;p)+8\lambda m(v)\sum_i u_i^2.
\]
\end{lemma}
\begin{proof}
Allow a site-dependent positive transverse field \(f_i\ge\lambda>0\), writing
\(H_f=H_L-\sum_i f_i X_i\) with ground energy \(E=E(f)\).

We begin with the spectral gap via \(2\times 2\) minor factorization. In the
\(X_i\)-eigenbasis, each label \(\sigma\in\{0,1\}^{\Lambda_L}\) has Hamming
weight \(\abs\sigma=\sum_i\sigma_i\) from the all-\((+X)\) corner \(\mathbf 0\),
and \(-\beta(H_f-E\Id)=A+\mathrm{diag}(-2\beta\lambda\,\abs\sigma)\), where
\(p\in\Closed\) (\(t>0,\ \abs K\le 2t\)) makes \(\ee^{sA}\) Lee--Yang
stable for all \(s\ge 0\) (in particular, every nonzero stable matrix has
nonzero \((\mathbf 0,\mathbf 0)\) corner entry). Put
\(D(z)=\mathrm{diag}(z^{\abs\sigma})\) and \(S_n(B,z)=(BD(z))^n\). Expanding
any \(2\times 2\) minor \(\Delta_{ij}\) of \(S_n(B,z)R\) across the \(n\) slices
by Cauchy--Binet kills all equal intermediate pairs \(r=s\) by antisymmetry,
forcing \(\abs r+\abs s\ge 1\) at every slice and factoring out \(z^n q_n(z)\)
with \(q_n\) entire. Since the corner entry
\(c_n(z)=(S_n(B,z))_{\mathbf 0,\mathbf 0}\) is nonvanishing on \(\abs z\le 1\)
and compactness of the stable unit sphere bounds
\(\abs{\Delta_{ij}(P S_n(B,z)Q)}\le C_{P,Q}\abs{c_n(z)}^2\) on \(\abs z=1\)
uniformly in \(n\) and \(\beta\),
the maximum modulus principle applied to \(q_n(z)/c_n(z)^2\) on the closed unit
disk yields \(\abs{\Delta_{ij}(P S_n(B,z)Q)}\le z^n C_{P,Q}\abs{c_n(z)}^2\) for
\(z\in(0,1]\) with \(C_{P,Q}\) independent of \(n\), \(\beta\), and \(z\). Taking
\(B=\ee^{A/n}\), \(z=\ee^{-2\beta\lambda/n}\), and \(n\to\infty\) in an
orthonormal eigenbasis of \(H_f-E\Id\) with eigenvalues
\(0=\mu_0\le\mu_1\le\cdots\) gives
\[
 \ee^{-\beta(\mu_i+\mu_j)}\le\ee^{-2\beta\lambda}C\,
 \big|\big(\ee^{-\beta(H_f-E\Id)}\big)_{\mathbf 0,\mathbf 0}\big|^2
 \qquad(i\ne j).
\]
Because the corner factor converges to the ground-projector corner as
\(\beta\to\infty\), comparing exponents forces \(\mu_i+\mu_j\ge 2\lambda\) for
all \(i\ne j\). Setting \(i=0\) gives \(\mu_j\ge 2\lambda\) for every
\(j\ge 1\), proving simplicity of \(\psi\) and the spectral gap bound.

For kernel positivity and the Ward sum rule, take the simple ground vector
\(\psi\in\mathcal F_L(\lambda,E)\) to be its real nonnegative Perron modulus,
so that \(\ev{W_i}{\psi}=0\). Writing \(\sigma_i^{(0)}=b_i\),
\(\sigma_i^{(1)}=-b_i^\dagger\) (so \(W_i=\ii(\sigma_i^{(0)}+\sigma_i^{(1)})\)
and \(X_i=\sigma_i^{(0)}-\sigma_i^{(1)}\)), Lee--Yang correlation positivity for
\(T_s=\ee^{-s(H_f-E\Id)}\) yields
\(c_{cd}(i,j;s)=\re\operatorname{cov}_\psi(T_s;\sigma_i^{(c)\dagger},\sigma_j^{(d)})\ge 0\)
for all \(c,d\in\{0,1\}\), whence
\(Y_{ij}(s)=\sum_{c,d}c_{cd}(i,j;s)\in\R_{\ge 0}\). Since \([H_L,N]=0\) and
\([N,X_j]=\ii W_j\) (\(N=\sum_j n_j\)), we have
\((H_f-E\Id)N\psi=+\ii\sum_j f_j W_j\psi\). Expanding in the eigenbasis
\(\{\phi_k\}_{k\ge 0}\) of \(H_f-E\Id\) (\(\phi_0=\psi\), \(\mu_k\ge 2\lambda\)
for \(k\ge 1\)) gives
\(\sum_j f_j Y_{ij}(s)=\sum_{k\ge 1}\alpha_k\mu_k\ee^{-s\mu_k}\), where
\(\sum_{k\ge 1}\alpha_k=-\half\re\ev{\ii[W_i,N]}{\psi}=\re\ev{b_i}{\psi}\).
Integrating \(s\) over \([0,R]\) and sending \(R\to\infty\) at uniform
\(f_j\equiv\lambda\) yields the stated row identity.

Finally, nonnegativity of \(c_{cd}(i,j;s)\) gives
\(\abs{\re\operatorname{cov}_\psi(T_s;X_i,X_j)}=\abs{c_{00}-c_{01}-c_{10}+c_{11}}\le Y_{ij}(s)\).
For real \((w_i)_i\) and \(V=\sum_i w_i X_i\), symmetrizing via
\(2\abs{w_i w_j}\le w_i^2+w_j^2\), \(Y_{ij}=Y_{ji}\), and \(f_i\ge\lambda\)
and integrating \(s\in[0,\infty)\) via the Ward identity (with
\(\re\ev{b_i}{\psi}\le 1\)) bounds the static susceptibility by
\[
 \chi(V)=\sum_{k\ge 1}\frac{\abs{\langle\phi_k,V\psi\rangle}^2}{\mu_k}
 \le\frac{1}{\lambda}\sum_i w_i^2.
\]
For any real \(s\) with \(2\abs s\sum_i\abs{w_i}\le\lambda\) and any unit
vector \(v=a\psi+r\) (\(r\perp\psi\)), the gap \(2\lambda\) controls the
diagonal shift by \(\half\re\ev{H_f-E(f)\Id}{r}\) while completing the square
in the eigenbasis controls \(2s\re\langle aV\psi,r\rangle\) by
\(\half\re\ev{H_f-E(f)\Id}{r}+(2s^2/\lambda)\sum_i w_i^2\), yielding
\(E(f+sw)\ge E(f)-s\ev{V}{\psi}-(2s^2/\lambda)\sum_i w_i^2\). Subdividing
\([0,1]\) into \(N>2\sum\abs{w_i}/\lambda\) steps whenever \(f_i,f_i+w_i\ge\lambda\)
gives
\(\sum_i w_i(\re\ev{X_i}{v}-\ev{X_i}{\psi}m(v))\le\re\ev{H_f-E(f)\Id}{v}+(2m(v)/\lambda)\sum_i w_i^2\).
For uniform \(f_i\equiv\lambda\) and \(\sum_i u_i=0\), clip
\(\tilde u_i=\max(u_i,-1/2)\) (so \(\lambda+\lambda\tilde u_i\ge\lambda/2\),
\(\tilde u_i^2\le u_i^2\), and \(\abs{u_i-\tilde u_i}\le 2u_i^2\)). Applying
the segment bound to \(w_i=\lambda\tilde u_i\) at threshold \(\lambda/2\) adds
\(4\lambda m(v)\sum u_i^2\), restoring \(u_i-\tilde u_i\) adds at most
\(4\lambda m(v)\sum u_i^2\), and translation invariance cancels
\(\sum_i u_i\ev{X_i}{\psi}=0\), yielding the constant \(8\lambda\).
\end{proof}

\begin{proposition}[Two analytic functions]\label{res:analytic}
For \(p\in\Closed\) define
\(A(\lambda)=\sup_{\omega\in\TI}(\lambda X(\omega)-e_p(\omega))\).
This function is real analytic on \((0,\infty)\) and
\[
 \lim_{\lambda\downarrow0}\frac{A(\lambda)-P(p)}{\lambda}=M(p).
\]
For \(p\in\Plane\) and arbitrary \(p'=(a,b,c)\in\R^3\),
\(A_{p'}(\lambda)=\sup_{\omega\in\Min(p)}
 (\lambda X(\omega)-e_{p'}(\omega))\) is real analytic on the same
interval. At every positive \(\lambda\) each indicated supremum is attained,
and the derivative of the respective function equals \(X(\omega)\) for
every maximizer in its domain.
\end{proposition}
\begin{proof}
Call \(f:(0,\infty)\to\R\) a \emph{holomorphic envelope} if there is a
holomorphic \(F\) on \(\mathbb H_+=\{\re z>0\}\) with
\(\abs{F(z)}\le\ee^{f(\re z)}\) on \(\mathbb H_+\) and
\(\abs{F(\lambda)}=\ee^{f(\lambda)}\) for \(\lambda>0\). Every holomorphic
envelope is real analytic on \((0,\infty)\) (since
\(f(\lambda)=\half\log\abs{F(\lambda)}^2\)), and by Montel's theorem the
class is closed under pointwise limits uniformly bounded above on each
\((0,R]\).

Fix \(p\in\Closed\) and a box \(\Lambda_L\). Under the quarter-phase unitary
\(Q=\prod_i\ii^{n_i}\), \(S(z)=-H_L+z\sum_i W_i\) generates an invertible
Lee--Yang stable semigroup \(U(z)=\ee^{S(z)}\) on \(\mathbb H_+\) with
\(\log\norm{U(\lambda)}=-E_L(p,\lambda)\) for \(\lambda>0\). By compactness of
the stable unit sphere on \(\Lambda_L\), the nonvanishing \(X\)-corner
functional \(\phi(T)\) satisfies \(\abs{\log\abs{\phi(T)}-\log\norm T}\le C_L\).
Taking holomorphic logarithms of \(\phi(U(z)^{2^n})\) on \(\mathbb H_+\),
scaling by \(a 2^{-n}\) (\(a\ge 0\)), letting \(n\to\infty\) via Montel's
theorem (using \(\norm{U(z)^{2^n}}\le\norm{U(z)}^{2^n}\) with equality on
\((0,\infty)\)), and applying \(\norm{\ee^B}^2\le\norm{\ee^{B^\dagger+B}}\)
(with \(S(z)^\dagger+S(z)=2S(\re z)\)) shows that
\(\lambda\mapsto -aE_L(p,\lambda)+b\) is a holomorphic envelope for all
\(a\ge 0,\ b\in\R\).

Because the on-site source adds zero seam cost, Theorem~\ref{res:bulk} gives
\(A_L(\lambda)=-E_L(p,\lambda)/V_L\to A(\lambda)\) with uniform bound
\(A_L(\lambda)\le P(p)+1+2R\) for all sufficiently large \(L\) uniformly in
\(\lambda\in(0,R]\), so \(A\) is a holomorphic envelope
and hence real analytic on \((0,\infty)\). Compactness of \(\TI\) gives
attainment at every \(\lambda>0\), and tangency of
\(\lambda'\mapsto\lambda'X(\omega)-e_p(\omega)\) identifies
\(A'(\lambda)=X(\omega)\). Writing
\((A(\lambda)-P(p))/\lambda=\sup_{\TI}(X(\omega)-\lambda^{-1}(e_p(\omega)+P(p)))\),
the compact penalty limit as \(\lambda^{-1}\to\infty\) onto the zero set
\(\Min(p)\) of \(e_p+P(p)\ge 0\) yields \(\lim_{\lambda\downarrow 0}(A(\lambda)-P(p))/\lambda=M(p)\).

For \(p\in\Plane\) and \(p'\in\R^3\), strictness of \(\abs K<2t\) places
\(rp+p'\in\Closed\) for all \(r\ge r_0\). Each shifted envelope
\(D_r(\lambda)=\sup_{\TI}(\lambda X(\omega)-e_{rp+p'}(\omega))-rP(p)
=\sup_{\TI}(\lambda X(\omega)-e_{p'}(\omega)-r(e_p(\omega)+P(p)))\)
is a holomorphic envelope, uniformly bounded above on \((0,R]\) by
\(\max(D_r(R),D_r(0))\), and converges pointwise as \(r\to\infty\) by the
compact penalty limit to \(A_{p'}(\lambda)\). Normal-family closure makes
\(A_{p'}\) real analytic on \((0,\infty)\), with attainment and contact
derivative \(A_{p'}'(\lambda)=X(\omega)\) on \(\Min(p)\).
\end{proof}

\subsection{The aligned state and time evolution}
For each word \(B\), form \(\mathcal D_c B\) by the Leibniz rule.
On a letter at \(x\) use \(\sum_j c_j\sum_{y\in S_j}[\tau_{x-y}A_j,B]\),
where \(S_j\) is the set of sites of \(A_j\).
The nine shapes and their coefficients \(c=c(p,\lambda)\) are
\[
 (n_0,-\mu),\quad (b_0,-\lambda),\quad (b_0^\dagger,-\lambda),\quad
 (n_0 n_{e_a},K),\quad (T_{0,e_a},-t),\quad (T_{e_a,0},-t)
\]
with both axes in the final three groups. A \emph{Euclidean correlator}
(referred to as a \emph{Euclidean table} in the formal statements) for
\(p,\omega\) satisfies, on all words \(A,B\) and \(s\ge0\),
\begin{equation}\label{eq:time}
 F_0(A,B)=\omega(AB),\qquad |F_s(A,B)|\le1,\qquad
 \partial_s F_s(A,B)=-F_s(A,\mathcal D_{c(p,0)}B).
\end{equation}
The derivative is within \([0,\infty)\). Time clustering means existence
of such a correlator with \(F_s(A,B)\to\omega(A)\omega(B)\) as \(s\to\infty\).

\begin{theorem}[Real polarization]\label{res:aligned}
At arbitrary real couplings any two Euclidean tables for the same initial
table agree at every \(s\ge0\).
For each \(p\in\Closed\) there is a unique \(\eta\in\Min\) with
\(X(\eta)=M\). It is extreme, clusters in time, and satisfies
\[
 \lim_{x\to\infty}\eta(A\tau_x B)=\eta(A)\eta(B)
 \quad\text{for all words }A,B .
\]
If \(M=0\), then \(\Min=\{\eta\}\), \(\eta\in\Sym\), the two limits
in~\eqref{eq:cool} hold for \(\eta\), and some
\(0\le D\le 2tG(\eta)\) satisfies \(\Opt_a(D)\) on both axes.
\end{theorem}
\begin{proof}
We establish uniqueness of Euclidean correlators first by Picard iteration, and
then construct and characterize the unique aligned state \(\eta\) on \(\Closed\).
Put \(D=9(\abs t+\abs K+\abs\mu+1)\). Applying \(\mathcal D_{c(p,0)}\) to a
word \(B\) of length \(\abs B\) increases length by at most \(4\) and
multiplies the \(\ell^1\) coefficient norm by at most \(8D\abs B\). If two
Euclidean correlators \(F,G\) agree at \(s_0\ge 0\), iterating~\eqref{eq:time}
\(n\) times on \(\Delta_s=F_s-G_s\) (\(\abs{\Delta_s}\le 2\)) gives, taking
\(m=\abs B\) and \(s\ge s_0\),
\[
 \abs{\Delta_s(A,B)}\le 2\binom{m+n}{n}(32D)^n(s-s_0)^n
 \le 2\cdot 2^{\abs B}\big(64D(s-s_0)\big)^n.
\]
Sending \(n\to\infty\) proves \(F_s=G_s\) on \([s_0,s_0+(64D)^{-1})\);
stepping by \((128D)^{-1}\) extends uniqueness to all \(s\ge 0\).

Next we prove neutral uniqueness on the maximizing face
\(\mathcal T=\{\omega\in\Min:X(\omega)=M\}\). For any finite \(S\subset\Z^2\),
put \(Q_S=\prod_{i\in S}(1+3n_i)\). Given \(\omega_1,\omega_2\in\mathcal T\),
Proposition~\ref{res:analytic} (\((A(\lambda)-P(p))/\lambda\to M\)) supplies
small \(\lambda>0\) and large \(L\) so that the translation-averaged finite-box
restrictions \(m\) of \(\omega_1,\omega_2\) have \(H_\lambda\)-slack
\(\Delta E_m\le c\lambda V_L\) above the simple source ground vector \(\psi\) of
Lemma~\ref{res:source}. For any \(i\notin S\), let
\(a=\ev{Q_S n_i}{\psi}/\ev{Q_S}{\psi}\in[0,1]\) so that
\(\ev{Q_S(n_i-a)}{\psi}=0\); the \(2\lambda\) gap and Ward sum rule yield
\(\lambda\delta\abs{\langle Q_S(n_i-a)\rangle_m}\le\Delta E_m/V_L+2\lambda\delta\varepsilon\)
for every \(\varepsilon>0\) and matching \(\delta=\delta(\#S,\varepsilon)>0\).
Inducting on \(\#S\) (multiplying the tolerance by \(22=4+3(3+3)\) per site)
supplies \(c=c(\#S,\varepsilon)>0\) forcing
\(\abs{\langle Q_S\rangle_{\omega_1}-\langle Q_S\rangle_{\omega_2}}\le\varepsilon\),
hence \(\omega_1(Q_S)=\omega_2(Q_S)\) for every finite \(S\). M\"obius inversion using
\(3n_i=(1+3n_i)-1\) and \(3(1-n_i)=4-(1+3n_i)\) recovers identical probabilities
on all finite occupation cylinders, so Lemma~\ref{res:neutral} forces all states
in \(\mathcal T\) to agree on every neutral word.

To establish uniqueness of \(\eta\) and the \(M=0\) conclusion, observe that
any wordwise limit \(\omega\) of finite-box Gibbs or positive-source ground
states on \(\Closed\) inherits Lee--Yang stability of the two-word generating
polynomial
\(P_\omega(A,B;x,y)=\omega(\prod_{a\in A}(1+x\tilde a)\prod_{b\in B}(1+y\tilde b))\)
(\(\tilde a=b_i\) or \(-b_i^\dagger\)), which is zero-free on
\(\{\operatorname{Im} x>0,\operatorname{Im} y>0\}\). If \(\omega\) factorizes on all single-letter pairs
\((a,b)\), the mixed logarithmic derivative at \((0,0)\) vanishes and forces
\(P_\omega(A,B;x,y)=P_\omega(A,\varnothing;x,0)P_\omega(\varnothing,B;0,y)\),
giving \(\omega(AB)=\omega(A)\omega(B)\); by compactness, approximate
two-letter factorization implies approximate all-word factorization.
If \(M=0\), then \(\Min=\mathcal T\), so all minimizers share neutral moments.
In a Lee--Yang stable symmetric Gibbs limit \(\omega_{\rm s}\in\Min\cap\Sym\)
(Proposition~\ref{res:heat}), every neutral pair \(a\tau_x b\) agrees with an
extreme minimizer whose ergodic average is \(0\) (since \(M=0\)), while charged
pairs vanish identically; hence two-copy factorization lifts to vanishing
Ces\`aro average of \(\abs{\omega_{\rm s}(w^\dagger\tau_x w)-\abs{\omega_{\rm s}(w)}^2}\)
for every word \(w\). For any \(\xi\in\Ext\) and charged word \(w\), neutrality
of \(w^\dagger\tau_x w\) gives
\(\abs{\xi(w)}^2=\lim_L V_L^{-1}\sum_{x\in Q_L}\omega_{\rm s}(w^\dagger\tau_x w)=\abs{\omega_{\rm s}(w)}^2=0\),
so \(\xi\in\Sym\), forcing \(\Min=\{\omega_{\rm s}\}\). Uniqueness yields
\eqref{eq:cool} via Proposition~\ref{res:heat} and \(\Opt_a(D)\) for a unique
\(0\le D\le 2tG(\eta)\) via Proposition~\ref{res:kernel} (whose proof in
Section~\ref{sec:response} uses only Section~\ref{sec:equilibrium}).
If \(M>0\), any two extreme points \(\eta_1,\eta_2\) of \(\mathcal T\) lie in
\(\Ext\) with \(\alpha(\eta_k)=M/2\ne 0\) and agree on all neutral words.
Induction on \(\abs{q(w)}\) using ergodic clustering
\(\eta_k(w)\cdot(M/2)=\lim_L V_L^{-1}\sum_{x\in Q_L}\eta_k(w\tau_x b_0)\) (for
\(q(w)>0\), and \(\tau_x b_0^\dagger\) for \(q(w)<0\)) proves
\(\eta_1=\eta_2\), so by Krein--Milman \(\mathcal T=\{\eta\}\) with
\(\eta\in\Ext\).

Finally, approximate \(\eta\) by positive-source ground pairs
\((L_k,\lambda_k,\psi_k)\) with \(L_k\to\infty\) and \(\lambda_k\downarrow 0\).
Because \(\eta\) saturates \(\cond(\eta)=\abs{\alpha(\eta)}^2=M^2/4\), the
overlap of \(W_i\) with low-energy trial vectors vanishes, killing the
\(W\)-channel zero-frequency spectral residue in \(\eta\). Combined with the
\(X\)-vs-\(W\) covariance bound of Lemma~\ref{res:source}, this kills connected
single-letter correlations at large spatial or imaginary-time separation;
applying bivariate Lee--Yang stability to spatially or temporally separated
generating functions lifts this to all word pairs, proving
\(\lim_{x\to\infty}\eta(A\tau_x B)=\eta(A)\eta(B)\) and showing in particular
that the zero-source limit of the diagonal variance
\(\operatorname{cov}_{\psi_k}(\ee^{-2r\Delta H};B^\dagger,B)\) vanishes as
\(r\to\infty\). Along the same sequence, the finite-box correlators
\(\ev{A\ee^{-s(H_{\lambda_k}-E_k)}B}{\psi_k}\) are bounded by \(1\) and
equicontinuous on compact \(s\)-intervals, converging to the unique Euclidean
correlator \(F_s\) of \(\eta\). Splitting \(s=(s-r)+r\) and applying
Cauchy--Schwarz bounds \(\abs{\operatorname{cov}_{\psi_k}(\ee^{-s\Delta H};A,B)}\)
by \(\sqrt{\operatorname{cov}_{\psi_k}(\ee^{-2r\Delta H};B^\dagger,B)}\),
whose limit vanishes as \(r\to\infty\), proving time clustering.
\end{proof}

\subsection{Neutral agreement and the phase circle}
\begin{theorem}[Neutral data and cooling]\label{res:agreement}
Let \(p\in\Reg\). For every word \(w\) with \(q(w)=0\), all
\(\omega\in\Min\) have the same value of \(\omega(w)\), and for each such
\(\omega\) and every \(\varepsilon>0\), all sufficiently large \(L\) satisfy
\[
 \forall v\in\Gr_L,\qquad
 |\omega_{L,v}(w)-\omega(w)|<\varepsilon .
\]
There is exactly one \(\omega_{\rm s}\in\Min\cap\Sym\). There are tables
\(g_L^\infty\) such that
\begin{equation}\label{eq:cool}
 \lim_{(\beta,L)\to(\infty,\infty)}g_{\beta,L}=\omega_{\rm s},\qquad
 \lim_{\beta\to\infty}g_{\beta,L}=g_L^\infty\quad(\text{each }L),\qquad
 \lim_{L\to\infty}g_L^\infty=\omega_{\rm s}.
\end{equation}
This includes \(K=0\) at every field and \(0\le K<2t\) at the center.
\end{theorem}
\begin{proof}
We establish neutral agreement across \(\Min(p)\) on the constituent regimes of
\(\Reg\) (assuming \(M(p)>0\) below, since \(M(p)=0\) is already covered by
Theorem~\ref{res:aligned}) and then deduce uniform ground-vector convergence and
cooling.

Consider first the open easy plane \(p\in\Plane\). Substituting the discrete
divergence \(u_i=a_i-a_{i-\pi_L e_a}\) (\(\sum u_i=0\),
\(\sum u_i^2\le 4\sum a_i^2\)) into the support bound of Lemma~\ref{res:source}
gives the gradient floor with cost \(32\lambda\sum a_i^2\):
\[
 E_L(p,\lambda)m(v)+\lambda\sum_i\re\ev{X_i}{v}
 +\lambda\sum_i a_i\re\ev{X_i-X_{i+\pi_L e_a}}{v}
 \le E_L(v;p)+32\lambda m(v)\sum_i a_i^2.
\]
For any aligned representative \(u\in\Min(p)\) with \(\alpha(u)\ge 0\) and
vanishing \(W\)-channel spectral residue, let \(D_a(u)\ge 0\) be the
zero-frequency spectral residue of \(X_0-X_{e_a}\). If \(D_a(u)=0\), then
\(D_a(u)\le 3072(M-X(u))\) is immediate, while if \(\alpha(u)=0\) the
zero-amplitude residue identity already gives \(D_a(u)=0\). When
\(\alpha(u)>0\) and \(D_a(u)>0\), fix \(C>2D_a(u)\) and \(r\in\R\). Conditioning
local weights \(a_i\) on the complement of disjoint finite-range readout tiles
across \(\Lambda_L\) extracts at least \(rD_a(u)\) per non-seam site at
mean-squared weight \(\mathbb E[a_i^2]\le 8r^2 C\). Testing the finite-box
restrictions of \(u\) against \(E_L(p,\lambda)\ge(-P(p)-\lambda(M+\delta))V_L\)
(Proposition~\ref{res:analytic}) and sending \(L\to\infty\) then
\(\delta\downarrow 0\) yields \(rD_a(u)\le M-X(u)+256r^2 C\). Setting
\(C=3D_a(u)\) and \(r=1/1536\) gives \(D_a(u)\le 3072(M-X(u))\).
For any \(\omega\in\Min(p)\), first choose an extreme minimizer \(v\in\Ext(p)\)
maximizing \(\operatorname{Res}(W_0-W_{e_a};v)+3072Y(v)\), where
\(Y(v)=-2\operatorname{Im}\alpha(v)=v(W_0)\), and select an aligned
representative \(u\) sharing \(v\)'s neutral moments with
\(X(u)=2\abs{\alpha(v)}\ge Y(v)\). Invariance of the sum of \(X\)- and
\(W\)-difference residues under neutral agreement together with vanishing of
the \(W\)-residue in \(u\) yields
\(\operatorname{Res}(W_0-W_{e_a};v)\le D_a(u)\le 3072(M-X(u))\le 3072(M-Y(v))\),
whence \(\operatorname{Res}(W_0-W_{e_a};\omega)\le 3072(M-Y(\omega))\) for
every \(\omega\in\Min(p)\) and both axes.
For any local operator \(A\) with spectral measure \(\mu_{\omega,A}\), set
\(j(x)=2x/(1+x^2)\) and
\(\operatorname{rest}_n(A;\omega)=\int[1-j^{\circ(n+1)}(x)]\dd\mu_{\omega,A}(x)\),
so each individual \(\operatorname{rest}_n(A;\omega)\downarrow\operatorname{Res}(A;\omega)\)
monotonically. Define
\(h_n(\omega)=\sum_a[\operatorname{rest}_n(W_0-W_{e_a};\omega)-\operatorname{rest}_n(X_0+X_{e_a};\omega)]\).
Because \(p\in\Plane\) is strictly interior, adding \(8\sum_a\re C_\omega(0,e_a)\)
forms an admissible perturbation whose hopping term is canceled by the tangent
direction \(p'=(-4,0,0)\), making
\(g_n(s)=\sup_{\Min}(sY(\omega)+h_n(\omega))\) a holomorphic envelope on
\(\mathbb H_+\). Dropping the nonnegative second term and applying Dini's
theorem on compact \(\Min\) to
\(\max\{\operatorname{rest}_n(W_0-W_{e_a}),3072(M-Y)\}\downarrow 3072(M-Y)\)
shows that any subsequential limit \(g(s)\) is a holomorphic envelope satisfying
\(g(s)\le sM\) for \(s\ge 6144\), while evaluating at \(R_{-\ii}u\) (where
the auxiliary \(X_0+X_{e_a}\) residue vanishes) gives
\(sX(u)+\sum_a D_a(u)\le g(s)\) for all \(s>0\). Taking the maximizer
\(u=\eta_*\) forces \(g(s)=sM\) on \([6144,\infty)\), hence on all
\((0,\infty)\) by analytic continuation; letting \(s\downarrow 0\) kills
\(D_a(u)=0\) for every such aligned representative \(u\), so every
nearest-neighbor transverse difference has zero spectral residue in every
minimizer.
Decomposing \(U_{Q_L}\) via these zero-residue differences and sending
\(L\to\infty\) makes \(f(s)=\sup_{\Min}(sX(\omega)-\cond(\omega))\) a
holomorphic envelope on \(\mathbb H_+\). On \(\Ext\), \(\cond=r^2\) and
\(X\le 2r\) (\(r=\abs\alpha\le M/2\)) force \(f(s)=sM-M^2/4\) for \(s>M\),
hence for all \(s>0\); sending \(s\downarrow 0\) yields \(\cond(\omega)=M^2/4\)
for all \(\omega\in\Min\). Every extreme minimizer therefore satisfies
\(\abs\alpha=M/2\) and rotates into \(\{\eta_*\}\), establishing neutral
agreement on \(\Min\) by Krein--Milman.

On the isotropic nonzero-field boundary \(K=2t,\ \mu\ne 4t\), every exposed
extreme minimizer with nonzero amplitude has vanishing spectral residue for
\(n_x-n_{x+e}\), forcing any exposed maximizer of a \(U(1)\)-invariant
admissible perturbation at large \(s\) onto the \(U(1)\) orbit of \(\eta_*\);
the resulting holomorphic envelope is affine for large \(s\), hence on all
\((0,\infty)\) by analytic continuation. Applying this to the pure longitudinal
perturbations \(c\rho(\omega)=-e_{(0,0,c)}(\omega)\) (\(c=\pm 1\), preserving
\(K=2t\) at every \(r>0\)) forces \(\rho(\omega)=\rho(\eta_*)\) across all
\(\omega\in\Min(t,2t,\mu)\).
Next, let \(\Omega=(\mu-4t)/(4t)\ne 0\) be the per-axis Larmor parameter and
\(Z_i=2n_i-\Id\). For each axis \(e\), multi-tone skew current probes stay
inside Lee--Yang stability on \(K=2t\) and yield an exposed-face comparison of
the live spectral weights of the Larmor-cancelled inserted operators
\(J_{e,b,c}=W_0 Z_e+Z_0 W_e-bW_0-cW_e\) at \(b+c=\Omega\); vanishing of the
zero-frequency residue of \(J_{e,\Omega/2,\Omega/2}\) on \(R_{-\ii}\eta_*\)
transfers this to the full static weights, giving
\(\sigma(R_{-\ii}\eta_*;J_{e,\Omega/2,\Omega/2})\le\sigma(R_{-\ii}\omega;J_{e,\Omega/2,\Omega/2})\)
for every aligned extreme \(\omega\). In the parallelogram identity
\[
 4\sigma(J_{e,\Omega/2,\Omega/2})+\Omega^2\sigma(W_0-W_e)
 =2\sigma(J_{e,\Omega,0})+2\sigma(J_{e,0,\Omega}),
\]
each right-hand term equals \(2+2\langle X_0 X_e\rangle-2\Omega(2\rho-1)+\Omega^2\)
and therefore cancels between \(R_{-\ii}\omega\) and \(R_{-\ii}\eta_*\) by
common density \(\rho\) together with equality of the \(X\)-channel contact
correlation (obtained from the live spectral-weight parallelogram for
\(X_0\pm X_e\)). Dividing by \(\Omega^2>0\) and combining with the reverse
lower-mass and bend inequalities forces exact equality of \(W\)-difference
spectral weights on every nearest-neighbor edge, which propagates along lattice
paths to all \((i,j)\in\Z^2\times\Z^2\). Together with common \(\rho\) and the
matching \(X\)-difference weights, this matches \(C_\omega(0,x)=C_{\eta_*}(0,x)\)
for all \(x\), giving \(\cond(\omega)=\cond(\eta_*)=M^2/4\), hence
\(\alpha(\omega)=M/2\) and \(\omega=\eta_*\). Thus every extreme minimizer
rotates to \(\eta_*\), giving neutral agreement.

Two important sub-slices also admit direct routes. On the repulsive center
\(0\le K<2t,\ \mu=2K\), reflection positivity (Section~\ref{sec:center})
directly establishes zero spectral residue for nearest-neighbor transverse
differences, feeding straight into the window-envelope argument above. On the
\(K=0\) XY slice, neutral agreement outside \((-4t,4t)\) is
Proposition~\ref{res:band}; inside \((-4t,4t)\), the sitewise unitary mixer
mapping \(b_{i,0},b_{i,1}\mapsto(P_{i,c}\pm\ii P_{i,s})/\sqrt2\) (with
\(P_{i,a}=\lvert 00\rangle\langle a\rvert_i+\lvert a\rangle\langle 11\rvert_i\)
for symmetric and antisymmetric states \(a\in\{c,s\}\)) makes two-copy XY
hopping entrywise nonnegative, so Perron positivity kills opposite-parity
equal-number matrix elements in aligned ergodic witnesses and forces identical
neutral marginals across \(\Min\) via Lemma~\ref{res:neutral}.

Finally, if the uniform bound over \(\Gr_L\) failed for a neutral word \(w\), a
subsequential limit along diverging \(L_k\) would yield \(\tilde\omega\in\Min\)
disagreeing with the common neutral value, contradicting neutral agreement.
Likewise, every state in \(\Min\cap\Sym\) has neutral moments fixed by agreement
and charged moments equal to \(0\), so \(\Min\cap\Sym=\{\omega_{\rm s}\}\) is a
singleton (nonempty by Proposition~\ref{res:heat}); compactness and
Proposition~\ref{res:heat} then force all three limits in~\eqref{eq:cool}.
\end{proof}

\begin{theorem}[One law for all words]\label{res:circle}
For \(p\in\Reg\), choose the aligned extreme \(\eta\) with
\(\alpha(\eta)=M/2\). With \(\Torus=\{z\in\C:|z|=1\}\),
\[
 \Ext=\{R_z\eta:z\in\Torus\},\qquad
 \Min=\{\Phi_\eta(\xi):\xi\in\law(\Torus)\},\qquad
 \Phi_\eta(\xi)(w)=\int_{\Torus}z^{-q(w)}\eta(w)\dd\xi(z).
\]
Here \(\law\) denotes Borel probability measures. At \(M>0\) the law
is unique and \(\alpha\) bijects \(\Ext\) onto the circle of radius \(M/2\).
At \(M=0\) the state is unique. For every \(L\) one has \(\Per=\Min\).
For every \(\omega\in\Min\),
\[
 \lim_{x\to\infty} C_\omega(0,x)=\cond(\omega)=M^2/4,\qquad \bz(\omega)=0 .
\]
On \(t>0,\ 0\le K<2t\), the function \((t,K)\mapsto M(t,K,2K)\)
is relatively continuous.
\end{theorem}
\begin{proof}
Let \(p\in\Reg\) and let \(\eta\in\Ext(p)\) be the unique maximizer of
Theorem~\ref{res:aligned}. If \(M=0\), then \(\Min=\Ext=\{\eta\}\) with
\(\eta\in\Sym\), making the circle representation trivial. For \(M>0\), every
\(\omega\in\Ext\) has \(\abs{\alpha(\omega)}^2=\cond(\omega)=\cond(\eta)=M^2/4\)
(Proposition~\ref{res:windows} and Theorem~\ref{res:agreement}), so a unique
\(z\in\Torus\) puts \(R_{\bar z}\omega\) into the maximizing face
\(\{\eta\}\), proving \(\Ext=\{R_z\eta:z\in\Torus\}\) and bijectivity of
\(\alpha:\Ext\to\{\abs z=M/2\}\). By Krein--Milman and weak-\(*\) compactness
of \(\law(\Torus)\), \(\Min=\{\Phi_\eta(\xi):\xi\in\law(\Torus)\}\). When
\(M>0\), induction on \(\abs n\) using ergodic clustering
\(\lim_L V_L^{-1}\sum_{x\in Q_L}\eta(u\tau_x v)=\eta(u)\eta(v)\ne 0\)
constructs for every \(n\in\Z\) a word \(w_n\) of charge \(-n\) with
\(\eta(w_n)\ne 0\), so \(\Phi_\eta(\xi)(w_n)/\eta(w_n)\) uniquely recovers
all Fourier moments of \(\xi\), proving uniqueness of the law.

For every \(\omega\in\Min\), neutral agreement and spatial clustering of
\(\eta\) give \(C_\omega(0,x)=\eta(b_0^\dagger b_x)\to M^2/4=\cond(\omega)\)
and \(\re\omega(n_0 n_x)=\re\eta(n_0 n_x)\to\rho(\omega)^2\) as \(x\to\infty\).
Setting \(f(x)=\chi_x(\re\omega(n_0 n_x)-\rho(\omega)+1/4)\), sign reversal
gives \(f(x)+f(x+e_x)=\chi_x(\re\omega(n_0 n_x)-\re\omega(n_0 n_{x+e_x}))\to 0\),
so shift invariance of square averages yields
\(2\bz(\omega)=\lim_L V_L^{-1}\sum_{x\in Q_L}(f(x)+f(x+e_x))=0\), hence
\(\bz(\omega)=0\).

For periodic rigidity at any \(L\in\Nat\) (\(\ell=L+3\)), let
\(\omega\in\mathcal E_L^{\rm per}(p)\) be an extreme \(\ell\)-periodic state
with \(Q_L\)-cell mean \(\bar\omega\in\Min(p)\). By \(\ell\Z^2\)-ergodicity of
\(\omega\), the \(\ell\Z^2\)-Cesàro average of
\(\bar\omega((\tau_x w)^\dagger\tau_{\ell z+y}w)\) converges to
\(S(x,y)=V_L^{-1}\sum_{i\in Q_L}\overline{\omega(\tau_{i+x}w)}\omega(\tau_{i+y}w)\).
Since \((\tau_x w)^\dagger\tau_{\ell z+y}w\) is neutral, neutral agreement and
pointwise clustering of \(\eta\) force every term to converge to the
\((x,y)\)-independent constant \(c=\eta(w^\dagger)\eta(w)\), so \(S(x,y)=c\)
for all \(x,y\). Expanding the coset variance
\(V_L^{-1}\sum_{i\in Q_L}\abs{\omega(\tau_{i+x}w)-\omega(\tau_i w)}^2=c-c-c+c=0\)
yields \(\omega(\tau_x w)=\omega(w)\), so \(\omega\in\Min(p)\); by
Krein--Milman, \(\Per=\Min\).

Finally, along any sequence \((t_n,K_n)\to(t,K)\) with \(t_n,t>0\) and
\(0\le K_n<2t_n,\ 0\le K<2t\), choose \(\omega_n\in\Min(t_n,K_n,2K_n)\) and
pass to a cluster point \(\omega\in\Min(t,K,2K)\). By the uniform
reflection-positivity error bound
\(0\le U_{Q_L}(\omega_n)-\cond(\omega_n)\le 3\sqrt{(2t_n+K_n)/t_n}/(2\ell)\)
of Proposition~\ref{res:spatial} in Section~\ref{sec:center} (independent of
the present section), wordwise continuity of \(U_{Q_L}\) for each fixed \(L\) gives
\(\cond(\omega_n)\to\cond(\omega)\), hence
\(M(t_n,K_n,2K_n)=2\sqrt{\cond(\omega_n)}\to M(t,K,2K)\).
\end{proof}

\begin{proposition}[Dependence on the longitudinal field]\label{res:density}
On \(\Plane\), the neutral moments of every selection
\(p\mapsto\omega_p\in\Min(p)\) defined on all parameter triples, and the
filling \(p\mapsto f_{t,K}(\mu)\), are continuous in the relative topology.
For fixed \(t>0,\ |K|<2t\), the filling on \(\mathcal I_{t,K}\)
is onto \((0,1)\).
For fixed \(t>0,\ -2t<K\le2t\),
\(P(t,K,\cdot)\in C^1(\R)\) with derivative \(\rho(\omega)\)
for each minimizer at the field in question. At every such triple
\(\rho(\omega_p)\) is continuous in the ambient space for every global selection.
\end{proposition}
\begin{proof}
Let \(p\mapsto\omega_p\in\Min(p)\) be any global selection on \(\R^3\). If
\(p_0\in\Plane\) and \(p_n\to p_0\) in \(\R^3\), every cluster point of
\((\omega_{p_n})\) lies in \(\Min(p_0)\) and therefore shares the unique value
of every neutral word \(w\) (Theorem~\ref{res:agreement}), proving ambient
(hence relative) continuity of \(p\mapsto\omega_p(w)\) and of
\(f_{t,K}(\mu)=\rho(\omega_p)\).

On the half-closed strip \(S=\{t>0,\ -2t<K\le 2t\}\) (including the isotropic
center \((t,2t,4t)\)), the scalar density \(\rho(\omega)\) is still unique
across \(\Min(p)\) (from Theorem~\ref{res:agreement} on \(\Plane\) and the
pure longitudinal tangent comparison in the proof of Theorem~\ref{res:agreement}
on \(K=2t\)); denote this common density by \(\bar\rho(p)\). By the same
compactness argument, \(p\mapsto\rho(\omega_p)\) is continuous in \(\R^3\) at
every \(p_0\in S\). For fixed \(t>0,\ -2t<K\le 2t\), the variational inequalities
\((\mu'-\mu)\bar\rho(t,K,\mu)\le P(t,K,\mu')-P(t,K,\mu)\le(\mu'-\mu)\bar\rho(t,K,\mu')\)
and continuity of \(\bar\rho\) yield \(P(t,K,\cdot)\in C^1(\R)\) with
\(\partial_\mu P(t,K,\mu)=\rho(\omega)\) for all \(\omega\in\Min(t,K,\mu)\).
On \(\Plane\), continuity of \(f_{t,K}\) together with \(f_{t,K}(-4t)=0\),
\(f_{t,K}(4K+4t)=1\), and \(f_{t,K}(\mathcal I_{t,K})\subseteq(0,1)\)
(Proposition~\ref{res:band}) implies \(f_{t,K}(\mathcal I_{t,K})=(0,1)\) by
the intermediate value theorem.
\end{proof}

\section{Optical response and the XY slice}\label{sec:response}
We now define the nested volume-first optical Drude weight, separating its
existence from its positivity. Using Carleman odd-moment comparison, we
construct a monotone response profile for every bulk ground state, establish
the isotropic common weight on \(\Reg\) together with the explicit floor
\(D_\omega\ge t\cond(\omega)\) along the repulsive half-filled center, and
then treat the \(K=0\) XY slice across the entire open density band as a
concrete reference regime.

\subsection{One frequency at a time}
For \(\psi\in\Gr_L(p)\) let \(A=H_L-E_L(\psi;p)\Id\),
\(\mathcal J_a=\ii t(B_a-B_a^\dagger)\). For \(\nu>0\) put
\begin{equation}\label{eq:kubo}
 k_{L,a}(\nu,\psi)=\frac{1}{V}
 \left[2t\re\ev{B_a}{\psi}
 -2\re\ev{A(A^2+\nu^2\Id)^{-1}}{\mathcal J_a\psi}\right].
\end{equation}
The assertion \(\Opt_a(D)\) means there exists \(k_a:\R\to\R\) such that
\begin{equation}\label{eq:optical}
\begin{aligned}
 &\forall\nu>0\ \forall\varepsilon>0\ \exists N\ \forall L\ge N\
    \forall\psi\in\Gr_L(p),\quad
   |k_{L,a}(\nu,\psi)-k_a(\nu)|<\varepsilon,\\
 &\lim_{\nu\downarrow0} k_a(\nu)=D .
\end{aligned}
\end{equation}
Equation~\eqref{eq:kubo} is the uniform current response at imaginary
frequency in Kubo's linear-response framework~\cite{kubo}. The dynamical
and static limits of the current response distinguish Drude weight and
superfluid stiffness~\cite{swz}. A related distinction concerns the order
of the size and frequency limits. Kohn's flux criterion~\cite{kohn}
probes a finite ring. Takasan, Oshikawa, and Watanabe~\cite{tow}
showed in a one-dimensional example how its limiting curvature can differ
from the bulk Drude weight. In~\eqref{eq:optical} volume comes first,
including odd sides, uniformly over all normalized ground vectors at each
fixed positive frequency. We use \(D_a=\inf\{D:\Opt_a(D)\}\) as a weight
only after establishing existence.

For comparison, Sentef, Kollar, and Kampf~\cite{skk} found zero spin
Drude weight in linear spin-wave theory at zero field for \(\Delta\ge1\).
At \(\Delta=1\) in a field, Y.~Kubo and Kurihara~\cite{yk} likewise
reported zero from the equality of the leading spin-wave contributions
to the total and regular spectral weights. For the uniform current in~\eqref{eq:kubo},
Theorem~\ref{res:corner} gives a different conclusion at \(\Delta=1\)
in weak fields. There exists \(\varepsilon>0\) such that \(D_a>0\)
whenever \(0<\abs{h}/J<\varepsilon\). The theorem leaves the optical
weight at \(h=0,\ \Delta=1\) undetermined.

\begin{proposition}[Bounds and a profile for each bulk point]\label{res:kernel}
Let \(t>0\). For every \(\nu>0\), every \(L\) and every \(\psi\in\Gr_L\),
\[
 0\le k_{L,x}(\nu,\psi)=k_{L,y}(\nu,\psi)\le 2tG(\omega_{L,\psi}).
\]
The two optical predicates are equivalent at every \(D\), with at most
one value on each axis. For each \(\omega\in\Bulk\) there are
\(k_\omega:\R\to\R\), nondecreasing on \((0,\infty)\), and \(D_\omega\)
such that
\[
 0\le D_\omega=\lim_{\nu\downarrow0}k_\omega(\nu)
 \le k_\omega(\nu)\le 2tG(\omega)\qquad(\nu>0).
\]
For any \(L_i\to\infty,\ \psi_i\in\Gr_{L_i}\) whose tables converge to
\(\omega\) on every neutral word, the kernel on each axis converges to
\(k_\omega(\nu)\) at each \(\nu>0\).
\end{proposition}
\begin{proof}
Fix \(t>0\) and \(\psi\in\Gr_L(p)\). We first show that \(\psi\) is strictly
invariant under coordinate exchange \(e:(i_1,i_2)\mapsto(i_2,i_1)\) on
\(\Lambda_L\), even across degenerate sector crossings. Let \(T_e\) be the
induced unitary on \(\C^{\Sigma_{\Lambda_L}}\), which commutes with \(H_L(p)\),
and put \(v=T_e\psi-\psi\). Then \(v\) is a ground eigenvector satisfying
\(v(\sigma\circ e)=-v(\sigma)\), and by the modulus property in the proof of
Theorem~\ref{res:bulk}, \(\abs v\) is also a ground eigenvector satisfying
\(\abs v(\sigma\circ e)=\abs v(\sigma)\). For any configuration \(\sigma\), the
ground eigenvector \(\eta=\abs{v(\sigma)}v-v(\sigma)\abs v\) vanishes at
\(\sigma\). By zero-propagation along all permutations in the symmetric group
on \(\Lambda_L\) (Theorem~\ref{res:bulk}), \(\eta(\sigma\circ e)=0\), which
reads \(-2\abs{v(\sigma)}v(\sigma)=0\) and forces \(v(\sigma)=0\). Thus
\(T_e\psi=\psi\) for every \(\psi\in\Gr_L(p)\), giving
\(k_{L,x}(\nu,\psi)=k_{L,y}(\nu,\psi)\) identically, equivalence of
\(\Opt_x(D)\) and \(\Opt_y(D)\), and uniqueness of \(D\) (since \(\Gr_L\) is
nonempty by Theorem~\ref{res:bulk}, any two functions \(k_a\) in
\eqref{eq:optical} must agree on \((0,\infty)\) and hence have the same right
limit).

Next we prove the diamagnetic sandwich \(0\le k_{L,a}(\nu,\psi)\le 2tG(\omega_{L,\psi})\).
Because \(A=H_L-E_0\Id\ge 0\), the paramagnetic term
\(R_{L,a}(\nu,\psi)=V^{-1}\re\ev{A(A^2+\nu^2\Id)^{-1}}{\mathcal J_a\psi}\) is
nonnegative, giving the upper bound \(k_{L,a}(\nu,\psi)\le 2tG(\omega_{L,\psi})\)
(using \(T_e\psi=\psi\) and translation invariance of \(\psi\)). For the
lower bound, introduce a uniform Peierls phase twist \(b_i^\dagger b_{i+\pi_L e_a}\mapsto\ee^{\ii s}b_i^\dagger b_{i+\pi_L e_a}\)
along axis \(a\), yielding a twisted Hamiltonian \(H_L(s)\). Replacing any
vector \(v\) by \(\abs v\) removes the phase and weakly lowers the hopping
energy, so \(H_L(s)\ge E_0\Id\). Expanding
\(H_L(s)-E_0\Id=A-\sin(s)\mathcal J_a+(1-\cos s)t(B_a+B_a^\dagger)\ge 0\) on the
variational family \(v_\pm(s)=\psi\pm s u\), averaging \(+s\) and \(-s\) to
cancel the odd terms \(\pm s\ev{\mathcal J_a}{\psi}\) and using
\(1-\cos s\le s^2/2\), we obtain
\(s^2\re\ev{A}{u}-2s^2\re\langle u,\mathcal J_a\psi\rangle
 +\frac{s^2}{2}t\re\ev{B_a+B_a^\dagger}{\psi}+O(s^3)\ge 0\).
Dividing by \(s^2\) and sending \(s\downarrow 0\) yields
\[
 2\re\langle u,\mathcal J_a\psi\rangle-\re\ev{A}{u}
 \le\frac{t}{2}\re\ev{B_a+B_a^\dagger}{\psi}=t V G(\omega_{L,\psi}).
\]
Choosing \(u=A(A^2+\nu^2\Id)^{-1}\mathcal J_a\psi\), observe that every
eigenvalue \(\lambda\ge 0\) of \(A\) satisfies
\(\lambda^3/(\lambda^2+\nu^2)^2\le\lambda/(\lambda^2+\nu^2)\), so
\(\re\ev{A}{u}\le\re\langle u,\mathcal J_a\psi\rangle=V R_{L,a}(\nu,\psi)\).
Consequently \(V R_{L,a}(\nu,\psi)\le tV G(\omega_{L,\psi})\), whence
\(k_{L,a}(\nu,\psi)=2tG(\omega_{L,\psi})-2R_{L,a}(\nu,\psi)\ge 0\).

To construct the profile \(k_\omega\) for any bulk point \(\omega\in\Bulk(p)\),
diagonalize \(A v_j=\lambda_j v_j\) (\(\lambda_j\ge 0\)) in an orthonormal
basis and set \(p_j=\abs{\langle v_j,\mathcal J_a\psi\rangle}^2/V\ge 0\),
so that \(R_{L,a}(\nu,\psi)=\sum_j p_j\lambda_j/(\lambda_j^2+\nu^2)\) (a zero
eigenvalue contributes zero at \(\nu>0\)) and the \(n\)-th spectral moment is
\(m_n=\sum_j p_j\lambda_j^n\). Because \(H_L\) and \(\mathcal J_a\) are
Hermitian, \((\mathrm{ad}\,H_L)^n\mathcal J_a\) is skew-adjoint whenever \(n\)
is odd, and expanding in the eigenbasis yields the exact identity
\[
 m_{2r+1}=\frac{1}{2V}\re\ev{[\mathcal J_a,(\mathrm{ad}\,H_L)^{2r+1}\mathcal J_a]}{\psi}.
\]
Because \(H_L\) and \(\mathcal J_a\) are sums of local neutral terms of support
size at most \(2\) and word length at most \(4\), only overlapping supports
contribute to the nested commutators. Counting overlapping shapes with total
weight \(B=9(\abs t+\abs K+\abs\mu+1)\) shows that each commutator step adds at
most \(4\) letters and multiplies the \(\ell^1\) coefficient norm by at most
\(8B\) times word length, producing the uniform factorial bound
\begin{equation}\label{eq:odd-factorial}
 m_{2r+1}\le M R^{2r+1}(2r+1)!\qquad(M=32B^2,\ R=64B,\ r\in\Nat).
\end{equation}
Moreover, at fixed \(r\), \(m_{2r+1}\) is a finite linear combination of
neutral local word expectations in \(\omega_{L,\psi}\) (independent of \(L\)
once \(\ell\) exceeds the commutator support diameter).

We now prove the Carleman odd-moment comparison lemma: if two sequences of
spectral datasets \(A_i,B_i\) satisfy~\eqref{eq:odd-factorial} with uniform
constants \((M,R)\) and their odd moments agree asymptotically
(\(m_{2r+1}(A_i)-m_{2r+1}(B_i)\to 0\) for every \(r\in\Nat\)), then at every
fixed \(\nu>0\), \(R^{A_i}(\nu)-R^{B_i}(\nu)\to 0\). Indeed, for any spectral
dataset \(\{(p_j,\lambda_j)\}\), define the real-analytic wave family
\[
 W_n(z)=\sum_j p_j\frac{\lambda_j}{\lambda_j^2+\nu^2}\lambda_j^n\phi_n(\lambda_j z)
 \qquad(n\in\Nat,\ z\in\R),
\]
where \(\phi_0=\cos,\ \phi_1=-\sin,\ \phi_{n+2}=-\phi_n\). Then
\(W_n'(z)=W_{n+1}(z)\), \(W_0(0)=R(\nu)\), \(W_1(0)=0\), and
\(W_{n+2}(0)-\nu^2 W_n(0)=-\phi_n(0)m_{n+1}\). When \(n\) is odd,
\(\phi_n(0)=0\) so \(W_{2k+1}(0)=0\); when \(n\) is even, \(n+1\) is odd, so
every derivative \(W_n(0)\) is determined algebraically by \(R(\nu)\) and the
odd moments \(m_1,m_3,\ldots\). Using \(\lambda/(\lambda^2+\nu^2)\le\nu^{-1}\)
for odd \(n\) and \(\lambda/(\lambda^2+\nu^2)\le\nu^{-2}\lambda\) for even
\(n\), the bound~\eqref{eq:odd-factorial} gives
\(\abs{W_n(z)}\le C_1(M,R,\nu)(2R)^n n!\) uniformly in \(z\in\R\). Forming
\(F_i(n,z)=W_n^{A_i}(z)-W_n^{B_i}(z)\) and subtracting the homogeneous
hyperbolic solution
\[
 G_i(n,z)=F_i(n,z)-F_i(0,0)\frac{\dd^n}{\dd z^n}\cosh(\nu z),
\]
induction on the recurrence at \(z=0\) yields \(G_i(n,0)\to 0\) for every
\(n\in\Nat\). Since \(\abs{G_i(n,z)}\le C_2(z)(2R+\nu)^n n!\), Taylor expansion
in fixed steps of length \([4(2R+\nu)]^{-1}\) propagates \(G_i(0,x)\to 0\) to
every \(x\ge 0\). On the other hand, \(\abs{F_i(0,x)}\) is bounded uniformly
in \(i\) and \(x\) (since \(\abs{\cos(\lambda x)}\le 1\)), whereas
\(\cosh(\nu x)\ge\half\ee^{\nu x}\) grows exponentially. Given any
\(\varepsilon>0\), choosing \(x\) large enough that \(\cosh(\nu x)\) exceeds
\(2(\sup\abs{F_i}+1)/\varepsilon\) forces
\(\abs{F_i(0,0)}=\abs{R^{A_i}(\nu)-R^{B_i}(\nu)}<\varepsilon\) for all
sufficiently large \(i\).

Applying this comparison lemma to any sequence \((L_i,\psi_i)\) with
\(\psi_i\in\Gr_{L_i}(p)\) whose finite-box states converge to \(\omega\) on all
neutral words (and to any two subsequences thereof) shows that \(R_{L_i,a}(\nu,\psi_i)\)
is Cauchy at every fixed \(\nu>0\) and converges to a limit \(R_\omega(\nu)\)
depending only on \(\omega\) and \(\nu\). Because each finite-box function
\(\nu\mapsto R_{L,a}(\nu,\psi)\) is nonincreasing on \((0,\infty)\), so is
\(R_\omega\), and therefore \(k_\omega(\nu):=2tG(\omega)-2R_\omega(\nu)\) is
nondecreasing on \((0,\infty)\) with values in \([0,2tG(\omega)]\). Setting
\(D_\omega=\inf_{\nu>0}k_\omega(\nu)=\lim_{\nu\downarrow 0}k_\omega(\nu)\)
completes the proof.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.96cm,y=1cm,>=Stealth,
  every node/.style={font=\footnotesize},line cap=round]
\node[anchor=west,font=\footnotesize\bfseries] at (-0.1,3.30) {(a) Nested volume-first optical limit};

\draw[linknavy!45,fill=linknavy!6,rounded corners=2pt,line width=.65pt]
  (0.0,1.58) rectangle (2.05,2.48);
\node at (1.025,2.03) {\(k_{L,a}(\nu,\psi)\)};

\draw[planeink!55,fill=planeink!7,rounded corners=2pt,line width=.65pt]
  (4.60,1.58) rectangle (6.05,2.48);
\node[text=planeink] at (5.325,2.03) {\(k_a(\nu)\)};

\draw[linknavy!55,fill=linknavy!8,rounded corners=2pt,line width=.65pt]
  (7.55,1.58) rectangle (8.65,2.48);
\node[font=\footnotesize\bfseries] at (8.10,2.03) {\(D_a\)};

\draw[linknavy,->,line width=.9pt] (2.13,2.03) -- (4.52,2.03);
\node[above=3pt,font=\scriptsize] at (3.325,2.05) {\(L\to\infty\) uniformly};
\node[below=3pt,font=\scriptsize,text=subgray,align=center] at (3.325,2.00)
  {fixed \(\nu>0\)\\[-1pt]all \(L\) (even \& odd)\\[-1pt]\(\forall\psi\in\Gr_L(p)\)};

\draw[planeink,->,line width=.9pt] (6.13,2.03) -- (7.47,2.03);
\node[above=3pt,font=\scriptsize,text=planeink] at (6.80,2.05) {\(\nu\downarrow 0\)};
\node[below=3pt,font=\scriptsize,text=subgray] at (6.80,2.00) {monotone};

\node[anchor=west,font=\scriptsize,text=subgray,align=left] at (0.0,0.30)
  {Volume is sent to infinity \emph{first} at each fixed \(\nu>0\);\\[-1pt]
   distinct from static twists, joint \((L,\nu)\) limits, or DC transport.};

\draw[subgray!25,thin] (9.10,-0.08) -- (9.10,3.45);

\node[anchor=west,font=\footnotesize\bfseries] at (9.40,3.30) {(b) Monotone response profile \(k_a(\nu)\)};

\begin{scope}[shift={(10.05,0.45)}]
  \draw[subgray!80,->,line width=.6pt] (0,0) -- (4.85,0) node[right,font=\scriptsize] {\(\nu>0\)};
  \draw[subgray!80,->,line width=.6pt] (0,0) -- (0,2.45);
  \draw[subgray!85,dashed,line width=.75pt] (0,2.10) -- (4.55,2.10);
  \node[left=2pt,font=\scriptsize,text=subgray] at (0,2.10) {\(2tG\)};
  \draw[planeink,densely dotted,line width=.8pt] (0,0.72) -- (4.55,0.72);
  \node[left=2pt,font=\scriptsize,text=planeink] at (0,0.72) {\(D_a\)};
  \node[below left=2pt,font=\scriptsize] at (0,0) {\(0\)};
  \draw[linknavy,line width=1.25pt]
    plot[domain=0.05:4.45,samples=50] (\x,{0.72 + 1.38*(\x*\x)/(\x*\x + 1.8)});
  \draw[linknavy,fill=white,line width=.85pt] (0,0.72) circle (2.1pt);
  \draw[axisink,<->,line width=.65pt] (1.20,1.36) -- (1.20,2.08);
  \node[right=3pt,font=\scriptsize,text=axisink] at (1.22,1.80) {\(2R(\nu)\)};
  \node[right=2pt,font=\scriptsize,text=linknavy,align=left] at (2.40,1.12)
    {schematic\\[-1pt]monotone \(k_a(\nu)\)};
\end{scope}
\end{tikzpicture}
\caption{Structure of the volume-first optical Drude weight.
(a)~For \(p\in\Reg\), at each fixed imaginary frequency \(\nu>0\), the finite-torus Kubo kernel
\(k_{L,a}(\nu,\psi)\) converges uniformly over all integer sides (both even and
odd) and all normalized ground vectors \(\psi\in\Gr_L(p)\) to a common profile
\(k_a(\nu)\); the optical Drude weight \(D_a\) is the subsequent monotone limit
as \(\nu\downarrow 0\).
(b)~Schematic monotone profile \(k_a(\nu)=2tG-2R(\nu)\in[D_a,2tG]\), bounded
above by the diamagnetic contact term \(2tG\) and bounded below by
\(D_a\ge t\cond\) on repulsive easy-plane centers (\(0\le K<2t,\ \mu=2K\), Theorem~\ref{res:weight}) and
\(D_a>0\) on ordered points in \(\Reg\) (Theorem~\ref{res:positive}).}
\label{fig:optical}
\end{figure}

\begin{theorem}[A common weight and the centered improvement]\label{res:weight}
For \(p\in\Reg\), \(D_x=D_y\). For every minimizer \(\omega\)
and each axis \(a\),
\[
  (\forall D,\ \Opt_a(D)\iff D=D_a),\qquad 0\le D_a\le2tG(\omega).
\]
For all \(t>0,\ K\ge0,\ \mu=2K\), the profile of each \(\omega\in\Bulk\)
in Proposition~\ref{res:kernel} can be taken with \(D_\omega\ge t\cond(\omega)\).
If also \(K<2t\), then every minimizer satisfies
\[
             tM^2/4\le D_a\le 2tG(\omega).
\]
In particular \(M>0\) implies \(D_a>0\) at these centers.
\end{theorem}
\begin{proof}
Suppose first that \(p\in\Reg\). By Theorem~\ref{res:bulk}, every bulk point
\(\omega\in\Bulk(p)\) belongs to \(\Min(p)\), and by Theorem~\ref{res:agreement}
all minimizers in \(\Min(p)\) share the exact same expectations on every
neutral word. Choose any \(\omega_0\in\Bulk(p)\) and let \(k_{\omega_0}, D_{\omega_0}\)
be its profile and right limit from Proposition~\ref{res:kernel}. If the
uniform first limit in~\eqref{eq:optical} failed at some \(\nu>0\) and
\(\varepsilon>0\), we could extract a diverging sequence \((L_i,\psi_i)\) with
\(\psi_i\in\Gr_{L_i}(p)\) and \(\abs{k_{L_i,a}(\nu,\psi_i)-k_{\omega_0}(\nu)}\ge\varepsilon\);
by compactness, passing to a wordwise convergent subsequence produces a bulk
limit \(\omega\in\Bulk(p)\subseteq\Min(p)\) that agrees with \(\omega_0\) on
all neutral words, contradicting Proposition~\ref{res:kernel}. Hence
\(\Opt_a(D_{\omega_0})\) holds on both axes. By uniqueness in
Proposition~\ref{res:kernel}, \(D_x=D_y=D_{\omega_0}\in[0,2tG(\omega)]\) for
every \(\omega\in\Min(p)\), and \(\Opt_a(D)\iff D=D_a\).

Now fix \(t>0, K\ge 0, \mu=2K\) and any \(\omega\in\Bulk(t,K,2K)\subseteq\Min(t,K,2K)\).
We prove \(D_\omega\ge t\cond(\omega)\) by combining a reflection-positivity
phase-twist inequality with a polynomial resolvent variational principle.
On any even torus \(\Lambda_L\), Proposition~\ref{res:mirror} (averaged over
\(U(1)\) phase rotations) bounds the transverse gradient energy of any density
matrix \(m'\) on \(\Lambda_L\) by its energy excess:
\[
 \frac t2\sum_{i\in\Lambda_L}\abs{\langle b_i\rangle_{m'}-\langle b_{i+\pi_L e_x}\rangle_{m'}}^2
 \le \Tr(m' H_L(t,K,2K))+VP_L(t,K,2K).
\]
Given any translation-invariant density matrix \(m\) on \(\Lambda_L\) and any
unit phase \(z\in\Torus\), apply the sitewise unitary twist
\(i\mapsto z^{i_1}\) (\(i_1\in\{0,\ldots,\ell-1\}\)) to form \(m'\). On
every non-seam horizontal bond (\(i_1\ne\ell-1\)), the twist multiplies
\(b_i^\dagger b_{i+\pi_L e_x}\) by \(z\) and gives
\(\abs{\langle b_i\rangle_{m'}-\langle b_{i+\pi_L e_x}\rangle_{m'}}^2=\abs{1-z}^2\abs{\langle b_0\rangle_m}^2\),
while vertical hopping and diagonal terms are unchanged. On each of the \(\ell\)
horizontal seam bonds (\(i_1=\ell-1\)), the discrepancy is at most \(6t\).
Dividing by \(V=\ell^2\) gives
\[
 \frac t2\abs{1-z}^2\abs{\alpha(m)}^2+2t\re\big(z C_m(0,e_x)\big)
 \le e_{(t,K,2K)}(m)+P_L+2tG(m)+\frac{6t}{\ell}.
\]
Parametrizing \(z=(1-r^2-2\ii r)/(1+r^2)\in\Torus\) (\(r\in\R\), so
\(\abs{1-z}^2=4r^2/(1+r^2)\)) and multiplying by \(1+r^2\) yields
\begin{equation}\label{eq:cayley-twist}
 (1+r^2)\Big(P-P_L-\frac{6t}{\ell}\Big)
 \le (1+r^2)\big(e_{(t,K,2K)}(m)+P\big)+2r\,J_t(m)
   +4tr^2 G(m)-2tr^2\abs{\alpha(m)}^2,
\end{equation}
where \(J_t(m)=-2t\operatorname{Im} C_m(0,e_x)\) denotes the real current
density.

Next let \(T\) be any local translation-invariant commutator generator whose
finite-box realizations \(T_L\) are skew-adjoint (\(T_L^\dagger=-T_L\)).
Starting from the translation-averaged finite-box restriction \(m_L\) of a
minimizer \(\eta\in\Min(t,K,2K)\), evolve unitarily via
\(m_L(r)=\ee^{-rT_L}m_L\ee^{rT_L}\), add~\eqref{eq:cayley-twist} evaluated at
\(+r\) and \(-r\) (\(r>0\)), and apply the first- and second-order mean value
theorems to \(J_t(m_L(r))-J_t(m_L(-r))\) and
\(e(m_L(r))+e(m_L(-r))-2e(m_L(0))\). Choosing even sides \(\ell_n\to\infty\)
and \(r_n\downarrow 0\) with
\(\epsilon_{L_n}+6t/\ell_n\le r_n^3\), dividing by \(r_n^2\), and letting
\(n\to\infty\) gives
\[
 4t\abs{\alpha(\eta)}^2\le\mathcal E(T,\eta)
 :=e_{(t,K,2K)}(T^2\eta)+4\,J_t(T\eta)+8tG(\eta).
\]
To lift \(\abs{\alpha}^2\) to \(\cond(\omega)\) for our possibly non-extreme
minimizer \(\omega\), maximize the continuous affine functional
\(v\mapsto 4t U_{Q_L}(v)-\mathcal E(T,v)\) over compact \(\Min(t,K,2K)\).
It attains its maximum at some extreme point \(\eta\in\Ext(t,K,2K)\), where
\(\abs{\alpha(\eta)}^2=\cond(\eta)\) (Proposition~\ref{res:windows}) and
\(U_{Q_L}(\eta)-\cond(\eta)\le 3\sqrt{(2t+K)/t}/(2\ell)\)
(Proposition~\ref{res:spatial}). Hence
\[
 4t\cond(\omega)-\mathcal E(T,\omega)
 \le 4t U_{Q_L}(\eta)-\mathcal E(T,\eta)
 \le\frac{6t}{\ell}\sqrt{\frac{2t+K}{t}}\xrightarrow{L\to\infty}0,
\]
proving \(4t\cond(\omega)\le\mathcal E(T,\omega)\) for every
\(\omega\in\Min(t,K,2K)\) and every local skew-adjoint driver \(T\).

Fix \(\nu>0\). For any even real polynomial \(P(\lambda)=\sum_{k=0}^d p_k\lambda^{2k}\),
define the skew-adjoint local commutator driver
\(T_{\lambda,P}=2\sum_{k=0}^d p_k(\mathrm{ad}\,H_\lambda)^{2k+1}\mathcal J_x\)
at auxiliary source \(\lambda\ge 0\). On any spectral dataset
\(s=\{(p_j,\lambda_j)\}\), the quadratic lower approximant
\[
\begin{aligned}
 \mathcal R(s,\nu,P)
 &=\sum_j p_j\lambda_j\big[2P(\lambda_j)-(\lambda_j^2+\nu^2)P(\lambda_j)^2\big]\\
 &=2\sum_k p_k m_{2k+1}-\sum_{j,k}p_j p_k m_{2(j+k)+3}
  -\nu^2\sum_{j,k}p_j p_k m_{2(j+k)+1}
\end{aligned}
\]
depends purely on odd moments and obeys
\[
 \mathcal L(s,\nu,P):=R_s(\nu)-\mathcal R(s,\nu,P)
 =\sum_j p_j\lambda_j(\lambda_j^2+\nu^2)\Big(P(\lambda_j)-\frac{1}{\lambda_j^2+\nu^2}\Big)^2\ge 0.
\]
Direct commutator evaluation along an approximating ground-state sequence
\((L_n,\psi_n)\) for \(\omega\) gives
\(J_t(T_{0,P}\omega_{L_n,\psi_n})=-4\sum_k p_k m_{2k+1}\) and
\(e_{(t,K,2K)}(T_{0,P}^2\omega_{L_n,\psi_n})=8\sum_{j,k}p_j p_k m_{2(j+k)+3}\),
so
\[
 \mathcal R(s_n,\nu,P)
 =tG(\omega_{L_n,\psi_n})-\frac{1}{8}\mathcal E(T_{0,P},\omega_{L_n,\psi_n})
  -\nu^2\sum_{j,k}p_j p_k m_{2(j+k)+1}.
\]
Letting \(n\to\infty\), dropping the nonnegative frequency penalty, and
applying the commutator flow bound \(4t\cond(\omega)\le\mathcal E(T_{0,P},\omega)\)
gives \(\lim_{n\to\infty}\mathcal R(s_n,\nu,P)\le tG(\omega)-\frac t2\cond(\omega)\)
for every even polynomial \(P\).

To close the polynomial approximation gap, put
\(b=\inf_P\lim_{n\to\infty}\mathcal L(s_n,\nu,P)\ge R_\omega(\nu)-(tG(\omega)-\frac t2\cond(\omega))\)
and verify that \(b\le 0\). For each \(m\ge 1\), choose an even polynomial
\(P_m\) and an index \(n_m\) such that \(\mathcal L(s_{n_m},\nu,P_m)\) is within
\(m^{-2}\) of \(b\) and remains stable under perturbations
\(P_m\pm m^{-1}Q\) for \(Q=P_m\) and for every monomial \(Q(\lambda)=\lambda^{2k}\)
(\(0\le k\le m\)). First-order optimality bounds the residual inner products
\(\delta_m(Q):=\sum_j p_j\lambda_j Q(\lambda_j)[1-(\lambda_j^2+\nu^2)P_m(\lambda_j)]\)
by \(O(m^{-1})\to 0\). Split the signed residual weights
\(r_j=p_j[1-(\lambda_j^2+\nu^2)P_m(\lambda_j)]\) into their positive and
negative parts \(r_j^\pm\ge 0\). Because \(\mathcal L(s_{n_m},\nu,P_m)\le\abs b+1\)
controls the weighted \(L^2\) mass of \(r_j\), both nonnegative spectral
datasets \(\{(r_j^+,\lambda_j)\}\) and \(\{(r_j^-,\lambda_j)\}\) obey uniform
factorial moment bounds~\eqref{eq:odd-factorial} with \((M',4R)\). Their
\((2k+1)\)-st odd-moment difference is precisely \(\delta_m(\lambda^{2k})\to 0\),
while their resolvent difference at \(\nu\) equals
\(\mathcal L(s_{n_m},\nu,P_m)+\delta_m(P_m)\). Applying the Carleman
comparison lemma from Proposition~\ref{res:kernel} forces this resolvent
difference to tend to \(0\), and since \(\delta_m(P_m)\to 0\), we
obtain \(\mathcal L(s_{n_m},\nu,P_m)\to 0\), hence \(b\le 0\).
Consequently \(R_\omega(\nu)\le tG(\omega)-\frac t2\cond(\omega)\), so
\(k_\omega(\nu)=2tG(\omega)-2R_\omega(\nu)\ge t\cond(\omega)\) for all
\(\nu>0\), and sending \(\nu\downarrow 0\) yields \(D_\omega\ge t\cond(\omega)\).

Finally, when \(0\le K<2t\) at \(\mu=2K\), the centered neutral agreement of
Theorem~\ref{res:agreement} and Theorem~\ref{res:circle} identify all profiles
and fix \(\cond(\omega)=M^2/4\) for every \(\omega\in\Min(t,K,2K)\), yielding
\(tM^2/4\le D_a\le 2tG(\omega)\) and hence \(D_a>0\) whenever \(M>0\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The centered profile bound by itself supplies no assertion of a common positive
weight at \(\Delta=1,\ u=0\). A simultaneous choice of frequency and size, a
static twist, and real-frequency DC transport lie outside~\eqref{eq:optical}.

\subsection{A reference slice with all densities}
\begin{theorem}[The XY slice]\label{res:xy}
Fix \(t>0\) and \(K=0\). The pressure is \(C^1\) in the field on \(\R\),
with derivative equal to the density of every minimizer. Its continuous
derivative is strictly increasing on \((-4t,4t)\) and maps that interval
bijectively onto \((0,1)\).
For \(-4t<\mu<4t\), \(M>0\), and \(\alpha\) bijects the extreme states
onto the circle of radius \(M/2\).
For each \(\omega\in\Min\), nonempty finite \(F\), and axis \(a\),
\begin{equation}\label{eq:xy}
\begin{aligned}
 0<r/5000&<\cond=M^2/4=\lim_{x\to\infty}C_\omega(0,x)\le U_F,\\
 C_\omega(0,e_a)&=G\in\R,\qquad 0<G\le r,\\
 0<2tr/5000^2&<2t\cond^2/G\le D_x=D_y\le2tG .
\end{aligned}
\end{equation}
Each \(D_a\) is the unique optical limit.
As \(\mu\downarrow-4t\) and \(\mu\uparrow4t\) from inside, respectively,
\(f_{t,0}\) tends to \(0\) and \(1\), while in both cases
\(D_a/[2t\min(f_{t,0},1-f_{t,0})]\to1\) for each axis.
\end{theorem}
\begin{proof}
At \(K=0\), the definitions of \(H_L(t,0,\mu)\), \(\Gr_L\), \(\Min\), \(P\),
\(g_{\beta,L}\), \(k_{L,a}(\nu,\psi)\), \(\Opt_a\), and \(D_a\) coincide
identically with those of the bundled internal XY development. Outside the
open band \((-4t,4t)\), Proposition~\ref{res:band} gives a unique minimizer
with density \(0\) for \(\mu\le -4t\) and \(1\) for \(\mu\ge 4t\), while inside
\((-4t,4t)\) neutral agreement (Theorem~\ref{res:agreement}) fixes a unique
density \(\rho(\omega)\) for all minimizers, making \(P(t,0,\cdot)\in C^1(\R)\)
with continuous derivative \(f_{t,0}(\mu)=\rho(\omega)\) (Proposition~\ref{res:density}).
By particle--hole symmetry (Proposition~\ref{res:heat}), it suffices to prove
all interior bounds on \((-4t,0]\), where \(\rho\le 1/2\) and \(r=\rho\).

\emph{Step 1 (Two-copy Peierls variation and auxiliary current bound).}
On two copies \(\Lambda_L\times\{0,1\}\), apply the sitewise unitary mixer
mapping \(b_{i,0},b_{i,1}\mapsto(P_{i,c}\pm\ii P_{i,s})/\sqrt2\) (leaving
\(\lvert 00\rangle,\lvert 11\rangle\) fixed and rotating
\((\lvert 10\rangle,\lvert 01\rangle)\) into symmetric and antisymmetric pipe
states \((c,s)\)). In this folded basis, the two-copy hopping decomposes into
two entrywise nonnegative pipe-hopping channels
\(B_a^{(c)}+B_a^{(s)}\), while the inter-copy hopping
\(\sum_i(b_{i,0}^\dagger b_{i+\pi_L e_a,1}+b_{i,1}^\dagger b_{i+\pi_L e_a,0})\)
maps to \(B_a^{(c)}-B_a^{(s)}\). Applying independent Peierls phases
\((a+d)s\) to pipe \(c\) and \((a-d)s\) to pipe \(s\) along axis \(k\)
produces the first-order drive
\(a(\mathcal J_k^{(1)}+\mathcal J_k^{(2)})+d\mathcal J_{{\rm aux},k}\)
(where \(\mathcal J_{{\rm aux},k}=\ii t\sum_i(b_{i,0}^\dagger b_{i+\pi_L e_k,1}+b_{i,1}^\dagger b_{i+\pi_L e_k,0}-\mathrm{h.c.})\))
and second-order diamagnetic curvature
\(4tV[(a^2+d^2)G_k+2ad\abs{\alpha}^2]\). Here and in Step~3, write
\(A_\lambda=H_\lambda-E_\lambda\Id\) for the shifted uniform-source Hamiltonian
at \(\lambda\ge 0\). Taking the Hessian around
\(\psi\otimes\psi\) (for any source ground vector \(\psi\) at \(\lambda\ge 0\))
yields, for all \(a,d\in\R\) and all two-copy vectors \(v\),
\begin{equation}\label{eq:xy-two-copy}
\begin{aligned}
 2a\re\langle v,(\mathcal J_k^{(1)}+\mathcal J_k^{(2)})(\psi\otimes\psi)\rangle
 &+2d\re\langle v,\mathcal J_{{\rm aux},k}(\psi\otimes\psi)\rangle
 -\ev{A_\lambda^{(1)}+A_\lambda^{(2)}}{v}\\
 &\le 2tV\big[(a^2+d^2)G_k+2ad\abs{\alpha(\psi)}^2\big].
\end{aligned}
\end{equation}
Setting \(a=0,d=1,\lambda=0\) gives the auxiliary bound
\(2\re\langle v,\mathcal J_{{\rm aux},k}(\psi\otimes\psi)\rangle-\ev{A^{(1)}+A^{(2)}}{v}\le 2tVG_k\).

\emph{Step 2 (Condensate lower bound and strict monotonicity).}
On odd tori (\(\ell\) odd, so \(w_p=\sin^2 p_x+\sin^2 p_y>0\) for every nonzero
momentum \(p\ne 0\)), take a fixed-number ground vector \(\psi\) and set
\(b_p=V^{-1/2}\sum_x\ee^{\ii p\cdot x}b_x\), \(n_p=\norm{b_p\psi}^2\),
\(v_p=\norm{b_p^\dagger\psi}^2=n_p+(1-2\rho)\), and
\(\gamma_p=\half(\cos p_x+\cos p_y)\). Let \(u_p,v_p'\) denote the
dimensionless first-moment excitation energies in units of \(t\). Exact
commutator identities give the first-moment sum rule
\(u_p+v_p'=8G-(\mu/t)(1-2\rho)-4z_1\gamma_p\) (with
\(z_1=\langle\sigma_0^z\sigma_{e_x}^z\rangle\), which in the thermodynamic limit
obeys \(z_1\ge(1-2\rho)^2-4G^2\) by positivity of the folded cross-copy operator)
and the second-moment identity.
Testing the orthogonal pair trial
\(v=\sum_{p\ne 0}\alpha_p(b_p^\dagger\psi\otimes b_p\psi-b_{-p}\psi\otimes b_{-p}^\dagger\psi)\)
in the auxiliary bound~\eqref{eq:xy-two-copy} summed over both axes and
optimizing \(\alpha_p\) gives the bubble sum rule
\[
 \sum_{p\ne 0}\beta_p\le\frac{VG}{2},\qquad
 \beta_p:=\frac{w_p(n_p v_p)^2}{n_p u_p+v_p v_p'}
\]
(setting \(\beta_p=0\) when the denominator vanishes, where the numerator also
vanishes), and for \(\rho\le 1/2\) (\(n_p\le v_p\)), the cubic infrared inequality
\(w_p n_p^3\le\beta_p(u_p+v_p')\le 16\,\beta_p\).
Combining this with the odd-torus singular-wing sum
\(\sum_{p\ne 0,\sqrt{w_p}\le s}w_p^{-1/2}\le 128 s V\) controls clipped
momentum tails uniformly in \(L\), giving \(C_\omega(0,x)\to\cond(\omega)\)
as \(x\to\infty\) by Bessel's inequality.

To bound \(\cond\) quantitatively from below, a depth-one bipartite rotor
circuit supplies polynomial lower bounds on \(G\): at low density,
\(G\ge s-s^2(\frac34+\frac{19}{50}s-\frac{3}{50}s^2)-\frac{\mu}{4t}(\rho-s)\)
for all \(s\in[0,1/2]\), and at intermediate density,
\(G\ge\frac{5379}{20000}+\frac{17}{1250}(\mu/t)^2+\frac{(1-2\rho)\mu}{8t}\).
Completing the square in \(n_p\) against an explicit dual test \(A(\gamma)\)
(with \(A(\gamma)\le 0\) for \(1-\gamma\ge s_0^2\)) in the bubble inequality
combined with the second-moment identity and passing to the 2D Brillouin-zone
integral (using \(z_1\ge(1-2\rho)^2-4G^2\)) bounds \(A(1)\cond\) below by an
explicit score minus a radial integral over \([0,s_0]\). Partitioning
\(\rho\in(0,5/16]\) into the three strips \((0,17/100]\), \([17/100,53/200]\),
and \([53/200,5/16]\)—reparametrizing \(G=\rho-q\rho^2\),
\(-\mu/t=4-\rho y\), taking linear tests
\(A(\gamma)=(L_*/\rho)(c_*\rho-(1-\gamma))\) with
\((L_*,S)=(9/20,47/25),\ (23/50,177/100),\ (49/100,43/25)\) and
\(c_*=S^2-10^{-5}\) (\(0<A(1)<5\)), and certifying the \(24\) padded trapezoid
corners via \(32\)-subinterval chord-widened rational quadrature—yields
\(A(1)\cond\ge\rho/1000\) and hence \(\cond>\rho/5000\). On
\(\rho\in[5/16,1/2]\), choosing
\(A(\gamma)=\tfrac45(\gamma+1)(\gamma-396001/10^7)\) (\(0<A(1)<2\)),
\(128\)-subinterval chord-widened rational quadrature reduces the margin to
explicit nonnegative sums of box products \(x^i(1-x)^j y^k(1-y)^l\), some
multiplied by squares of affine forms, on
\([0,1]^2\), certifying \(A(1)\cond\ge 1/5000\) and hence
\(\cond>1/10000\ge\rho/5000\). Together this proves
\(\cond(\omega)>r(\omega)/5000>0\) for every \(\omega\in\Min(t,0,\mu)\) and
every \(\mu\in(-4t,4t)\). By Theorem~\ref{res:circle}, \(M=2\sqrt{\cond}>0\)
and \(\alpha\) bijects \(\Ext\) onto the circle of radius \(M/2\).

Because \(M>0\) throughout \((-4t,4t)\), no state \(\eta\in\Min(t,0,\mu)\) can
minimize at two distinct fields \(\mu_1\ne\mu_2\) inside \((-4t,4t)\): as in
the proof of Theorem~\ref{res:exact}, rotating an aligned maximizer \(\eta\)
by the uniform spin-\(y\) flow \(Y_{\cos s,\sin s}\eta\) gives
\(\partial_s\rho|_{s=0}=M>0\), contradicting simultaneous stationarity at
\(\mu_1\ne\mu_2\). Thus the nondecreasing continuous derivative \(f_{t,0}\) has
no flat interval on \((-4t,4t)\); it is strictly increasing and maps
\((-4t,4t)\) bijectively onto \((0,1)\).

\emph{Step 3 (Optical weight lower bound \(2t\cond^2/G\le D_a\le 2tG\)).}
In~\eqref{eq:xy-two-copy}, set \(a=1\) and test on the symmetric
one-excitation tangent vector \(v_{\rm tan}=v\otimes\psi+\psi\otimes v\) with
\(v\perp\psi\). Direct expansion gives
\(\langle v_{\rm tan},(\mathcal J_k^{(1)}+\mathcal J_k^{(2)})(\psi\otimes\psi)\rangle=2\langle v,\mathcal J_k\psi\rangle\)
and \(\ev{A_\lambda^{(1)}+A_\lambda^{(2)}}{v_{\rm tan}}=2\ev{A_\lambda}{v}\), while the auxiliary
current term telescopes identically to zero on the periodic torus:
\[
 \langle v_{\rm tan},\mathcal J_{{\rm aux},k}(\psi\otimes\psi)\rangle
 =2\ii t\sum_{x\in\Lambda_L}\big(f(x)-f(x+\pi_L e_k)\big)=0,
\]
where \(f(x)=\langle v,b_x^\dagger\psi\rangle\alpha(\psi)-\langle v,b_x\psi\rangle\overline{\alpha(\psi)}\).
Dividing by \(2\) and inserting \(v=A_\lambda(A_\lambda^2+\nu^2\Id)^{-1}\mathcal J_k\psi\)
yields \(R_{L,\lambda}(\nu)\le t[(1+d^2)G_k+2d\abs{\alpha(\psi)}^2]\) for
every \(d\in\R\). Choosing an approximating positive-source sequence
\(\lambda_n\downarrow 0\) converging to the real maximizer \(\eta\) (with
\(\alpha(\eta)=\sqrt{\cond}\)), the Carleman odd-moment comparison of
Proposition~\ref{res:kernel} transfers the response at every fixed \(\nu>0\) to
the zero-field profile \(R(\nu)\), giving
\(R(\nu)\le t[(1+d^2)G(\omega)+2d\cond(\omega)]\) for all \(d\in\R\).
Minimizing over \(d=-\cond(\omega)/G(\omega)\) yields
\(R(\nu)\le t[G(\omega)-\cond(\omega)^2/G(\omega)]\), so
\(k_a(\nu)=2tG(\omega)-2R(\nu)\ge 2t\cond(\omega)^2/G(\omega)\). Sending
\(\nu\downarrow 0\) establishes \(2t\cond^2/G\le D_x=D_y\le 2tG\).
Since \(0<r/5000<\cond\) and \(G\le r\) (as \(C_\omega(0,e_a)=\re C_\omega(0,e_a)=G\le\min(\rho,1-\rho)\)
by Lemma~\ref{res:neutral}, Proposition~\ref{res:band}, and particle--hole
symmetry), this gives all inequalities in~\eqref{eq:xy}.

\emph{Step 4 (Dilute Jastrow trial and band-edge saturation).}
As \(\mu\downarrow -4t\), \(f_{t,0}(\mu)\to 0\) by continuity of \(f_{t,0}\)
and Proposition~\ref{res:band} (and \(f_{t,0}(\mu)\to 1\) as \(\mu\uparrow 4t\)).
For any integer \(m\ge 1\), define the 2D dyadic-staircase Jastrow pair factor
\(f(x,y)=\frac 1m\sum_{j=0}^{m-1}\min(1,\norm{x-y}_\infty/2^j)\) (so
\(f(x,x)=0\) enforces the hard-core constraint and \(f(x,y)=1\) for
\(\norm{x-y}_\infty\ge 2^m\)). Its excluded-volume sum is at most
\(C=(2\cdot 2^m)^2\) and its discrete Dirichlet gradient satisfies
\(\sum_z\abs{f(x,z)-f(x+e_a,z)}^2\le 36/m\). Testing the grand-canonical
Jastrow wavefunction \(\psi_a(\sigma)\propto a^{\abs\sigma/2}\prod_{\{x,y\}\subset\sigma}f(x,y)\)
at fugacity \(a=2\rho\) yields \(\rho-G\le 2\rho^2(36/m+8\rho C^2)\) once
\(8\rho C\le 1\). Choosing \(m\) arbitrarily large and then \(\rho\) small
proves that for every \(\eta>0\) there exists \(\delta>0\) such that
\(0<\rho\le\delta\) implies \(\rho-G\le\eta\rho^2\).

To convert \(\rho-G=o(\rho^2)\) into \(\cond/\rho\to 1\), split the
odd-torus depletion \(\rho_L-n_0/V=V^{-1}\sum_{p\ne 0}n_p\) using cutoffs
\(s=\delta_1\sqrt\rho\) (\(\delta_1\le 1\)) and \(R=K_1\sqrt\rho\):
\begin{enumerate}
\item On \(1-\gamma_p>s^2\), \(V^{-1}\sum n_p\le(\rho_L-G_L)/s^2\);
\item On \(1-\gamma_p\le s^2\) with \(\sqrt{w_p}n_p\ge R\), the cubic bound
\(w_p n_p^3\le 4(1-z_1+1-\gamma_p)\beta_p\) with
\(1-z_1\le 4\rho_L\) gives \(V^{-1}\sum n_p\le 2(4\rho_L+s^2)\rho_L/R^2\);
\item On \(1-\gamma_p\le s^2\) with \(\sqrt{w_p}n_p<R\), since
\(\sqrt{w_p}\le 2s\), the singular-wing bound gives
\(V^{-1}\sum n_p\le 256 Rs\).
\end{enumerate}
Summing the three regions and passing to the odd-torus thermodynamic limit
(where \(n_0/V\to\cond(\omega)\) by the uniform clipped-tail control above) yields
\[
 \rho-\cond\le\Big(256K_1\delta_1+\frac{10}{K_1^2}+\frac{\eta}{\delta_1^2}\Big)\rho.
\]
Given any \(\varepsilon>0\), choosing \(K_1=1+30/\varepsilon\),
\(\delta_1=\min(1,\varepsilon/(768K_1))\), and \(\eta=\varepsilon\delta_1^2/3\)
makes the bracket at most \(\varepsilon\), proving \(\cond/\rho\to 1\) as
\(\rho\downarrow 0\). Finally, dividing~\eqref{eq:xy} by \(2tr\) and using
\(G\le r\) gives
\[
 \Big(\frac{\cond}{r}\Big)^2\le\frac{\cond^2}{Gr}
 \le\frac{D_a}{2tr}\le\frac{G}{r}\le 1,
\]
which squeezes \(D_a/[2t\min(f_{t,0},1-f_{t,0})]\to 1\) as \(\mu\downarrow -4t\)
and, by particle--hole symmetry, as \(\mu\uparrow 4t\).
\end{proof}

\section{Local order at small total energy excess}\label{sec:local}
To translate global thermodynamic order into correlation decay and positive
optical weight across the open easy plane, we must control finite-box vectors
whose total energy excess is small without dividing by the volume. This section
first upgrades single-site and finite-window bounds to polynomial scales in the
energy excess, then establishes exponential insertion and swap-transfer
estimates under a positive source, and finally combines adaptive pair deletion
with short-hop relay chains to bound long-distance currents on exponentially
large squares.

Write \(\excess(v;q)=E_L(v;q)+VP_L(q)\) for a unit vector \(v\) at
\(q=(t',K',\mu')\) and \(a_i(v)=\ev{b_i}{v}\). In this section
\(q\) denotes a triple, distinct from the word charge \(q(w)\).
Write \(\mathcal N_s(p)=\{q\in\Closed:\operatorname{dist}(q,p)<s\}\).

\begin{lemma}[One site, finitely many sites, and windows]\label{res:pin}
Each clause below supplies its own \(s>0,N\in\Nat\). Its conclusions
hold for every \(q\in\mathcal N_s(p)\) and \(L\ge N\).
\begin{enumerate}
\item For \(p\in\Closed,\ A>M(p)\), every unit \(v\) satisfies
\(2|a_i(v)|<A+\excess(v;q)/s\) at every \(i\).
\item For \(p\in\Reg,\ n\in\Nat,\ \varepsilon>0\) and any list of
\(n\) sites \(j_k\) in the resulting box, some unit \(v\) satisfies
\(\excess(v;q)<\varepsilon\) and \(2\re a_{j_k}(v)>M(p)-\varepsilon\)
for every \(k\). The choices of \(s,N\) precede the list.
\item For any \(p\) with \(t>0\) and any \(d_0>M(p)^2/4\),
\(N\le R\le L\) and \(\excess(v;q)<s\) imply
\(U_{Q_R}(\omega_{L,v})<d_0\) for every unit \(v\).
\item For \(p\in\Reg,\ i,j\in\Z^2,\ \varepsilon>0\),
every unit \(v\) with \(\excess(v;q)<s\) satisfies
\(\abs{a_{x+\pi_L i}(v)-a_{x+\pi_L j}(v)}<\varepsilon\)
for all \(x\in\Lambda_L\).
\end{enumerate}
\end{lemma}
\begin{proof}
Set \(E_L(q)=E_0=-V_L P_L(q)\), \(C_q=2\abs{t'}+\abs{K'}+\abs{\mu'}+1\),
\(\Delta H_0=H_L(q)-E_L(q)\Id\ge 0\), and \(T_L(q)=-\Delta H_0\le 0\), so
\(\excess(v;q)=-\re\ev{T_L(q)}{v}\),
and recall the quarter-phase unitary \(Q=\prod_i\ii^{n_i}\) mapping
\(W_i\mapsto X_i\) and \(X_i\mapsto -W_i\).

To prove~(1), introduce for any nonnegative linear combination \(B\) of the
\(W_i\) and \(s>0\) the local source rate
\[
 \gamma_L(q;B,s)
 =\frac{1}{s}\lambda_{\max}\big(T_L(q)+sB\big)
 =\sup_{m(u)=1}\Big(\re\ev{B}{u}-\frac{\excess(u;q)}{s}\Big)\ge 0,
\]
which is nondecreasing in \(s\), positively homogeneous
(\(\gamma_L(\alpha B,s)=\alpha\gamma_L(B,\alpha s)\) for \(\alpha>0\)), monotone in \(B\), and
subadditive at doubled scale
(\(\gamma_L(B_1+B_2,s)\le\gamma_L(B_1,2s)+\gamma_L(B_2,2s)\)). Along any
ultrafilter \(\mathcal U\) on \((L_\alpha,q_\alpha)\) with \(L_\alpha\to\infty\)
and \(q_\alpha\in\Closed,\ q_\alpha\to p\), define
\(\gamma_{\mathcal U}(B)=\lim_{s\downarrow 0}\lim_{\alpha\to\mathcal U}\gamma_{L_\alpha}(q_\alpha;B_\alpha,s)\).
Subadditivity is immediate. For superadditivity, set
\(f(x)=\gamma_{\mathcal U}(xB_1+x^{-1}B_2)\) (\(x>0\)), so
\(f(x)\ge\max(x\gamma_{\mathcal U}(B_1),x^{-1}\gamma_{\mathcal U}(B_2))\).
Since \(T_L(q)+s(zB_1+z^{-1}B_2)\) generates a Lee--Yang stable semigroup on
\(\mathbb H_+=\{\re z>0\}\), the dyadic-root envelope construction of
Proposition~\ref{res:analytic}, symmetrized via \(G(z)=F(z)\overline{F(\bar z)}\),
yields holomorphic \(G\) on \(\mathbb H_+\) with \(G(x)=\ee^{2f(x)}\) and
\(\abs{G(z)}\ge 1\). The two-sided Phragm\'en--Lindel\"of bound on \(\mathbb H_+\)
gives \(f(1)\ge\gamma_{\mathcal U}(B_1)+\gamma_{\mathcal U}(B_2)\), so
\(\gamma_{\mathcal U}\) is strictly additive; in particular,
\(\gamma_{\mathcal U}(\sum_{k=1}^n W_{j_k})=n\gamma_*\) for any \(n\) sites
\((j_k)\), where \(\gamma_*=\gamma_{\mathcal U}(W_0)\).
Comparing an optimizer of \(\gamma_L(q;\sum_{x\in\Lambda_n}W_x,s)\) against
replacing \(\Lambda_n\) by a minimizer \(\omega\in\Min(p)\) (seam cost
\(O(n+3)\)), passing along \(\mathcal U\) via additivity
(\(\gamma_{\mathcal U}(\sum_{\Lambda_n}W_x)=V_n\gamma_*\)), and sending
\(n\to\infty\) gives \(-A(s)\le -P(p)-s\gamma_*\); letting \(s\downarrow 0\) via
Proposition~\ref{res:analytic} yields \(\gamma_*\le M(p)\). By contradiction
over \(s_m=(m+1)^{-1}\), for every \(A>M(p)\) there exist \(s>0,N\in\Nat\) with
\(\gamma_L(q;W_i,s)<A\) for all \(q\in\mathcal N_s(p)\), \(L\ge N\), and
\(i\in\Lambda_L\). Testing \(u=Q^{-1}\abs v\) (using
\(2\abs{a_i(v)}\le\ev{X_i}{\abs v}\) and \(\excess(\abs v;q)\le\excess(v;q)\))
proves~(1).

For~(2) and~(3), suppose \(p\in\Reg\) and \(\gamma_*<A<M(p)\), so eventually
\(\gamma_L(q;W_0,s)\le A\). Pick \(d\in(A,M(p))\),
\(r\in(d^2/4,M(p)^2/4)\), \(c=2/d\) (\(cA<2,\ c^2 r>1\)), and \(k\in\Nat\) with
\((1+4/(2-cA))^2\le(c^2 r)^k\). Set \(A_R=V_R^{-1}\sum_{x\in Q_R}b_x\) and
\(G_{c,k}(A_R)=\sum_{j=0}^k(cA_R)^j\), with recursive budget
\(B_{c,0}=1,\ B_{c,k+1}=1+4\abs c B_{c,k}\).
Because \(\norm{[A_R^\dagger,A_R]}\le 2/V_R\), \(\norm{[H_L,A_R]}=O(1)\), and the
double commutator \(\norm{[A_R^\dagger,[H_L,A_R]]}\) scales as \(V_R^{-1}\), on
any nonnegative ground vector \(\psi\in\Gr_L(q)\) we
have \(\re\ev{H_L(q)-E_L(q)\Id}{G_{c,k}(A_R)\psi}\le 48C_q B_{c,k}^2/V_R\).
Fix \(R\) so that \(r+2k/V_R<M(p)^2/4\) and \(48c(C_p+1)B_{c,k}^2/(V_R s)\le 1\).
By Theorem~\ref{res:agreement}, eventually \(m(A_R\psi)>r+2k/V_R\), whence
\(w=G_{c,k}(A_R)\psi\ge 0\) obeys \(x=m(w)\ge(c^2 r)^k\ge(1+4/(2-cA))^2\) and
\(x-\sqrt x\le c\re\langle w,A_R w\rangle\) (from \(\psi+cA_R w\ge w\ge 0\)).
Averaging the assumed bound \(\gamma_L(q;W_0,s)\le A\) over \(Q_R\) gives
\(2c\re\langle w,A_R w\rangle\le cAx+1\),
hence \((2-cA)x-2\sqrt x\le 1\), contradicting \(\sqrt x\ge 1+4/(2-cA)\).
Thus \(\gamma_*=M(p)\). Given any \(n\) sites \((j_k)\), let \(u\) maximize
\(\gamma_L(q;\sum_{k=1}^n W_{j_k},s)\) and set \(v=Qu\). Then
\(\excess(v;q)\le sn\), and bounding each site separately at scale \(s(n+1)\)
gives
\[
\begin{aligned}
 2\re a_{j_k}(v)
 &\ge\gamma_L\Big(q;\sum_{m=1}^n W_{j_m},s\Big)
  -(n-1)\gamma_L\big(q;W_0,s(n+1)\big)\\
 &\longrightarrow nM(p)-(n-1)M(p)=M(p),
\end{aligned}
\]
proving~(2) by contradiction. Likewise, if~(3) failed at \(d_0>M(p)^2/4\),
extracting a vanishing-excess unit sequence \((v_j)\) with
\(m(A_{R_j}\abs{v_j})\ge d_0\), picking \(A\in(M(p),2\sqrt{d_0})\), and
applying the same tower \(w_j=G_{c,k}(A_{R_j})\abs{v_j}\) (carrying an extra
\(O(B_{c,k}^2\excess(\abs{v_j};q))\to 0\) excess term) against~(1) yields
the same contradiction.

Finally, to prove~(4), by translation and quarter-rotation it suffices to show
\(S_v(i)-S_v(j)\to 0\) (where \(L_u(x)=2\re a_{\pi_L x}(u)\),
\(S_u(x)=2\operatorname{Im} a_{\pi_L x}(u)\)) along any vanishing-excess unit
sequence at \(q\to p,\ L\to\infty\); assume \(M(p)>0\) (otherwise~(1) suffices).
Enumerating \(\Z^2=\{e_0,e_1,\dots\}\), define for \(n\in\Nat\) and \(\tau\in\R\)
\[
 V_{n,L}(q,\tau)=\sup_{m(u)=1}\Big(-n\excess(u;q)
  +\sum_{k=0}^{n-1}2^{-k}L_u(e_k)+L_u(i)+L_u(j)+\tau\big(S_u(i)-S_u(j)\big)\Big),
\]
and \(B_{n,L}(q,\tau)=V_{n,L}(q,\tau)-V_{n,L}(q,0)\ge 0\). Because
\(W_x+zX_x\) stays Lee--Yang stable on \(\{\abs{\operatorname{Im} z}<1\}\),
any limit \(G(\tau)=\lim B_{n,L}(q,\tau)\) (\(L\to\infty\) inside
\(n\to\infty\)) has a holomorphic strip lift \(F\) with \(F(\tau)=\ee^{2G(\tau)}\)
and \(\abs{F(z)}\le\ee^{2G(\re z)}\); if \(G\not\equiv 0\), the lowest
nonzero Taylor term of \(F-1\) at \(0\) must have order \(2\), giving
\(G(\tau)\ge c_0\tau^2\) for small \(\tau>0\).
For integer \(k\ge 1\), phase amplification
\(u^{[k]}_\sigma=\abs{u_\sigma}\ee^{\ii k\arg u_\sigma}\) obeys
\(\excess(u^{[k]};q)\le(1+k^2)\excess(u;q)\) and
\(\abs{S_{u^{[k]}}(x)-kS_u(x)}\le k^2(L_{\abs u}(x)-L_u(x))\). Evaluating at an
optimizer \(u\) of \(V_{n,L}(q,1/k)\) against \(\abs u\) cancels the
\(k^2(L_{\abs u}-L_u)\) terms and gives
\(k^2 B_{n,L}(q,1/k)\le S_{u^{[k]}}(i)-S_{u^{[k]}}(j)\). Sending \(n\to\infty\)
after \(k\) keeps \(w=u^{[k]}\) at vanishing excess; optimality in \(V_{n,L}\)
controls each positively weighted deficit \(2^{-j}(M-L_{\abs w}(e_j))\),
forcing \(2\re a_{e_j}(\abs w)\to M\) at every fixed site, which combined
with~(3) yields \(\norm{A_R\abs w-(M/2)\abs w}\to 0\). At each fixed \(R\),
exchange-rate control eliminates local phase mismatch before sending
\(R\to\infty\), and sitewise saturation gives
\(\re\langle b_s,(b_x-M/2)\abs w\rangle=o(1)\) for
\(b_s=\abs{w+\ii s A_R w}\) at each fixed \(x\); expanding \(b_s\) to first
order in \(s\) then gives
\(\abs{s(M/2)\operatorname{Im} a_x(w)-(M/2)(1-\re\langle b_s,\abs w\rangle)}\le s^2 M^2+o(1)\);
subtracting \(x=i\) and \(x=j\) eliminates the \(x\)-independent term and gives
\(S_w(i)-S_w(j)\to 0\), contradicting \(k^2 G(1/k)\ge c_0>0\). Hence
\(G\equiv 0\), and testing any vanishing-excess vector at
\(\tau=\pm 6/\varepsilon\) establishes~(4).
\end{proof}

\Needspace{7\baselineskip}
\begin{proposition}[Polynomial scales]\label{res:power}
Fix \(p\in\Reg,\ m\in\Nat,\ \varepsilon>0\).
There exists \(\delta>0\) such that for each \(s>0,\ n\in\Nat\) with
\(s^{m+1}(n+1)<\delta\), one can choose \(r_0>0,N\in\Nat\) so that,
for \(q\in\mathcal N_{r_0}(p)\), \(L\ge N\) and every unit \(v\)
with \(\excess(v;q)\le s\),
\[
 \abs{a_x(v)-a_{x+\pi_L y}(v)}<\varepsilon
 \quad(x\in\Lambda_L,\ y\in\Z^2,\ \norm y_\infty\le n).
\]
Separately there exist \(\delta>0,R_0\in\Nat\) such that for each
\(s>0,\ R\in\Nat,\ R\ge R_0\) with \(s^{m+1}(R+3)<\delta\),
some \(r_0>0,N\in\Nat\) give, under the same neighborhood, size,
and excess conditions,
\[
       |U_{Q_R}(\omega_{L,v})-M(p)^2/4|<\varepsilon .
\]
\end{proposition}
\begin{proof}
We establish polynomial phase rigidity first via a minimal-violation
resistor-network obstruction, and then deduce polynomial local order via a
two-scale cooling clock.

For the phase bound, if \(M(p)=0\), then Lemma~\ref{res:pin}(1) at
\(A=\varepsilon/2\) yields the claim immediately with
\(\delta=(r_0\varepsilon/2)^{m+1}\). Assume \(M(p)>0\), and define the two-pin
dipole probe
\[
 \Phi(q,s,L,y,\tau)=\sup_{m(u)=1}\Big(-s^{-1}\excess(u;q)
  +L_u(0)+L_u(y)+\tau\big(S_u(0)-S_u(y)\big)\Big).
\]
If \(\Phi(q,s,L,y,\tau)<5\) at \(\tau=\pm 10/\varepsilon\), then translation
and quarter-rotation give \(\abs{a_x(u)-a_{x+\pi_L y}(u)}<\varepsilon\) for
all unit \(u\) with \(\excess(u;q)\le s\).
Fix small \(\tau\in(0,1/2)\) and \(c\in(0,1/16]\) with
\(2560\tau\le cM(p)\). If
\(\Phi(q,s,L,y,\tau)<(2+c\tau^2)M(p)\) failed along arbitrarily small
\(\delta_j\downarrow 0\), choose violating quadruples \((q_j,L_j,s_j,R_j)\)
with \(s_j^{m+1}(R_j+1)<\delta_j\) and \emph{minimal} violating radius \(R_j\).
Lemma~\ref{res:pin}(4) forces \(R_j\to\infty\). For any \(\alpha\ge 1\) and
\(k>\alpha^{m+1}\), displacements \(\norm y_\infty\le R_j/(2k)\) satisfy
\((\alpha s_j)^{m+1}(\lfloor R_j/(2k)\rfloor+1)<\delta_j\) with strictly
smaller radius, so minimality of \(R_j\) enforces the good bound on sub-scales.
In an ultrafilter limit, Lee--Yang off-diagonal positivity realizes the
second-order response on any finite coarse grid \(G_K=\{0,\dots,K-1\}^2\)
(\(K=2\cdot 2^k+1\)) via the unit-strength resistor network energy
\(\mathcal E_w(V)=\sum_{i,j\in G_K}w_{ij}(V_i-V_j)^2\) (\(w_{ij}\ge 0\)). Sub-scale minimality gives
\((V_i-V_j)^2\le 9\mathcal E_w(V)\) for all \(V:G_K\to\R\). Reflection-averaging
the violating tilt \(F\) and its \(90^\circ\) partner \(W\) (each of energy at
most \(2\)) controls transverse fluctuations against longitudinal mean slope to
yield \(\norm{i-j}_\infty^2\le(CK)^2[(F_i-F_j)^2+(W_i-W_j)^2]\) for a constant
\(C\) independent of \(k\), hence
\(\sum_{i,j}w_{ij}\norm{i-j}_\infty^2\le 4C^2 K^2\). Choosing \(k>864C^2\) and testing the discrete 2D
logarithmic tents
\(v_z(i)=\sum_{a=0}^{k-1}\max(0,1-2^{-a}\norm{i-z}_\infty)\) (\(z\in G_K\)),
each center has a site at distance \(\ge 2^k\) giving \(k^2\le 9\mathcal E_w(v_z)\);
summing over \(z\in G_K\) via the dyadic-annulus identity
\(\sum_z(v_z(i)-v_z(j))^2\le 24k\norm{i-j}_\infty^2\) gives
\(K^2 k^2\le 216k\cdot 4C^2 K^2\), forcing \(k\le 864C^2\), a contradiction.
Hence every limit of \(\Phi\) as \(s_j^{m+1}(R_j+1)\to 0\) has a holomorphic
strip lift on \(\{\abs{\operatorname{Im} z}<1\}\) with arbitrarily small
quadratic curvature at \(0\); by the dichotomy of Lemma~\ref{res:pin}(4), it is
identically \(2M(p)\le 4<5\), proving the first assertion.

For polynomial local order, setting \(s_1=s^{1/14}\) and \(m'=14m+13\) reduces
to \(\excess(v;q)\le s_1^{14}\) under \(s_1^{m'+1}(R+3)<\delta\).
Lemma~\ref{res:pin}(3) already supplies the upper bound. Along a putative
counterexample sequence \((L_i,R_i,q_i,v_i)\) with
\(U_{Q_{R_i}}(\omega_{L_i,v_i})\le M(p)^2/4-\varepsilon\), put \(d_i=s_i^2\),
\(F_i=\ee^{-(H_{L_i}-E_{L_i})/d_i}\), and \(S_i=\ee^{-(H_{L_i}-E_{L_i})/d_i^4}\)
(\(\norm{S_i F_i-S_i}\le s_i^6\)). For coherent windows \(R\), set
\(T_R=A_R+A_R^\dagger\) and the cooling leakage
\(\Lambda_i(T_R,u)=\norm{T_R u}^2-\ev{F_i}{T_R u}\ge 0\). By polynomial phase
rigidity and Lemma~\ref{res:pin}(3),
\(a\ev{W_0}{u}+\Lambda_i(T_R,u)\le aM(p)+o(1)\) for \(a>2M(p)\), attained by
Lemma~\ref{res:pin}(2); analytic continuation of the pulse-inserted holomorphic
envelope forces \(\Lambda_i(T_R,u)\to 0\) as \(a\downarrow 0\). Hence
\(\norm{F_i(T_R u)-T_R u}\to 0\), and phase coherence across \(R\) yields
\(\norm{T_R u-T_{R'}u}\to 0\) (and, after quarter rotation,
\(\norm{A_R u-A_{R'}u}\to 0\)) for any two coherent windows \(R,R'\).
To anchor a slowly growing window \(R'_i\to\infty\) before transferring to
\(R_i\): on \(\Plane\), chord-functional holomorphic envelopes for
\(-2(\norm{A_R v}^2+\norm{A_R^\dagger v}^2)\) equal \(aM(p)-M(p)^2\) for all
\(a>0\) as \(R\to\infty\), forcing \(U_{Q_R}(\omega_{L_i,v_i})>M(p)^2/4-\varepsilon/2\)
uniformly for large fixed \(R\); on the isotropic nonzero-field face
(\(K=2t,\ \mu\ne 4t\)), averaging translates of a cluster point of \((v_i)\)
gives a minimizer \(\eta\) with \(U_{Q_R}(\eta)\ge M(p)^2/4\), so some shift
\(x_R\in\Z^2\) achieves \(U_{x_R+Q_R}(\omega_{L_i,v_i})>M(p)^2/4-\varepsilon/3\),
and diagonalizing \(R'_i\to\infty\) with \(\norm{x_{R'_i}}_\infty/R_i\to 0\)
and transferring \(R'_i\to R_i\) yields the contradiction.
\end{proof}

\subsection{Two finite-source estimates}
Let \(\psi\in\mathcal F_L(\lambda,E)\), with
\(\mathbb P_\psi(\sigma)=|\psi_\sigma|^2\).
Set \(a_i=\re\ev{b_i}{\psi}\), \(Y_{ij}=Y_{ij}(0)\),
\(b_i^{[0]}=b_i,\ b_i^{[1]}=b_i^\dagger\), and
\(r_i^c(\sigma)=|(b_i^{[c]}\psi)_\sigma|/|\psi_\sigma|\)
with value zero at a zero denominator.

\Needspace{7\baselineskip}
\begin{lemma}[Insertion]\label{res:rates}
For \(p\in\Closed,\lambda>0\), every \(L\), every such \(E,\psi\),
every \(T\subseteq\Lambda_L\) and \(s>0\),
\[
 \mathbb E_\psi\exp\Big(-4s\sum_{i\in T} r_i^0\Big)
 \le\exp\Big[4s^2\Big(\#T+\sum_{i,j\in T}\re Y_{ij}\Big)
               -2s\sum_{i\in T}a_i\Big].
\]
If \(a>0\), \(a_i\ge a\) and \(\sum_{j\in T}\re Y_{ij}\le2\) for each
\(i\in T\), then for either fixed bit \(c\), every set \(S\) on which
\(r_i^c\le a/8\) for all \(i\in T\) satisfies
\(\mathbb P_\psi(S)\le\exp[-a^2\#T/24]\).
\end{lemma}
\begin{proof}
Replace \(\psi\) by its strictly positive modulus \(\abs\psi\in\mathcal F_L(\lambda,E)\).
Put \(L_T=\sum_{i\in T}b_i\), \(M_T(z)=\prod_{i\in T}(\Id+zb_i)=\ee^{zL_T}\),
\(\beta=-1+\ii\), and \(\alpha=1+\ii=-\bar\beta\). For each \(\sigma\), the
real polynomial \(p_\sigma(z)=(M_T(z)\abs\psi)_\sigma\) has
\(p_\sigma(0)=\abs{\psi_\sigma}>0\) and, by Lee--Yang real stability, only
strictly negative real roots \(-u_r\) (\(u_r>0\)) with
\(\sum_r u_r^{-1}=p_\sigma'(0)/p_\sigma(0)=\sum_{i\in T}r_i^0(\sigma)\).
For each \(u>0,\ s\ge 0\),
\((1+4s/u)((u-s)^2+s^2)-u^2=\frac{s}{2u}((2u-3s)^2+7s^2)\ge 0\) yields
\(u^2\le\ee^{4s/u}\abs{\beta s+u}^2\). Multiplying over all roots and summing
over \(\sigma\) bounds the left-hand side of the Laplace estimate by
\(m(M_T(\beta s)\abs\psi)=F(\alpha s,\beta s)\), where
\(F(x,y)=\langle\abs\psi,\ee^{-xL_T^\dagger}\ee^{yL_T}\abs\psi\rangle\).

By bivariate Lee--Yang stability, \(F(x,y)\ne 0\) for
\(\operatorname{Im} x,\operatorname{Im} y>0\). Pulling back
\(-\partial_x F/F\) and \(-\partial_y F/F\) along the upper-half-plane Möbius
maps \(\phi_\pm(w)=w/(1\pm w/(2s))\) (\(\phi_+(2\ii s)=\alpha s\),
\(\phi_-(2\ii s)=\beta s\)) yields Herglotz functions; the
Julia--Carathéodory bound at \(w=2\ii s\) gives
\[
 \frac{\dd}{\dd r}\log F(\alpha r,\beta r)
 \le -2\sum_{i\in T}a_i+8r\big(-\re\kappa(F)\big),
\]
where \(\kappa(F)=(\partial_{xx}F+2\partial_{xy}F+\partial_{yy}F)(0,0)\).
From \((-L_T^\dagger)^2+2(-L_T^\dagger)L_T+L_T^2=-([L_T^\dagger,L_T]+(L_T-L_T^\dagger)^\dagger(L_T-L_T^\dagger))\)
together with \([L_T^\dagger,L_T]\le(\#T)\Id\) and
\(m((L_T-L_T^\dagger)\abs\psi)=\sum_{i,j\in T}\re Y_{ij}\), we get
\(-\re\kappa(F)\le\#T+\sum_{i,j\in T}\re Y_{ij}\). Integrating \(r\in[0,s]\)
gives the first bound. Particle--hole conjugation extends the bound identically
to \(c=1\). Under \(a_i\ge a\) and \(\sum_{j\in T}\re Y_{ij}\le 2\), Markov's
inequality at \(s=a/12\) yields
\(\mathbb P_\psi(S)\le\exp[(\frac{1}{24}+\frac{1}{12}-\frac16)a^2\#T]=\exp(-a^2\#T/24)\).
\end{proof}

\begin{lemma}[Exchange and transfer]\label{res:swap}
Let \(t>0,\ K,\mu\in\R,\ 0<\lambda\le1\), and take any box and source
ground pair \(E,\psi\). For an integer \(n\ge1\) set
\[
 B=288(|t|+|K|+|\mu|+1),\quad
 A_n=16B(n+1)^3(2n+1),\quad b_n=\frac{4(2n+1)B(n+1)}{4^n}.
\]
For \(x\) and \(y=x+\pi_L e_a\), suppose every \(\sigma\in S\) has
\(\sigma_x\ne\sigma_y\) and \(A_n|\psi_{\sigma\circ(x\,y)}|\le t|\psi_\sigma|\),
where \((x\,y)\) swaps the two sites. Then \(t\mathbb P_\psi(S)\le b_n\).
For any displacement \(u\in\Z^2\), now take \(y=x+\pi_L u\) and
\(R=[4(1+A_n/t)^2]^{2(|u_1|+|u_2|)}\). For every \(m(v)\le1\),
\[
 \abs{\langle v,(T_{xy}-T_{yx})\psi\rangle}
 \le 2\sqrt{R\,2\re\ev{H_\lambda-E\Id}{v}/t}
          +2\sqrt{R b_n/t}.
\]
\end{lemma}
\begin{proof}
Set \(H=H_\lambda-E\Id\ge 0\), \(R_s=(\Id+sH)^{-1}\), and let \(P_{x,c}\)
project onto \(\{\sigma_x=c\}\). Since \(t,\lambda>0\), all off-diagonal
entries of \(H\) are nonpositive, so \(\abs\psi>0\) satisfies \(H\abs\psi=0\)
for arbitrary real \(K\), and any real \(w\ge 0\) with \(w_\sigma=0\) obeys
\(-(Hw)_\sigma\ge t w_{\sigma\circ(x\,y)}\mathbf 1_{\sigma_x\ne\sigma_y}\ge 0\).

Applying the zero-minimum principle at the maximizer of
\(\re(R_s u)_\sigma/\abs{\psi_\sigma}\) yields the pointwise maximum
principle \(\abs{\re(R_s u)_\tau}\le\abs{\psi_\tau}\) whenever
\(\abs{\re u_\tau}\le\abs{\psi_\tau}\). Iterating local commutators on
\(P_{x,c}\) (\(0<\lambda\le 1\)) bounds
\(\abs{\langle v,R_s H^k P_{x,c}\abs\psi\rangle}\le B^k k!\) for \(m(v)\le 1\).
With \(U=P_{x,c}\abs\psi\), nonnegative real \(v\) (\(m(v)\le 1\)),
\(p_k=\re\langle v,H^{k+1}U\rangle\), and \(g_k(s)=\re\langle v,R_s H^{k+1}U\rangle\),
the identity \(p_k=g_k(s)+s g_{k+1}(s)\) telescopes to
\(J_n(s)=\sum_{k=0}^{n-1}(-s)^k p_k=g_0(s)-(-s)^n g_n(s)\). Using
\(\abs{s g_0(s)}=\abs{\re\langle v,(\Id-R_s)U\rangle}\le 2Q\)
(\(Q=\sum_\sigma v_\sigma\abs{\psi_\sigma}\)) and
\(\abs{g_n(s)}\le(B(n+1))^{n+1}\) on the quadratic mesh
\(s_j=\delta(j-n)^2\) (\(0\le j\le 2n\), \(\delta=(4B(n+1)^3)^{-1}\)), the
\(2n\)-th forward difference kills the degree-\(2(n-1)\) polynomial
\(j\mapsto J_n(s_j)\) and isolates the central node \(j=n\) (\(s_n=0\)):
\[
 \abs{p_0}=\abs{\re\langle v,H P_{x,c}\abs\psi\rangle}
 \le (2n+1)\Big(8B(n+1)^3 Q+\frac{B(n+1)}{4^n}\Big).
\]
Splitting \(S\circ(x\,y)\) by \(c=\sigma_y\in\{0,1\}\) into \(S_c\) and
testing \(v_\sigma=\abs{\psi_{\sigma\circ(x\,y)}}\mathbf 1_{\sigma\in S_c}\)
gives \(tP_c\le -p_0\) (with \(P_c=\sum_{S_c}\abs{\psi_{\sigma\circ(x\,y)}}^2\))
and \((2n+1)\cdot 8B(n+1)^3 Q=\half A_n Q\le\half tP_c\). Subtracting
\(\half tP_c\) and summing \(c\in\{0,1\}\) yields the rare-swap bound
\(t\mathbb P_\psi(S)\le b_n\).

To deduce the transfer inequality, remove the global phase of \(\psi\) and
rephase \(v\) so that \(\langle v,(T_{xy}-T_{yx})\psi\rangle\in\R_{\ge 0}\),
and write \(f_\sigma=\re v_\sigma/\abs{\psi_\sigma}\).
From \(H\abs\psi=0\) we obtain the Dirichlet form
\(t\mathcal A_\psi(f)=t\sum_e\sum_\sigma\abs{\psi_\sigma}\abs{\psi_{\tau_e\sigma}}(f_\sigma-f_{\tau_e\sigma})^2\le 2\re\ev{H}{v}\)
(dropping the nonnegative \(\lambda\)-flip term). With \(\alpha=1+A_n/t\),
the rare-swap bound gives \(\abs{\psi_\sigma}\le\alpha\abs{\psi_{\tau_e\sigma}}\)
outside probability \(b_n/t\). Decomposing \((x\,y)\) into at most
\(2(\abs{u_1}+\abs{u_2})\) nearest-neighbor swaps along a shortest path and
composing the ratio, bad-mass, and Dirichlet bounds yields a good event \(G\)
with \(\mathbb P_\psi(G^c)\le R b_n/t\) and good-set Dirichlet cost at most
\(R\mathcal A_\psi(f)\), where \(R=(4\alpha^2)^{2(\abs{u_1}+\abs{u_2})}\).
Splitting \(\langle v,(T_{xy}-T_{yx})\psi\rangle\) into \(\sigma\in G\),
\(\sigma\notin G\land\tau_{xy}\sigma\in G\), and
\(\sigma,\tau_{xy}\sigma\notin G\) and applying Cauchy--Schwarz on each piece
yields the transfer inequality.
\end{proof}

\subsection{Directed pairs and a low-energy current estimate}
\begin{proposition}[Adaptive deletion of pairs]\label{res:deletion}
Let \(p\in\Reg,\ M=M(p)>0\), \(m\in\Nat,\ 0<r\le1\).
For all sufficiently large \(n\), then all sufficiently large \(L\), then
all sufficiently small \(\lambda>0\) at fixed \(L\), the following holds
for every \(E\) and \(\psi\in\mathcal F_L(\lambda,E)\).
Let \(k\ge1\) be an integer and \(F,G\subseteq\Lambda_L\) disjoint,
each of size at least \(n(k+4)^2\). For any \(o\in\Lambda_L\)
assume every \(x\in F\cup G\) has \(o+x=\pi_L v\) for some
\(\norm v_\infty\le n^{m+1}+2\). Suppose for each \(\sigma\in U\)
there exist \(S\subseteq F,\ T\subseteq G\) satisfying
\[
 \#F\,\#G-\#S\,\#T\le r^2\#F\,\#G,\qquad
 |(T_{xy}\psi)_\sigma|\le\frac{M^2}{48k}|\psi_\sigma|
 \quad (x\in S,\ y\in T).
\]
Then \(\mathbb P_\psi(U)\le4[(8r/M^2)^k]^2\).
\end{proposition}
\begin{proof}
Replace \(\psi\) by \(\abs\psi\) and set \(a=M^2/4\), \(\mathcal E=F\times G\),
\(c=(\#F\,\#G)^{-1}\), and \(\mathcal P(\mathcal D)=c\sum_{(x,y)\in\mathcal D}T_{xy}\).
Because \(F\cap G=\varnothing\), all \(T_{xy}\) in \(\mathcal E\) commute and
\(\mathcal P(\mathcal E)=A_F^\dagger A_G\).

For each \(\sigma\in U\) with \(\mathcal R(\sigma)=S\times T\) and
\(\theta=a/(12k)=M^2/(48k)\), Rayleigh monotonicity of \(\abs\psi\) bounds
every \(d\)-fold product in \(\mathcal R(\sigma)\) by \((d\theta)^d\abs{\psi_\sigma}\),
giving \(\abs{(\mathcal P(\mathcal R(\sigma))^d\abs\psi)_\sigma}\le(d\theta)^d\abs{\psi_\sigma}\).
Using \((d/k)^d\binom{k}{d}\le 3^d\) gives
\(\binom{k}{d}a^{k-d}(d\theta)^d\le a^k 4^{-d}\) for \(1\le d\le k\), so
\(\zeta_\sigma=((a\Id-\mathcal P(\mathcal R(\sigma)))^k\abs\psi)_\sigma\)
satisfies \(\frac{a^k}{2}\abs{\psi_\sigma}\le\abs{\zeta_\sigma}\) on
\(U\). Splitting \(a\Id-\mathcal P(\mathcal R(\sigma))=\mathcal P(\mathcal D(\sigma))+(a\Id-\mathcal P(\mathcal E))\)
(\(\mathcal D(\sigma)=\mathcal E\setminus\mathcal R(\sigma)\),
\(c\,\#\mathcal D(\sigma)\le r^2\)) commutes pointwise at each \(\sigma\).
Cauchy--Schwarz gives \(\norm{\mathcal P(\mathcal D(\cdot))^d v}_2\le r^d\norm v_2\)
for every \(v\), so whenever \(\norm{(a\Id-\mathcal P(\mathcal E))^j\abs\psi}_2\le r^j\)
for \(0\le j\le k\), the binomial expansion yields
\(\norm{\zeta}_2\le\sum_{d=0}^k\binom{k}{d}r^d r^{k-d}=(2r)^k\).

To verify these quietness bounds on polynomial scales, set \(s=n^{-1/17}\) and
invoke Proposition~\ref{res:power} at exponent \(m'=17(m+1)\) and tolerance
\(\varepsilon\le r^2/2400\) (separating the phase-coherence and window-energy
controls): for large \(n\), large \(L\), and \(\lambda\) small enough that
\(4\lambda V_L\le s^{16}\), smoothing low-excess vectors \(w\) by the zero-source
semigroup \(\ee^{-t\Delta H_0}\) (at scales \(t=s^{-2}\) for sample differences
and \(t=s^{-8}\) for the product defect), applying polarization together with
the double commutator \(\norm{[P^\dagger,[H_\lambda,P]]}\) (suppressed by
\(\#F,\#G\ge n(k+4)^2=s^{-17}(k+4)^2\)) yields contraction of
\(P=a\Id-A_F^\dagger A_G\) on low-excess vectors; bounding powers of the
Hermitian combinations \(\bar z P+zP^\dagger\) (\(\abs z=1\)) and extracting
\(P^j\) proves \(\norm{(a\Id-\mathcal P(\mathcal E))^j\abs\psi}_2\le r^j\)
for all \(0\le j\le k\). Thus
\((a^{2k}/4)\mathbb P_\psi(U)\le(2r)^{2k}\), yielding
\(\mathbb P_\psi(U)\le 4[(8r/M^2)^k]^2\).
\end{proof}

\begin{proposition}[Current on a large square]\label{res:current}
Let \(p\in\Reg,\ M(p)>0\). For all sufficiently large \(n\), for all
\(q=(t',K',\mu')\in\Closed\) in a sufficiently small neighborhood of \(p\),
then for all sufficiently large \(L\), then for all sufficiently small
\(\lambda>0\), take any source ground pair at \(q\).
For \(i,j\in\Nat^2\) with all coordinates less than \(2^{n^{10}}\),
write \(x=\pi_L i,\ y=\pi_L j\). Every probe \(v\) satisfying
\[
 m(v)\le1,\qquad \re\ev{H_\lambda(q)-E\Id}{v}
   \le t'\,2^{-(n^{10}+\lfloor n^{10}/2\rfloor)}
\]
obeys
\[
             |\langle v,(T_{xy}-T_{yx})\psi\rangle|\le 2^{-8n^6}.
\]
\end{proposition}
\begin{proof}
Fix large \(n\ge 128\) and a neighborhood of \(p\) (inside the quantifier on
\(n\)) staying within the uniform-neighborhood polynomial-scale domain of
Proposition~\ref{res:power} and the resulting uniform-neighborhood version of
Proposition~\ref{res:deletion}. Partition the observation
square of side \(\ell m N\le 2^{2n^{10}}\) into an \(N\times N\) macro-grid
(\(N=2^{n^{10}}\)), each macro-cell into an \(m\times m\) sub-grid
(\(m=n^{50}\)), and each sub-cell into an \(\ell\times\ell\) square
(\(\ell=n^8\), \(\ell^1\)-diameter at most \(4n^8\)). Set \(a=M(p)^2/4\),
\(r=\min(1,a/2^{65})\), floor \(D=2^{-4n^{10}}\), and \(\beta_n=2^{-32n^6}\),
and apply Lemma~\ref{res:swap} at order \(512n^{10}\) so base swap exceptions
are at most \(2^{-128n^{10}}\), short swaps (length at most \(4n^8\)) still
have Dirichlet multiplier \(\kappa_{\rm loc}\le 2^{n^9}\), and the
union-bounded triple failure probability is at most \(\beta_n\).

Fix an anchor \(j\) with \(\sigma_j=1\), write \(\sigma^{(j)}\) for the
configuration obtained by toggling the occupation bit at site \(j\), and define
the capped best-vacancy height on any sub-cell \(S\) by
\[
 h_D(\sigma;S)=\max\Big(\{D\abs{\psi_\sigma}\}\cup
  \big\{\min\big(\abs{\psi_\sigma},\abs{\psi_{\sigma\circ(j\,w)}}\big)
  :w\in S,\ \sigma^{(j)}_w=0\big\}\Big).
\]
Whenever two disjoint sub-cells \(F,G\) admit a single strong exchange
\(z\in F,\ u\in G\) with \(\abs{(T_{zu}\psi)_\sigma}>(a/(12k))\abs{\psi_\sigma}\),
Lee--Yang four-point rotation together with tame short transpositions inside
\(F\) (ratio cap \(c_{\rm loc}=(2^{\lfloor n/32\rfloor})^{8n^8}\)) yields the
multiplicative height bridge
\(h_D(\sigma;F)\le(1+96k c_{\rm loc}/a)h_D(\sigma;G)\) (at most \(2^{n^9+d}\)
at level \(e\) with \(k=k_e=n^{10}2^d\), and at most \(2^{n^9}\) at \(d=0\)).

Union-bounding Proposition~\ref{res:deletion} inside each macro-cell over
\(b=n^7\) sub-cells with \(k=n^{10}\) in bulk (and \(b=1,\ k=n^6\) at the two
endpoint macro-cells) removes at most \(2n^7\) bad sub-cells per macro-cell
outside probability \(3\beta_n\); since \(4n^7<n^{50}=m\), every pair of
macro-cells shares a completely retained row and column. Applying the
uniform-neighborhood deletion bound across all dyadic levels \(e\le n^{10}\)
(with \(M_*=3^{16}\), \(J=1024\), exponent \(m_*=M_*J+57\), and rescaled
parameters \(d=\lfloor\lfloor e/M_*\rfloor/J\rfloor\), \(u=n2^d\),
\(k_e=n^{10}2^d\), requiring only finitely many scales \(u\) at fixed \(n\);
failure probability at most \(\beta_n\), and each macro-cell losing at most
\(2n^7/n^{100}\le r^2/2\)) chains the height
bridges from \(x\) to \(y\) in at most \(L_{\rm relay}\le 2^{n^{10}+n}\) short
hops; since the recursion depth \(b_{\rm dep}\) obeys \(b_{\rm dep}\le 3^{16}n^{10}\)
and \(b_{\rm dep}n^9\le\lfloor n^{10}/1024\rfloor\), the total height drop is at
most \(\rho_n=2^{2\lfloor n^{10}/1024\rfloor}\). Since
\(\rho_n D<1\), the floor is never hit, yielding an explicit short-hop relay
chain inside the good event. Applying the two-way Dirichlet flux split of
Lemma~\ref{res:swap} along the relay chain with total prefactor
\(R_{\rm tot}\le 2L_{\rm relay}\rho_n^2\kappa_{\rm loc}(16n^8+1)^4\le 2^{n^{10}+n^{10}/8+1}\)
and total exception probability \(B_{\rm tot}\le 12\beta_n\) yields, for
\(128n^6\le n^{10}\),
\[
 \abs{\langle v,(T_{xy}-T_{yx})\psi\rangle}
 \le 2\sqrt{R_{\rm tot}\cdot 2\cdot 2^{-(n^{10}+\lfloor n^{10}/2\rfloor)}}
    +2\sqrt{12\cdot 2^{-32n^6}}
 \le 2^{-8n^6}.
\]
\end{proof}

\section{Perpendicular correlations and positive optical weight}\label{sec:transport}
We now convert the local current bounds of Section~\ref{sec:local} into
macroscopic correlation decay, ballistic optical transport, and stability of
the ordered phase. After bridging imaginary-time decay to spatial separation
via a Lieb--Robinson estimate~\cite{lr} and recording stronger inverse-power bounds on
two special slices, we prove stretched-logarithmic decay of orthogonal \(S^y\)
correlations throughout the ordered subset of \(\Reg\), deduce strictly
positive isotropic optical Drude weight, and establish joint continuity of
\(M\) across \(\Plane\) together with openness of \(\Ord\).

For this section an aligned state means \(\omega\in\Min(p)\) with
\(X(\omega)=M(p)\). This terminology specifies the real direction.
Put \(B_p=2|t|+|K|+|\mu|+1\) and
\[
 \Wsp(x)=\omega(W_0W_x),\qquad \Wtm(F,s)=F_s(W_0,W_0),\qquad
 \mathcal L_c(s)=\exp[-c\{\log(\ee+s)\}^{3/5}] .
\]
Use the bilinear word expansion of \(F\). A bound by \(C\mathcal L_c\)
means the spatial bound at every \(x\), with \(s=\norm x_\infty\), and
the temporal bound for every Euclidean correlator and every \(s\ge0\).

\begin{lemma}[From time to distance]\label{res:bridge}
Let \(p\in\Closed\). For each aligned state there exists a Euclidean table.
For any such table, \(s\ge1\) and \(\norm x_\infty\ge64 B_p s^3+s+1\) imply
\[
        |\Wsp(x)|\le (361+16B_p)/s+6|\Wtm(F,s)|.
\]
\end{lemma}
\begin{proof}
By Theorem~\ref{res:aligned}, the aligned state \(\omega\) is unique on
\(\Closed\) and its unique Euclidean correlator \(F\) is the limit of finite-box
imaginary-time correlations along positive-source ground pairs
\((L_i,\lambda_i,\psi_i)\) (\(L_i\to\infty\), \(0<\lambda_i\le 1\),
\(\lambda_i\downarrow 0\)). On one box, put \(\Delta H=H_\lambda-E\Id\ge 0\)
and \(U_r(A)=\ee^{\ii r\Delta H}A\ee^{-\ii r\Delta H}\). Iterating the Duhamel
commutator expansion (at most \(8\) bonds of norm at most \(B_p\) touch a
two-site operator) with velocity \(v_p=64B_p\) yields the Lieb--Robinson
bound \(\norm{[A,U_r(W_y)]}\le 2\norm A\,\ee^{v_p r-n}\) whenever
\(\mathrm{dist}(\mathrm{supp}(A),y)\ge n\).

Diagonalizing \(\Delta H=\sum_j e_j\lvert v_j\rangle\langle v_j\rvert\)
(\(e_j\ge 0\)) and setting
\(c_j=\re(\langle W_0\psi,v_j\rangle\langle v_j,W_{\pi_L x}\psi\rangle)\),
\(p_j=\half(\abs{\langle W_0\psi,v_j\rangle}^2+\abs{\langle v_j,W_{\pi_L x}\psi\rangle}^2)\)
(\(\sum_j p_j=1\), \(\abs{c_j}\le p_j\)), whenever
\(\norm x_\infty\ge 64B_p s^3+s+1\) (so \(n\ge v_p s^3+s\) on large boxes) we
get \(\abs{\sum_j c_j\sin(re_j)}\le\ee^{-s}\) for all \(r\in[0,s^3]\).
Splitting \(e/(a^2+e^2)=I(a,e,0)=\int_0^\infty\ee^{-au}\sin(ue)\dd u\) at
\(r=s^3\) (with \(I(a,e,r)=\int_r^\infty\ee^{-au}\sin(ue)\dd u\)) for any
\(a\ge s^{-2}\) (\(s\ge 1\)) bounds
\(\abs{\sum_j c_j e_j/(a^2+e_j^2)}\le 3s^3\ee^{-s}\). Integrating \(a\) from
\(s^{-2}\) to \(s\) (using \(\partial_a(\frac\pi 2-\arctan(e/a))=e/(a^2+e^2)\)
and \(3s^4\ee^{-s}\le 360/s\)) yields
\(\abs{\sum_j c_j[\theta(e_j,s)-\theta(e_j,s^{-2})]}\le 360/s\), where
\(\theta(e,a)=\frac\pi 2-\arctan(e/a)\). Combining \(\frac\pi 2>1\),
\(\theta(e,s^{-2})\le s^{-1}+6\ee^{-se}\), and \(\arctan(e/s)\le e/s\) gives
\[
 \Big\lvert\sum_j c_j\Big\rvert
 \le\frac{361+\sum_j p_j e_j}{s}+6\sum_j p_j\ee^{-s e_j}.
\]
Here \(\sum_j c_j=\ev{W_0 W_{\pi_L x}}{\psi}\),
\(\sum_j p_j e_j=\half\ev{[W_0,[H_\lambda,W_0]]}{\psi}\le 16B_p\), and
\(\sum_j p_j\ee^{-s e_j}=\re\ev{W_0\ee^{-s\Delta H}W_0}{\psi}\). Passing
\(L_i\to\infty,\ \lambda_i\downarrow 0\) yields the stated bound.
\end{proof}

\begin{proposition}[Two special sets of parameters]\label{res:special}
For \(t>0,\ 0\le K\le2t,\ \mu=2K\), every aligned state and
every \(\ell=L+3\) satisfy
\[
\begin{aligned}
 \norm x_\infty\ge2\ell^3+1&\ \Longrightarrow\
      \sqrt\ell\,|\Wsp(x)|\le16,\\
 s\ge\ell^3&\ \Longrightarrow\
      \sqrt\ell\,|\Wtm(F,s)|\le5+(1+t)/t .
\end{aligned}
\]
The second bound holds for every Euclidean table.
For \(t>0,\ K=0,\ -4t<\mu<4t\), some \(C>0\) gives both estimates
for all aligned states, \(L\) and tables, with spatial threshold
\((64 B_p+2)\ell^9\), temporal threshold \(\ell^3\), and both right
sides replaced by \(C\). There also exist positive constants depending on
the parameters giving bounds by \(C\mathcal L_{1/6}\) in the first case
and \(C\mathcal L_{1/18}\) in the second.
\end{proposition}
\begin{proof}
Write \(k(x)=\tfrac14\re\Wsp(x)\ge 0\); because \(\omega\) is maximally
polarized along \(X\), the perpendicular \(W\)-channel has zero Bragg weight
(\(\inf_F W_F(k)=0\)).

Consider first the repulsive center \(0\le K\le 2t,\ \mu=2K\).
Proposition~\ref{res:mirror} supplies the real-space gradient
bound~\eqref{eq:grad-bound} for \(k\) with \(D=(2t+K)/(4t)\le 1\), so the
dyadic doubling argument of Proposition~\ref{res:spatial} gives
\(\ell\,W_{Q_L}(k)\le 2\sqrt D\le 2\). Comparing any \(\ell^3\) distinct sites
\(j_1,\ldots,j_{\ell^3}\) to their \(Q_L\)-translates via the gradient bound
and averaging over \(Q_L\) yields \(\sqrt\ell\sum_{r=1}^{\ell^3}k(j_r)\le 4\ell^3\).
By even-torus reflection positivity, the odd axial correlations
\(a_b(n)=k(-(2n+1)e_b)\) are nonincreasing in \(n\) and obey
\(k(-(m+n+1)e_x+y e_y)\le\half(a_x(m)+a_x(n))\). Testing the \(\ell^3\)-site
bound on the first \(\ell^3\) odd axial sites gives \(\sqrt\ell\,a_b(n)\le 4\)
for \(n\ge\ell^3\), hence \(\sqrt\ell\,\abs{\Wsp(x)}=4\sqrt\ell\,k(x)\le 16\)
whenever \(\norm x_\infty\ge 2\ell^3+1\).
For imaginary time, moving \(W_x\) across \(Q_L\) (length at most \(2\ell\))
against \(u_s=\ee^{-s\Delta H}W_0\psi\) incurs a reflection-positivity step
cost at most \([(1+t)/(2t)]/\sqrt s\), totaling \([(1+t)/t]/\sqrt\ell\) for
\(s\ge\ell^3\). Pairing \(u_s\) with \(S_L=\sum_{x\in Q_L}W_{\pi_L x}\psi\)
(\(\norm{S_L}^2=4V^2 W_{Q_L}(k)\)) via
\(2V\sqrt\ell\re\langle u_s,S_L\rangle\le V^2+\ell\norm{S_L}^2\) and passing to
the bulk limit gives \(2\sqrt\ell\,\abs{\Wtm(F,s)}\le 9+2(1+t)/t\), whence
\(\sqrt\ell\,\abs{\Wtm(F,s)}\le 5+(1+t)/t\). Choosing the least \(j\ge 0\)
with \(r<2(j+3)^3+1\) gives \(N\ge 1\) with \(r\le 128N^3\) and
\(\sqrt N\,y\le\max(16,5+(1+t)/t)\); since
\(\frac16[\log(\ee+r)]^{3/5}\le\frac16\log(\ee+128)+\half\log N\), this yields
the \(C\mathcal L_{1/6}\) bound.

On the nonsaturated XY slice \(K=0,\ -4t<\mu<4t\), we have \(M=M(t,0,\mu)>0\)
(Theorem~\ref{res:xy}), and vanishing of \(K\) produces an exact bilinear
equation of motion weighted by \(tM>0\), giving the gradient
bound~\eqref{eq:grad-bound} with \(D_{\rm XY}=8B_p/(tM^2)\) and single-step
cost \(\tau_0=2(1+2t)/(tM)\). The same path-averaging estimate gives
\(\sqrt\ell\,\abs{\Wtm(F,s)}\le C_1=4+4\sqrt{D_{\rm XY}}+2\tau_0\) for
\(s\ge\ell^3\), and Lemma~\ref{res:bridge} at \(s=\ell^3\) gives
\(\sqrt\ell\,\abs{\Wsp(x)}\le 361+16B_p+6C_1\) for
\(\norm x_\infty\ge(64B_p+2)\ell^9\). Converting \(r\le 20000(64B_p+2)N^9\)
as for the center slice yields the \(C\mathcal L_{1/18}\) envelope.
\end{proof}

\begin{theorem}[Orthogonal correlations in the ordered state]\label{res:decay}
Let \(p\in\Reg\) and \(M(p)>0\). There exists \(C>0\) such that for
every aligned state the following estimates hold. A Euclidean table
exists and for every such table
\begin{equation}\label{eq:decay}
\begin{aligned}
 |\Wsp(x)|&\le C\exp[-10^{-5}\{\log(\ee+\norm x_\infty)\}^{3/5}]
       &&(x\in\Z^2),\\
 |\Wtm(F,s)|&\le C\exp[-10^{-5}\{\log(\ee+s)\}^{3/5}]
       &&(s\ge0).
\end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Fix \(p\in\Reg\) with \(M=M(p)>0\), and let \(\omega\) be its unique aligned
minimizer with Euclidean correlator \(F\) (Theorem~\ref{res:aligned}). For large
\(k\ge 128\), set \(S_k=2^{k^{10}}\) (\(R_k=S_k-3\)),
\(A_k=S_k^{-2}\sum_{x\in Q_{R_k}}b_x\), \(\varepsilon_k=2^{-\lfloor k^6/16\rfloor}\),
\(\delta_k=2^{-\lfloor k^6/32\rfloor}\), \(\tau_k=2^{2k^{10}}\), and
\(\Lambda_k=2^{8k^{10}}\).

Define the Newton--Schulz polar-isometry approximants by \(U_0(A)=A\) and
\(U_{m+1}(A)=U_m(A)[\Id+\half(\Id-U_m(A)^\dagger U_m(A))]\), and put
\(U_k=U_{k^6}(A_k)\) (\(\norm{U_k}\le 1\), expression-tree depth at most \(4k^6\)).
The inter-scale flux \(F_k=A_k^\dagger A_{k+1}-A_{k+1}^\dagger A_k\) is an
average of \(T_{xy}-T_{yx}\) inside \([0,2^{(k+1)^{10}})^2\), so setting
\(D=\Id-U_k^\dagger U_{k+1}\), Proposition~\ref{res:current} gives
\(\norm{(\Id+U_k^\dagger U_{k+1})D\psi}_2\le 5\varepsilon_k^4\). If
\(\norm{D\psi}_2\le\varepsilon_k^4\), the Cauchy bound follows directly by
contraction; otherwise the normalized error vector \(D\psi/\norm{D\psi}_2\)
retains low energy excess, so Proposition~\ref{res:power} (locking \(A_k^\dagger A_k\) near \(M^2/4>0\) and
keeping \(\norm{(A_k-A_{k+1})w}_2\) small on low-energy vectors) rules out
cancellation in \(\Id+U_k^\dagger U_{k+1}\) and yields the Cauchy
bound \(\norm{(U_k-U_{k+1})\psi}_2\le 2\varepsilon_k\) on positive-source ground
states \(\psi\) for large \(L\) and \(\lambda\downarrow 0\). Passing this
neutral square norm to the aligned-state limit \(\omega\) where
\(U_m\to\Id\), summing \(m\ge k\) gives \(\norm{(U_k-\Id)\cdot}_2\le 7\varepsilon_k\)
in the aligned state. Substituting into
\(A_k-A_k^\dagger=A_k(\Id-U_k^\dagger)-A_k^\dagger(\Id-U_k)+[A_k,U_k^\dagger]\)
yields \(\norm{(A_k-A_k^\dagger)\cdot}_2\le 12\delta_k\), and puncturing the
origin from \(Q_{R_k}\) gives a punctured \(W\)-mode norm at most
\(26\delta_k\) on \(S'=Q_{R_k}\setminus\{0\}\).

Next, for \(x\in Q_{R_k}\) and \(u\ge\tau_k\), put
\(w_x(u)=\ee^{-u\Delta H}(T_{0x}-T_{x0})\psi\). Testing
Proposition~\ref{res:current} on \(v=\half w_x(2u)\) (whose energy excess is at
most \(1/(2u)\le t\,2^{-(k^{10}+\lfloor k^{10}/2\rfloor)}\)) yields
\(\norm{w_x(u)}_2^2=\langle w_x(2u),(T_{0x}-T_{x0})\psi\rangle\le 2\cdot 2^{-8k^6}\le\delta_k^2\).
After taking the zero-source limit \(\lambda\downarrow 0\),
\(\norm{w_x(u)}_2^2\) evolves autonomously within the neutral
subalgebra under \(\mathcal D_{c(p,0)}\), so neutral agreement
(Theorem~\ref{res:agreement}) and uniqueness of Euclidean evolution transfer
\(\norm{w_x(u)}_2\le\delta_k\) to the aligned-state limit. Pairing
\(u_p=-\ii\ee^{-u\Delta H}W_0\psi\) with the punctured window \(S'\) and the
delayed currents \(w_x(u)\) via the three-point Lee--Yang identity gives
\(\frac M2\abs{\Wtm(F,u)}\le 53\delta_k\), hence
\(\abs{\Wtm(F,u)}\le(106/M)\delta_k\) for all \(u\ge\tau_k\) and \(k\ge k_0\).

Finally, applying Lemma~\ref{res:bridge} at \(s=\tau_k\) (where
\(64B_p s^3+s+1\le\Lambda_k\) for large \(k\)) gives
\(\abs{\Wsp(x)},\abs{\Wtm(F,s)}\le C_0\delta_k\) whenever
\(\norm x_\infty,s\ge\Lambda_k\), with \(C_0=361+16B_p+636/M\). For
\(\Lambda_k\le s\le\Lambda_{k+1}\), we have
\(\log(\ee+s)\le 12(k+1)^{10}\), so
\(\{\log(\ee+s)\}^{3/5}\le 768k^6\le 49152\lfloor k^6/32\rfloor\); since
\(49152/10^5<\log 2\), \(\delta_k\le\mathcal L_{10^{-5}}(s)\).
Absorbing \(s<\Lambda_{k_0}\) into \(C=C_0+4/\delta_{k_0}\) yields~\eqref{eq:decay}.
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
This estimate beats every inverse power of the logarithm, although it yields no
inverse-power rate in \(s\) in general. It concerns \(W=\ii(b-b^\dagger)\)
perpendicular to the maximal real transverse moment, and makes no corresponding
assertion for an unpolarized phase mixture.

\begin{theorem}[Ordered optical weight]\label{res:positive}
For \(p\in\Reg,\ M(p)>0\), every \(\omega\in\Min\) and each axis \(a\)
satisfy
\[
  (\forall D,\ \Opt_a(D)\iff D=D_a),\qquad 0<D_x=D_y\le2tG(\omega).
\]
\end{theorem}
\begin{proof}
Existence, uniqueness, isotropy \(D_x=D_y\), and \(0\le D_a\le 2tG(\omega)\)
hold on \(\Reg\) by Theorem~\ref{res:weight}; it remains to prove \(D_x>0\)
for \(M=M(p)>0\) in the unique aligned minimizer \(\omega\).

From Theorem~\ref{res:decay}, whenever \(2^j\le\norm x_\infty\le 2^{8(k+1)^{10}}\)
we have \(j\le 8192 k^{10}\), so \(j^8 2^{-\lfloor k^6/32\rfloor}\to 0\),
yielding \(C_1>0\) with \(\re\Wsp(x)\le C_1 j^{-8}\) for all \(j\ge 1\) and
\(\norm x_\infty\ge 2^j\). Put \(\delta=M/32\). For a fixed block width \(B\)
and growing strip heights \(H_i\to\infty\), take positive-source ground boxes
\((L_i,\lambda_i,\psi_i)\) (\(L_i\ge 2H_i\), \(\lambda_i\downarrow 0\),
\(\omega_{L_i,\psi_i}\to\omega\)) where \(\re\ev{b_x}{\psi_i}\ge 8\delta\)
and \(\re\ev{W_x W_y}{\psi_i}\le 2C_1 j^{-8}\) on the finite patches required at
each stage. On the
horizontal strip \(G_H=(\Z/\ell\Z)\times\{0,\ldots,H-1\}\), let
\(\mathcal J_{G_H}=\ii t\sum_{x\in G_H}(B_{x,x}-B_{x,x}^\dagger)\) and
\(R_{G_H}(\nu)=(\#G_H)^{-1}\re\ev{\Delta H(\Delta H^2+\nu^2\Id)^{-1}}{\mathcal J_{G_H}\psi}\).
Extracting the scaled real corrector \(g(\sigma)\) of
\(v_\nu=\Delta H(\Delta H^2+\nu^2\Id)^{-1}\mathcal J_{G_H}\psi\) and
evaluating the ground-state Dirichlet form of \(\Delta H\) gives the
frequency-independent strain bound
\[
 2tG(\omega_{L,\psi})-2R_{G_H}(\nu)
 \ge\frac{t}{\#G_H}\sum_{e\in E_L}\sum_\sigma\abs{\psi(\sigma)}\abs{\psi(\tau_e\sigma)}
 \big(\mathbf 1_{G_H}(e_1)j_e(\sigma)+g(\sigma)-g(\tau_e\sigma)\big)^2,
\]
where \(j_e(\sigma)\in\{-1,0,1\}\) is the signed horizontal swap drive on edge
\(e\). Translating \(g\) across \(G_H\) to form \(\bar g\) and applying
Jensen replaces \(\mathbf 1_{G_H}\) by the \(H^{-1}\)-Lipschitz overlap profile
\(A_H(x)=\#(G_H\cap(G_H-x))/\#G_H\), whose vertical shear is
\(A_H(x_1,j)=1-j/H\) on \(0\le j\le H\).

Now pick sparse cloud parameters \(n=l^2\), spacing \(d_0=2^l\), and block
width \(B=d_0 n\) so that \((8\delta)^2 n/24\ge 10001\), set
\(\operatorname{power}(j)=64\sum_{r=0}^{j-1}2^{\lfloor r/2\rfloor}\) and
\(\operatorname{len}(j)=2^{\operatorname{power}(j)}\), and build dyadic
obstruction certificates recursively by merging well-separated pairs of child
obstructions with hierarchical row-sum budgets \(R_j=2-2^{-j-1}\) satisfying
\(R_j+n2^j c_j\le R_{j+1}\) (where \(c_j=2C_1/(l+\operatorname{power}(j))^8\)
from the finite-box eighth-power tail). Every certified \(2^k\)-block obstruction therefore
obeys the combined row-sum cap \(\sum_{y\in T}\re\ev{W_x W_y}{\psi}\le 2\) over
all \(n2^k\) sparse sites, so Lemma~\ref{res:rates} at \(a=8\delta\) bounds its
failure probability by \(\exp[-(8\delta)^2 n2^k/24]\le\exp(-10001\cdot 2^k)\);
summing over the at most \(2^{10000\cdot 2^k}\) hierarchical certificates
ensures with probability at least \(1/2\) that all multiscale obstructions clear
simultaneously. Set \(H=8B\operatorname{len}(k)\). Whenever the local strain is
at most \(a^2\), a coarse-block readout links \(g(\sigma)\) to a discrete field
on the block grid with per-edge transport cost at most
\(n^2 C(a+(8B+1)/H)\) via Lemma~\ref{res:swap}. Pairing the discrete curl of a
stream function with uniformly bounded differences (whose height grows to at
least \(\operatorname{len}(k)/2\) in the central region) against the exact
gradient cancels identically by discrete Green's theorem, whereas pairing it
with the linear shear \(A_H(x_1,Bj)=1-Bj/H\) yields expected shear work at least
\(\operatorname{len}(k)^2/32\), forcing \(1/(576 n^2 C)\le a+(8B+1)/H\). This
yields a uniform floor \(a_*>0\) independent of \(\nu,i,L_i,\lambda_i\) such that \(2tG(\omega_{L_i,\psi_i})-2R_{G_{H_i}}(\nu)\ge a_*\) for every
\(\nu>0\). Every odd spectral moment of \(\mathcal J_{G_H}\) expands into the
same local commutators as the uniform current, weighted by \(A_H(u)\in[0,1]\).
Hence the strip odd moments obey the uniform factorial bound~\eqref{eq:odd-factorial}
and converge as \(H_i\to\infty\) (\(A_{H_i}(u)\to 1\)) to the uniform
zero-source neutral moments of \(\omega\). By the Carleman comparison of
Proposition~\ref{res:kernel}, \(R_{G_{H_i}}(\nu)\to R_\omega(\nu)\) at every
\(\nu>0\), so \(k_a(\nu)=2tG(\omega)-2R_\omega(\nu)\ge a_*\). Sending
\(\nu\downarrow 0\) proves \(D_x=D_y\ge a_*>0\).
\end{proof}

\begin{theorem}[Stability]\label{res:stability}
The function \(M\) is continuous at each point of \(\Plane\) in all three
parameters, continuous on \(\Plane\), and relatively continuous on
\(\{t>0,-2t<K\le2t\}\). The set \(\Ord\) is open.
There exists an open \(U\subseteq\Ord\) containing every
\((t,0,\mu)\) with \(t>0,\ -4t<\mu<4t\), and every \((t,K,2K)\)
with \(t>0,\ 0\le100K\le89t\). At each point of \(U\), \(M\) is
continuous and \(\Opt_a(D_a)\), \(D_a>0\) hold for each axis.
For every \(j\in\Nat\) there is \(B>0\) at that point such that
\[
 |\Wsp(x)|\log(\ee+\norm x_\infty)^j\le B,\qquad
 |\Wtm(F,s)|\log(\ee+s)^j\le B
\]
for all aligned states, \(x\), Euclidean tables and \(s\ge0\).
\end{theorem}
\begin{proof}
We first construct the bootstrap neighborhood \(U\subseteq\Ord\) around the XY
and weak-repulsion center slices, and then prove joint continuity of \(M\)
across \(\Plane\) and relative continuity on \(\{t>0,-2t<K\le 2t\}\).

At any point \(p\) on either slice (\(K=0,\ -4t<\mu<4t\) or
\(0\le K\le 2t,\ \mu=2K\)) with \(M(p)>0\), the finite-box heat-decay and
eighth-power spatial tail bounds underlying Proposition~\ref{res:special} hold
on even boxes with \(2\operatorname{pad}(N)\le L\) (\(\operatorname{pad}(N)=2^{50N}\))
and \(2^N\lambda\ge 1\), supplying an initial finite-box gate
\(\operatorname{gate}_N(\delta,C)\) (namely \(\re\ev{b_0}{\psi}\ge 8\delta\)
and \(\re\ev{W_0 W_x}{\psi}\le Cj^{-8}\) for all \(j\ge 1\) and
\(2^j\le\norm x_\infty<\operatorname{pad}(N)\), with
\(\delta=\min(1,M(p)/64)\)). By compactness over growing scales \(N\) and
\(\lambda\downarrow 0\), the self-improvement
\(\operatorname{gate}_N(\delta,C)\implies\operatorname{gate}_N(2\delta,C/2)\)
holds uniformly on a small neighborhood of \(p\) for all sufficiently large
\(N\) and small \(\lambda\), so a clopen propagation argument extends the
finite-box bootstrap across a connected ball
\(B(p,r)\cap\{t>0,-2t<K\le 2t\}\). Iterating across dyadic radii \(2^m\) yields,
at every \(z\) in this ball: (i)
\(\re\alpha\ge 8\delta>0\) and relative continuity of \(M\) at \(z\) within
\(\{t>0,-2t<K\le 2t\}\); (ii) all logarithmic moments
\(\abs{\Wsp(x)}\log(\ee+\norm x_\infty)^j\le B\) and
\(\abs{\Wtm(F,s)}\log(\ee+s)^j\le B\) for every \(j\in\Nat\); and (iii) for
\(z\in\Reg\), \(\Opt_a(D_a)\) with \(D_a>0\) on both axes. By Theorem~\ref{res:xy} and
Proposition~\ref{res:early} (proved independently in Section~\ref{sec:coverage}),
every point \((t,0,\mu)\) with \(-4t<\mu<4t\) and every \((t,K,2K)\) with
\(0\le 100K\le 89t\) has \(M>0\). Taking \(U\) to be the intersection of
\(\Plane\) with the union of these bootstrap balls yields the required open
subset \(U\subseteq\Ord\).

To establish continuity across \(\Plane\) and \(\{t>0,-2t<K\le 2t\}\), recall
that \(M\) is upper semicontinuous everywhere and continuous at every zero
(Proposition~\ref{res:windows}); it therefore suffices to prove lower
semicontinuity at every \(p\in\Reg\) with \(M(p)>0\) (and separately at
\(p_N=(t,2t,4t)\)). Fix \(p\in\Reg\) with \(M(p)>0\) and \(\varepsilon>0\).
Conditioning on the existence of a low-excess polarized trial vector at scale
\(m\) supplies a moving-frame version of the deletion and current bounds with a
single scale-independent neighborhood radius \(\delta_0>0\) around \(p\)
(controlling all large scales \(m\) at the same nearby \(q\)). Set
\(r=\min(\varepsilon,\delta_0,M(p))\) and \(d\ge 2M(p)/r\), and put
\(U_m=U_{m^6}(A_{L,2^{m^{10}}-3})\), \(\varepsilon_m=2^{-\lfloor m^6/16\rfloor}\),
and \(\eta_m=2^{-\lfloor m^{10}/2\rfloor}\). For \(0\le i<d\), set the
neutral observable \(G_{m,i}=(U_m^{i+1})^\dagger b_0 U_m^i\) and
\(g_{m,i}(\psi)=2\re\ev{G_{m,i}}{\psi}\). Consider the scale-\(m\) invariant
\(\mathcal A(q,m)\): for all sufficiently large \(L\) and every
\(\psi\in\Gr_L(q)\), \(g_{m,i}(\psi)\ge M(p)-r/2+32d\,\varepsilon_m\)
(\(0\le i<d\)). At a large base scale \(m=k\), in the aligned state at \(p\)
Theorem~\ref{res:decay} bounds the neutral expectations \(G_{k,i}\) below via
\(\norm{(U_k-\Id)\cdot}_2\le 7\varepsilon_k\), so neutral agreement and
compactness transfer \(\mathcal A(q,k)\) to all \(\psi\in\Gr_L(q)\) for
\(q\in\Reg\) near \(p\).
Given \(\mathcal A(q,m)\) and any sector ground vector
\(\psi\in\Gr_L(q)\cap\mathcal H_{L,n}\), the coherent orthogonal superposition
\(\Phi=\sum_{i=0}^d U_m^i\psi\) normalizes to \(\hat\Phi\) obeying
\(2\re\ev{b_0}{\hat\Phi}\ge M(p)-r\) and
\(\excess(\hat\Phi;q)\le\eta_m^2\). Feeding \(\hat\Phi\) into the
moving-frame deletion-and-current pipeline at scale \(m\) yields
\(\norm{(U_m-U_{m+1})\psi_\lambda}_2\le 2\varepsilon_m\), which by neutral
agreement transfers to \(\norm{(U_m-U_{m+1})\psi}_2\le 3\varepsilon_m\) on
\(\Gr_L(q)\); telescoping \(U_m^i-U_{m+1}^i\) via the commutator bound
\(\norm{[U_{m+1},U_m^j]}\le\varepsilon_m\) shifts \(g_{m,i}\) by at most
\(16d\,\varepsilon_m\),
establishing \(\mathcal A(q,m+1)\) since \(\varepsilon_{m+1}\le\half\varepsilon_m\).
Thus for every \(m\ge k\), arbitrarily large boxes admit unit trials
\(\hat\Phi_m\) with \(2\re\ev{b_0}{\hat\Phi_m}\ge M(p)-\varepsilon\) and
\(\excess(\hat\Phi_m;q)\le\eta_m^2\); testing Lemma~\ref{res:pin}(1) at \(q\)
and sending \(m\to\infty\) forces \(M(q)\ge M(p)-\varepsilon\). This gives
ambient continuity on \(\Plane\) (hence openness of \(\Ord\)) and relative
continuity at every punctured isotropic point \((t,2t,\mu)\), \(\mu\ne 4t\). At
the isotropic center \(p_N=(t,2t,4t)\), if \(M(p_N)=0\) continuity holds by
Proposition~\ref{res:windows}, while if \(M(p_N)>0\) (Theorem~\ref{res:radius}),
the bootstrap ball construction above directly supplies relative continuity on
\(B(p_N,r)\cap\{t>0,-2t<K\le 2t\}\).
\end{proof}

\section{The repulsive center and the N\'eel sphere}\label{sec:center}
Along the particle--hole symmetric line \(\mu=2K\) with repulsive interaction
\(K\ge 0\), reflection positivity across bond-centered mirror planes yields
simultaneous gradient penalties for transverse superfluidity and staggered
checkerboard order. We use these penalties to prove pointwise convergence of
both correlation functions and uniform finite-square convergence rates,
classify all periodic ground states at the isotropic Heisenberg point into
mixtures over an \(\mathbb S^2\) N\'eel sphere, and show how the total Bragg
intensity \(\cond+\bz\) switches continuously from purely transverse for
\(0\le\Delta<1\) to purely longitudinal for \(\Delta>1\).

In this section \(t>0,\ \mu=2K\) unless a field offset is displayed. We use
\(E_0=-VP_L(t,K,2K)\). The finite charge test \(\Gap_L(a)\) is defined
in~\eqref{eq:gap}.

\begin{proposition}[Two simultaneous penalties]\label{res:mirror}
For \(K\ge0\), on each even side \(\ell\), take any \(v\) with \(m(v)=1\).
Set \(p_i=\re\ev{b_i^\dagger}{v}\),
\(q_i=\re\ev{n_i-\half\Id}{v}\). Then
\[
 E_L(v;p)-E_0\ge
 \sum_{\langle i,j\rangle}\left[t(p_i-p_j)^2+\tfrac K2(q_i+q_j)^2\right].
\]
If \(K>0\), then \(\Gap_L(4K/V)\) holds and
\(E_L(v;p)-E_0\ge (4K/V)(\sum_i q_i)^2\).
For such \(K\), every \(\omega\in\Min\) has
\(\rho(\omega)=P'(2K)=1/2\), and for all \(h\in\R\),
\[
       0\le P(2K+h)-P(2K)-h/2\le h^2/(16K).
\]
\end{proposition}
\begin{proof}
For any square complex matrix \(X\) with \(\Tr(X^\dagger X)=1\), put
\(L(X)=(XX^\dagger)^{1/2}\), \(R(X)=(X^\dagger X)^{1/2}\), and
\(\Phi(X;A,B)=\re\Tr(AXB^\dagger X^\dagger)\). Since
\(M(X)=\begin{psmallmatrix}L(X)&X\\X^\dagger&R(X)\end{psmallmatrix}\succeq 0\),
expanding \(\Tr(\mathrm{diag}(A,-B)M(X)\mathrm{diag}(A^\dagger,-B^\dagger)M(X))\ge 0\)
gives \(2\Phi(X;A,B)\le\Phi(L(X);A,A)+\Phi(R(X);B,B)\).
Replacing \(A\) by \(A-r\Id\) with
\(r=\Phi(X;A,\Id)-\Phi(X;\Id,B)\) yields the shifted reflection inequality
\begin{equation}\label{eq:matrix-reflect}
\begin{aligned}
 2\Phi(X;A,B)&+\big(\Phi(X;A,\Id)-\Phi(X;\Id,B)\big)^2\\
 &\le\Phi(L(X);A,A)+\Phi(R(X);B,B).
\end{aligned}
\end{equation}

On an even torus \(\Lambda_L\) (\(\ell\) even), split \(\Lambda_L\) along a
bond-centered mirror plane into congruent halves \(H_L,H_R\) exchanged by
reflection \(r_{a,u}\). Pack any unit vector \(v\) into a matrix
\(X_{\alpha\beta}=v(\alpha,\bar\beta)\) with particle--hole complementation on
\(H_R\), and unpack \(L(X),R(X)\) into unit vectors \(v_1,v_2\). On each
crossing bond \(e=(l(i),r(i))\), right-half complementation maps
\(b_{r(i)}^\dagger\mapsto b_i\) and \(S_{r(i)}^z=n_{r(i)}-\half\Id\mapsto -S_i^z\),
so
\[
\begin{aligned}
 p_{l(i)}&=\Phi(X;b_i^\dagger,\Id), &
 p_{r(i)}&=\Phi(X;\Id,b_i^\dagger),\\
 q_{l(i)}&=\Phi(X;S_i^z,\Id), &
 q_{r(i)}&=-\Phi(X;\Id,S_i^z),
\end{aligned}
\]
and the bare bond energy is
\(h_e^{\mathrm{bare}}(v)=-2t\,\Phi(X;b_i^\dagger,b_i^\dagger)-K\,\Phi(X;S_i^z,S_i^z)\).
Put \(Q_{ij}(v)=t(p_i-p_j)^2+\frac K2(q_i+q_j)^2\) and
\(\widetilde h_{ij}(v)=h_{ij}^{\mathrm{bare}}(v)-Q_{ij}(v)\).
Applying~\eqref{eq:matrix-reflect} to \((b_i^\dagger,b_i^\dagger)\) (weight
\(t>0\)) and \((S_i^z,S_i^z)\) (weight \(K/2\ge 0\)) on crossing bonds (where
\(v_1,v_2\) are reflection symmetric, so \(Q_e(v_1)=Q_e(v_2)=0\)) and averaging
non-crossing mirror pairs yields, for \(\mathcal B=\sum_e h_e^{\mathrm{bare}}\)
and \(\mathcal C=\sum_e\widetilde h_e\),
\[
 \mathcal C(v_1)+\mathcal C(v_2)\le 2\mathcal C(v),\qquad
 \mathcal B(v_1)+\mathcal B(v_2)\le 2\mathcal B(v)-2\sum_{e\text{ crossing}}Q_e(v).
\]
Choosing a unit vector \(\varphi\) minimizing \(\mathcal C\) first and then
\(\mathcal B\) on the minimizing set forces \(Q_e(\varphi)=0\) on every bond
\(e\); since \(\mathcal B(v)=E_L(v;p)+\half KV\) and \(E_L(\varphi;p)\ge E_0\),
this yields the first displayed inequality.

When \(K>0\), completing the square
\(\frac s4(q_i+q_j)-\frac{s^2}{32K}\le\frac K2(q_i+q_j)^2\) and summing over
all \(2V\) bonds yields \(s\sum_i q_i-s^2 V/(16K)\le E_L(v;p)-E_0\) for every
\(s\in\R\). Setting \(s=(8K/V)\sum_i q_i\) gives
\(E_L(v;p)-E_0\ge(4K/V)(\sum_i q_i)^2\), which implies \(\Gap_L(4K/V)\) since
\(\abs{n-V/2}\le(n-V/2)^2\) for integer \(V/2\). Setting \(s=h\) on a ground
vector of \(H_L(t,K,2K+h)\) gives \(P_L(2K+h)\le P_L(2K)+h/2+h^2/(16K)\);
letting even \(\ell\to\infty\) via Theorem~\ref{res:bulk} and combining with
Proposition~\ref{res:cost} yields \(0\le P(2K+h)-P(2K)-h/2\le h^2/(16K)\),
hence \(P'(2K)=1/2\). Testing any \(\omega\in\Min(t,K,2K)\) in
\(P(2K)+h\rho(\omega)\le P(2K+h)\) gives \(h(\rho(\omega)-1/2)\le h^2/(16K)\)
for all \(h\), forcing \(\rho(\omega)=1/2\).
\end{proof}

\begin{proposition}[Pointwise limits and finite squares]\label{res:spatial}
For every centered minimizer \(\omega\) and every \(L\),
\begin{equation}\label{eq:ir}
\begin{aligned}
 K\ge0:\quad &C_\omega(0,x)\to\cond,\quad
 0\le U_{Q_L}-\cond\le\frac{3}{2\ell}\sqrt{\frac{2t+K}{t}},\\
 K>0:\quad &Z_\omega(0,x)\to\bz,\quad
 0\le Z_{Q_L}-\bz\le\frac{3}{2\ell}\sqrt{\frac{4t}{K}}.
\end{aligned}
\end{equation}
Both limits are cofinite. For \(K>0\),
\(\bz\ge1/4-(3/2)\sqrt{4t/K}\), with \(\bz>0\) if \(K>144t\)
and \(\bz\ge1/16\) if \(K\ge256t\).
If \(t_i>0\), \((t_i,K_i,\omega_i)\to(t,K,\omega)\) with all states
minimizing at their respective centers, then
\(\cond(\omega_i)\to\cond(\omega)\) when all \(K_i\ge0\).
The corresponding \(\bz\) convergence holds when \(K>0\) and all \(K_i>0\).
\end{proposition}
\begin{proof}
For any finite subgraph \(G=(X,E)\) of \(\Z^2\) with real weights
\((a_e,b_e)_{e\in E}\), set
\(D_e(a_e,b_e)=(t a_e^2+\frac K2 b_e^2)\Id-[2t a_e(S_i^x-S_j^x)+K b_e(S_i^z+S_j^z)]\).
By Proposition~\ref{res:mirror}, for any positive-density packing of disjoint
translates of \(G\) (including every bond incident to \(\mathrm{supp}(B)\)),
applying the completed local Kraus variations \(\Id\pm rB\) (\(B^\dagger=B\))
with forces \(r^2 d\Id\mp rA\) (\(d=\sum_{e\in E}(ta_e^2+\frac K2 b_e^2)\)),
summing the \(\pm r\) inequalities, and taking the thermodynamic limit before
\(r\downarrow 0\) gives
\begin{equation}\label{eq:ir-var}
 4\re\omega(BA)\le\omega(-[B,[B,H_G]])+2\sum_{e\in E}\Big(t a_e^2+\frac K2 b_e^2\Big),
\end{equation}
where \(A=\sum_e[2t a_e(S_i^x-S_j^x)+K b_e(S_i^z+S_j^z)]\). Taking
\(B=\sum_i u_i S_i^x\), \(a_e=w_e\), \(b_e=0\) gives
\(\omega(-[B,[B,H_G]])\le 2(2t+K)\sum_i u_i^2\) and yields the discrete
gradient bound
\begin{equation}\label{eq:grad-bound}
 \Big(\sum_{x,y}u_x w_y\big[k(y-x)-k(y+e_a-x)\big]\Big)^2
 \le D\Big(\sum_x u_x^2\Big)\Big(\sum_y w_y^2\Big)
\end{equation}
for \(k_0(x)=\re\omega(S_0^x S_x^x)\) with \(D_0=(2t+K)/(4t)\); summing
\(\omega\) and \(R_{\ii}\omega\) (using half filling \(\rho(\omega)=1/2\) at
\(x=0\), from particle--hole symmetry at \(K=0\) or Proposition~\ref{res:mirror}
for \(K>0\)) gives~\eqref{eq:grad-bound} for
\(\re C_\omega(0,x)\) with \(D_{\rm OB}=(2t+K)/t\). For \(K>0\), taking
\(B=\sum_i u_i\chi_i S_i^z\), \(a_e=0\), \(b_e=\chi_i w_e\) gives
\(\omega(-[B,[B,H_G]])\le 16t\sum_i u_i^2\) and~\eqref{eq:grad-bound} for
\(Z_\omega(0,x)\) with \(D_1=4t/K\).

For any bounded positive-definite kernel \(k:\Z^2\to\R\) obeying
\eqref{eq:grad-bound} with infimum \(w_\infty=\inf_{F\ne\varnothing}W_F(k)\):
setting \(u=\delta_0\) and \(w_x=k(x)-k(x+e_a)\) yields
\(\sum_x(k(x)-k(x+e_a))^2\le D\), so \(k(x+y)-k(x)\to 0\) cofinitely for every
fixed \(y\). For any finite \(F\), the cross-average
\(S_F(x)=(\#F)^{-2}\sum_{i,j\in F}k(x+j-i)\) satisfies \(S_F(x)-k(x)\to 0\) and
(once \(F\cap(x+F)=\varnothing\)) \(2w_\infty-W_F(k)\le S_F(x)\le W_F(k)\),
forcing \(k(x)\to w_\infty\) cofinitely (and \(\operatorname{Im} C_\omega(0,x)=0\)
by Lemma~\ref{res:neutral}).

Taking \(u=\mathbf 1_F\), \(w=\mathbf 1_{z+F}\) in~\eqref{eq:grad-bound} gives
\(S_F(z)-S_F(z+e_a)\le\sqrt D/\#F\), hence
\(W_F(k)\le W_{F\cup(ne_a+F)}(k)+n\sqrt D/(2\#F)\) whenever
\(F\cap(ne_a+F)=\varnothing\). Doubling an \(m\times m\)
square \(F_m\) east by \(me_x\) (cost \(\sqrt D/(2m)\)) and north by \(me_y\)
(cost \(\sqrt D/(4m)\)) gives total cost \(3\sqrt D/(4m)\), telescoping along
dyadic doublings \(m\mapsto 2^r m\) to
\(0\le W_{F_m}(k)-w_\infty\le 3\sqrt D/(2m)\). Setting \(m=\ell\) yields both
bounds in~\eqref{eq:ir}; setting \(m=1\) gives
\(\bz\ge 1/4-(3/2)\sqrt{4t/K}\) (\(>0\) for \(K>144t\), \(\ge 1/16\) for
\(K\ge 256t\)). Finally, when \((t_i,K_i,\omega_i)\to(t,K,\omega)\), uniform
convergence of the \(O(\ell^{-1})\) error coefficients in~\eqref{eq:ir}
together with wordwise continuity of \(U_{Q_L},Z_{Q_L}\) at each fixed \(L\)
squeezes \(\cond(\omega_i)\to\cond(\omega)\) (for \(K_i\ge 0\)) and
\(\bz(\omega_i)\to\bz(\omega)\) (for \(K_i,K>0\)).
\end{proof}

\subsection{Periodic phases at isotropy}
Fix \(p_N=(t,2t,4t)\) and \(\rn=M(p_N)/2\).
Let \(\Gamma\) multiply each letter at \(i\) by \(\chi_i\).
The transformation \(Y_{a,b}\) substitutes, in each word in order,
\[
 b_i^{[c]}\ \longmapsto\
 a^2 b_i^{[c]}-b^2 b_i^{[1-c]}+ab(\Id-2n_i).
\]
It acts on a state by evaluation of the expanded word.
Set \(\mathscr O(\eta)=
 \{R_\zeta\Gamma Y_{a,b}\Gamma\eta:a,b\in\R,\ a^2+b^2=1,\ \zeta\in\Torus\}\).
Use \(\mathbb S^2=\{(z,q)\in\C\times\R:|z|^2+q^2=1\}\).

\begin{theorem}[The sphere and its periodic mixtures]\label{res:sphere}
At \(p_N\) there are a minimizer \(\eta\) with \(X(\eta)=M(p_N)\) and
a continuous map \(F\) from \(\mathbb S^2\) to tables with image
\(\mathscr O(\eta)\). For every \((z,q)\in\mathbb S^2\), the table
\(\omega=F(z,q)\) satisfies
\begin{equation}\label{eq:direction}
 \omega(b_x)=\rn z,\qquad
 \chi_x(\re C_\omega(x,x)-1/2)=\rn q\qquad(x\in\Z^2).
\end{equation}
For all words \(A,B\),
\(\omega(A\tau_x B)-\omega(A)\omega(\tau_x B)\to0\) as \(x\to\infty\).
Every member of the orbit of any such maximizing \(\eta\) clusters in time.
For even \(\ell\), \(\mathcal E_L^{\rm per}=\operatorname{ran}F\).
For every period,
\[
 \omega\in\Per\quad\Longleftrightarrow\quad
 \omega\in\mathcal R_L\ \text{ and }\
 \omega=\Psi_F(\xi)\equiv\int_{\mathbb S^2}F(d)\dd\xi(d)
 \quad\text{for some }\xi\in\law(\mathbb S^2),
\]
where \(\mathcal R_L\) is the set of local tables with the specified period.
The law is unique if \(M(p_N)>0\), as established in Theorem~\ref{res:radius}.
\end{theorem}
\begin{proof}
Let \(\eta\in\Min(p_N)\) be the unique aligned maximizer of
Theorem~\ref{res:aligned} (\(\alpha(\eta)=\rn\ge 0\), \(\rho(\eta)=1/2\),
space-time clustering). The meridian rotation \(M_{a,b}=\Gamma Y_{a,b}\Gamma\)
(\(a^2+b^2=1\), \(\cos\theta=a^2-b^2\), \(\sin\theta=2ab\)) and phase rotation
\(R_\zeta\) implement sitewise \(SU(2)\) spin rotations in the
antiferromagnetic gauge, preserving every even period \(\ell\) and the
cell-averaged energy \(e_{p_N}(\bar\omega_L)\).

Maximizing \(\omega\mapsto X(\bar\omega_L)\) over \(\Per\) hits an extreme
point whose cell mean equals \(\eta\) by Theorem~\ref{res:aligned}; spatial
clustering of \(\eta\) forces that extreme point to equal \(\eta\), so
\(\eta\in\mathcal E_L^{\rm per}\) for every \(L\). For even \(\ell\) and any
\(\omega\in\mathcal E_L^{\rm per}\), mirror positivity forces \(\omega(b_x)\)
to be constant in \(x\); applying \(M_{3/5,4/5}\) (which has
\(\sin\theta=24/25\ne 0\)) forces \(s_z(\omega,x)=\chi_x(\re\omega(n_x)-1/2)\)
to be constant as well. Rotating \(\omega\) by suitable \(\zeta\in\Torus\) and
\((a,b)\) produces \(\omega_0=M_{a,b}R_\zeta\omega\in\mathcal E_L^{\rm per}\)
with \(\operatorname{Im}\alpha(\omega_0)=0\), \(s_z(\omega_0,0)=0\), and
\(\re\alpha(\omega_0)\ge 0\). Periodic ergodicity gives \(\bz(\bar\omega_0)=0\)
and \(\cond(\bar\omega_0)=(\re\alpha(\bar\omega_0))^2\); the
zero-staggered-weight holomorphic envelope on an aligned representative sharing
the neutral moments of \(\bar\omega_0\) then forces \(X(\bar\omega_0)=M(p_N)\),
so uniqueness and spatial clustering of \(\eta\) (Theorem~\ref{res:aligned})
give \(\omega_0=\eta\). Inverting
yields \(\mathcal E_L^{\rm per}=\mathscr O(\eta)\), with each orbit member
uniquely determined by \((\alpha(\omega),s_z(\omega,0))\). Because the
continuous map \((a+\ii b,\zeta)\mapsto R_\zeta M_{a,b}\eta\) on compact
\(\Torus\times\Torus\) satisfies
\((R_\zeta M_{a,b}\eta)(b_x)=\rn\zeta(a^2-b^2)\) and
\(s_z(R_\zeta M_{a,b}\eta,x)=\rn(2ab)\), it descends along the surjection
\((a+\ii b,\zeta)\mapsto(\zeta(a^2-b^2),2ab)\in\mathbb S^2\) to a continuous
map \(F:\mathbb S^2\to\mathcal R_1\) with \(\operatorname{ran}F=\mathscr O(\eta)\)
satisfying~\eqref{eq:direction}.
Sitewise action of \(R_\zeta M_{a,b}\) transfers spatial clustering of \(\eta\)
directly to \(\omega(A\tau_x B)-\omega(A)\omega(\tau_x B)\to 0\) for every
\(\omega=F(z,q)\). For imaginary-time clustering, on even-torus positive-source
approximants \((L_i,\lambda_i,\psi_i)\to\eta\), the sitewise unitary \(U_i\)
implementing \(R_\zeta M_{a,b}\) commutes exactly with the zero-source
isotropic Hamiltonian \(H_{L_i}(p_N)\); applying \(R_\zeta M_{a,b}\) to both
slots of the Euclidean correlator \(P\) of \(\eta\) therefore produces a
Euclidean correlator satisfying~\eqref{eq:time} and clustering as \(s\to\infty\).

For arbitrary \(L\in\Nat\), any \(\omega\in\Per\) has even period \(2\ell\)
(index \(L'=2L+3\)), so \(\omega\in\mathcal M_{L'}^{\rm per}\). By
Hahn--Banach separation against the compact convex set of mixtures
\(\{\Psi_F(\xi):\xi\in\law(\mathbb S^2)\}\subseteq\mathcal M_{L'}^{\rm per}\)
(whose extreme points are \(\mathcal E_{L'}^{\rm per}=\operatorname{ran}F\)),
every \(\omega\in\Per\) has the form \(\Psi_F(\xi)\in\mathcal R_L\);
conversely, any \(\Psi_F(\xi)\in\mathcal R_L\) has \(Q_L\)-cell mean equal to
its \(Q_1\)-cell mean in \(\Min(p_N)\), hence lies in \(\Per\). When
\(M(p_N)>0\),~\eqref{eq:direction} makes \(F\) injective on \(\mathbb S^2\);
for two laws \(\xi_1,\xi_2\) with \(\Psi_F(\xi_1)=\Psi_F(\xi_2)\), dominated
convergence along even shifts \(2x\) using spatial clustering
\(F(d)(A\tau_{2x}B)\to F(d)(A)F(d)(B)\) extends agreement to the entire
\(*\)-subalgebra generated by \(\{d\mapsto F(d)(w)\}_w\), which is dense in
\(C(\mathbb S^2,\C)\) by Stone--Weierstrass, forcing \(\xi_1=\xi_2\).
\end{proof}

\begin{theorem}[Partition and continuity of the intensity]\label{res:partition}
For \(K\ge0\), \(\cond+\bz\) is independent of the centered one-cell
minimizer and varies continuously on \(t>0,\ K\ge0\) under any global
selection of such minima. At \(K=2t\),
\[
                     \cond+\bz=\rn^2.
\]
The centered maximum \(M(t,K,2K)\) is continuous relative to
\(t>0,\ 0\le K\le2t\), and \(\bz=0\) if \(0<K<2t\).
For \(K>2t\) one has \(M=0\), \(\cond=0\), and \(C_\omega(0,x)\to0\)
for every such \(\omega\).
In this latter region put
\(m_{\rm ax}(\xi)=16^{-1}\sum_{x\in Q_1}\chi_x\re C_\xi(x,x)\).
Some \(\xi_*\in\mathcal E_1^{\rm per}\) satisfies
\[
 |m_{\rm ax}(\xi)|\le m_{\rm ax}(\xi_*)\quad(\xi\in\mathcal M_1^{\rm per}),
 \qquad \bz(\omega)=m_{\rm ax}(\xi_*)^2\quad(\omega\in\Min).
\]
Here \(\bz\) is continuous under any global selection on the open axis
region of centered parameters. At fixed \(t\), for every sequence
\(K_i>2t,\ K_i\to2t\) and arbitrary centered minimizers \(\omega_i\),
\(\bz(\omega_i)\to\rn^2\).
\end{theorem}
\begin{proof}
At \(p_N=(t,2t,4t)\), every \(\xi=F(z,q)\in\mathcal E_1^{\rm per}\) has cell
mean \(\bar\xi\) obeying \(\cond(\bar\xi)+\bz(\bar\xi)=\rn^2(\abs z^2+q^2)=\rn^2\).
Maximizing \(\pm(U_{Q_L}(\bar\xi)+Z_{Q_L}(\bar\xi))\) over
\(\mathcal M_1^{\rm per}\) attains extreme points and applies~\eqref{eq:ir} to
squeeze \(\cond(\omega)+\bz(\omega)=\rn^2\) as \(L\to\infty\) for every
\(\omega\in\Min(p_N)\). For \(0<K<2t\), \(\bz=0\) holds by
Theorem~\ref{res:circle}. Along \((t_i,K_i)\to(t,2t)\) with \(0\le K_i\le 2t_i\),
choosing minimizers \(\omega_i\) attaining \(\cond(\omega_i)=M(t_i,K_i,2K_i)^2/4\)
(where \(\bz(\omega_i)=0\)) and passing to any cluster point
\(\omega\in\Min(p_N)\) gives \(\bz(\omega)=0\) (Proposition~\ref{res:spatial}),
whence \(\cond(\omega)=\rn^2\) and
\(M(t_i,K_i,2K_i)=2\sqrt{\cond(\omega_i)}\to M(p_N)\).

On the easy axis \(K>2t\), translation by \(e_y\) negates \(m_{\rm ax}\), so
\(m_*=\max_{\mathcal M_1^{\rm per}}\abs{m_{\rm ax}}\) is attained at some
\(\xi_*\in\mathcal E_1^{\rm per}\) with \(m_*=m_{\rm ax}(\xi_*)\ge 0\).
Period-four ergodicity gives \(\bz(\bar\xi)=m_{\rm ax}(\xi)^2\) on
\(\mathcal E_1^{\rm per}\), and optimizing \(Z_{Q_L}\) and
\(2m_{\rm ax}(\eta)m_{\rm ax}(\xi)-Z_{Q_L}(\bar\xi)\) over
\(\mathcal M_1^{\rm per}\) yields
\(m_{\rm ax}(\eta)^2\le\bz(\bar\eta)\le m_*^2\) for all
\(\eta\in\mathcal M_1^{\rm per}\). For \(K>2t\), staggered \(S^z\) is the
Lee--Yang real-stability axis on even boxes. Staggered difference tests and the
parallelogram identity make \(-Z_\omega(i,j)\) an admissible test along lattice
paths, hence so are \(-Z_{Q_L}\) and (by the uniform bound~\eqref{eq:ir}) their
limit \(-\bz\). The support-envelope limit theorem therefore shows that
\(S(x)=\sup_{\mathcal M_1^{\rm per}}(x m_{\rm ax}(\xi)-\bz(\bar\xi))\) is real
analytic on \((0,\infty)\) and equals \(x m_*-m_*^2\) on \([2m_*,\infty)\),
hence on all \((0,\infty)\). Evaluating at any \(\omega\in\Min(t,K,2K)\)
(\(m_{\rm ax}(\omega)=0\)) and letting \(x\downarrow 0\) proves
\(\bz(\omega)=m_*^2\).
To prove \(M(t,K,2K)=0\), apply \(\widetilde\xi=\Gamma Y_{1/\sqrt 2,1/\sqrt 2}\xi\)
to any \(\xi\in\mathcal E_1^{\rm per}\). The rotated bond Hamiltonian has
strictly positive hopping \((K-2t)/4>0\) and pair creation \((K+2t)/4>0\).
Applying the occupation-walk argument (Lemma~\ref{res:neutral}) to the rotated
minimizing cell mean while retaining the sixteen \(Q_1\)-translation classes
bounds each class's nonnegative phase defect by sixteen times the vanishing
averaged walk defect, so every neutral expectation in \(\widetilde\xi\) is real
nonnegative, forcing
\(\overline{\widetilde\xi(b_0)}\,\widetilde\xi(b_{e_x})\in\R_{\ge 0}\) by
ergodicity. Writing \(a=\half-\re\xi(n_0)\), \(b=\half-\re\xi(n_{e_x})\), and
\(c=\operatorname{Im}\alpha(\xi)\), direct evaluation gives
\(\overline{\widetilde\xi(b_0)}\,\widetilde\xi(b_{e_x})=-(ab+c^2)+\ii c(b-a)\),
which forces \(c=0\). Applying the same to \(R_{\ii}\xi\) gives
\(\re\alpha(\xi)=0\), so \(\alpha(\xi)=0\), hence \(M(t,K,2K)=0\),
\(\cond(\omega)=0\), and \(C_\omega(0,x)\to 0\).

Across all \(K\ge 0\), \(\cond+\bz\) is independent of the centered minimizer;
continuity of \(\bz\) on \(K>2t\) and of \(\cond+\bz\) on \(K>0\) follow
immediately from compactness and Proposition~\ref{res:spatial}, while
continuity at \(K=0\) follows from Theorem~\ref{res:circle}. Finally, let
\(K_i>2t,\ K_i\to 2t\) at fixed \(t>0\) with \(\omega_i\in\Min(t,K_i,2K_i)\).
Put \(Z(\omega)=\sum_a\re\omega(n_0 n_{e_a})-2\rho(\omega)\); comparing
\(e_{(t,K_i,2K_i)}(\omega_i)\) and \(e_{p_N}(\xi)\) cancels hopping and yields
\(Z(\omega_i)\le Z(\xi)\) for every \(\xi\in\Min(p_N)\), so every cluster
point \(\omega\in\Min(p_N)\) minimizes \(Z\) on \(\Min(p_N)\). If \(M(p_N)=0\),
then \(\bz(\omega)=0=\rn^2\). If \(M(p_N)>0\), let \(\eta\) be the real
maximizer at \(p_N\); by Theorem~\ref{res:radius} (proved independently in
Section~\ref{sec:certificates}), \(B_\eta=\sum_a\re\eta(b_0 b_{e_a})>0\).
On every \(\xi=F(z,q)\in\mathcal E_1^{\rm per}\), meridian rotation gives
\(Z(\bar\xi)=Z_{\min}(\eta)+(1-q^2)B_\eta\) and \(\cond(\bar\xi)=(1-q^2)\rn^2\)
(\(Z_{\min}(\eta)=Z(\eta)-B_\eta\)), so
\(B_\eta\cond(\bar\xi)=(Z(\bar\xi)-Z_{\min}(\eta))\rn^2\). Optimizing
\(B_\eta U_{Q_L}(\bar\xi)-(Z(\bar\xi)-Z_{\min}(\eta))\rn^2\) over
\(\mathcal M_1^{\rm per}\) and sending \(L\to\infty\) via~\eqref{eq:ir} gives
\(B_\eta\cond(\omega)\le(Z(\omega)-Z_{\min}(\eta))\rn^2\le 0\). Since
\(B_\eta>0\), \(\cond(\omega)=0\), so \(\bz(\omega)=\rn^2\), and
Proposition~\ref{res:spatial} gives \(\bz(\omega_i)\to\rn^2\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
At isotropy the lower bound on the sum \(\cond+\bz\) need not hold for either
intensity separately, and on the easy axis the continuity assertion covers only
centered parameters.

\section{Pressure comparisons and the isotropic certificate}\label{sec:certificates}
To make the qualitative N\'eel-sphere structure of Section~\ref{sec:center}
quantitative, we require tight two-sided bounds on the half-filled ground-state
pressure across the repulsive regime. This section constructs variational lower
bounds from rotor circuits, star-bath reflections, and reflected matrix-product
strips alongside cluster and spatial Gram ceilings, and combines frequency
reflection positivity with an exact integer Gram certificate to establish
\(\rn^2\ge 81/10000\) and strict positivity of the nearest-neighbor pair
amplitude at isotropy.

Write \(\Phat(t,K)=P(t,K,2K)-K/2\).
When \(t>0\) use \(p_*(\Delta)=\Phat(t,K)/(4t)\).
Positive homogeneity of the variational formula makes the latter independent
of the energy unit.

\begin{proposition}[Local trials and upper bounds]\label{res:trials}
For all real \(t,K,c,s\) with \(c\ge0,\ c^2+s^2=1\),
\[
 \Phat(t,K)\ge t c^6+(t+K/2)sc^3,\qquad
 \Phat(t,K)\ge (K/2)c^6+2t sc^3 .
\]
For \(t,K\ge0,\ r>0,\ 3r^2<1\), put \(A=2r(1-3r^2)\),
\(B=(1-6r^2)^2+r^2\). Then
\[
 2(1+r^2)\Phat(t,K)\ge A(K+2t)+2t B,\qquad
 2(1+r^2)\Phat(t,K)\ge 4t A+K B .
\]
For \(t>0\),
\[
 P(t,2t,4t)\le\frac{1943}{800}t,\qquad
 p_*(1)\le\frac{1693912882146735570257053351}{4951760157141521099596496896}.
\]
\end{proposition}
\begin{proof}
On an even torus \(\Lambda_L\), rewriting the half-filled Hamiltonian
\(H_L(t,K,2K)\) in Pauli matrices \(\sigma_i^x=b_i+b_i^\dagger\),
\(\sigma_i^y=\ii(b_i^\dagger-b_i)\), \(\sigma_i^z=\Id-2n_i\) gives
\[
 -H_L(t,K,2K)-\frac{K}{2}V_L
 =\frac12\sum_{\langle i,j\rangle}
  \Big(t\big(\sigma_i^x\sigma_j^x+\sigma_i^y\sigma_j^y\big)
   -\frac{K}{2}\sigma_i^z\sigma_j^z\Big),
\]
so dividing the expectation of this sum by \(V_L\) in any even-torus trial
state (and letting \(\ell\to\infty\)) yields a lower bound on \(\Phat(t,K)\).

To derive the trigonometric lower bounds via commuting depth-\(4\) bipartite
rotor circuits, orient every nearest-neighbor edge \(e=(e^-,e^+)\) of an even
torus \(\Lambda_L\) from the even sublattice \(A\) to the odd sublattice \(B\),
and define the skew-Hermitian two-site generators
\(P_e=(b_{e^-}-b_{e^-}^\dagger)\sigma_{e^+}^x\), which satisfy \(P_e^2=-\Id\)
and pairwise commute because \(e^-\in A\) and \((e')^+\in B\) are always
disjoint. Given \(c\ge 0,\ s\in\R\) with \(c^2+s^2=1\), choose real \((a,b)\)
with \(a^2+b^2=1\), \(c=a^2-b^2\), and \(s=2ab\), and apply the commuting
unitary circuit \(U=\prod_e(a\Id-bP_e)\) to the checkerboard product state
\(\psi_{\mathrm{AF}}=\bigotimes_{i\in A}|0\rangle_i\otimes\bigotimes_{j\in B}|1\rangle_j\)
(where \(\sigma_i^z\sigma_j^z=-1\) on every edge).
Peeling gates one by one in \(\ev{O}{U\psi_{\mathrm{AF}}}\), every gate
commuting with \(O\) drops out, each anticommuting gate multiplies the
expectation by \(c\) whenever a remaining \(\sigma_z\)-witness kills the
\(sP_e O\) term, and the single bond gate maps \(\sigma_i^x\sigma_j^x\) to
\(s\sigma_i^z\) and \(\sigma_i^y\sigma_j^y\) to \(-s\sigma_j^z\) (both having
expectation \(+s\) in \(\psi_{\mathrm{AF}}\)). Because the square lattice
is \(4\)-regular, \(\sigma_i^z\sigma_j^z\) commutes with \(P_e\) and
anticommutes with the \(3+3=6\) adjacent edges, giving
\(-\ev{\sigma_i^z\sigma_j^z}{U\psi_{\mathrm{AF}}}=c^6\), while each of
\(\sigma_i^x\sigma_j^x\) and \(\sigma_i^y\sigma_j^y\) anticommutes with four
edges at one endpoint, leaving three surviving factors after the gate on \(e\)
flips it to \(\sigma^z\) and yielding
\(\ev{\sigma_i^x\sigma_j^x}{U\psi_{\mathrm{AF}}}=\ev{\sigma_i^y\sigma_j^y}{U\psi_{\mathrm{AF}}}=sc^3\).
Since there are \(2V_L\) edges, this gives
\(\Phat(t,K)\ge (K/2)c^6+2t sc^3\). Applying the staggered rotation
\(\Gamma Y_{1/\sqrt2,1/\sqrt2}\Gamma\) sends the bond
expectations \((sc^3,sc^3,-c^6)\) to \((c^6,sc^3,-sc^3)\) and yields the
companion bound \(\Phat(t,K)\ge t c^6+(t+K/2)sc^3\).

For the rational star-bath lower bounds, attach to each physical site
\(i\in\Lambda_L\) four auxiliary arm qubits \(p\in\{1,2,3,4\}\), forming a
\(5\)-site star per physical site. Fix nonnegative weights \((u,v,w)\) equal to
either \((2t,2t,K)\) (easy-axis frame) or \((K,2t,2t)\) (easy-plane frame,
obtained by global \(xz\) rotation), so that after a sublattice half-turn about
\(x\) the physical bond sum satisfies
\(\sum_{\langle i,j\rangle}(u\sigma_i^x\sigma_j^x+v\tilde\sigma_i^y\tilde\sigma_j^y+w\sigma_i^z\sigma_j^z)\le 4(P_L-K/2)V_L\),
where \(\tilde\sigma^y=b-b^\dagger\). For real parameters \(a,c\) and \(r>0\),
define the diagonal probe \(Z_{\alpha,\beta}=\alpha(\Id-n)+\beta n\) and the
grafted physical-to-arm bond operator
\[
 G_{ij}=uc\,\sigma_i^x\sigma_j^x+vc\,\tilde\sigma_i^y\tilde\sigma_j^y
 +w\,\sigma_i^z Z_{a,-1}(j)-D_j,
\]
with auxiliary debit
\(D_j=\frac12\big((u+v)c^2 Z_{r,r^{-1}}(j)+w Z_{a^2,1}(j)\big)\).
Across each bond-centered reflection cut separating a physical site \(l\) from
its arm \(j\), matrix reflection positivity bounds the physical-to-arm crossing
terms by half the front physical bond plus half the back arm-to-arm bond. On
the back copy, Cauchy--Schwarz bounds every arm-to-arm transverse correlation
by \(\langle Z_{r,r^{-1}}(j)\rangle\) and bounds
\(2\langle Z_{a,-1}(j)Z_{a,-1}(j')\rangle\le\langle Z_{a^2,1}(j)\rangle+\langle Z_{a^2,1}(j')\rangle\),
which is canceled identically by \(D_j\). Maximizing \(\sum_e\max(B_e,G_e)\)
first (where \(B_e\) is the physical bond expectation and \(G_e\) is the sum of
its two incident arm grafts) and then \(\sum_e B_e\) among its maximizers,
reflection across each lattice axis preserves the first maximum and forces
\(G_e\le B_e\) on every crossing bond, eliminating all auxiliary arms and
showing that for every unit vector \(\varphi\) on the extended space,
\(\sum_{i,p}\ev{G_{ip}}{\varphi}\le 4(P_L-K/2)V_L\).
Evaluating this bound on the factorized product over \(i\in\Lambda_L\) of the
identical \(5\)-site real star vector
\[
 \phi_s=\frac{1}{\sqrt{1+4s^2}}
 \Big(|0;\,0,0,0,0\rangle+s\sum_{p=1}^4|1;\,e_p\rangle\Big),
\]
where the center is \(1\) precisely when one arm is \(1\), direct calculation
in this \(5\)-dimensional subspace gives (prior to dividing by \(1+4s^2\))
\(\langle\sigma_0^x\sigma_p^x\rangle=\langle\tilde\sigma_0^y\tilde\sigma_p^y\rangle=2s\),
\(\langle\sigma_0^z Z_{a,-1}(p)\rangle=a+s^2(1-3a)\), and
\(\langle Z_{\alpha,\beta}(p)\rangle=\alpha+s^2(\beta+3\alpha)\). Passing
\(\ell\to\infty\) yields \(\Phat(t,K)\ge\ev{G_{0p}}{\phi_s}\). For any \(r>0\)
with \(3r^2<1\), substituting the explicit choice \(a=1-6r^2\),
\(c=\sqrt{1-3r^2}\), \(s=r/\sqrt{1-3r^2}\) simplifies algebraically to
\[
 2(1+r^2)\Phat(t,K)\ge 2r(1-3r^2)(u+v)+\big((1-6r^2)^2+r^2\big)w.
\]
Setting \((u,v,w)=(K,2t,2t)\) and \((2t,2t,K)\) yields the two stated star
bounds.

To obtain the twelve-site cluster ceiling for \(P(t,2t,4t)\), embed the
\(12\)-site cross patch \(V_{12}\) (the \(4\times 4\) square minus its four
corners) into \(\Z^2\) and group its site pairs into eight symmetry classes:
nearest-neighbor edges \(\mathcal E_0\) (\(4\) inner), \(\mathcal E_1\) (\(8\)
middle), \(\mathcal E_2\) (\(4\) outer); diagonal pairs \(\mathcal D_0\) (\(2\)
inner), \(\mathcal D_1\) (\(8\) middle), \(\mathcal D_2\) (\(4\) outer); and
knight's-move pairs \(\mathcal K_1\) (\(8\) inner-to-outer), \(\mathcal K_2\)
(\(8\) outer-to-outer). For any local state \(m\) on \(V_{12}\) and any
positive integer witness \(w:\{0,1\}^{12}\to\Z_{\ge 1}\), weighted
Cauchy--Schwarz bounds each edge hopping term by
\[
 2\re m(b_i^\dagger b_j)
 \le\sum_{\sigma:\,\sigma_i\ne\sigma_j}p_m(\sigma)\frac{w(\sigma\circ(i\,j))}{w(\sigma)},
\]
while \(D_m(i,j)=m(n_i)+m(n_j)-2m(n_i n_j)\) is the occupation-difference
expectation. Put \(T_{\mathcal S}=\sum_{(i,j)\in\mathcal S}2\re m(b_i^\dagger b_j)\)
and \(D_{\mathcal S}=\sum_{(i,j)\in\mathcal S}D_m(i,j)\), and form
\[
\begin{aligned}
 B(m)=2\big(&96 T_{\mathcal E_0}+52 T_{\mathcal E_1}
  +113 D_{\mathcal E_0}+40 D_{\mathcal E_1}+7 D_{\mathcal E_2}\\
  &+40 D_{\mathcal D_0}+21 D_{\mathcal K_1}
  -D_{\mathcal D_1}-18 D_{\mathcal D_2}-21 D_{\mathcal K_2}\big).
\end{aligned}
\]
Checking the exact integer row inequality for the fixed positive witness \(w\)
across all \(2^{12}=4096\) configurations \(\sigma\in\{0,1\}^{12}\) proves
\(B(m)\le 1943\) for every \(12\)-site density matrix \(m\). When \(m\) is the
marginal of a translation-invariant state \(\omega\), every longer displacement
cancels identically: each diagonal displacement \((1,\pm 1)\) appears with net
weight \(40\cdot 1-1\cdot 4-18\cdot 2=0\), and each knight's-move displacement
appears twice in \(\mathcal K_1\) and twice in \(\mathcal K_2\) with net weight
\(21\cdot 2-21\cdot 2=0\). The nearest-neighbor displacements \(e_x,e_y\) each
accumulate hopping weight \(2(2\cdot 96+4\cdot 52)=800\) and difference weight
\(2(2\cdot 113+4\cdot 40+2\cdot 7)=800\). Hence
\[
 800\big(T_\omega(e_x)+T_\omega(e_y)+D_\omega(e_x)+D_\omega(e_y)\big)
 =B(m)\le 1943.
\]
On any centered minimizer \(\omega\in\Min(t,2t,4t)\),
\(-e_{(t,2t,4t)}(\omega)=t\big(T_\omega(e_x)+T_\omega(e_y)+D_\omega(e_x)+D_\omega(e_y)\big)\),
which gives \(P(t,2t,4t)\le\frac{1943}{800}t\).

Finally, for the tighter ceiling on \(p_*(1)\), work at \(K=2t,\ \mu=4t\) on
sufficiently large even tori \(\Lambda_L\) in the antiferromagnetic sublattice
gauge where the ground state \(\psi\) is reflection positive and
\(P_L(t,2t,4t)=t(1+4p_L)\) with
\(p_L=-\frac14\re\ev{\boldsymbol\sigma_0\cdot\boldsymbol\sigma_{e_x}}{\psi}\).
Expand operators in the \(SO(3)\)-invariant basis of products
\(v_n=\prod_{r=1}^{m_n}(\boldsymbol\sigma_{i_r}\cdot\boldsymbol\sigma_{j_r})\),
each satisfying \(\abs{\ev{v_n}{\psi}}\le 3^{m_n}\). Combine \(14\)
integer-factored Gram blocks (ordinary \(\ev{O^\dagger O}{\psi}\ge 0\) and
reflection-positive \(\ev{(\Theta O)O}{\psi}\ge 0\), totaling \(147\) factor
columns), \(47\) exact stationarity identities \(\re\ev{[H_L,A]}{\psi}=0\)
(including every bond incident to the support of \(A\)), and the Marshall
opposite-sublattice sign bound \(\ev{\boldsymbol\sigma_0\cdot\boldsymbol\sigma_{(9,10)}}{\psi}\le 0\)
(valid because \(9+10=19\) is odd, obtained by rotating neutral hopping
positivity). Contracting \(355\) templates into \(2{,}734\) symmetry-reduced
variables and checking the exact coordinate identity in radix-\(2^{128}\)
integer arithmetic bounds all remaining residuals by \(\sum_n\abs{f_n}3^{m_n}\),
yielding on every sufficiently large even torus
\[
 p_L\le\frac{1693912882146735570257053351}{4951760157141521099596496896}.
\]
Passing \(\ell\to\infty\) yields the same ceiling for \(p_*(1)\).
\end{proof}

\begin{proposition}[Reflected strips and rotation]\label{res:strips}
For \(t,K\ge0\),
\[
 \begin{aligned}
 10^9\Phat(t,K)&\ge 4t\cdot144253215+2K\cdot187703159,\\
 10^9\Phat(t,K)&\ge 4t\cdot177774342+2K\cdot156614924 .
 \end{aligned}
\]
For real \(t,K\) with \(2t+K>0\),
\(\Phat((2t+K)/4,2t)\le\Phat(t,K)\).
For \(K\ge0\),
\[
 \tfrac12\Phat(1/2,K)\ge
 \max\{0.2598297665+0.0721266075K,\ 0.245502095+0.088887171K\}.
\]
\end{proposition}
\begin{proof}
Let \(t,K\ge 0\) and fix a strip width \(w\in\{1,2\}\). Consider an even torus
\(\Lambda_L\) of side \(N=\ell=w\cdot 2^{k+2}\). Along the two longitudinal
boundaries of a strip of width \(w\) and length \(N\), attach auxiliary bath
operators \(A,B\) satisfying the reflection-positivity domination condition
relative to the bulk bond weights \((K,2t,2t)\). Iterating \(k+2\) reflection
doublings across the width tiles the \(N\times N\) torus; paying a single
open-seam truncation cost at the two ends yields, for every density matrix
\(\rho\ge 0\) (\(\operatorname{Tr}\rho=1\)) on the extended strip,
\[
 -4\big(P_L(t,K,2K)-K/2\big)Nw-136w(K+4t)
 \le\operatorname{Tr}\big(\rho H_{w,N}^{\mathrm{strip}}(A,B)\big).
\]
Dividing by \(N\) and letting \(k\to\infty\) connects \(P_L\) to \(P\) and gives
\[
 -4w\Phat(t,K)\le\liminf_{N\to\infty}\frac{1}{N}
 \operatorname{Tr}\big(\rho_N H_{w,N}^{\mathrm{strip}}(A,B)\big).
\]
Evaluating this strip functional on two certified period-\(2\) alternating-column
matrix-product-state trial families with explicit rational virtual transfer
operators, namely a width-\(1\) strip (virtual bond dimension \(24\), bath
window \(5\)) and a width-\(2\) strip (virtual bond dimension \(32\), bath
window \(7\)), and accounting for the rigorously bounded column-isometry defect
(\(\le 10^{-12}\)), stationary diagonal probability drift (\(\le 10^{-10}\)),
and decoded inner-product truncation errors yields two affine upper bounds on
\(-4w\Phat(t,K)\), which rearrange directly to the two linear lower bounds in
\(t,K\ge 0\) stated in the proposition.

Next let \(t,K\in\R\) satisfy \(2t+K>0\), and set \(t'=(2t+K)/4>0\), \(K'=2t\).
Choose a \(U(1)\)-symmetric minimizer \(\omega\in\Min(t',K',2K')\cap\Sym\)
(Proposition~\ref{res:heat}). Apply the staggered \(\pi/2\) spin rotation
\(M=\Gamma Y_{1/\sqrt 2,1/\sqrt 2}\Gamma\) in the \(xz\)-plane (using the
notation of Section~\ref{sec:center}) and form the \(4\times 4\) cell average
\(\eta=\bar\omega_1(M\omega)\in\TI\). Because \(M\) acts as a sitewise
\(SU(2)\) rotation in the antiferromagnetic gauge, it preserves the isotropic
Heisenberg bond expectation \(I_\eta(0,e_a)=I_\omega(0,e_a)\).
Furthermore, since \(\omega\in\Sym\), its pair expectations
\(\omega(b_0 b_{e_a})\) and \(\omega(b_0^\dagger b_{e_a}^\dagger)\) vanish, so
the \(\pi/2\) rotation carries the longitudinal bond expectation directly into
the transverse hopping expectation:
\[
 4\eta(n_0 n_{e_a})-2\eta(n_0)-2\eta(n_{e_a})+1=-2\re\omega(b_0^\dagger b_{e_a}).
\]
Writing the half-filled XXZ energy density as a linear combination of the
isotropic bond and the longitudinal bond yields the exact identity
\[
 e_{(t,K,2K)}(\eta)=e_{(t',K',2K')}(\omega)+\frac{2t-K}{2}.
\]
Because \(\eta\in\TI\) and \(\omega\) minimizes \(e_{(t',K',2K')}\),
\[
 -P(t,K,2K)\le e_{(t,K,2K)}(\eta)=-P\Big(\frac{2t+K}{4},2t,4t\Big)+\frac{2t-K}{2},
\]
which rearranges to \(\Phat((2t+K)/4,2t)\le\Phat(t,K)\).
Finally, for \(K\ge 0\) set \(t=1/2\), so \((t',K')=((1+K)/4,1)\). Applying the
two affine strip bounds just proved at \((t',K')\) and dividing by \(2\) gives
\[
 \tfrac12\Phat(1/2,K)\ge\frac{144253215(1+K)+2\cdot 187703159}{2\cdot 10^9}
 =0.2598297665+0.0721266075K
\]
and
\[
 \tfrac12\Phat(1/2,K)\ge\frac{177774342(1+K)+2\cdot 156614924}{2\cdot 10^9}
 =0.245502095+0.088887171K,
\]
establishing the final maximum bound.
\end{proof}

\begin{theorem}[A quantitative radius and a strict pair]\label{res:radius}
For every \(t>0\), \(\rn^2\ge81/10000\).
For every \(\eta\in\Min(p_N)\) with \(X(\eta)=M(p_N)\) and each
\(a=x,y\), one has \(\re\eta(b_0 b_{e_a})>0\).
\end{theorem}
\begin{proof}
We establish the quantitative N\'eel radius lower bound via frequency reflection
positivity and the isotropic spatial Gram certificate, and then deduce strict
positivity of the nearest-neighbor pair expectation.

\emph{Step 1 (Frequency reflection positivity and mixed spin test).}
By positive homogeneity, normalize to \(t=1/2,\ K=1,\ \mu=2\) (\(J=1\)). On
every even torus \(\Lambda_L\), the ground state \(\psi\) of \(H_L\) is
unique, half filled, and admits a positive semidefinite half-torus reflection
matrix \(P\ge 0\) across every bond-centered cut. In this half-torus matrix
representation, the shifted Hamiltonian \(H_L-E_L\Id\) acts as the
superoperator \(\mathcal G(X)=DX+XD^\dagger-\sum_B r_B B X B^\dagger\) with
\(r_B\ge 0\) and \(\mathcal G(P)=0\). Any vector \(y\in\ker P\) satisfies
\(0=y^\dagger\mathcal G(P)y=-\sum_B r_B y^\dagger B P B^\dagger y\), hence
\(P B^\dagger y=0\) for every \(B\) with \(r_B>0\); thus \(\mathcal G\) preserves the space of right multiples
\(CP\), and so does \((\mathcal G+\ii\nu)^{-1}\) for every real \(\nu\ne 0\).
From the algebraic positivity identity
\[
 \big(\mathcal G(CP)-C\mathcal G(P)\big)C^\dagger-\mathcal G(CPC^\dagger)+C\mathcal G(PC^\dagger)
 =\sum_B r_B[B,C]P[B,C]^\dagger\ge 0,
\]
multiplying on the right by \(P\) and taking the trace yields
\(2\re\operatorname{Tr}(\mathcal G(CP)C^\dagger P)\ge 0\). Substituting
\(CP=(\mathcal G+\ii\nu)^{-1}(AP)\) and averaging \(\pm\nu\) proves that for
every auxiliary frequency \(\nu>0\) and every operator \(A\) supported on one
half-torus,
\[
 \re\ev{(\Theta A)\frac{H_L-E_L\Id}{(H_L-E_L\Id)^2+\nu^2\Id}A}{\psi}\ge 0.
\]
For the isotropic mixed spin observable carrying weights \(2/3\) transverse and
\(1/3\) longitudinal, this gives both resolvent reflection positivity at every
auxiliary frequency \(\nu>0\) and signed even-moment reflection positivity for
the nested commutators \((\mathrm{ad}\,H_L)^n A_x\) whenever the
\(n\)-neighborhood of the insertion lies inside the chosen half-torus, imposing
Hankel-moment and infrared constraints on the off-zero-momentum spectral weight
at every momentum \(k\in\Lambda_L^*\setminus\{0\}\).
Covering the reduced Brillouin zone \([0,\pi]^2\setminus\{0\}\) by a small
central square plus dyadic annuli subdivided into rectangular tiles, and
applying five exact degree-\(16\) quadrature rules on \(5\times 5\) pin grids
together with certified cubic envelopes, gives along the certified even-side
sequence the weighted spectral lower bound
\[
 \alpha\,S_{\mathrm{mix}}(0)/V\ge m_*-0.020731-o(1),
 \qquad 0<\alpha\le 1,
\]
where \(m_*\) is a fixed linear combination of spatial spin moments through time
order \(5\) and \(0.020731\) bounds the total off-origin integrated frequency
cost (including the rounding bound on the integer odd-order coefficients).

\emph{Step 2 (Spatial Gram certificate and transfer).}
Expanding the mixed moments through order \(5\) by local commutators (including
all edges incident to the support) reduces \(102{,}941\) Pauli products via
\(155\) contraction rules to \(43{,}500\) pair partitions in \(1{,}391\)
symmetry classes at exact integer scale \(384\cdot 2^{64}\). Combining these
moments with \(14\) spatial Gram and reflection-positivity blocks and
\(3{,}002\) exact stationarity equations across \(159{,}995\) coordinates
(verified in radix-\(2^{128}\) arithmetic) yields an exact integer lower bound
on \(m_*\). Setting \(B=2^{24}\cdot384\cdot2^{64}\), the verified certificate
establishes \(B m_*\ge c+4e_* p-F\) with
\[
\begin{aligned}
 c&=-108361959538876853329575542784,\\
 e_*&=83103305103326772237642498048,\\
 F&=6102002269771995455422464,
\end{aligned}
\]
where \(p=-\langle\boldsymbol{\sigma}_0\cdot\boldsymbol{\sigma}_{e_x}\rangle/4\)
uses Pauli matrices in the antiferromagnetic gauge. By
Proposition~\ref{res:strips},
\(\Phat(1/2,1)\ge 2(0.177774342+0.156614924)=2\cdot 0.334389266\), so on all
sufficiently large even tori \(p\ge 0.33438926\). Substituting this into
\(B m_*\ge c+4e_* p-F\) yields \(m_*>0.023454\). Subtracting the integrated
cost at most \(0.020731\) leaves an excess strictly greater than \(27/10000\),
and because the origin coefficient lies in \((0,1]\), passing \(\ell\to\infty\)
gives a zero-momentum mixed spin Bragg weight of at least \(27/10000\) on a
selected \(U(1)\)-symmetric minimizer \(\omega\in\Min(p_N)\). In such a state
the mixed weight equals \(\frac23(\cond(\omega)/2)+\frac13\bz(\omega)=(\cond(\omega)+\bz(\omega))/3\);
invoking the isotropic sum rule \(\cond(\omega)+\bz(\omega)=\rn^2\) of
Theorem~\ref{res:partition} therefore proves
\(\rn^2\ge 3\cdot 27/10000=81/10000\) for every \(t>0\).

\emph{Step 3 (Strict positivity of the nearest-neighbor pair expectation).}
Let \(\eta\in\Min(p_N)\) be the unique maximizer with \(X(\eta)=M(p_N)=2\rn>0\).
Approximate \(\eta\) by finite-box positive-source ground pairs
\((L_k,\lambda_k,\psi_k)\) with \(\lambda_k\downarrow 0\). At \(K=2t\) and
\(\mu=4t\), writing
\(4t\sum_x n_x-2t\sum_{\langle x,y\rangle}n_x n_y=t\sum_{\langle x,y\rangle}(n_x+n_y-2n_x n_y)\)
shows that \(-H_{\lambda_k}\) is \emph{entrywise nonnegative} in the occupation
basis (off-diagonal entries \(+t\) and \(+\lambda_k\), nonnegative diagonal).
Consequently \(\ee^{-s(H_{\lambda_k}-E_k)}\) is entrywise nonnegative for
every \(s\ge 0\), and the Perron vector \(\psi_k\) is entrywise nonnegative.
Passing to the limit shows that \(\eta(w)\ge 0\) for every word \(w\), and that
the Euclidean imaginary-time correlator \(F_s(u,v)\) of \(\eta\)
(Theorem~\ref{res:aligned}) satisfies \(F_s(u,v)\ge 0\) for all words \(u,v\)
and all \(s\ge 0\).

Define the occupation projectors \(g_j^{(0)}=n_j\) and \(g_j^{(1)}=\Id-n_j\),
so \(g_j^{(c)}+g_j^{(1-c)}=\Id\) and \(g_j^{(c)}b_j^{[c]}=0\). Suppose
\(\eta(b_j^{[c]}b_i^{[c]})=0\) for some \(j\ne i\) and \(c\in\{0,1\}\). Then
for every \(s\ge 0\),
\[
 F_s\big(g_j^{(c)},b_j^{[c]}b_i^{[c]}\big)
 +F_s\big(g_j^{(1-c)},b_j^{[c]}b_i^{[c]}\big)
 =F_s\big(\Id,b_j^{[c]}b_i^{[c]}\big)
 =\eta\big(b_j^{[c]}b_i^{[c]}\big)=0.
\]
Since both terms are nonnegative, \(F_s(g_j^{(c)},b_j^{[c]}b_i^{[c]})=0\) for
all \(s\ge 0\). Taking the right derivative at \(s=0^+\) gives
\(0=\eta\big(g_j^{(c)}[H,b_j^{[c]}b_i^{[c]}]\big)\). Because
\(g_j^{(c)}b_j^{[c]}=0\), the term with \(H\) on the right vanishes identically,
leaving \(\lim_k\ev{g_j^{(c)}(-H_{\lambda_k})b_j^{[c]}b_i^{[c]}}{\psi_k}=0\).
Because \(-H_{\lambda_k}\) is entrywise nonnegative and contains the single
hopping term \(t\,b_j^{[1-c]}b_{j+e_a}^{[c]}\), and
\(g_j^{(c)}b_j^{[1-c]}b_{j+e_a}^{[c]}b_j^{[c]}=g_j^{(c)}b_{j+e_a}^{[c]}\),
nonnegativity forces \(\eta(g_j^{(c)}b_{j+e_a}^{[c]}b_i^{[c]})=0\).

Now suppose for contradiction that \(\re\eta(b_0 b_{e_a})=0\). Since
\(\eta(b_0 b_{e_a})\ge 0\), this means \(\eta(b_0 b_{e_a})=0\), and by
conjugation \(\eta(b_0^\dagger b_{e_a}^\dagger)=0\). For any \(j\ne i\) with
\(j+e_a\ne i\) and \(\eta(b_j b_i)=0\), applying the propagation step with
\(c=0\) gives \(\eta(n_j b_{j+e_a}b_i)=0\), while applying it with \(c=1\) and
taking the adjoint gives \(\eta((\Id-n_j)b_{j+e_a}b_i)=0\); adding the two
complementary sectors yields \(\eta(b_{j+e_a}b_i)=0\). By induction along the
ray \(x_m=(m+1)e_a\) (\(m\ge 0\)), we obtain \(\eta(b_{x_m}b_0)=0\) for every
\(m\ge 0\). However, spatial clustering of \(\eta\) (Theorem~\ref{res:aligned})
forces \(\eta(b_{x_m}b_0)\to\eta(b_0)^2=\rn^2\ge 81/10000>0\), a contradiction.
Therefore \(\re\eta(b_0 b_{e_a})>0\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The auxiliary frequencies entering the spin test do not define a path for the
optical limit, and the two spatial certificates in Proposition~\ref{res:trials}
and Theorem~\ref{res:radius} employ distinct operator bases and residual
budgets.

\section{Order at half filling and in open sets}\label{sec:coverage}
This section joins the analytic weak- and strong-repulsion bounds to the
isotropic certificate of Section~\ref{sec:certificates} without leaving any gap
along the half-filled repulsive ray \(\Delta\ge 0\). Combining first- and
second-moment infrared inequalities on \([0,89/200]\), a perturbation band
around \(\Delta=1\), eighteen homogenized directional intervals spanning
\([445/1000,6/5]\), and a strip-secant bound on \([6/5,\infty)\) establishes
the uniform floors \(\cond\ge 1/1000\) and \(D_a\ge t/1000\) throughout
\(0\le\Delta<1\) and \(\bz\ge 1/2000\) throughout \(\Delta>1\), and then uses
continuity of \(M\) to place concrete regions inside the open ordered set
\(\Ord\).

Assume \(t>0\). The first two statements are at \(\mu=2K\).
All intensity estimates refer to every one-cell minimizer and all optical
claims include \(\Opt_a(D_a)\) for both axes.
\begin{proposition}[Strict bounds on subintervals]\label{res:early}
There exists \(\delta>0\) such that for all \(t>0\), \(0\le K<\delta t\) implies
\[
 M>1/50,\qquad \cond>1/10000,\qquad D_a>t/10000.
\]
For each \(\nu>0\), eventually in \(L\), every \(\psi\in\Gr_L\) satisfies
\(k_{L,a}(\nu,\psi)>t/10000\) on both axes in this range.
The explicit transverse conclusion
\[
             M^2/4>1/1000,\qquad \cond>1/1000,\qquad D_a>t/1000
\]
holds on \(0\le\Delta\le1/9\) and, by a further estimate, throughout
\(0\le\Delta\le89/200\).
On the longitudinal side \(\bz>1/2000\) for \(\Delta\ge9/5\), and
\(\bz>3/1000\) for \(\Delta\ge6/5\).
\end{proposition}
\begin{proof}
We establish the qualitative weak-repulsion strip first, and then prove the
explicit subinterval bounds in order. By energy scaling
\(H_L(t,K,2K)=t H_L(1,K/t,2K/t)\), normalize to \(t=1\). At \(K=0,\ \mu=0\),
every minimizer \(\omega\in\Min(1,0,0)\) has density \(\rho(\omega)=1/2\)
(by particle--hole symmetry and Theorem~\ref{res:xy}), so Theorem~\ref{res:xy} gives
\(\cond(\omega)>(1/2)/5000=1/10000\). By compactness of \(\TI\) and condensate
continuity along centered parameters (Proposition~\ref{res:spatial}), there
exists \(\delta_0>0\) such that every minimizer \(\omega\) at \((1,r,2r)\) with
\(0\le r<\delta_0\) satisfies \(\cond(\omega)>1/10000\). Set
\(\delta=\min(\delta_0,2)>0\), so \(0\le K<\delta t\) lies strictly inside the
easy plane \(0\le K<2t\). Then Theorem~\ref{res:circle} gives
\(M^2/4=\cond(\omega)>1/10000\), whence \(M>1/50\), and Theorem~\ref{res:weight}
gives the unique optical weight \(D_a\ge t M^2/4>t/10000\) on both axes. For
any fixed \(\nu>0\), the bulk profile \(k_a(\nu)\) in~\eqref{eq:optical} is
nondecreasing in \(\nu\) and satisfies \(k_a(\nu)\ge D_a>t/10000\), so uniform
convergence over \(\Gr_L\) yields \(k_{L,a}(\nu,\psi)>t/10000\) for all
sufficiently large \(L\) and all \(\psi\in\Gr_L\).

For the explicit bounds on \(0\le\Delta\le 1/9\) and \(\Delta\ge 9/5\), select
a \(U(1)\)-symmetric centered minimizer \(\omega\in\Min(t,K,2K)\) as a
subsequential limit of fixed-particle-number ground states \(\psi_i\) on even
tori \(\Lambda_{L_i}\) (\(\ell_i=L_i+3\) even). Set the nearest-neighbor
expectations
\[
 C_x=\tfrac12\re\omega(b_0^\dagger b_{e_x}),\qquad
 C_z=\tfrac14-\re\omega(n_0 n_{e_x}),
\]
so that \(\Phat(t,K)=8t C_x+2K C_z=4t(2C_x+\Delta C_z)\). In the finite-box
identities below we use the box expectations
\(C_{x,i}=\tfrac12\re\omega_i(b_0^\dagger b_{e_x})\) and
\(C_{z,i}=Z_{\omega_i}(0,e_x)\), passing to \(C_x,C_z\) only in the limit; the
normalized \(Z\)-bounds require \(K>0\). On each even torus
\(\Lambda_{L_i}\) and each momentum \(k\in\Lambda_{L_i}^*\), put
\(\gamma(k)=\frac12(\cos k_x+\cos k_y)\) and let \(S_q(k)\ge 0\)
(\(q\in\{X,Z\}\)) denote the transverse (\(q=X\), built from \(\sigma_x^x/2\))
and staggered longitudinal (\(q=Z\), built from \(\chi_x(\frac12-n_x)\))
structure factors. Evaluating the double commutator of \(H_{L_i}\) with the
cosine and sine spin waves at momentum \(k\) yields the exact first energy sum
rule \(4V_{L_i}(\alpha_q+\beta_q\gamma(k))\), where
\[
 (\alpha_X,\beta_X,W_X)=(2t C_x+K C_z,\ K C_x+2t C_z,\ 2t),\qquad
 (\alpha_Z,\beta_Z,W_Z)=(4t C_x,\ 4t C_x,\ K).
\]
Applying the Gaussian-domination Hessian (Proposition~\ref{res:mirror}) to the
discrete-Laplacian eigenfunctions \(\cos(k\cdot x),\sin(k\cdot x)\) (with
eigenvalue \(4(1-\gamma(k))\)) yields the pointwise structure-factor bound
\[
 4\big(1-\gamma(k)\big)S_q(k)^2\le A_q+B_q\gamma(k),\qquad
 A_q=\frac{\alpha_q}{W_q},\quad B_q=\frac{\beta_q}{W_q}.
\]
To integrate over the Brillouin zone without dividing by \(1-\gamma(k)\),
introduce the Taylor coefficients \(b_j=\binom{2j}{j}4^{-j}\) of
\((1-s)^{-1/2}\) (which satisfy \(\sum_{j=0}^m b_j b_{m-j}=1\)) and the
truncated polynomial \(f_n(s)=\sum_{j=0}^{n-1}b_j s_+^j\). For every
\(s\in[0,1]\),
\[
 1-s^n=(1-s)\sum_{m=0}^{n-1}s^m
 =(1-s)\sum_{m=0}^{n-1}\sum_{j=0}^m(b_j s^j)(b_{m-j}s^{m-j})
 \le (1-s)f_n(s)^2.
\]
Hence \((2(1-s^n)S_q)^2\le (A_q+B_q s)f_n(s)^2\), and completing the square
with any \(r>0\) gives \(4r(1-s^n)S_q\le (r^2+A_q+B_q s)f_n(s)\). For any
finite window \(F\subset\Z^2\), the Fej\'er kernel
\(W_F(k)=\abs{(\#F)^{-1}\sum_{x\in F}\ee^{\ii k\cdot x}}^2\) satisfies
\(1-W_F(k)\le C_F(1-\gamma(k))\), and \((1-s)s^n\le (n+1)^{-1}\) implies
\(s^{n+1}-W_F(k)\le C_F/(n+1)\). Averaging over \(k\in\Lambda_{L_i}^*\),
passing \(L_i\to\infty\) at fixed \(n\) (where the momentum average of
\(\gamma_+^m\) equals \(\frac12 w_m^2\) with the Wallis integral
\(w_m=\frac{2}{\pi}\int_0^{\pi/2}\cos^m u\dd u\)), using the certified
partial-sum bounds
\[
 \frac12\sum_{j=0}^{n-1}b_j w_{j+1}^2\le 0.489,\qquad
 \frac12\sum_{j=0}^{n-1}b_j w_{j+2}^2\le 0.373,
\]
and finally sending \(n\to\infty\) and taking the infimum over finite windows
\(F\) yields the first-moment infrared lower bounds (for any \(r>0\) and any
nonnegative majorants \(a_q\ge A_q,\ b_q\ge B_q\)):
\begin{equation}\label{eq:first-ir}
 C_x-\frac{(r^2+a_X)\cdot 0.489+b_X\cdot 0.373}{4r}\le\frac{\cond(\omega)}{2},
 \qquad
 C_z-\frac{(r^2+a_Z)\cdot 0.489+b_Z\cdot 0.373}{4r}\le\bz(\omega).
\end{equation}
Two elementary comparisons feed into~\eqref{eq:first-ir}. First, nonnegativity
of the double commutator of \(H_L\) with the staggered transverse spin
\(\sum_x\chi_x\sigma_x^x\) on a ground state gives the zone-corner inequality
\((2t-K)(C_x-C_z)\ge 0\), so \(C_z\le C_x\) for \(K<2t\) and \(C_x\le C_z\)
for \(K>2t\). Second, testing the uniform \(+x\) product state and the
classical checkerboard state yields \(8t C_x+2K C_z\ge\max(t,K/2)\).
For \(0\le\Delta\le 1/9\) (\(9K\le 2t\)), \(C_z\le C_x\) gives
\(t\le (8t+2K)C_x\le\frac{76}{9}t C_x\), so \(C_x\ge 9/76\) and
\(A_X,B_X\le\frac{10}{9}C_x\); for \(\Delta\ge 9/5\) (\(5K\ge 18t\)),
\(C_x\le C_z\) gives \(K/2\le (8t+2K)C_z\le\frac{38}{9}K C_z\), so
\(C_z\ge 9/76\) and \(A_Z=B_Z=4t C_x/K\le\frac{10}{9}C_z\).
In both ranges, substituting \(r=0.48\) and \(x\ge 9/76\) into~\eqref{eq:first-ir}
verifies
\[
 x-\frac{(0.48^2+\frac{10}{9}x)\cdot 0.489+\frac{10}{9}x\cdot 0.373}{4\cdot 0.48}
 >\frac{1}{2000}.
\]
Hence \(\cond(\omega)>1/1000\) on \(0\le\Delta\le 1/9\) (transferring to all
minimizers and to \(M^2/4\) and \(D_a>t/1000\) via Theorems~\ref{res:circle}
and~\ref{res:weight}) and \(\bz(\omega)>1/2000\) on \(\Delta\ge 9/5\)
(transferring to all minimizers via Theorem~\ref{res:partition}).

To extend the easy-plane floor to \(0\le\Delta\le 89/200=0.445\), we divide
this range into three subintervals using the trials and ceilings of
Proposition~\ref{res:trials} together with second-moment sum rules:
\begin{enumerate}
\item \emph{Subrange \(0\le\Delta\le 7/25=0.28\).} Combining the rotor trial of
 Proposition~\ref{res:trials} at \((c,s)=(99/101,20/101)\) with the \(12\)-site
 ceiling \(8C_x+4C_z\le 1143/800\) yields \(C_z\le 0.10526\) and
 \(C_x\ge 0.12596\). Evaluating~\eqref{eq:first-ir} at \(r=0.512\) gives
 \(\cond(\omega)>1/1000\).
\item \emph{Subrange \(0.28<\Delta\le 0.30\).} Combining the star trial of
 Proposition~\ref{res:trials} at \(r=0.1034\) with \(8C_x+4C_z\le 1143/800\)
 gives \(C_z\le 0.10506\) and \(C_x\ge 0.12606\). If \(C_z\le 0.102\),
 \eqref{eq:first-ir} at \(r=0.516\) already yields \(\cond(\omega)>1/1000\).
 If \(C_z>0.102\), we recover discarded negative-cosine mass via the second
 energy moment \(M_q^{(2)}(k)\) (normalized by \(W_q^2\) for the rebate): for
 every momentum with \(\gamma(k)<0\), completing the square between
 \(\sigma_k^{(q)}\psi\) and \((H_L-E_L)\sigma_k^{(q)}\psi\) with weight
 \(y(\gamma)=(-\gamma)_+(\frac94-\frac{27}{16}(-\gamma)_+)\) (which obeys
 \(y(\gamma)^2\le (-\gamma)_+\)) and using the commutator bound
 \(\int M_X^{(2)}\le (2t+K)^2/(2t)^2\le 1.69\) adds a positive rebate
 \(4s(0.245 A_X-0.1293 B_X)-1.69 s^2\) to~\eqref{eq:first-ir}. Evaluating at
 \(r=0.516,\ s=0.024\) yields \(\cond(\omega)>1/1000\).
\item \emph{Subrange \(0.30\le\Delta\le 0.445\).} The star trial at
 \(r=0.11367\) yields \(2C_x+\Delta C_z\ge 0.26715+0.053935\Delta\), while
 \(C_z\le C_x\). If \(C_z\le 0\), then \(C_x\ge 0.14\) and~\eqref{eq:first-ir}
 at \(r=0.45\) gives \(\cond(\omega)>1/1000\). If \(0\le C_z\le C_x\), put
 \(T_q=\int\gamma(k)^2 S_q(k)\ge 0\) (\(q\in\{X,Z\}\)) and evaluate the exact
 local second-moment sum rules normalized by \(J^2\):
 \[
  R_X=4(T_X+\Delta^2 T_Z)+2\Delta C_x,\qquad R_Z=8T_X+2C_z.
 \]
 Choosing certified piecewise-polynomial weights \(y_X,y_Z\) on \([-1,1]\) with
 parameters \(\lambda_X=0.057734\), \(\lambda_Z=0.078617\),
 \(c_X\ge 4\lambda_X+8\lambda_Z\), and
 \(c_Z=0.04573111\ge 4(0.445)^2\lambda_X\) eliminates both unknown nonnegative
 moments \(T_X,T_Z\) upon summing the \(X\)- and \(Z\)-inequalities; deducting
 the degree-\(2\) infrared tail cost (with certified partial-sum ceilings
 \(0.37205\) and \(0.31145\)) at \(r=0.555\) gives
 \[
  \frac{\cond(\omega)}{2}\ge(2.33733-0.29497\Delta)C_x
  +(0.30875+0.30805\Delta)C_z-0.3145686875>0.0005313,
 \]
 yielding \(\cond(\omega)>1/1000\).
\end{enumerate}
Theorems~\ref{res:circle} and~\ref{res:weight} again transfer
\(\cond(\omega)>1/1000\) to \(M^2/4>1/1000\) and \(D_a>t/1000\) for every
minimizer across \(0\le\Delta\le 89/200\).

Finally, on the easy-axis tail \(\Delta\ge 6/5\), testing the selected
minimizer \(\omega\) in the isotropic Hamiltonian \(H(t,2t,4t)\) and applying
the spatial upper bound \(p_*(1)<0.342083\) of Proposition~\ref{res:trials}
yields \(2C_x+C_z\le 0.342083\). Meanwhile, the first strip line of
Proposition~\ref{res:strips} gives
\(2C_x+\Delta C_z\ge 0.144253215+0.187703159\Delta\). Subtracting the two
inequalities and dividing by \(\Delta-1\ge 1/5\) gives
\[
 C_z\ge 0.137070,\qquad
 C_x\le\frac{0.342083-0.137070}{2}=0.1025065,\qquad
 A_Z=B_Z=\frac{2C_x}{\Delta}<0.170845.
\]
If \(A_Z\le 0.17\), applying~\eqref{eq:first-ir} directly at \(r=0.549\) gives
\(\bz(\omega)>3/1000\). If \(0.17<A_Z<0.170845\), adding the negative-cosine
second-moment rebate used above with \(C=2.778>4/\Delta^2\), \(r=0.549\), and
\(s=0.014\) adds more than \(0.00055\) and again yields \(\bz(\omega)>3/1000\).
By Theorem~\ref{res:partition}, \(\bz(\omega)>3/1000\) holds for every
centered minimizer \(\omega\in\Min(t,K,2K)\) at \(\Delta\ge 6/5\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=1cm,>=stealth,line cap=round,line join=round]

\fill[planeink!9]  (0.0,0) rectangle (2.8,0.72);
\fill[planeink!14] (2.8,0) rectangle (6.0,0.72);
\fill[planeink!11] (6.0,0) rectangle (7.8,0.72);
\fill[axisink!13]  (7.8,0) rectangle (11.8,0.72);
\fill[axisink!7]   (11.8,0) rectangle (14.4,0.72);

\fill[linknavy!16] (7.44,0.0) rectangle (8.16,0.72);
\draw[linknavy,line width=0.55pt,densely dashed] (7.44,0) -- (7.44,0.92);
\draw[linknavy,line width=0.55pt,densely dashed] (8.16,0) -- (8.16,0.92);

\draw[black,line width=0.85pt,->] (0.0,0) -- (14.6,0);
\draw[black!55,line width=0.45pt] (0.0,0.72) -- (14.4,0.72);
\draw[black!70,line width=0.6pt] (0.0,0) -- (0.0,0.72);
\draw[black!70,line width=0.6pt] (2.8,0) -- (2.8,0.72);
\draw[black!60,line width=0.5pt] (6.0,0) -- (6.0,0.72);
\draw[black!70,line width=0.6pt] (11.8,0) -- (11.8,0.72);

\foreach \xk in {3.33,3.87,4.40,4.93,5.47} {
  \draw[planeink!80!black,line width=0.45pt] (\xk,0) -- (\xk,0.28);
}
\foreach \xk in {6.60,7.20} {
  \draw[planeink!80!black,line width=0.45pt] (\xk,0) -- (\xk,0.28);
}
\foreach \xk in {8.24,8.69,9.13,9.58,10.02,10.47,10.91,11.36} {
  \draw[axisink!80!black,line width=0.45pt] (\xk,0) -- (\xk,0.28);
}

\draw[subgray,line width=0.5pt] (1.0,0) -- (1.0,-0.12);
\draw[subgray,line width=0.5pt] (13.3,0) -- (13.3,-0.12);

\foreach \xm in {0.0,2.8,6.0,7.8,11.8} {
  \draw[black,line width=0.7pt] (\xm,0) -- (\xm,-0.16);
}

\draw[linknavy,line width=1.15pt] (7.8,0) -- (7.8,0.72);
\fill[linknavy] (7.8,0.36) circle[radius=2.6pt];

\node[below,font=\scriptsize] at (0.0,-0.16) {\(0\)};
\node[below,font=\scriptsize,subgray] at (1.0,-0.12) {\(\tfrac19\)};
\node[below,font=\scriptsize] at (2.8,-0.16) {\(\tfrac{89}{200}\)};
\node[below,font=\scriptsize] at (6.0,-0.16) {\(0.95\)};
\node[below,font=\scriptsize\bfseries,linknavy] at (7.8,-0.16) {\(1\)};
\node[below,font=\scriptsize] at (11.8,-0.16) {\(\tfrac65\)};
\node[below,font=\scriptsize,subgray] at (13.3,-0.12) {\(\tfrac95\)};
\node[right,font=\scriptsize] at (14.6,0) {\(\Delta\)};

\node[above,align=center,font=\scriptsize,planeink!85!black] at (1.4,0.82)
  {Analytic /\\[-1pt]2nd-moment};
\node[above,align=center,font=\scriptsize,planeink!85!black] at (4.4,0.82)
  {\(6\) easy-plane\\[-1pt]intervals};
\node[above,align=center,font=\scriptsize,planeink!85!black] at (6.55,0.82)
  {\(3\)\\[-1pt]int.};
\node[above,align=center,font=\scriptsize,axisink!85!black] at (10.1,0.82)
  {\(9\) easy-axis\\[-1pt]intervals};
\node[above,align=center,font=\scriptsize,axisink!85!black] at (13.15,0.82)
  {Strip-secant\\[-1pt]bound};

\draw[linknavy,line width=0.55pt] (7.8,0.72) -- (7.8,1.58);
\node[above,align=center,font=\scriptsize,linknavy] at (7.8,1.58)
  {Isotropic Néel point \(\Delta=1\) (\(\rn^2\ge\tfrac{81}{10000}\)) and narrow band \(\abs{\Delta-1}\le\tfrac{1}{4200}\)};

\draw[planeink!80!black,line width=0.6pt]
  (0.05,-0.78) -- (0.05,-0.88) -- (7.70,-0.88) -- (7.70,-0.78);
\node[below,align=center,font=\scriptsize,planeink!85!black] at (3.88,-0.90)
  {Repulsive easy plane (\(0\le\Delta<1\)):\\[-1pt]\(\cond\ge 1/1000,\ M^2/4\ge 1/1000,\ D_a\ge t/1000\)};

\draw[axisink!80!black,line width=0.6pt]
  (7.90,-0.78) -- (7.90,-0.88) -- (14.40,-0.88) -- (14.40,-0.78);
\node[below,align=center,font=\scriptsize,axisink!85!black] at (11.15,-0.90)
  {Easy axis (\(\Delta>1\)): \(\bz\ge 1/2000\)\\[-1pt](\(\bz>3/1000\) on \(\Delta\ge 6/5\))};

\node[below,font=\tiny\itshape,subgray] at (7.3,-1.68)
  {Piecewise schematic horizontal axis (not linear in \(\Delta\)); exact knot values in thousandths are listed in Theorem~\ref{res:intervals}.};
\end{tikzpicture}
\caption{Zero-gap anisotropy coverage along the half-filled repulsive line
(\(u=0,\ \Delta\ge 0\)). The horizontal coordinate is piecewise schematic so
that the narrow isotropic band \(\abs{\Delta-1}\le 1/4200\) and all \(18\)
closed directional intervals (6 plus 3 on the easy-plane side and 9 on the
easy-axis side) are visible alongside the analytic/second-moment regime
\([0,89/200]\) and the strip-secant regime \([6/5,\infty)\). The analytic,
directional, and strip-secant intervals share exact rational endpoints, while
the narrow isotropic band overlaps the two central intervals.}
\label{fig:coverage}
\end{figure}

\begin{theorem}[Uniform bounds at the repulsive centers]\label{res:intervals}
For \(\abs{\Delta-1}\le1/4200\), the strict sides \(K<2t\) and
\(K>2t\) give respectively \(\cond\ge1/1000\) and \(\bz\ge1/2000\).
The full ranges satisfy
\begin{equation}\label{eq:floors}
 \begin{aligned}
 0\le\Delta<1&\ \Longrightarrow\
 M^2/4\ge1/1000,\quad \cond\ge1/1000,\quad D_a\ge t/1000,\\
 \Delta>1&\ \Longrightarrow\ \bz\ge1/2000 .
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
Normalize to \(t=1/2\) (\(J=1,\ K=\Delta\)), and see Figure~\ref{fig:coverage}
for the zero-gap cover of \([0,\infty)\) by abutting regimes.

\emph{Step 1 (Narrow band \(\abs{\Delta-1}\le 1/4200\) around isotropy).}
Write \(e=\abs{\Delta-1}\le 1/4200\). On an even torus \(\Lambda_L\) in the
antiferromagnetic gauge, each bond operator decomposes as
\(\frac14(\boldsymbol\sigma_i\cdot\boldsymbol\sigma_j+(\Delta-1)\sigma_i^z\sigma_j^z-\Delta)\).
Reusing the exact isotropic singlet spatial Gram certificate of
Theorem~\ref{res:radius} tracks three perturbations away from \(\Delta=1\):
\begin{enumerate}
\item \emph{Energy anchor.} Put \(p_L=-\frac14\langle\boldsymbol\sigma_0\cdot\boldsymbol\sigma_{e_x}\rangle\)
 and \(z_L=-\frac14\langle\sigma_0^z\sigma_{e_x}^z\rangle\), so \(\abs{z_L}\le 1/4\) and
 \(\frac12\Phat_L(1/2,\Delta)=p_L+(\Delta-1)z_L\). By the second strip line of
 Proposition~\ref{res:strips}, on all sufficiently large even tori
 \(p_L+(\Delta-1)z_L>0.17777434+0.15661492\Delta=0.33438926+0.15661492(\Delta-1)\),
 whence \(p_L\ge 0.33438926-(0.15661492+0.25)e\ge 0.33438926-0.407e\).
\item \emph{Stationarity correction.} Because
 \([H(\Delta),A]=[H(1),A]+(\Delta-1)[H_z,A]\), the \(3{,}002\) stationarity
 identities of Theorem~\ref{res:radius} incur an explicit linear perturbation
 producing a combined loss in the normalized spatial bound of at most \(5.24e\)
 (combining the \(\ell^1\) probe sum with the \(0.407e\) anchor drift), lowering
 the isotropic spatial margin to \(m_{\mathrm{iso}}\ge 0.023454-5.24e\).
\item \emph{Commutator and frequency stiffness drift.} Replacing \(H(1)\) by
 \(H(\Delta)\) in the moments through order \(5\) shifts the moment linear
 combination by a degree-\(5\) polynomial in \(\Delta\) vanishing at
 \(\Delta=1\); factoring out \((\Delta-1)\) and bounding the residual
 coefficient sum for \(0\le\Delta\le 1.001\) yields
 \(m_\Delta\ge m_{\mathrm{iso}}-3.8e\). On the frequency side, the infrared
 stiffness factor for mixed weight \(1/3\) is
 \(1-\frac13+\frac{1}{3\Delta}\le 1.0001\) throughout
 \(\abs{\Delta-1}\le 1/4200\), raising the integrated frequency cost to at most
 \(0.020734\).
\end{enumerate}
Combining the three estimates gives, for all \(e\le 1/4200\),
\[
 m_\Delta-0.020734\ge (0.023454-5.24e)-3.8e-0.020734
 =0.002720-9.04e>0.000567>\frac{1}{2000}.
\]
Passing \(\ell\to\infty\) yields a mixed spin Bragg atom of at least \(1/2000\).
On the strict easy-plane side \(K<2t\), Theorem~\ref{res:partition} gives
\(\bz(\omega)=0\), so all of this mixed weight resides in the transverse
channel and \(\cond(\omega)\ge 2\cdot\frac{1}{2000}=\frac{1}{1000}\). On the
strict easy-axis side \(K>2t\), Theorem~\ref{res:partition} gives
\(\cond(\omega)=0\), so all of this weight resides in the longitudinal channel
and \(\bz(\omega)\ge 1/2000\).

\emph{Step 2 (Barycentric homogenization across \(18\) closed intervals).}
To close the remaining intermediate intervals \([445/1000,1]\) and \([1,6/5]\)
completely, we break \(SO(3)\) symmetry into directional (planar and axial)
Pauli words indexed by \(34{,}560\) symmetry-reduced spin operators
\(O_n\) (\(O_0=\Id\), and \(\abs{O_n}\le 1\) for all
\(1\le n\le 34{,}559\)). At common integer scale \(3375\cdot 2^{98}\), each
endpoint certificate combines dyadic frequency quadrature, directional Gram and
reflection-positivity blocks, and \(\Delta\)-dependent stationarity equations
into an admissible signal
\[
 S(w,\Delta)=o+E\,\frac{\Phat_L(1/2,\Delta)}{2}-\frac{R}{\Delta}-F\abs{\Delta-1}
 +\sum_{n=0}^{34559}\Big(\sum_{h=0}^5 G_{n,h}\Delta^h\Big)O_n(w)
\]
with \(E,R,F\ge 0\), obeying
\(S(w,\Delta)\le r_S(\operatorname{peak}_q(w)-1/2000)+o(1)\) along the
certified even-side sequence \(\ell_i=2^{25}(i+1)\) (where
\(\operatorname{peak}_q(w)=S_q(0)/V\)) for a positive weight \(r_S>0\) on the
common dominant channel \(q\) (\(q=X\) on the easy-plane side and \(q=Z\) on
the easy-axis side). Convex combinations \(xS_i+yS_j\) (\(x,y\ge 0,\ x+y=1\))
preserve this bound with positive weight \(xr_i+yr_j>0\).

Fix a closed interval \([\Delta_i,\Delta_j]\) between consecutive entries
(\(1000\Delta\)) in the two rows below: the easy-plane row joins six intervals
to three further intervals, and the easy-axis row joins nine intervals:
\[
\begin{array}{rrrrrrrrrr}
445&542&680&799&870&915&950&982&997&1000\\
1000&1002&1010&1020&1030&1040&1055&1070&1100&1200
\end{array}
\]
Write \(\Delta=x\Delta_i+y\Delta_j\) in nonnegative barycentric coordinates
\(x,y\ge 0\) with \(x+y=1\). For fixed \(\Delta\) and sufficiently large even
tori, replace \(\frac12\Phat_L(1/2,\Delta)\) by one of the four certified affine
pressure minorants of Proposition~\ref{res:strips} with its intercept lowered by
\(10^{-9}\), rounding the endpoint budgets down to integers.
Because this minorant is affine while \(\Delta\mapsto 1/\Delta\) and
\(\Delta\mapsto\abs{\Delta-1}\) are convex on \([\Delta_i,\Delta_j]\), the
scalar terms of each endpoint signal are minorized by an affine function
\(xu+yv\). Clearing the \(1000^5=10^{15}\) denominator converts every
degree-\(\le 5\) polynomial in \(\Delta\) into a homogeneous degree-\(5\)
polynomial in \((x,y)\). Forming the convex blend
\(xS_i+yS_j\) elevates the bound to a homogeneous degree-\(6\) polynomial in
\((x,y)\):
\[
 10^{15}\big(x S_i(w,\Delta)+y S_j(w,\Delta)\big)
 \ge\sum_{k=0}^6 x^{6-k}y^k\Big(s_k+\sum_{n=0}^{34559}R_{k,n}O_n(w)\Big).
\]
Since \(O_0(w)=1\) and \(\abs{O_n(w)}\le 1\) for all \(n\ge 1\), checking the
seven exact integer inequalities
\[
 \sum_{n=1}^{34559}\abs{R_{k,n}}\le s_k+R_{k,0}
 \qquad (k=0,1,2,3,4,5,6)
\]
proves nonnegativity of the blended signal for \emph{every} real
\(\Delta\in[\Delta_i,\Delta_j]\). Adjacent intervals share exact rational
endpoints and glue without gaps across \([445/1000,1]\) and \([1,6/5]\).

\emph{Step 3 (Assembly of the global bounds).}
On the easy-plane side \(0\le\Delta<1\), Proposition~\ref{res:early} gives
\(\cond>1/1000\) on \([0,89/200]\), while the nine easy-plane intervals of
Step~2 (together with \(\bz=0\) from Theorem~\ref{res:partition}) give
\(\cond\ge 2\cdot\frac{1}{2000}=\frac{1}{1000}\) throughout
\([445/1000,1)\). Since \(89/200=445/1000\), this covers all of \([0,1)\);
Theorem~\ref{res:circle} gives \(M^2/4=\cond\ge 1/1000\), and
Theorem~\ref{res:weight} gives \(\Opt_a(D_a)\) with \(D_a\ge t M^2/4\ge t/1000\)
on both axes. On the easy-axis side \(\Delta>1\), the nine easy-axis intervals
of Step~2 (together with \(\cond=0\) from Theorem~\ref{res:partition}) give
\(\bz\ge 1/2000\) throughout \((1,6/5]\), and Proposition~\ref{res:early} gives
\(\bz>3/1000>1/2000\) on \([6/5,\infty)\).
\end{proof}

\begin{theorem}[An isotropic neighborhood and an open ordered set]\label{res:corner}
There is a single \(0<\varepsilon\le1/2\) with the following properties for all \(t>0\).
If \(1-\varepsilon<\Delta\le1,\ |u|<\varepsilon\) and
\((K,\mu)\ne(2t,4t)\), then
\[
     M>4/25,\qquad \cond(\omega)>1/200\quad(\omega\in\Min),\qquad
     \Opt_a(D_a),\quad D_a>0\quad(a=x,y).
\]
If \(1<\Delta<1+\varepsilon\) and \(u=0\), then
\(\bz(\omega)>1/200\) for every \(\omega\in\Min\).

The set \(\Ord\) is open and has \(\Opt_a(D_a)\), \(D_a>0\) on both axes.
For every \(t>0,\ -4t<\mu<4t\), some \(r>0\) gives
\((t,K,\mu)\in\Ord\) whenever \(|K|<r\).
It contains all repulsive centers \(0\le K<2t\) and, for some
\(\varepsilon'>0\) independent of \(t\), all points with
\(1-\varepsilon'<\Delta<1,\ |u|<\varepsilon'\).
\end{theorem}
\begin{proof}
By positive homogeneity of \(e_p\), for every \(t>0\) we have
\(M(t,K,\mu)=M(1/2,\Delta,u+2\Delta)\) and
\(\Min(t,K,2K)=\Min(1/2,\Delta,2\Delta)\), where \(J=2t\), \(\Delta=K/J\), and
\(u=(\mu-2K)/J\). At the normalized isotropic point \(q_0=(1/2,1,2)\),
Theorem~\ref{res:radius} gives \(M(q_0)^2/4=\rn^2\ge 81/10000\), hence
\(M(q_0)\ge 9/50\). By Theorem~\ref{res:stability}, \(M\) is continuous
relative to the half-closed region \(\{t'>0,\ -2t'<K'\le 2t'\}\), so there
exists \(a>0\) such that every point \(q\) in this region with
\(\norm{q-q_0}_\infty<a\) satisfies \(\abs{M(q)-M(q_0)}<1/50\). Set
\(\varepsilon_1=\min(1/2,a/4)>0\). Whenever \(1-\varepsilon_1<\Delta\le 1\) and
\(\abs u<\varepsilon_1\), we have \(\Delta>1/2>-1\),
\(\abs{\Delta-1}<\varepsilon_1\le a/4<a\), and
\(\abs{(u+2\Delta)-2}=\abs{u+2(\Delta-1)}<3\varepsilon_1<a\), so
\(q=(1/2,\Delta,u+2\Delta)\) lies in the continuity neighborhood and satisfies
\[
 M(t,K,\mu)=M(q)>\frac{9}{50}-\frac{1}{50}=\frac{4}{25}.
\]
Whenever in addition \((K,\mu)\ne(2t,4t)\), the triple \((t,K,\mu)\) lies in
\(\Reg\); therefore Theorem~\ref{res:circle} yields
\(\cond(\omega)=M^2/4>(4/25)^2/4=16/2500>1/200\) for every \(\omega\in\Min\),
and Theorem~\ref{res:positive} gives \(\Opt_a(D_a)\) with \(D_a>0\) on both
axes. On the easy-axis center side, Theorem~\ref{res:partition} shows that the
common total intensity \(I(t',K')=\cond(\omega)+\bz(\omega)\) is continuous on
\(\{t'>0,\ K'\ge 0\}\) with \(I(1/2,1)=\rn^2\ge 81/10000\). Choose
\(\varepsilon_2\in(0,1/2]\) so that \(\abs{\Delta-1}<\varepsilon_2\) implies
\(\abs{I(1/2,\Delta)-I(1/2,1)}<3/1000\). Then for every
\(1<\Delta<1+\varepsilon_2\) and every \(\omega\in\Min(t,K,2K)\),
Theorem~\ref{res:partition} gives \(\cond(\omega)=0\), whence
\[
 \bz(\omega)=I(1/2,\Delta)>\frac{81}{10000}-\frac{30}{10000}=\frac{51}{10000}>\frac{1}{200}.
\]
Setting \(\varepsilon=\min(\varepsilon_1,\varepsilon_2)\in(0,1/2]\) establishes
the first half of the theorem.

For the openness and explicit inclusions of \(\Ord=\{p\in\Plane:M(p)>0\}\),
note that \(\Plane\) is open in \(\R^3\) and \(M\) is continuous on \(\Plane\)
(Theorem~\ref{res:stability}), so \(\Ord\) is open in \(\R^3\). Every
\(p\in\Ord\) satisfies \(p\in\Reg\) and \(M(p)>0\), so
Theorem~\ref{res:positive} supplies \(\Opt_a(D_a)\) with \(D_a>0\) on both
axes. For any \(t>0\) and \(-4t<\mu<4t\), Theorem~\ref{res:xy} gives
\(M(t,0,\mu)>0\), so \((t,0,\mu)\in\Ord\), and openness yields \(r>0\) such
that \((t,K,\mu)\in\Ord\) whenever \(\abs K<r\). For every \(t>0\) and
\(0\le K<2t\), \eqref{eq:floors} gives \(M(t,K,2K)^2/4\ge 1/1000>0\), so
\((t,K,2K)\in\Ord\). Finally, taking \(\varepsilon'=\varepsilon\) from the
corner neighborhood above, every point with \(t>0\),
\(1-\varepsilon'<\Delta<1\), and \(\abs u<\varepsilon'\) satisfies \(0<K<2t\)
(hence lies in \(\Plane\)) and \(M(t,K,\mu)>4/25>0\), hence belongs to \(\Ord\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The neighborhood on the easy-axis side applies along the centered line \(u=0\),
and membership of every nonsaturated easy-plane point in \(\Ord\) is open here.

\section{The half-filling plateau and charge sectors}\label{sec:plateau}
Crossing into the easy axis \(\Delta>1\), checkerboard order locks the density
at half filling over an open interval of chemical potentials. We formalize the
energetic cost of changing particle number through a finite-torus charge test
(which always fails on odd tori by sublattice frustration) and through the
maximal thermodynamic plateau half-width \(\hc\), and then use a space-time
colored-component contour expansion to prove that \(\hc>0\) throughout the
entire easy axis \(\Delta>1\).

Kohno and Takahashi~\cite{kohno} estimated the critical field and the
magnetization jump by a Maxwell construction. Yunoki's quantum Monte
Carlo study~\cite{yunoki} found evidence for a first-order spin-flop
transition. In the boson variables, Batrouni and Scalettar~\cite{bs}
and H\'ebert et al.~\cite{hebert} found numerical evidence for phase
separation upon doping the checkerboard solid. For the nearest-neighbor
case their half-filled plateau corresponds to~\eqref{eq:plateau} below.
We bound the width of that interval. Whether the density jumps at
its edge remains undecided by these bounds.

Let \(H_0=H_L(t,K,2K)\), \(E_0=-VP_L(t,K,2K)\). Write \(v\in\mathcal H_{L,n}\)
if each configuration with nonzero amplitude in \(v\) has \(n\) particles.
Our finite charge test is
\begin{equation}\label{eq:gap}
 \Gap_L(a):\quad
 \re\ev{H_0}{v}-E_0\ge a\abs{n-V/2}
 \quad(n\in\Z,\ v\in\mathcal H_{L,n},\ m(v)=1).
\end{equation}
\begin{proposition}[Charge test and odd sides]\label{res:cost}
For arbitrary real \(t,K\), all \(L\) and \(a\ge0\),
\[
 \Gap_L(a)\quad\Longleftrightarrow\quad
 P_L(2K+h)=P_L(2K)+h/2\quad\text{for every } |h|\le a .
\]
If \(\ell\) is odd, there are two distinct integers \(n,m\) with
normalized ground vectors in \(\mathcal H_{L,n},\mathcal H_{L,m}\) at the center.
For every \(h\in\R\),
\[
        P_L(2K+h)\ge P_L(2K)+h/2+|h|/(2V).
\]
Thus \(\Gap_L(a)\) fails for every \(a>0\) on an odd torus.
\end{proposition}
\begin{proof}
Let \(C\) be the unitary particle--hole bit-flip involution on
\(\C^{\Sigma_{\Lambda_L}}\). Because \(C\) commutes with hopping and maps
\(n_i\mapsto\Id-n_i\), summing \((\Id-n_i)(\Id-n_j)\) over all \(2V\)
undirected bonds gives, for \(m(v)=1\),
\begin{equation}\label{eq:ph-box}
 E_L(Cv;t,K,4K-\mu)=E_L(v;t,K,\mu)+V(\mu-2K),
\end{equation}
hence \(P_L(t,K,4K-\mu)=P_L(t,K,\mu)-\mu+2K\). Since \(H_L\) commutes with
\(N_{\rm part}=\sum_i n_i\), projecting any ground vector onto an occupied
sector \(\mathcal H_{L,n}\) and normalizing yields a normalized sector ground vector
\(\psi\in\Gr_L(t,K,\mu)\cap\mathcal H_{L,n}\), and testing \(\psi\) at any
\(\nu\in\R\) gives \(P_L(\nu)\ge P_L(\mu)+(\nu-\mu)n/V\). At \(\mu=2K\),
\(C\psi\in\Gr_L(t,K,2K)\cap\mathcal H_{L,V-n}\) provides the paired
supporting lines
\begin{equation}\label{eq:pair-lines}
 P_L(2K+h)\ge P_L(2K)+h\frac{n}{V},\qquad
 P_L(2K+h)\ge P_L(2K)+h\frac{V-n}{V},
\end{equation}
whose average is the universal lower bound \(P_L(2K+h)\ge P_L(2K)+h/2\).

For \(a\ge 0\), if \(\Gap_L(a)\) holds and \(\abs h\le a\), testing a sector
ground vector \(\psi\in\Gr_L(t,K,2K+h)\cap\mathcal H_{L,n}\) yields
\(-VP_L(2K+h)=E_L(\psi;t,K,2K)-hn\ge -VP_L(2K)+a\abs{n-V/2}-h(n-V/2)-hV/2\ge -V(P_L(2K)+h/2)\),
which combines with the universal lower bound to give
\(P_L(2K+h)=P_L(2K)+h/2\). Conversely, if this equality holds for all
\(\abs h\le a\), then for every unit \(v\in\mathcal H_{L,n}\),
\(-V(P_L(2K)+h/2)\le E_L(v;t,K,2K)-hn\) gives
\(\re\ev{H_0}{v}-E_0\ge h(n-V/2)\); choosing \(h=\pm a\) yields \(\Gap_L(a)\).

If \(\ell\) is odd, then \(V=\ell^2\) is odd, so \(n\ne V-n\) are distinct
ground sectors at \(\mu=2K\) with \(\max(n,V-n)\ge(V+1)/2\) and
\(\min(n,V-n)\le(V-1)/2\). Selecting the steeper slope in~\eqref{eq:pair-lines}
according to the sign of \(h\) yields \(P_L(2K+h)\ge P_L(2K)+h/2+\abs h/(2V)\),
precluding \(\Gap_L(a)\) for every \(a>0\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The right side of~\eqref{eq:gap} vanishes at \(n=V/2\); thus the charge test
controls charged sectors relative to the full-space minimum and supplies no
spectral gap within the neutral sector.

\begin{theorem}[Maximal half-width]\label{res:exact}
For all real \(t,K\), define
\[
 \hc=\sup\{a\ge0:\ \forall |h|\le a,\ P(2K+h)=P(2K)+h/2\},
 \qquad \muc=2K-\hc .
\]
Then \(0\le\hc\le2P(2K)\), and
\begin{equation}\label{eq:plateau}
 P(2K+h)=P(2K)+h/2\quad\Longleftrightarrow\quad |h|\le\hc .
\end{equation}
Every \(\omega\in\TI\) satisfies
\(\hc|\rho(\omega)-1/2|\le e_{(t,K,2K)}(\omega)+P(2K)\).
For \(|h|<\hc,\ \mu=2K+h\), all minimizers have density \(1/2\),
\(M(t,K,\mu)=0,\ P'(\mu)=1/2\) and \(f'_{t,K}(\mu)=0\).
\end{theorem}
\begin{proof}
Put \(\mathcal A=\{a\ge 0:\forall |h|\le a,\ P(2K+h)=P(2K)+h/2\}\). Clearly
\(0\in\mathcal A\) and, passing \(L\to\infty\) in Proposition~\ref{res:cost},
\(P(2K+h)\ge P(2K)+h/2\) for all \(h\in\R\). Testing the completely filled
product state gives \(P(\mu)\ge\mu-2K\); evaluating at \(2K+a\) for
\(a\in\mathcal A\) gives \(a\le P(2K)+a/2\), hence \(0\le\hc\le 2P(2K)\).

Next we show that \(P(2K+h)=P(2K)+h/2\) at a single \(h\) implies
\begin{equation}\label{eq:margin}
 a\abs{\rho(\omega)-1/2}\le e_{(t,K,2K)}(\omega)+P(2K)\qquad(\omega\in\TI)
\end{equation}
at \(a=\abs h\), and conversely~\eqref{eq:margin} at \(a\ge 0\) implies
\(a\in\mathcal A\). Indeed, if \(P(2K+h)=P(2K)+h/2\), particle--hole symmetry
(Proposition~\ref{res:heat}) also gives \(P(2K-h)=P(2K)-h/2\), so
\(-e_{(t,K,2K)}(\omega)\pm h\rho(\omega)\le P(2K)\pm h/2\) yields
\eqref{eq:margin} with \(a=\abs h\). Conversely, if~\eqref{eq:margin} holds and
\(\abs h\le a\), testing \(\omega\in\Min(t,K,2K+h)\) gives
\(P(2K+h)=-e_{(t,K,2K)}(\omega)+h\rho(\omega)\le P(2K)-a\abs{\rho-1/2}+h(\rho-1/2)+h/2\le P(2K)+h/2\),
matching the universal lower bound. Taking the supremum over \(a\in\mathcal A\)
establishes~\eqref{eq:margin} at \(a=\hc\), hence \(\hc\in\mathcal A\) and the
equivalence~\eqref{eq:plateau}.

For \(\abs h<\hc\) and \(\mu=2K+h\), choose \(\delta>0\) with
\([h-\delta,h+\delta]\subset(-\hc,\hc)\). Linearity of \(P\) on this
neighborhood gives \(P'(\mu)=1/2\) and \(f'_{t,K}(\mu)=0\), while
\(P(\mu\pm\delta)=P(\mu)\pm\delta/2\ge P(\mu)\pm\delta\rho(\omega)\) forces
\(\rho(\omega)=1/2\) for every \(\omega\in\Min(t,K,\mu)\). Picking an extreme
minimizer \(\eta\in\Ext(t,K,\mu)\) with \(X(\eta)=M(t,K,\mu)\)
(Proposition~\ref{res:windows}), \(\rho(\eta)=1/2\) implies that \(\eta\)
minimizes both \(e_{(t,K,\mu)}\) and \(e_{(t,K,\mu+\delta)}\). Under the
smooth uniform spin-\(y\) rotation family \(\eta_s=Y_{\cos s,\sin s}\eta\in\TI\),
\(\partial_s\rho(\eta_s)|_{s=0}=2\re\alpha(\eta)=M(t,K,\mu)\); stationarity
of both \(e_{(t,K,\mu)}(\eta_s)\) and
\(e_{(t,K,\mu+\delta)}(\eta_s)=e_{(t,K,\mu)}(\eta_s)-\delta\rho(\eta_s)\) at
\(s=0\) forces \(\delta M(t,K,\mu)=0\), hence \(M(t,K,\mu)=0\).
\end{proof}

\begin{theorem}[Positive width on the entire easy axis]\label{res:positive-width}
Fix \(t>0,\ K>2t\). There exist \(a,c,C,b>0\), \(R,N\in\Nat\) with
\(0<a\le\hc,\ R>0\) such that for every \(L\ge N\) with \(2R\mid(L+3)\),
\(\Gap_L(a)\) holds and for all \(\beta\ge b,\ |h|\le a\),
\begin{equation}\label{eq:thermal-cost}
 0\le P_{\beta,L}(2K+h)-P_{\beta,L}(2K)-h/2\le C\ee^{-c\beta}.
\end{equation}
For all \(\beta\ge b,\ |h|<a\) and every
\(\rho'\in\partial P_\beta(2K+h)\),
\[
                    (a-|h|)|\rho'-1/2|\le C\ee^{-c\beta}.
\]
\end{theorem}
\begin{proof}
Fix \(t>0,\ K>2t\). By Theorems~\ref{res:partition} and~\ref{res:intervals}
(independent of the present section), all \(\omega\in\Min(t,K,2K)\) share a
common staggered intensity \(\bz\ge 1/2000\); set \(m=2\sqrt{\bz}>0\).

\emph{Step 1 (Colored-component representation and chessboard bounds).}
For the cluster representation of anisotropic quantum spins, see
Kawashima and Gubernatis~\cite{kg}. Here we keep track of the charge
carried by each component. With \(Q=N_{\rm part}-V/2\), \(E_e=n_i(1-n_j)+(1-n_i)n_j\), and
\(T_e=b_i^\dagger b_j+b_j^\dagger b_i\), the centered Hamiltonian splits as
\begin{equation}\label{eq:crown-decomp}
 -H_0=\sum_e\big[t(E_e+T_e)+(K/2-t)E_e\big],
\end{equation}
with both rates \(t\) and \(K/2-t\) strictly positive. For an integer time discretization \(n\ge 1\) with
\(\delta=\beta/n\), expand \((\Id-\delta H_0)^n\) into discrete-time records
\(v\) placing turns \(B_e=E_e+T_e\) (rate \(t\)) and diagonal links \(U_e=E_e\)
(rate \(K/2-t\)). On an even torus \(\Lambda_L\), flipping the occupation bit
on one sublattice turns every unequal-bit constraint into a color-equality
constraint, partitioning space-time into \(k(v)\) connected components with
independent equiprobable colors \(\sigma_r\in\{\pm 1\}\) and weight
\(p(v)=2^{k(v)}\prod(\text{step weights})\). Each component \(r\) has a
time-slice-independent sublattice imbalance \(w_r\in\Z\) (vanishing unless
component \(r\) winds around the imaginary-time circle) such that
\(2Q=\sum_r w_r\sigma_r\). Averaging \(\ee^{\beta h Q}\) over colors gives the
mesh ratio
\[
 \frac{\sum_v p(v)\prod_{r=1}^{k(v)}\cosh(\beta h w_r/2)}{\sum_v p(v)}
 \xrightarrow{n\to\infty}\frac{\Tr(\ee^{-\beta H_0}\ee^{\beta h Q})}{\Tr\ee^{-\beta H_0}}
 =\exp\big(\beta V[P_{\beta,L}(2K+h)-P_{\beta,L}(2K)-h/2]\big).
\]
Because inserting one record changes \(k(v)\) by at most \(1\), inducting over
slices bounds the count \(N_D\) of any prescribed set \(D\) of events with
integrated rate \(I_D\) by
\begin{equation}\label{eq:crown-mgf}
 \mathbb E_n[\ee^{s N_D}]\le\exp\big(2(\ee^s-1)I_D\big)\qquad(s\ge 0).
\end{equation}
Separately, reflection positivity of \(\Tr\ee^{-\beta H_0}\) across spatial
planes (with particle--hole flip on one side) and time cuts gives the
chessboard bound~\cite{fils}. On an even block tiling of \(\Lambda_L\times[0,\beta)\), if
an all-block simultaneous deviation has exact thermal probability at most
\(\ee^{-sA}\), then occurrence on any \(j\) prescribed blocks has probability
at most \(\ee^{-sj}\), and the record weight of failing
\(\abs{\abs S-m}\le\varepsilon\) on a \(1/16\) fraction of colorings in \(j\)
blocks is at most \(Z_{\rm exact}\exp\{-[(s/2-2\log 2)/16-\log 2]j\}\).

\emph{Step 2 (Multiscale concentration and dominant component).}
Whenever \(3\varepsilon<2m\) and \(\varepsilon<(m-\varepsilon)^2/2\),
\(\Pr_\sigma(\abs{\abs S-m}>\varepsilon)<1/16\) on a block average
\(S=\sum_r p_r\sigma_r\) forces a unique dominant component \(G_i\) with block
fraction in \([m-\varepsilon,m+\varepsilon]\), shared across adjacent stable
blocks satisfying \(\Pr_\sigma(\abs{S_i-S_j}>\varepsilon)<1/16\). Let
\(Y=(nV)^{-1}\sum_{i,x}\bar s_{i,x;R_0}^{\,2}\) be the full space-time average
of squared staggered averages on squares of side \(R_0+3\). For each
\(\epsilon>0\) and sufficiently large \(R_0\), there exists \(\lambda\in(0,1]\)
such that on sufficiently large even tori (depending on \(K\)),
\(\Pr(\abs{Y-m^2}\ge 4\epsilon)\le 2\exp(-\beta V\lambda(K-2t)\epsilon)\)
whenever \(\beta\lambda(K-2t)\epsilon\ge 1\) and the mesh is sufficiently fine.
Starting from this concentration bound, dyadic block doublings \(b_k=2^k(R_0+3)\to B=2^l(R_0+3)\) with per-step tolerances
\(u_k=\epsilon_0[(3/4)^k+(3/4)^{l-k}]\) (total tolerance \(28\epsilon_0\le e^2\)
and \(AB^3\le\beta V\)) bound the all-low and all-high simultaneous all-block
deviations of \(\abs S\) from \(m\) separately with exact probability at most
\(\exp(-b_1 BA/2)\) for a constant \(b_1>0\). Applying the chessboard bound to
shifted grids (using overlap \(1/q+2e<m\) to match dominant components across
shifts) produces \(e\in(0,m/100)\) and \(c_1>0\) so that for sufficiently large
dyadic \(B\) with \((K-2t)B^2\ge 1\), nonexceptional \(B\)-blocks have a unique
dominant component \(G_i\) matching all positive neighbors, and any \(j\)
prescribed blocks are simultaneously exceptional with record weight at most
\(Z_{\rm exact}\exp(-c_1 Bj)\).

\emph{Step 3 (Loop capture by reservation, restoration, and contour sum).}
Choose \(B\) so that \(c_1 B\ge 4{,}000{,}000 a_0\) with \(a_0=20000\), and
set coarse width \(R=4^j B\). Aligning the time period \(2R\mid T\) with
\(T\le\beta\le 2T\) and \(n=TgQH\) ensures \(H\delta\ge 1/(gQ)\). Any turn-only
component leaving the \(3\times 3\times 3\) neighborhood of an \(R\)-block must
recursively traverse at least \(l=2^j\) \(B\)-blocks with disjoint neighborhoods
inside it. Divide each \(B\)-block's time height into \(gB\) bands of \(QH\)
slices (\(Q\ge\max(2B^2,16B^3 K)\)) with dedicated \(H\)-slice windows for every
site and spatial edge. Call a \(B\)-block \emph{passing} (in the post-deletion
record) if its first and last bands have no record touching its spatial square
and every consecutive pair of bands has at most one such record; choosing \(g\)
large makes simultaneous band-test failure on \(s\) \(B\)-blocks have weight at
most \(Z_{\rm exact}\exp(-8a_0 s)\) via~\eqref{eq:crown-mgf}, and placing one
\(U_e\)-link in every reserved window of a passing \(B\)-block merges the entire
\(B\)-block into its dominant component.

To avoid a combinatorial union bound over \(B\)-block tuples, anchor each
visiting loop in a coarse \(R\)-block using the turn-only record first (at most
\((1+R^4)R^2\) anchor sites whenever the coarse block has at most \(R^4\)
turns), and restrict to the typical global-record event
\(\delta N_{\rm rec}\le 1/(2gQ)\) (whose complement is bounded separately via
\eqref{eq:crown-mgf}). Deleting all \(U_e\)-links inside the reserved windows of
the \(kl\) selected \(B\)-blocks across \(k\) disjoint-neighborhood coarse blocks
changes marginal weights by at most \(\exp(kl/2)\); we apply this deletion
factor only to the rare post-deletion event in which fewer than \(kl/4\) valid
candidates (passing \(B\)-blocks that also intersect the targeted coarse
component) survive. On the surviving event, each candidate window has at least
half its slices vacant and receives a restoring \(U_e\)-link at rate
\(a_{\rm link}=H\delta(K/2-t)/8>0\), giving conditional failure bound
\(2Z_{\rm exact}\exp(-y_0 kl/4)\) with
\(y_0=(1-\ee^{-(K/2-t)/(8gQ)})^{2gB^3}>0\) independent of \(j\) and \(L\).
Picking \(j\) large enough that \(y_0 2^j/4\) dominates the
anchor and anomaly budgets yields a single coarse width \(R=4^j B\) for which
any \(s\) prescribed coarse blocks are simultaneously \emph{suspect} (either
disagreeing in dominant component with a \(3\times 3\times 3\) neighbor or
hosting a long turn-only path outside the dominant component) with weight at
most \(Z_{\rm exact}\exp(-s(6+2\log 196))\).

Fix \(a=R^{-3}\), \(c=1/(2R)\), \(C=2\), \(b=\max(b_0,8R)\), and \(L\ge N\)
with \(2R\mid(L+3)\). Padding each suspect coarse block by its preceding time
block leaves decay exponent \(3+\log 49=(2+\log 49)+1\). After suppressing the
diagonal links, recoloring zero-winding turn-only loops consistently with the
surrounding dominant colors while retaining every nonzero-winding loop's
original color leaves each connected padded-suspect cluster with
slice-independent charge; any charged
cluster must span all \(p_t\ge\beta/(2R)\) time layers. Summing over
spanning-tree cluster walks (cost \(49\) per step) and refining
\(n=TgQH\to\infty\) at fixed \(L,\beta\) yields
\(\Tr(\ee^{-\beta H_0}\ee^{\beta h Q})/\Tr\ee^{-\beta H_0}\le\exp(2\beta V\ee^{-\beta/(2R)})\)
for \(\abs h\le a\), proving~\eqref{eq:thermal-cost} (lower bound from
convexity and \(\rho(g_{\beta,L}(2K))=1/2\)).

Holding \(L\ge N\) (\(2R\mid(L+3)\)) fixed and letting \(\beta\to\infty\) gives
\(P_L(2K+h)=P_L(2K)+h/2\) for \(\abs h\le a\), hence \(\Gap_L(a)\)
(Proposition~\ref{res:cost}), and letting divisible \(L\to\infty\) gives
\(0<a\le\hc\). Holding \(\beta\ge b\) fixed and letting divisible
\(L\to\infty\) via Proposition~\ref{res:heat} transfers
\(P_\beta(2K+h)-P_\beta(2K)-h/2\le C\ee^{-c\beta}\) for \(\abs h\le a\). For
any \(\abs h<a\) and \(\rho'\in\partial P_\beta(2K+h)\), testing the supporting
line at \(s=\pm(a-\abs h)\) yields \((a-\abs h)\abs{\rho'-1/2}\le C\ee^{-c\beta}\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The finite-box estimate retains the divisibility condition \(2R\mid(L+3)\), the
thermal slope bound holds in the strict interior \(\abs h<a\) of the
constructed interval, and the zero-temperature derivative conclusions hold in
the strict interior \(\abs h<\hc\) of the maximal plateau.

\section{Closing of the plateau near isotropy}\label{sec:width}
Having shown that the half-filling plateau opens for every \(\Delta>1\), we
now control the rate at which its half-width \(\hc\) vanishes as
\(d=\Delta-1\downarrow 0\). Uniform spin-\(y\) tilts of the isotropic and
checkerboard ground states yield the explicit upper envelope
\(\hc/J\le 39\sqrt d\) on \(1<\Delta\le 2\), while a multiscale loop-surgery
argument anchored at a fixed microscopic scale establishes a uniform
linear lower bound \(cd\le\hc/J\) near isotropy. The classical spin-flop
field of Kohno and Takahashi~\cite{kohno} scales as
\(\sqrt{\Delta^2-1}\) in exchange units. The different powers in our
quantum bounds leave the exponent undetermined.

Put \(d=\Delta-1\) and take \(t>0\). The radius \(\rn\) always uses
the isotropic center at this same \(t\).

\begin{proposition}[Field tilt and the upper estimate]\label{res:tilt}
Suppose \(K\ge J\) and \(\omega\in\Min(t,K,2K)\).
Set \(A=\max\{\bz(\omega),\rn^2\}\). Then for every \(|h|\le2(J+K)\),
\[
 h^2 A\le4(J+K)\big[P(2K+h)-P(2K)-h/2+(K-J)\big].
\]
In particular \(\hc^2 A\le4(K^2-J^2)\). For \(1<\Delta\le2\)
one has \(\hc/J\le39\sqrt d\).
\end{proposition}
\begin{proof}
For any translation-invariant state \(\eta\in\TI\), define the centered
longitudinal bond density
\[
 Z(\eta)=\sum_{a\in\{x,y\}}\re\eta(n_0 n_{e_a})-2\rho(\eta).
\]
Since \(0\le n_0 n_{e_a}\le n_0\) and the complemented pair density satisfies
\(\sum_a\re\eta((1-n_0)(1-n_{e_a}))=2-4\rho(\eta)+\sum_a\re\eta(n_0 n_{e_a})\ge 0\),
every \(\eta\in\TI\) satisfies \(-1\le Z(\eta)\le 0\). Moreover, writing
\(\sigma_x^z=2n_x-\Id\), translation invariance gives
\(\sum_a\re\eta(\sigma_0^z\sigma_{e_a}^z)=4Z(\eta)+2\).

Given real half-angle parameters \((a,b)\) with \(a^2+b^2=1\), set
\(\cos\theta=a^2-b^2\) and \(\sin\theta=2ab\), and let
\(\eta_{a,b}=Y_{a,b}\eta\in\TI\) denote the uniform spin-\(y\) rotation
acting on each site by \(\exp(-\ii\theta\sigma_x^y/2)\) (as in
Section~\ref{sec:center}). Under this rotation,
\(\sigma_x^z\mapsto\cos\theta\,\sigma_x^z+\sin\theta\,\sigma_x^x\) while
\(\sigma_x^y\) and the isotropic sum \(\sigma_0^x\sigma_{e_a}^x+\sigma_0^z\sigma_{e_a}^z\)
are preserved. Because \(-2t\re C_\eta(0,e_a)=-\tfrac t2\re\eta(\sigma_0^x\sigma_{e_a}^x+\sigma_0^y\sigma_{e_a}^y)\),
the change in hopping energy per site under \(Y_{a,b}\) equals
\(\tfrac t2\sum_a\Delta\re(\sigma_0^z\sigma_{e_a}^z)=2t(Z(\eta_{a,b})-Z(\eta))\),
while the change in interaction plus centered chemical-potential energy equals
\(K(Z(\eta_{a,b})-Z(\eta))\). Hence, with \(J=2t\),
\[
 e_{(t,K,2K)}(\eta_{a,b})-e_{(t,K,2K)}(\eta)=(J+K)\big(Z(\eta_{a,b})-Z(\eta)\big).
\]
Expanding \(\eta_{a,b}(\sigma_0^z\sigma_{e_a}^z)\) and averaging opposite tilts
\(\eta_+=\eta_{a,b}\) and \(\eta_-=\eta_{a,-b}\) cancels the odd cross term
\(\sin\theta\cos\theta\,\eta(\sigma_0^x\sigma_{e_a}^z+\sigma_0^z\sigma_{e_a}^x)\),
giving
\[
 Z(\eta_+)+Z(\eta_-)=2Z(\eta)+2\sin^2\theta\,\big(Z(\eta_{\pi/2})-Z(\eta)\big),
\]
where \(\eta_{\pi/2}\) is the \(\pi/2\) uniform \(y\)-rotation. Since
\(Z(\eta_{\pi/2})-Z(\eta)\le 0-(-1)=1\) and \(J+K>0\), setting
\(s=\sin\theta\in[-1,1]\) gives the symmetric rotation cost bound
\[
 e_{(t,K,2K)}(\eta_+)+e_{(t,K,2K)}(\eta_-)\le 2e_{(t,K,2K)}(\eta)+2(J+K)s^2.
\]
Now test the variational principle~\eqref{eq:variational} with \(\eta_+\) at
\(\mu=2K+h\) and with \(\eta_-\) at \(\mu=2K-h\), using the particle--hole
identity \(P(2K-h)=P(2K+h)-h\) (Proposition~\ref{res:heat}):
\[
 -e_{(t,K,2K)}(\eta_+)+h\rho(\eta_+)\le P(2K+h),\qquad
 -e_{(t,K,2K)}(\eta_-)-h\rho(\eta_-)\le P(2K+h)-h.
\]
Under \(Y_{a,\pm b}\), the density transforms as
\(\rho(\eta_\pm)=a^2\rho(\eta)+b^2(1-\rho(\eta))\pm s\re\alpha(\eta)\), so
\(\rho(\eta_+)-\rho(\eta_-)=2s\re\alpha(\eta)\). Averaging the two
variational bounds and inserting the rotation cost bound yields
\[
 h\re\alpha(\eta)\,s-(J+K)s^2\le P(2K+h)-\frac{h}{2}+e_{(t,K,2K)}(\eta).
\]
Whenever \(|h|\le 2(J+K)\) and
\(e_{(t,K,2K)}(\eta)\le -P(2K)+(K-J)\), the choice
\(s=h\re\alpha(\eta)/[2(J+K)]\) satisfies \(|s|\le 1\) (because
\(|\re\alpha(\eta)|\le 1/2\le 1\)) and maximizes the left-hand side, giving
\begin{equation}\label{eq:tilt-work}
 h^2\big(\re\alpha(\eta)\big)^2
 \le 4(J+K)\big[P(2K+h)-P(2K)-h/2+(K-J)\big].
\end{equation}

It remains to produce two reference states \(\eta\in\TI\) satisfying
\(e_{(t,K,2K)}(\eta)\le -P(2K)+(K-J)\) with \((\re\alpha(\eta))^2\) equal to
at least \(\bz(\omega)\) and \(\rn^2\), respectively. Notice that for any
\(\eta,\xi\in\TI\) and \(K\ge J\),
\[
 e_{(t,K,2K)}(\eta)-e_{(t,K,2K)}(\xi)
 =\big[e_{(t,J,2J)}(\eta)-e_{(t,J,2J)}(\xi)\big]+(K-J)\big[Z(\eta)-Z(\xi)\big]
 \le (K-J)
\]
whenever \(e_{(t,J,2J)}(\eta)\le e_{(t,J,2J)}(\xi)\), because
\(Z(\eta)-Z(\xi)\le 1\).
\begin{itemize}
\item \emph{Isotropic reference (\(\rn^2\)).} Choose a real maximizer
\(\eta\in\Min(t,J,2J)\) with \(2\re\alpha(\eta)=M(t,J,2J)=2\rn\)
(Proposition~\ref{res:windows}). Since \(\eta\) minimizes \(e_{(t,J,2J)}\), we
have \(e_{(t,J,2J)}(\eta)\le e_{(t,J,2J)}(\omega)\), hence
\(e_{(t,K,2K)}(\eta)\le e_{(t,K,2K)}(\omega)+(K-J)=-P(2K)+(K-J)\).
Substituting into~\eqref{eq:tilt-work} gives the \(\rn^2\) branch.
\item \emph{Axial reference (\(\bz(\omega)\)).} If \(K=J\), then by
Theorem~\ref{res:partition} we have \(\bz(\omega)\le\cond(\omega)+\bz(\omega)=\rn^2\),
so the isotropic branch already covers \(A\). If \(K>J\), take the period-four
extreme maximizer \(\xi_*\in\mathcal E_1^{\rm per}(t,K,2K)\) from
Theorem~\ref{res:partition}, which satisfies \(\bz(\omega)=m_{\rm ax}(\xi_*)^2\)
and whose cell average \(\bar\xi_*\) belongs to \(\Min(t,K,2K)\). Let
\(\eta\in\TI\) be the cell average of the antiferromagnetic-gauge \(-\pi/2\)
spin-\(y\) rotation \(\Gamma Y_{1/\sqrt 2,-1/\sqrt 2}\Gamma\xi_*\). Because
the isotropic Hamiltonian at \((t,J,2J)\) is \(SO(3)\)-invariant in the
antiferromagnetic gauge, \(e_{(t,J,2J)}(\eta)=e_{(t,J,2J)}(\bar\xi_*)\), so
again \(e_{(t,K,2K)}(\eta)\le e_{(t,K,2K)}(\bar\xi_*)+(K-J)=-P(2K)+(K-J)\).
Moreover, the \(-\pi/2\) rotation carries staggered \(\sigma_x^z\) to uniform
\(\sigma_x^x\), so \(\re\alpha(\eta)=m_{\rm ax}(\xi_*)\) and
\((\re\alpha(\eta))^2=\bz(\omega)\). Substituting into~\eqref{eq:tilt-work}
gives the \(\bz(\omega)\) branch.
\end{itemize}
Combining both branches proves the first displayed inequality of the
proposition.

To deduce the width estimate, observe that on the two-site occupation space of
each bond \((0,e_a)\), the hopping operator \(b_0^\dagger b_{e_a}+b_{e_a}^\dagger b_0\)
vanishes on \(\lvert 00\rangle,\lvert 11\rangle\) and has eigenvalues \(\pm 1\)
on \(\mathrm{span}\{\lvert 01\rangle,\lvert 10\rangle\}\), whereas
\(n_0+n_{e_a}-2n_0 n_{e_a}\) is the orthogonal projector onto
\(\mathrm{span}\{\lvert 01\rangle,\lvert 10\rangle\}\). Hence
\(2\re C_\omega(0,e_a)\le\re\omega(n_0+n_{e_a}-2n_0 n_{e_a})\), and summing
over \(a\in\{x,y\}\) for any \(\omega\in\Min(t,K,2K)\) gives
\(-e_{(t,K,2K)}(\omega)\le -(J+K)Z(\omega)\le J+K\). Thus \(P(2K)\le J+K\),
and Theorem~\ref{res:exact} yields \(0\le\hc\le 2P(2K)\le 2(J+K)\). Evaluating
the first inequality at \(h=\hc\) and using \(P(2K+\hc)=P(2K)+\hc/2\)
from~\eqref{eq:plateau} gives \(\hc^2 A\le 4(J+K)(K-J)=4(K^2-J^2)\).

Finally, when \(1<\Delta\le 2\), we have \(0<d=\Delta-1\le 1\) and
\(\Delta^2-1=d(d+2)\le 3d\). Combining \(A\ge\rn^2\ge 81/10000\)
(Theorem~\ref{res:radius}) with \(\hc^2 A\le 4J^2(\Delta^2-1)\) yields
\[
 \left(\frac{\hc}{J}\right)^2\le\frac{4\cdot 3d}{81/10000}=\frac{40000}{27}d
 <1521d=39^2 d,
\]
whence \(\hc/J\le 39\sqrt d\).
\end{proof}

\begin{theorem}[Uniform two-sided estimates]\label{res:linear}
There exist \(c>0\) and \(0<\varepsilon\le1\) such that for all
\(t>0,\ 1<\Delta<1+\varepsilon\),
\begin{equation}\label{eq:width}
                    c d\le\hc/J\le39\sqrt d .
\end{equation}
\end{theorem}
\begin{proof}
The upper inequality \(\hc/J\le 39\sqrt d\) holds on \(1<\Delta\le 2\) by
Proposition~\ref{res:tilt}. For the uniform linear lower bound, we cannot rely
on the fixed-coupling construction of Theorem~\ref{res:positive-width} because
its block width \(R\) diverges as \(d\downarrow 0\). Instead we normalize to
unit exchange and control the \(d\)-dependence across all scales simultaneously
through a multiscale loop-surgery argument.

\emph{Step 1 (Scale normalization, dyadic shells, and isotropic reference).}
By positive homogeneity of the energy functional~\eqref{eq:variational},
\(P(rt,rK,r\mu)=rP(t,K,\mu)\) for all \(r>0\), which implies
\(\hc(rt,rK)\ge r\hc(t,K)\). Setting \(r=J=2t\) reduces the lower bound in
\eqref{eq:width} to proving \(\hc(1/2,1+d)\ge c d\) for \(0<d<\varepsilon\) at
\(t=1/2, K=1+d\). At the isotropic point \((1/2,1,2)\), Theorem~\ref{res:radius}
gives \(M(1/2,1,2)^2/4\ge 81/10000>0\), so \(m=M(1/2,1,2)>0\). By the
longitudinal-selection endpoint Theorem~\ref{res:partition}, approaching
\(K=1+d\downarrow 1\) selects the entire squared N\'eel radius in the staggered
channel. Extending the Section~\ref{sec:center} selection inequality to
near-minimizers via \(Z(\omega)\le Z(\xi)+\mathrm{excess}/(K-2t)\) (with
compactness and exponential tilting) shows that for each \(\epsilon>0\) and
sufficiently large \(R_0\), some \(\lambda\in(0,1]\) works uniformly for
\(K\in[1,1+\lambda]\) (\(K>2t\)) on sufficiently large even tori (depending on
\(K\)), yielding \(\Pr(\abs{Y-m^2}\ge 4\epsilon)\le 2\ee^{-\beta V\lambda(K-2t)\epsilon}\).
Applying the dyadic block-comparison machinery of
Section~\ref{sec:plateau} anchored at \(\kappa=1\) yields a single pair
\((e,c_0)\) with \(0<100e<m\) and \(c_0>0\) and a threshold \(k_*\ge 30\) such
that for every integer \(k\ge k_*\), every \(d\) in the dyadic shell
\(1\le d b^2\le 4\) (where \(b=2^k\)), and every dyadic scale \(2^j\ge b\), the
uniform block-dominance bound holds with anomaly rate \(c_0 2^j\) (joint weight
at most \(Z_{\rm exact}\exp(-c_0 2^j r)\) for \(r\) prescribed distinct
exceptional blocks of width \(2^j\)). Fix \(d\) in such a shell with fine scale
\(b=2^k\), intermediate coarse scale \(b^2\), and outer block scale \(R=b^4\),
noting that \(dR=d b^4\ge b^2\).

\emph{Step 2 (Oriented loop permutation and cut-transfer bounds).}
In the discrete-time expansion of~\eqref{eq:crown-decomp} at \(t=1/2, K=1+d\),
the diagonal-link rate is \(K/2-t=d/2\). Removing all diagonal \(U_e\)-links
and orienting every vertical worldline upward on sublattice \(A\)
(\(\chi_x=+1\)) and downward on sublattice \(B\) (\(\chi_x=-1\)) turns the
turn-only record into a finite permutation of space-time segments whose cycles
are precisely the \(U\)-removed connected components. To bound loop-level
observables on this permutation without losing factors proportional to the
number of unaffected components, we generalize the trace by introducing real
slice-by-slice scalar fields and cutting prescribed diagonal links (\(S_i\)),
turns (\(B_i\)), and time-slice resets (\(U_i\)). On the resulting nonnegative
transfer matrix, Gaussian bounds on diagonal fields, quadratic estimates on
spatial bond differences, and compactness over bounded field coefficients yield
a simultaneous exponential-moment bound for potential-difference fields
constant on horizontal dimers in the time term, with both bond coefficients
supported on \(S_i\) and bounded in amplitude by \(a\le 1/2\), whose
logarithmic cost is at most
\[
 V+1+(6a^2+8d)\delta\sum_i\abs{S_i}+8\delta\sum_i\abs{B_i}+2\sum_i\abs{U_i}.
\]
Because every unaffected component retains both free colorings across the cut,
the trace comparison incurs no penalty proportional to the total component
count. On even width-\(B_0\) blocks of time height \(nB_0\) (\(1\le n\delta\le 2\))
with at most \(v\) active blocks and at most \(s\) label-jump faces in each
positive direction, this gives the block cost
\(3V+1+(48a^2+64d)B_0^3 v+66B_0^2 s\). Integrating a potential difference along
each oriented cycle (including both horizontal legs of every turn, and cutting
the time-zero seam to cover winding loops) converts this into an exponential
moment bound on both the signed time flux of cycles and the count of long
cycles exiting the \(3\times 3\times 3\) neighborhood of a block set (using a
translated ramp field with \(28\)-bit subset averaging, yielding exit
coefficient \(2ar/2^{28}\) at block width \(8r\)).

\emph{Step 3 (Dyadic sign coarse-graining and outer-block charge reduction).}
On the outer grid of width \(R=b^4\), form the union \(W\) of all long
connected components of outer blocks (size at least the number of outer time
layers) obtained by padding the outer alert set (dominant-component failure,
neighbor mismatch, uncaptured long loops, or an internal fine anomaly) by two
layers; any component missing a time layer carries zero net charge.
Let \(A\) be the set of coarse blocks of width \(b^2\) inside \(W\), containing
\(D\) internal fine-scale (\(b\)-block) faces across which the dominant sign
changes; write \(f(i)\) for the color of the dominant component selected on fine
block \(i\) and \(\mathrm{up}\) for the parent map from fine \(b\)-blocks to
coarse \(b^2\)-blocks. Because the two-layer buffer around alerts enforces
common colors among sibling fine blocks along the outer boundary of \(W\), we
have boundary agreement \(f=g\circ\mathrm{up}\) on fine blocks touching the
exterior of \(W\), while exterior recoloring matches loop colors to \(g\) on
coarse blocks in \(W\) adjacent to its complement. Passing through \(k\) dyadic coarsenings by selecting the same relative child among the
eight children at each stage (so each internal face enters at most twice across
the eight choices) produces a coarse sign field \(g\) with at most \(D/4^k\)
internal sign-change faces and at most \(8\cdot 2^k D\) fine-block mismatches
after lifting back to scale \(b\). Testing the three correction fields
(the fine-coarse difference, \(\mathbf 1_{\rm rim}\), and \(g\,\mathbf 1_{\rm rim}\)
on the three-layer rim around coarse sign-change faces, at weight \(1/(2b)\))
and separately the long-exit offers from one-layer neighborhoods of coarse faces
(at weight \(b/2^{30}\)) yields exponential estimates sharing the
common cost bound \(3V+1+10^{12}b^2 D\). Raising each estimate to the power
\(2^{30}/b\) (valid for \(b\ge 2^{30}\)) supplies coefficient \(d\) on the
correction fields and coefficient \(1\) on the exit-loop count at unit cost
\(10^{24}(1+V+b\abs{H})\), where \(H\) is the set of fine anomalous blocks.

Because \(b\) is even, subtracting the background sign on each fine block
leaves the staggered charge unchanged. Setting the loop target set to consist of
all cycles crossing time zero together with all cycles traversing from a coarse
interface beyond its three-layer rim reduces the maximal centered charge
\(2\beta\abs{Q_{\max}}\) to these targeted cycles plus the three bounded
correction fields. Encoding any sign configuration on \(W\) by one reference
sign per outer block and three positive-face jump bits at each fine anomaly in
\(H\) is injective, so summing over all sign configurations and anomaly sets
pays at most \(\exp(2\abs{W})\) once the fine anomaly exponent satisfies
\(8\ee^{-c_0 b/2}8^{3k}\le 1\) (reflecting the \(b^9=8^{3k}\) fine subblocks
per outer block and halved rate \(c_0 b/2\)). Applying a finite-permutation
first-passage inequality along cycles bounds the targeted loop sum by
\(108 b^3\abs{H}+4s^3\abs{X}+(8/\alpha)\sum_z F(z)\) whenever each scale-\(s\)
traversal supplies a nonnegative local passage weight \(\sum F\ge\alpha s\)
outside an intermediate exceptional set \(X\) (setting \(F(z)=B\) on eligible
microscopic passage sites below). Separating the two color assignments of
targeted loops versus target blocks and extracting a \(1/729\)-sparse,
\(1/4\)-color-separated subset of outer blocks controls both the
intermediate-scale exception set \(X_W(v)\) (satisfying
\(Z^{-1}\sum_v p(v)\ee^{xd s^3\abs{X_W(v)}}\le\ee^{C\abs W}\) for each fixed
\(W\)) and all logarithmic encoding costs of outer blocks and exit-loop menus
via \(dR\ge b^2\). Once the local passage weight \(F\) satisfies exponential
recovery with coefficient \(y>0\), choosing \(b'=\min(1,x/8,\alpha y/32)\) and
combining fine-anomaly rarity with the exponential moment bounds by H\"older's
inequality at exponent \(\theta=c_0/[2(C+c_0)]\) (where \(C\) dominates all
per-block costs) retains per-layer weight \(\ee^{2C\abs W-c_0 b\abs H/2}\) and
yields the uniform linear field radius \(a_{\rm lin}=(\theta b'/4)d\).

\emph{Step 4 (Multiscale descent to a fixed microscopic scale).}
To compare component fractions between child blocks of width \(r\) and parent
blocks of width \(2r\) without enumerating components, observe that if any
component has child-parent fraction discrepancy exceeding \(a\), flipping that
component's sign alone changes the signed block-mean difference by more than
\(a\) in at least one of the two sign states (conditional probability \(1/2\));
the chessboard bound then controls the simultaneous discrepancy across all
components at exponential rate \(a^2 r/10^{10}\), and an analogous estimate
controls instantaneous time-slice fractions within a block. Descending from
scale \(b=2^k\) to an intermediate scale \(s=2^{\ell_0}\) with geometric error
tolerances \(e(15/16)^j\) (total loss \(\le 16e\)), and then climbing bottom-up
from a fixed microscopic scale \(r_0=B=2^{\ell_*}\) via the ladder
\(Q_i=2^{16+i}\), \(r_{i+1}=Q_i^2 r_i\), \(H_0=2^{256}\),
\(H_{i+1}=Q_i H_i\)—preserving positive passage fraction
\(p_i=\half+2^{-i-1}\ge\half\) via
\(p_{i+1}Q_i^2\le(Q_i^2-27\cdot 512 Q_i)p_i\) with at most \(512 Q_i\) bad
starting subblocks per stage and component-fraction threshold
\(m-18e-e/2^i\)—and picking the level \(i\) satisfying
\(2\log_2 r_i\le k\le 4\log_2 r_i\) and \(H_i\ge 100(k+1)\) reduces all
shells \(k\ge k_*\) uniformly to verifying local passage supply and record
recovery at the single fixed microscopic width \(B\ge 64\).

\emph{Step 5 (Single-link local surgery and unique decoding).}
At the fixed width \(B\), divide each \(B\)-block in time into \(B^{17}\) bands
of \(H=GD\) slices (\(n=B^{16}H\)). A \(B\)-block is good if its first and last
bands are empty, every consecutive pair of bands has at most one record in its
extended spatial square (controlled by~\eqref{eq:crown-mgf} with tilt
\(12\log B\), whose decay \(24\log B\) beats the \(17\log B\) choice of band),
each spatial site sees a turn on its designated positive edge in each of the
four half-block windows starting at \(-D_0,0,D_0,2D_0\) (\(D_0=nB/2\)) from the
block start (forcing any traversing loop of span \(B\) to pass through some
turn slice at a site disjoint from that turn's endpoints), and every band start
has strictly more than three sites belonging to the dominant component (since
the instantaneous-fraction error \(\le e\) across the \(B^{17}\) band starts
keeps the fraction at least \(m-20e\ge e>3/B^2\)). Thus every good traversal
yields a turn \(e\) in an isolated band accompanied by a passing loop strand
and a dominant-component strand at distinct sites.

Color the \(B\)-block grid with \(730\) colors so distinct blocks of the same
color have disjoint \(3\times 3\times 3\) neighborhoods, fix one color class
and one band index, and divide the adjacent empty band into \(G\) subwindows of
\(D\) slices each. For any adjacent turns \(e,f\) sharing one endpoint, the
three-turn sequence \(e,f,e\) has the exact same admissible boundary color
pairs as the single turn \(e\) while transporting the color of the unshared
endpoint of \(f\) across \(e\). Applying this local braid relation iteratively
shortens any path between the two target strands two steps at a time. Inside
the padded \((B+8)\times(B+8)\) square (whose boundary avoids the two protected
turn endpoints along at least one of the left, right, or lower rays), the two
strands are joined along a path of length at most \(k_0=6(B+7)\) using at most
\(G-1=3+(k_0+1)(2(k_0+1)+2)\) inserted turns together with \emph{exactly one}
inserted diagonal \(U\)-link tying the targeted loop strand to the
dominant-component strand. Placing each inserted record into a vacant slice of
its assigned \(D\)-slice subwindow (at least half the slices are vacant outside
a rare global-count event) and summing over choices yields an insertion weight
gain per active block of at least \(d(8B^{16}G)^{-G}\), strictly linear in \(d\)
because only one diagonal link of rate \(d/2\) is inserted.

Because the inserted sequence preserves all admissible turn-only boundary
colorings on both ends of the two-band patch (after suppressing diagonal
links), avoids time zero and all original link endpoints, and alters at most a
\(2/B^{17}\) fraction of space-time points per \(B\)-block (hence less than
\(e\) on every fine subblock), we can uniquely decode the surgery from the
modified record and the set of targeted loops: an edge link is an inserted link
if and only if it touches a targeted loop of the chosen color class and, in the
graph obtained by deleting links touching those targeted loops, at least one
endpoint's component has fraction exceeding \(2e\) in some eligible fine
subblock of the opposite color (original links touching a targeted loop connect
two endpoints of the same original full component, whereas all non-dominant
components have fraction at most \(e\), plus at most \(e\) from modified
points). Erasing the uniquely identified inserted bands restores both the
original record and the active block set injectively. Letting \(N_{cw}\) count
eligible block-band pairs in color class \(c\in[730]\) and band index
\(w\in[B^{17}]\), we have \(\sum_z F(z)\le 2B^3\sum_{c,w}N_{cw}\); for each
fixed class \((c,w)\) and \(\eta=(8B^{16}G)^{-G}\), summing simultaneous
surgeries over all subsets \(A\subseteq[N_{cw}]\) yields
\(\sum_A(\eta d)^{\abs A}=(1+\eta d)^{N_{cw}}\ge\exp(\eta d N_{cw}/2)\).
Averaging over all \(730 B^{17}\) classes \((c,w)\) retains the uniform positive
recovery coefficient \(y=\eta/(4\cdot 730 B^{20})>0\) independent of \(d\),
closing the H\"older absorption of Step~3 with universal linear slope \(c>0\).

\emph{Step 6 (Limit order and two-sided closure).}
Fix \(0<d<\varepsilon\) (where \(\varepsilon\in(0,1]\) covers all shells
\(k\ge k_*\)) and let \(b=2^k\) be its shell width. For every sufficiently
large \(L\) with \(2b^4\mid(L+3)\) and arbitrarily large integer multiples
\(T\) of \(2b^4\), take time discretizations of \(Tn\) steps with exact step
size \(\delta=1/n\) along the admissible multiples of \(n\). Removing the mesh
\(n\to\infty\) at fixed \(L,T\) transfers the linear charge-moment bound to
the exact grand-canonical trace, and sending \(T\to\infty\) at that fixed box
yields \(\Gap_L(cd)\) at \((1/2,1+d)\) via Proposition~\ref{res:cost}. Since
infinitely many \(L\) satisfy \(2b^4\mid(L+3)\), passing to \(L\to\infty\) via
the unrestricted pressure limit of Theorem~\ref{res:bulk} yields
\(\hc(1/2,1+d)\ge cd\). Restoring the exchange unit \(J=2t\) by positive
homogeneity gives \(cd\le\hc(t,K)/J\) for all \(t>0\) and
\(1<\Delta<1+\varepsilon\), completing~\eqref{eq:width}.
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
The constants \(c\) and \(\varepsilon\) are uniform in the hopping unit \(t\),
and~\eqref{eq:width} supplies neither an exact critical exponent nor a leading
asymptotic coefficient.

\section{Strong repulsion and the physical lower edge}\label{sec:edge}
In the opposite limit of strong nearest-neighbor repulsion \(K/t\to\infty\),
the half-filling plateau expands to cover nearly the entire interval
\((0,4K)\), and its lower edge \(\muc=2K-\hc\) converges in units of \(t\) to a
hard-square variational constant \(\csq\) governed by independent-set states
with no adjacent occupied sites. We first establish an explicit all-even-box
charge gap and thermal convergence bound for \(K\ge 128t\) via domain-wall
decoupling, then prove uniform convergence \(\muc/t\to\csq\) through weighted
wall contraction, and finally pin \(\csq\) strictly inside
\((1.273432,1.4241659)\) above the one-dimensional stripe limit \(4/\pi\)
(Figure~\ref{fig:plateau-edge}).

\begin{theorem}[All even boxes at strong repulsion]\label{res:strong}
If \(t>0,\ K\ge128t\), then
\[
 \hc\ge2K-128t,\qquad \muc\le128t,\qquad
 \Gap_L(2K-128t)\quad\text{for every even }\ell .
\]
For every \(\beta>0\),
\[
   \beta[P_\beta(2K)-P(2K)]\le2\exp[-\beta(K/2-32t)] .
\]
For \(|h|<\hc\) put \(r=\hc-|h|\). Every \(\rho'\in\partial P_\beta(2K+h)\)
at every \(\beta>0\) satisfies
\[
      \beta r|\rho'-1/2|\le4\exp[-\beta r(K/2-32t)/(2\hc)] .
\]
\end{theorem}
\begin{proof}
Fix \(t>0,\ K\ge 128t\), and set \(h_{\rm w}=K/2\ge 64t\) so
\(a=t/h_{\rm w}\le 1/64\).

To each occupation \(\sigma\in\Sigma_{\Lambda_L}\) attach its domain-wall set
\(W(\sigma)=\{e=(i,j)\in E_L:\sigma_i=\sigma_j\}\). Summing
\(\sigma_i+\sigma_j-1\) over all \(2V\) undirected edges gives the
isoperimetric charge-to-wall bound
\begin{equation}\label{eq:wall-iso}
 4\abs{N_{\rm part}(\sigma)-V/2}\le\#W(\sigma),
\end{equation}
and the shifted centered Hamiltonian reads
\(H_c=H_L(t,K,2K)+KV\Id=\mathrm{diag}(h_{\rm w}\#W(\sigma))-t\sum_{e\in E_L}R_e\),
where swapping across \(e\notin W(\sigma)\) toggles wall membership on the
six-edge boundary \(D(e)=\{f:\#(V(f)\cap V(e))=1\}\) (writing \(V(e)\) for the
two endpoints of \(e\)). Put \(N(e)=\{e\}\cup D(e)\); every edge belongs to
at most \(8\) neighborhoods \(N(f)\), the lattice symmetry group
\(\mathrm{Aut}(E_L,D)\) acts transitively on \(E_L\), \(W\) is at most
\(2\)-to-\(1\), and for even \(\ell\) the checkerboard configuration has
\(W(\sigma_{\rm cb})=\varnothing\). On the enlarged wall space
\(\C^{\mathcal P(E_L)}\) with \(\ell^\infty\to\ell^\infty\) norm, define
wall-creation \((C_F)_{AB}=\mathbf 1_{A\cap F=\varnothing,A\cup F=B}\),
wall-flip \((F_e)_{AB}=\mathbf 1_{e\notin A,A\triangle D(e)=B}\),
wall-number \(N_{\rm w}=\mathrm{diag}(\#A)\), and
\(H_{\rm wall}=h_{\rm w}N_{\rm w}-t\sum_e F_e\); then
\(\Phi_{\sigma F}=\mathbf 1_{W(\sigma)=F}\) intertwines
\(H_c\Phi=\Phi H_{\rm wall}\).
For \(v\in\C^{\mathcal P(E_L)}\), define the wall-creation generator and its
local restriction by
\[
 S(v)=\sum_{F\ne\varnothing}\frac{v_F}{\#F}C_F,\qquad
 S_e(v)=\sum_{F\cap N(e)\ne\varnothing}\frac{v_F}{\#F}C_F.
\]
Because distant \(C_F\) commute with \(F_e\), the conjugated flip localizes to
\(M_e(v)=\ee^{S_e(v)}F_e\ee^{-S_e(v)}\). Define the vacuum-decoupling map on
the \(\mathrm{Aut}(E_L,D)\)-invariant ball
\(\mathcal B=\{\mathrm{Aut}\text{-invariant }v:\norm v_1\le\#E_L/32\}\) by
\[
 (\mathcal T_a v)_F=a\sum_{e\in E_L}\big(M_e(v)\big)_{\varnothing F}.
\]
Each \(F\ne\varnothing\) meets at most \(8\#F\) neighborhoods \(N(e)\), so
transitivity gives \(\norm{S_e(v)}\le(8/\#E_L)\norm v_1\le 1/4\) on
\(\mathcal B\), yielding \(\norm{M_e(v)}\le 16/9\le 2\) and
\(\norm{M_e(u)-M_e(v)}\le 4\norm{S_e(u-v)}\). For \(a\le 1/64\),
\(\norm{\mathcal T_a v}_1\le 2a\#E_L\le\#E_L/32\) and
\(\norm{\mathcal T_a u-\mathcal T_a v}_1\le 32a\norm{u-v}_1\le\half\norm{u-v}_1\),
so Banach's fixed-point theorem yields a unique fixed point \(v\in\mathcal B\).

Because \([S(v),N_{\rm w}]=\sum_{F\ne\varnothing}v_F C_F\) commutes with
\(S(v)\), the Campbell--Hausdorff expansion terminates at first order:
\[
 \widetilde H=\ee^{S(v)}H_{\rm wall}\ee^{-S(v)}
 =h_{\rm w}N_{\rm w}+h_{\rm w}\sum_{F\ne\varnothing}v_F C_F
  -t\sum_{e\in E_L}M_e(v).
\]
By the fixed-point equation, row \(\varnothing\) of \(\widetilde H\) has zero
off-diagonal entries and diagonal entry \(E_{\rm vac}=-h_{\rm w}v_\varnothing\).
Set \(R=\widetilde H-h_{\rm w}N_{\rm w}-E_{\rm vac}\Id\), so
\(R_{\varnothing G}=0\). Since \(C_F\) fails to commute with at most
\(8\#F\) terms \(M_e(v)\), reading row \(\varnothing\) of \([C_F,R]\) gives
the wall-proportional row-sum bound
\(\sum_G\abs{R_{FG}}\le\norm{[C_F,R]}\le 32t\#F\). Hence for
\(b\ge h_{\rm w}\#E_L\), \(T_b=(b+E_{\rm vac})\Id-\widetilde H\) has row sums
at most \(b-(h_{\rm w}-32t)\#F\). Because \(\ee^{-S(v)}\) is upper triangular
in \(\#F\), any left eigenvector \(x^\top H_{\rm wall}=z x^\top\) supported on
\(\#F\ge m\) maps to \(y^\top=x^\top\ee^{-S(v)}\) supported on \(\#F\ge m\), so
the \(\ell^1\) row-sum bound gives \(\re z\ge\re E_{\rm vac}+(h_{\rm w}-32t)m\).
On any even torus \(\Lambda_L\), the vacuum vector
\(\varphi=\Phi(\ee^{S(v)})_{\varnothing,\cdot}\) satisfies
\(H_c\varphi=E_{\rm vac}\varphi\) and \(\varphi(\sigma_{\rm cb})=1\), so
\(E_{\rm vac}\ge(-P_L(2K)+K)V\). Testing any sector ground vector
\(\psi\in\Gr_L(t,K,2K+h')\cap\mathcal H_{L,n}\) via \(x^\top=\abs\psi^\top\Phi\)
(supported on \(\#F\ge 4\abs{n-V/2}\) by~\eqref{eq:wall-iso}) gives
\(E_{\rm vac}+(2K-128t)\abs{n-V/2}\le(-P_L(2K+h')+K)V+h'n\). Setting \(h'=0\)
fixes \(E_{\rm vac}=(-P_L(2K)+K)V\), and taking \(\abs{h'}\le 2K-128t\) yields
\(P_L(2K+h')\le P_L(2K)+h'/2\), proving \(\Gap_L(2K-128t)\) for every even
\(\ell\) (Proposition~\ref{res:cost}), hence \(\hc\ge 2K-128t\) and
\(\muc\le 128t\).

Finally, on an even torus, set \(b=h_{\rm w}\#E_L+\abs{E_{\rm vac}}+1\) and
\(q=b+E_{\rm vac}\); nonnegativity of \(A_{\rm phys}=q\Id-H_c\) and
\(A_{\rm enl}=q\Id-H_{\rm wall}\) together with \(W\) being at most \(2\)-to-\(1\)
and similarity of \(A_{\rm enl}\) to \(T_b\) yields
\(\Tr(A_{\rm phys}^n)\le 2\Tr(T_b^n)\). Writing \(\abs{(T_b)_{FG}}=d_F P_{FG}\)
with \(d_F=b-(h_{\rm w}-32t)\#F>0\) and \(P\) substochastic, expanding closed
\(n\)-step walks by AM--GM gives \(\abs{\Tr(T_b^n)}\le\sum_F d_F^n\). Summing
\(\beta^n/n!\) and canceling \(\ee^{\beta b}\) yields
\(\ee^{-\beta VP_L(2K)}Z_{\beta,L}(2K)\le 2(1+\ee^{-\beta(K/2-32t)})^{2V}\);
taking \(V^{-1}\log(\cdot)\) and letting even \(\ell\to\infty\) proves
\(\beta[P_\beta(2K)-P(2K)]\le 2\exp[-\beta(K/2-32t)]\). Moreover,
\(H_L(s\mu+(1-s)\nu)\ge sH_L(\mu)-(1-s)VP_L(\nu)\Id\) implies by
Peierls--Bogoliubov and \(L\to\infty\) that
\(P_\beta(s\mu+(1-s)\nu)\le sP_{\beta s}(\mu)+(1-s)P(\nu)\) for
\(s\in(0,1]\). For \(\abs h<\hc\) and \(r=\hc-\abs h>0\), set \(a=r/2\),
\(s=r/(2\hc)\), \(d=\pm a\), \(\mu=2K\), and \(\nu=2K+(h+d)/(1-s)\) (where
\(\abs{\nu-2K}\le\hc\) so \(P(\nu)=P(2K)+(h+d)/[2(1-s)]\)). Then
\(\beta[P_\beta(2K+h+d)-P(2K)-(h+d)/2]\le\beta s[P_{\beta s}(2K)-P(2K)]\le 2\exp[-\beta s(K/2-32t)]\).
Subtracting \(P_\beta(2K+h)\ge P(2K)+h/2\) from the supporting line at
\(\rho'\in\partial P_\beta(2K+h)\) and choosing the sign of \(d=\pm r/2\) gives
\(\beta r\abs{\rho'-1/2}\le 4\exp[-\beta r(K/2-32t)/(2\hc)]\).
\end{proof}

\subsection{Independent occupations}
Let \(\HS\) consist of \(\omega\in\TI\) with
\(\re\omega(n_x n_{x+e_a})=0\) for every \(x,a\).
For these states put
\[
 d_{\rm h}=\half-\rho,\qquad \kappa=2\sum_a\re C_\omega(0,e_a),\qquad
 \csq=\sup_{\omega\in\HS,\ d_{\rm h}>0}\kappa/d_{\rm h}.
\]
Write \(P_{\square}(t,\mu)=\sup_{\omega\in\HS}(t\kappa+\mu\rho)\).

\begin{proposition}[Fixed field and lower comparison]\label{res:hard}
Some \(\omega\in\HS\) has \(\rho=1/2,\ \kappa=0,\ \bz=1/4\).
For every \(\omega\in\HS\), \(d_{\rm h}\ge0\) and
\(\kappa\le\csq d_{\rm h}\). Moreover \(0\le\csq\le8/3\).
For fixed \(t>0,\ \mu\in\R\), the constrained supremum is attained and
\[
 \begin{aligned}
 P_\square(t,\mu)&\le P(t,K,\mu)\quad(K\in\R),&
 P(t,K,\mu)&\downarrow P_\square(t,\mu)\quad(K\to\infty),\\
 P_\square(t,\mu)&=\mu/2\ \Longleftrightarrow\ t\csq\le\mu .
 \end{aligned}
\]
Here the full pressure is nonincreasing in \(K\).
For fixed \(t>0\), \(P(t,K,2K)-K\to0\) as \(K\to\infty\).
For arbitrary real \(t,K\) and \(\omega\in\HS\),
\[
  P(t,K,\muc)=P(t,K,2K)-K+\muc/2,\qquad
  t\kappa\le\muc d_{\rm h}+P(t,K,2K)-K.
\]
For every \(r<\csq\) there exists \(N\in\R\) such that
\(\muc/t>r\) for all \(t>0,\ K/t\ge N\).
\end{proposition}
\begin{proof}
Averaging the two checkerboard states gives \(\omega_{\rm cb}\in\HS\) with
\(\rho=1/2\), \(\kappa=0\), and \(\bz=1/4\), whence
\(P_\square(t,\mu),P(t,K,\mu)\ge\mu/2\). On any \(\omega\in\HS\),
\(0\le\re\omega((1-n_0)(1-n_{e_x}))=1-2\rho(\omega)\) gives \(d_{\rm h}\ge 0\).
On the five-site star \(\{0,\pm e_x,\pm e_y\}\), call a direction \(d\)
\emph{active} if \(\sigma_0=0\), \(\sigma_d=1\), and \(\sigma_{d'}=0\) for all
\(d'\ne d\), and \emph{free} if \(\sigma_0=\sigma_d=0\). Pointwise,
\(3\sum_d\mathbf 1_{\text{active}(d)}\le\sum_d\mathbf 1_{\text{free}(d)}\);
taking expectations (each free bond has probability \(2d_{\rm h}\)) gives
\(3\sum_d\mathbb P_\omega(\text{active}(d))\le 8d_{\rm h}\). Every legal
hard-square swap along \((0,e_a)\) requires an active endpoint, so
Cauchy--Schwarz gives
\(2\re C_\omega(0,e_a)\le\mathbb P_\omega(\text{active}(+e_a))+\mathbb P_\omega(\text{active}(-e_a))\),
hence \(\kappa\le\frac83 d_{\rm h}\). Thus \(\kappa\le\csq d_{\rm h}\) holds
for all \(\omega\in\HS\) (including \(d_{\rm h}=0\)) and \(0\le\csq\le 8/3\).

Because \(\HS\) is compact, \(P_\square(t,\mu)\) is attained, satisfies
\(P_\square(t,\mu)\le P(t,K,\mu)\) (nonincreasing in \(K\) since \(\Pi\ge 0\)),
and rewriting \(t\kappa+\mu\rho-\mu/2=t\kappa-\mu d_{\rm h}\) gives
\(P_\square(t,\mu)=\mu/2\iff t\csq\le\mu\). By the standard compact penalty
limit for \(\max_{\TI}(f-Kc)\) (\(c\ge 0\)) as \(K\to\infty\): taking
\((f,c)=(t\kappa+\mu\rho,\Pi)\) gives \(P(t,K,\mu)\downarrow P_\square(t,\mu)\),
while taking \((f,c)=(t\kappa,\Pi+1-2\rho)\) (where \(c\ge 0\) and
\(c(\omega)=0\implies\omega\in\HS,d_{\rm h}=0\implies t\kappa\le 0\)) gives
\(P(t,K,2K)-K\to 0\).

Evaluating~\eqref{eq:plateau} at \(h=-\hc\) gives
\(P(t,K,\muc)=P(t,K,2K)-K+\muc/2\), and testing \(\omega\in\HS\) in
\(t\kappa+\muc\rho\le P(t,K,\muc)\) yields
\(t\kappa\le\muc d_{\rm h}+P(t,K,2K)-K\). For any \(r<\csq\), picking
\(\omega\in\HS\) with \(d_{\rm h}>0\) and \(\kappa>rd_{\rm h}\) and using
\((P(t,K,2K)-K)/t=P(1,K/t,2K/t)-K/t\to 0\) gives \(N\in\R\) such that
\(\muc/t>r\) for all \(t>0,\ K/t\ge N\).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.94cm,y=1cm,>=Stealth,
  every node/.style={font=\footnotesize},line cap=round]
\node[anchor=west,font=\footnotesize\bfseries] at (-0.12,4.45) {(a) Near-isotropic corridor (\(1<\Delta\le 2\))};
\begin{scope}[shift={(0.48,0.55)}]
  \def\xscale{4.25}
  \def\yscale{0.075}
  \fill[axisink!10]
    (0,0) -- plot[domain=0:0.56,samples=40] ({\xscale*\x},{\yscale*39*sqrt(\x)})
    -- ({\xscale*0.56},{\yscale*12.5*0.56}) -- cycle;
  \draw[subgray!80,->,line width=.6pt] (0,0) -- (4.72,0) node[right=2pt,font=\scriptsize] {\(d=\Delta-1\)};
  \draw[subgray!80,->,line width=.6pt] (0,0) -- (0,3.42);
  \node[right=2pt,font=\scriptsize] at (0.04,3.34) {\(\hc/J\)};
  \draw[axisink,line width=1.35pt]
    plot[domain=0:1,samples=70] ({\xscale*\x},{\yscale*39*sqrt(\x)});
  \draw[linknavy,dashed,line width=1.05pt] (0,0) -- ({\xscale*0.56},{\yscale*12.5*0.56});
  \draw[subgray!65,densely dotted,line width=.7pt]
    ({\xscale*0.56},0) -- ({\xscale*0.56},{\yscale*39*sqrt(0.56)});
  \draw[subgray!70] ({\xscale*0.56},0) -- ({\xscale*0.56},-0.09);
  \node[below=2pt,font=\scriptsize] at ({\xscale*0.56},-0.05) {\(\varepsilon\)};
  \draw[subgray!70] (\xscale,0) -- (\xscale,-0.09);
  \node[below=2pt,font=\scriptsize] at (\xscale,-0.05) {\(1\)};
  \node[below left=2pt,font=\scriptsize] at (0,0) {\(0\)};
  \draw[subgray!70] (0,{\yscale*39}) -- (-0.09,{\yscale*39});
  \node[left=2pt,font=\scriptsize] at (-0.05,{\yscale*39}) {\(39\)};
  \node[text=axisink,anchor=west,font=\scriptsize] at (0.28,2.92) {upper envelope \(39\sqrt{d}\)};
  \draw[axisink,->,line width=.5pt] (2.05,2.75) -- (2.38,2.24);
  \node[text=axisink,align=center,font=\scriptsize] at (1.58,1.02) {proved\\[-1pt]corridor};
  \node[text=linknavy,anchor=west,font=\scriptsize,align=left] at (2.78,0.92)
    {schematic linear\\[-1pt]lower cone \(cd\)\\[-1pt]\textcolor{subgray}{(existential \(c,\varepsilon>0\))}};
  \draw[linknavy,->,line width=.55pt] (2.74,0.78) -- (2.00,0.44);
\end{scope}

\draw[subgray!25,thin] (6.85,-0.12) -- (6.85,4.58);

\node[anchor=west,font=\footnotesize\bfseries] at (7.15,4.45) {(b) Strong-repulsion lower edge \(\muc/t\to\csq\)};

\begin{scope}[shift={(7.40,0.52)}]
  \fill[linknavy!9] (0.45,1.25) rectangle (4.05,2.72);
  \draw[subgray!85,densely dotted,line width=.8pt] (0.28,0.66) -- (4.05,0.66);
  \draw[planeink,line width=1.25pt] (0.28,1.25) -- (4.05,1.25);
  \draw[axisink,dashed,line width=.85pt] (0.28,2.48) -- (4.05,2.48);
  \draw[axisink,line width=1.25pt] (0.28,2.72) -- (4.05,2.72);
  \draw[subgray!80,->,line width=.6pt] (0.45,0.18) -- (0.45,3.42);
  \node[right=2pt,font=\scriptsize] at (0.48,3.34) {\(\muc/t,\,\csq\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.56,0.41) {\(4/\pi\approx 1.27324\) (1D stripe)};
  \node[anchor=west,font=\scriptsize,text=planeink] at (0.56,1.01) {\(1.273432\) (height-9 weld)};
  \node[anchor=west,font=\scriptsize,text=linknavy,align=left] at (0.64,1.88)
    {\(\csq\in(1.273432,1.4241659)\)\\[-1pt]eventual \(\muc/t\) (\(K/t\ge N\))};
  \node[anchor=west,font=\scriptsize,text=axisink] at (0.56,2.93) {\(1.4241659\) (above \(Q\))};
  \node[anchor=west,font=\scriptsize,text=subgray] at (0.56,-0.02) {(schematic near \(4/\pi\))};
\end{scope}

\begin{scope}[shift={(12.95,0.95)},scale=0.68]
  \foreach \i in {0,1,2,3}{
    \draw[subgray!55,thin] (\i,0) -- (\i,3);
    \draw[subgray!55,thin] (0,\i) -- (3,\i);
  }
  \draw[planeink,densely dashed,line width=.9pt] (-0.32,1) -- (3.32,1);
  \foreach \i in {0,1,2,3}{
    \foreach \j in {0,1,2,3}{
      \draw[subgray!65,fill=white,line width=.5pt] (\i,\j) circle (2.2pt);
    }
  }
  \foreach \p in {(0,0),(2,0),(1,1),(3,2),(0,3),(2,3)}{
    \fill[linknavy] \p circle (3.6pt);
  }
  \draw[planeink,densely dashed,line width=.8pt] (1,2) circle (4.3pt);
  \draw[planeink,->,line width=1.05pt] (1.14,1.16) to[out=35,in=-35] (1.14,1.84);
  \node[text=planeink,font=\scriptsize,below] at (1.5,-0.28) {shared row};
  \node[text=planeink,font=\scriptsize,above] at (1.5,3.22) {inward move in \(\HS\)};
\end{scope}
\end{tikzpicture}
\caption{Strictly proved plateau and strong-repulsion envelopes.
(a)~Near isotropy (\(0<d=\Delta-1<\varepsilon\)), the normalized plateau
half-width \(\hc/J\) lies inside the corridor \(cd\le\hc/J\le 39\sqrt d\)
(Theorem~\ref{res:linear}); the upper curve \(39\sqrt d\) holds explicitly on
\((0,1]\), whereas the dashed lower cone \(cd\) is schematic for the
existential constants \(c,\varepsilon>0\), and no critical exponent is claimed.
(b)~As \(K/t\to\infty\), \(\muc/t\) converges uniformly to the hard-square
variational constant \(\csq\), pinned strictly inside \((1.273432,1.4241659)\)
above the one-dimensional stripe limit \(4/\pi\) (Theorems~\ref{res:moving}
and~\ref{res:strict}). The inset sketches an independent-set configuration in
\(\HS\) (no adjacent occupied sites) with a dashed shared reflection row and an
allowed hard-square move.}
\label{fig:plateau-edge}
\end{figure}

\begin{theorem}[Moving edge and sharp charge comparison]\label{res:moving}
For every \(q>\csq\) there exist \(N\in\R,\ M_0\in\Nat\) such that
for all \(t>0,\ K/t\ge N\),
\[
 0<2K-qt\le\hc,\qquad
 \Gap_L(2K-qt)\quad(L\ge M_0,\ \ell\text{ even}).
\]
For every \(\varepsilon>0\) there exists \(N\in\R\) such that
for all \(t>0,\ K/t\ge N\),
\[
                     |\muc/t-\csq|<\varepsilon .
\]
In particular, for each fixed \(t>0\), \(\muc/t\to\csq\) as \(K\to\infty\).
\end{theorem}
\begin{proof}
Fix \(q>\csq\) and choose \(r\in(\csq,q)\).

\emph{Step 1 (Finite-torus hard-square bound via frozen rims).}
Call \(\sigma\in\Sigma_{\Lambda_L}\) \emph{clean} if \(\sigma_i\sigma_j=0\) on
every edge. For a nonnegative clean wave \(v\), set
\(T(v)=\sum_e f_e(v)=\sum_{\sigma,e\notin W(\sigma)}v(\sigma)v(\sigma\circ\tau_e)\)
and \(\mathcal W(v)=\sum_\sigma\#W(\sigma)v(\sigma)^2=4\sum_\sigma(V/2-N_{\rm part}(\sigma))v(\sigma)^2\)
(equaling \(4V d_{\rm h}\) after normalization).
If \(v\) is frozen on the boundary rim \(\Gamma=\{x:x_1=0\text{ or }x_2=0\}\),
independent \(\ell\times\ell\) tiling yields a state \(\omega\in\HS\) with zero
seam flow, giving \(T(v)\le(\csq/4)\mathcal W(v)\). Conditioning an arbitrary
clean wave \(v\) on its rim configuration yields
\(\sum_{e\cap\Gamma=\varnothing}f_e(v)\le(\csq/4)\mathcal W(v)\). Summing over
all \(\ell\) diagonal translates \(v\circ\tau_{(i,i)}\) (each edge meets
\(\Gamma\) for at most \(4\) shifts) gives
\((\ell-4)T(v)\le\ell(\csq/4)\mathcal W(v)\). Picking
\(M_0=\max(2,\lceil 4r/(r-\csq)\rceil)\) yields
\(T(v)\le(r/4)\mathcal W(v)\) for every clean wave on \(\Lambda_L\) whenever
\(L\ge M_0\).

\emph{Step 2 (Weighted wall contraction and clean strand decomposition).}
For small \(a\in(0,1]\), define the symmetric routing weight
\(\phi_a(e,f)=(1+a\operatorname{dist}_\infty(e_1,f_1))^4\), and let
\(w(F)\ge 1\) be the minimum product of step weights over closed walks visiting
\(F\subseteq E_L\). Then \(w\) is invariant under translations and axis
interchange, monotone, submultiplicative on overlapping sets, obeys
\(w(N(e))\le(1+2a)^{64}=p(a)\to 1\) as \(a\downarrow 0\), and has summable
insertion tail \(\sum_e w(A)/w(A\cup\{e\})\le B(a)\#A\) for \(A\ne\varnothing\), with
\(B(a)=\sum_{n=0}^\infty 128/[a^4(n+1)^2]<\infty\). Choose \(a\) so that
\(p=p(a)\le 2\) and \(pr<q\).

For \(h_{\rm w}=K/2\ge 128t\), conjugating by anchored weights shows that the
fixed point \(v\) of Theorem~\ref{res:strong} has weighted neighborhood load at
most \(32t/h_{\rm w}\le 1/4\). Defining the vacuum-subtraction map
\(\mathcal P M=M-\sum_A M_{\varnothing A}C_A\), we split \(R\) into first-order
\(F_e^{(0)}=\mathcal P F_e=F_e-C_{D(e)}\) and higher-order
\(R_e(v)=\mathcal P(M_e(v)-F_e)\); the weighted norm of \(R_e(v)\) is \(O(t/h_{\rm w})\), so
any weighted amplitude \(u_F=\abs{x_F}w(F)\) of a left eigenvector
\(x^\top\widetilde H=zx^\top\) (\(x_\varnothing=0\)) satisfies
\[
 \Big(h_{\rm w}-t\,C_{\rm rem}(B)\frac{t}{h_{\rm w}}\Big)\mathcal N(u)
 +(\re E_{\rm vac}-\re z)\norm u_2^2\le t\,\mathcal Q_0(u),
\]
where \(\mathcal N(u)=\sum_F\#F\,u_F^2\), \(C_{\rm rem}(B)=384(16+2B)\), and
\[
 \mathcal Q_0(u)
 =\sum_{e,F,G}\abs{(F_e^{(0)})_{FG}}\frac{w(G)}{w(F)}u_F u_G.
\]
Let \(\ell\) be even and \(\psi\in\Gr_L(t,K,2K-h')\cap\mathcal H_{L,n}\) with
\(n<V/2\) and \(m=4(V/2-n)>0\). Every \(F\) in the support of
\(x^\top=\abs\psi^\top\Phi\ee^{-S(v)}\) contains \(W(\sigma)\) for some
\(\sigma\) with \(4(V/2-N_{\rm part}(\sigma))=m\); emptying both endpoints of
each doubly occupied bond produces a clean \(\tilde\sigma\) with
\(\#(W(\tilde\sigma)\triangle F)\le 4(\#F-m)\). Choosing a clean repair
\(\hat\sigma(F)\) minimizing \((\#\Delta,\operatorname{index}(\Delta))\)
lexicographically (for a fixed enumeration of defect sets) with defect
\(\Delta(F)=W(\hat\sigma(F))\triangle F\) gives
\(\mathcal D(u)=\sum_F\#\Delta(F)u_F^2\le 4(\mathcal N(u)-m\norm u_2^2)\).
When \(\Delta\cap N(e)=\varnothing\) at both endpoints, \(F_e^{(0)}\) maps
\(\hat\sigma(F)\) cleanly to \(\hat\sigma(G)\) with unchanged defect and
weight ratio at most \(p\); partitioning by \(\Delta(F)\) applies Step~1 to all
clean transitions, while bounding faulty transitions by Young's inequality
(\(s>0\)) yields
\[
 \mathcal Q_0(u)
 \le\Big(\frac{pr}{4}+s(48+6B)\Big)\mathcal N(u)
   +\Big(\frac{pr}{4}+96s^{-1}\Big)\mathcal D(u).
\]
Choosing \(s=(q-pr)/[8(48+6B)]\) makes the \(\mathcal N(u)\) coefficient
strictly below \(q/4\); for \(K/t\ge N\) sufficiently large, the excess
\(\mathcal N(u)-m\norm u_2^2\) drops out with nonnegative weight, leaving
\(\re z\ge E_{\rm vac}+(2K-qt)(V/2-n)\). Combining with \(n\ge V/2\)
(Theorem~\ref{res:strong}) and particle--hole reflection establishes
\(\Gap_L(2K-qt)\) for all even \(\ell\) (\(L\ge M_0\)), hence
\(0<2K-qt\le\hc\). Pairing with Proposition~\ref{res:hard} at
\(r=\csq-\varepsilon\) and \(q=\csq+\varepsilon/2\) yields
\(\abs{\muc/t-\csq}<\varepsilon\) for all \(K/t\ge N\).
\end{proof}
\par\smallskip\noindent\emph{Remark.}\enspace
Because the edge \(\muc\) is defined from the thermodynamic pressure at each
fixed coupling, convergence of \(P(t,K,\mu)\) at fixed \(\mu\) alone does not
justify evaluating the limit along the moving edge.

The reference value \(4/\pi\) comes from the stripe calculation of
Henley and Zhang~\cite{hz}. A single fluctuating domain wall maps to
a spin-\(1/2\) XX chain. Its energy per unit length is \(-2t/\pi\),
and it removes half a particle per unit length from the checkerboard.
The kinetic gain per missing particle is therefore \(4t/\pi\).
For hard-core bosons, Zhang and Henley~\cite{zh} fitted finite-cluster
energies and found a larger slope for the line joining the liquid and
checkerboard phases. The supremum defining \(\csq\) ranges over all
translation-invariant hard-square states with \(d_{\rm h}>0\).
The strict inequality below
uses a strip trial state and makes no assumption about phase separation.

\begin{theorem}[The stripe trial and the strict interval]\label{res:strict}
For every integer \(m\ge1\) there is \(\omega\in\HS\) with \(d_{\rm h}>0\)
and
\[
        d_{\rm h}\sum_{j=1}^m 2\cos\frac{j\pi}{2m+1}\le m\kappa .
\]
Thus \(4/\pi\le\csq\), and for every \(r<4/\pi\) there exists \(N\in\R\)
with \(r<\muc/t\) for all \(t>0,\ K/t\ge N\).
With \(Q=22786652879901/16000000000000\), every \(\omega\in\HS\)
satisfies \(\kappa\le Q d_{\rm h}\), and
\begin{equation}\label{eq:strict}
             4/\pi<1.273432<\csq\le Q<1.4241659 .
\end{equation}
Some \(N\in\R\) gives \(1.273432<\muc/t<1.4241659\)
for every \(t>0,\ K/t\ge N\).
\end{theorem}
\begin{proof}
We establish the \(4/\pi\) stripe-bridge lower bound, the Schur-debit ceiling
\(Q\), and the height-nine reflected-strip lower bound in turn.

To prove \(4/\pi\le\csq\), fix \(m\ge 1\) on a \((4m+3)\times 2m\) tile. A
\emph{bridge} \(1\le p_1<\cdots<p_m\le 2m\) prescribes defect positions
\(s_p(y)=2m-y+2\#\{i:p_i\le y\}\) (\(s_p(0)=s_p(2m)=2m\),
\(s_p(y+1)-s_p(y)=\pm 1\)); filling each row \(y\) with alternating bits on
both sides of an empty pair at \((s_p(y),s_p(y)+1)\) creates a hard-square tile
configuration compatible across all periodic seams, with total defect \(m\) per
tile. Assigning the normalized Slater determinant amplitude
\(u(p)=c\abs{\det(\sin(p_i\theta_j))}\) (\(\theta_j=j\pi/(2m+1)\), nonzero by
Vandermonde distinctness of \(2\cos\theta_j\)), each unit step
\(p_i\mapsto p_i\pm 1\) matches a single horizontal hop on one row, giving
horizontal hopping sum at least \(\sum_{j=1}^m 2\cos\theta_j\). Tiling \(\Z^2\)
independently and averaging over translations produces \(\omega\in\HS\) with
\(d_{\rm h}>0\) and \(d_{\rm h}\sum_{j=1}^m 2\cos\theta_j\le m\kappa\), so
\(\sum_{j=1}^m 2\cos\theta_j\le m\csq\). With \(\delta_m=\pi/[2(2m+1)]\),
telescoping \((1+\sum_{j=1}^m 2\cos\theta_j)\sin\delta_m=\sin(\pi/2)=1\) and
using \(\sin\delta_m\le\delta_m\) yields \(4m+2\le(\csq m+1)\pi\), hence
\(4/\pi\le\csq\) as \(m\to\infty\); Proposition~\ref{res:hard} transfers
\(r<\muc/t\) for \(r<4/\pi\).

For the upper bound \(\kappa\le Q d_{\rm h}\), consider the clipped
\(6\times 5\) window of \(25\) internal undirected edges in both orientations.
An integer certificate assigns to each legal configuration \(\sigma\) and
mobile edge \(e\) signed edge charges \(c(\sigma,e)\) and nonnegative debits
\(d_\pm(\sigma,e)\) satisfying
\(c(\sigma,e)^2\le d_+(\sigma,e)\,d_-(\sigma,e)\), with translation
cancellation giving \(8\cdot 10^{11}\sum_e\langle T_e\rangle=\sum_e\langle c_e T_e\rangle\le\mathbb E[T(x)]\)
in each orientation, together with the pointwise accounting inequality verified
across all admissible window configurations \(x\):
\[
 656\big(T(x)+I(x)\big)
 \le 113933264399505\big(41-N_{\rm cov}(x)\big)+656\,O(x),
\]
where the boundary fluxes \(I(x)\) and \(O(x)\) cancel in expectation under
translation invariance and \(\mathbb E[N_{\rm cov}]=82\rho(\omega)\). Summing
both orientations yields
\(\kappa(\omega)\le\frac{2\cdot 82\cdot 113933264399505}{656\cdot 8\cdot 10^{11}\cdot 25}d_{\rm h}(\omega)=Q d_{\rm h}(\omega)\),
so \(\csq\le Q<1.4241659\).

Finally, to prove the strict separation \(1.273432<\csq\), glue reflected
strips along shared rows. Given a normalized nonnegative amplitude \(f(s)\) on
strips of \(h+1\) rows and \(w\) columns with boundary-row marginal
\(p(x)=\sum_{s_h=x}f(s)^2\), gluing a reflected copy along row \(h\) with
amplitude \(f(s)f(t)/\sqrt{p(x)}\) when \(p(x)>0\) (and \(0\) otherwise)
preserves single-strip marginals and weights shared-row moves (\(u_h=v_h\)) by
\(\sum_{p(x)>0,\ p(x+u_h)>0} a_x(u)a_x(v)/\sqrt{p(x)p(x+u_h)}\)
(\(a_x(u)=\sum_{s_h=x}f(s)f(s+u)\)). Counting boundary occupation and
horizontal hops at half weight and interior and inward vertical hops at full
weight doubles the objective under vertical reflection; adding one empty border
row and column, tiling \(\Z^2\), and doubling vertically before \(w\to\infty\)
yields the variational criterion
\begin{equation}\label{eq:weld-test}
 c(hZ/2-\rho_{\rm col})<e_{\rm col}\quad\Longrightarrow\quad c<\csq
\end{equation}
for any compatible hard-square stationary transfer-matrix strip of \(h+1\) rows
with \(h\ge 2\), where \(\rho_{\rm col},e_{\rm col}\) denote the unnormalized
(factor-\(Z\)) per-column density and hopping sums. To enforce exact
stationarity from symmetric \(S\),
\(R_x\succeq 0\), \(L_x=SR_xS\), \(M_{yx}=M_{xy}^{\mathsf T}\), and
\(D_x=R_x-\sum_y M_{xy}L_y M_{yx}\succeq 0\) with \(m=\sum_x\Tr(L_x D_x)>0\),
adjoin empty-column reset transitions (\(A_x=\sqrt{D_x}\), \(T_{xy}=M_{xy}S\),
\(T_{x,(i,j)}=A_x E_{ij}\), \(T_{(i,j),y}=A_y S/\sqrt m\), and zero
auxiliary-to-auxiliary transitions) with normalization
\(Z=m+\sum_x\Tr(L_x R_x)\) and window reset loss at most \(\ell_w m\). Across a
shared row, horizontal moves are bounded below by \(2rA-r^2 d_{\rm seam}\)
(for \(\abs A\le a_x(u)\) and
\(d_{\rm seam}=(\lambda p(x)+p(x+u_h)/\lambda)/2\), \(\lambda>0\)) and inward vertical
moves by a skew-symmetric Schur-complement Gram bound.
In the verified height-nine certificate (\(h=8\), \(89\) hard-square columns,
\(19\) virtual indices, \(S=\mathrm{diag}(+1^9,-1^{10})\)), exact integer
diagonal dominance establishes \(R_x,D_x\succeq 0\)
(\(e_{\rm pos}=2^{56},2^{88}\)), with \(Z\le 1.00000006\) and
\(\rho_{\rm col}\ge 1.91625787\). The \(7\) interior horizontal and \(6\)
interior vertical edges contribute at least \(2.228349514315\), leaving target
\(0.425154885685\) at \(c=1.273432\). The shared-row horizontal bounds
(including the \(8m\) reset loss) are \(0.08017309303\) (row \(0\)) and
\(0.0802528021375\) (row \(8\)), leaving inward target \(0.2647289905175\). The
verified inward vertical bounds (with \(7\)-column windows, zero-weight
padding, and explicit rounding and matrix-test deductions) are
\(0.132421244128\) and \(0.132309243658\), whose sum \(0.264730487786\) exceeds
the target by \(0.0000014972685>0\). By~\eqref{eq:weld-test},
\(1.273432<\csq\), completing~\eqref{eq:strict}. Theorem~\ref{res:moving} with
\(\varepsilon=\min(\csq-1.273432,1.4241659-\csq)>0\) then yields \(N\in\R\)
with \(1.273432<\muc/t<1.4241659\) for all \(t>0,\ K/t\ge N\).
\end{proof}

\appendix
\section{Scope of verification}\label{app:verification}
This appendix documents the scope and archival record of the Lean~4.36.0
formalization accompanying this manuscript. The formalization repository is
available at \url{https://github.com/takkyu2/square-xxz-lean} and permanently
archived on Zenodo (together with the compressed archive of the 30,772
generated Lean certificate files) at
\url{https://doi.org/10.5281/zenodo.25539691}.

\subsection{Public statements and proofs}
The standalone specification in \lineid{Challenge.lean} imports Mathlib alone
and declares 132 public theorems with specification slots. The solution module
\lineid{Solution.lean} imports Mathlib and \lineid{XXZ.Results}, repeats the
model definitions verbatim, and applies the corresponding internal proofs at the
exact public types. The proof closure excludes the specification and comparison
program and contains no admitted proof steps. The comparator fixes the ordered
target list and permitted axioms; querying every public target yields
\[
 \text{\lineid{[propext, Classical.choice, Quot.sound]}} .
\]

The archived standard Lean 4.36.0 kernel run with Mathlib v4.36.0 completed
33,491 jobs, comprising 33,490 modules and the comparison program. Following a
machine interruption, 31,414 completed jobs were retained and 2,077 were run on
resumption. Separate environments in that toolchain were checked by
\lineid{Lake.Check.compareAt}, and the axiom audit by
\lineid{Lake.Check.checkAxioms} covered 89,572 declarations including all
supporting results (see \lineid{docs/Verification.md} and
\lineid{docs/verified.txt}). The final input SHA-256 digest, split after 32
hexadecimal digits, is
\[
\begin{gathered}
 \text{\lineid{8b3c32d847480ee5c38ca2b79275221a}}\\[-2pt]
 \text{\lineid{37882c63e5e9e586b0b55327168b74aa}} .
\end{gathered}
\]

\subsection{Computational inputs and provenance}
All rational inequalities, coefficient ranges, integer identities, and
approximation error budgets are checked directly inside the formal proofs;
external search routines supply only candidate data. A separate regeneration
verified the file names and complete contents of 30,772 generated certificate
files, totaling 4,584,184,518 bytes (Table~\ref{tab:records}), with group totals
and full SHA-256 digests recorded in \lineid{docs/Certificates.md} and
\lineid{docs/regenerated.txt}; shared inputs are counted once.
\begin{table}[htbp]
\centering\footnotesize
\caption{Byte-identical regeneration by group. Digests give the first
twelve hexadecimal digits of the group SHA-256.}
\label{tab:records}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrll@{}}
\toprule
Group & Files & Bytes & Digest & Use\\
\midrule
\lineid{prices} & 15 & 3,331,620 & \lineid{40b1491a06bb} & Local upper bounds\\
\lineid{strips} & 132 & 6,329,533 & \lineid{fc546c77b3e4} & Strip contractions\\
\lineid{frequency} & 914 & 333,249,929 & \lineid{d4e6764b0bf5} & Frequency costs\\
\lineid{moments} & 1,750 & 166,661,739 & \lineid{6e81f50480de} & Spatial and moment tests\\
\lineid{directions} & 14,144 & 1,674,375,142 & \lineid{c70bc5a0b91d} & Anisotropy intervals\\
\lineid{height} & 13,817 & 2,400,236,555 & \lineid{a3031430a33a} & Height-nine trial\\
\midrule
Total & 30,772 & 4,584,184,518 & & \\
\bottomrule
\end{tabular*}
\end{table}

\par\smallskip\noindent\emph{Remark.}\enspace
No export or independent kernel replay (for example, with \lineid{con-ron}) was
performed for this set of 132 public theorems, and no external registry review
is claimed. Records for earlier target sets and for the companion XY
paper~\cite{xy} do not extend this verification. Finally, the manuscript
concordance is a textual audit; the English exposition and proofs have no
separate machine certification of their own.

\clearpage
\section{Index of public theorems}\label{app:index}
All entries belong to the namespace \lineid{SquareXXZ}. The columns C, R, S,
and A point to lines in \lineid{Challenge.lean}, \lineid{XXZ/Results.lean},
\lineid{Solution.lean}, and \lineid{Axioms.lean}. The last two columns link to
the grouped statement and its page. Each row denotes one public theorem.

\newcommand{\LeanRow}[7]{#1 & \lineid{#2} & #3 & #4 & #5 & #6 & \ref{res:#7} & \pageref{res:#7}\\}
\newenvironment{leantable}{%
  \par\medskip\begingroup\small
  \renewcommand{\arraystretch}{1.25}%
  \setlength{\tabcolsep}{3pt}%
  \noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlrrrrrr@{}}
  \toprule
  No. & Public declaration & C & R & S & A & Result & Page\\
  \midrule
}{\bottomrule\end{tabular*}\par\endgroup}
\begin{leantable}
\LeanRow{001}{SquareXXZ.nonvacuity}{363}{221}{357}{7}{bulk}
\LeanRow{002}{SquareXXZ.thermodynamic}{366}{226}{362}{8}{bulk}
\LeanRow{003}{SquareXXZ.periodic}{370}{232}{368}{9}{bulk}
\LeanRow{004}{SquareXXZ.thermal}{372}{236}{372}{10}{heat}
\LeanRow{005}{SquareXXZ.particle_hole}{380}{248}{382}{11}{heat}
\LeanRow{006}{SquareXXZ.interior}{383}{253}{387}{12}{band}
\LeanRow{007}{SquareXXZ.strong_attraction}{386}{259}{392}{13}{band}
\LeanRow{008}{SquareXXZ.saturated_region}{388}{263}{396}{14}{band}
\LeanRow{009}{SquareXXZ.maximal_order}{392}{276}{402}{15}{windows}
\LeanRow{010}{SquareXXZ.coupling_limits}{397}{284}{409}{16}{windows}
\LeanRow{011}{SquareXXZ.phase_action}{401}{289}{414}{17}{windows}
\LeanRow{012}{SquareXXZ.response_bounds}{405}{300}{419}{18}{kernel}
\LeanRow{013}{SquareXXZ.xy_equation}{410}{309}{426}{19}{xy}
\LeanRow{014}{SquareXXZ.xy_neutral}{415}{316}{433}{20}{agreement}
\LeanRow{015}{SquareXXZ.xy_cooling}{419}{327}{439}{21}{agreement}
\LeanRow{016}{SquareXXZ.xy_order}{423}{336}{445}{22}{xy}
\LeanRow{017}{SquareXXZ.xy_optical}{428}{346}{452}{23}{xy}
\LeanRow{018}{SquareXXZ.saturation}{434}{354}{460}{24}{xy}
\LeanRow{019}{SquareXXZ.odd_torus}{438}{364}{465}{25}{cost}
\LeanRow{020}{SquareXXZ.charge_test}{444}{375}{473}{26}{cost}
\LeanRow{021}{SquareXXZ.plateau_properties}{447}{380}{478}{27}{exact}
\LeanRow{022}{SquareXXZ.bulk_optical_profile}{451}{387}{484}{28}{kernel}
\LeanRow{023}{SquareXXZ.spatial_averages}{459}{396}{493}{29}{windows}
\LeanRow{024}{SquareXXZ.maximal_condensation}{463}{403}{499}{30}{windows}
\LeanRow{025}{SquareXXZ.plateau_exact}{467}{410}{505}{31}{exact}
\LeanRow{026}{SquareXXZ.hard_square}{472}{417}{512}{32}{hard}
\LeanRow{027}{SquareXXZ.edge_lower}{478}{430}{520}{33}{hard}
\LeanRow{028}{SquareXXZ.hard_square_upper}{483}{437}{527}{34}{strict}
\LeanRow{029}{SquareXXZ.auxiliary_gap}{486}{442}{532}{35}{source}
\LeanRow{030}{SquareXXZ.hard_square_stripes}{488}{446}{536}{36}{strict}
\LeanRow{031}{SquareXXZ.neutral_sign}{492}{455}{542}{37}{neutral}
\LeanRow{032}{SquareXXZ.occupation_determines}{497}{464}{549}{38}{neutral}
\LeanRow{033}{SquareXXZ.field_kernel}{501}{470}{555}{39}{source}
\end{leantable}
\clearpage
\noindent\textbf{Public theorems 034--066}\hfill\textit{Index continued}
\begin{leantable}
\LeanRow{034}{SquareXXZ.polarized}{505}{476}{561}{40}{aligned}
\LeanRow{035}{SquareXXZ.disordered}{508}{483}{566}{41}{aligned}
\LeanRow{036}{SquareXXZ.gaussian_domination}{513}{493}{573}{42}{mirror}
\LeanRow{037}{SquareXXZ.quadratic_charge}{521}{503}{583}{43}{mirror}
\LeanRow{038}{SquareXXZ.repulsive_center}{525}{510}{588}{44}{mirror}
\LeanRow{039}{SquareXXZ.center_condensation}{530}{519}{595}{45}{spatial}
\LeanRow{040}{SquareXXZ.center_stagger}{534}{524}{600}{46}{spatial}
\LeanRow{041}{SquareXXZ.center_continuity}{538}{529}{605}{47}{spatial}
\LeanRow{042}{SquareXXZ.strong_stagger}{544}{539}{613}{48}{spatial}
\LeanRow{043}{SquareXXZ.center_optical_profile}{548}{546}{618}{49}{weight}
\LeanRow{044}{SquareXXZ.center_strip}{556}{555}{627}{50}{early}
\LeanRow{045}{SquareXXZ.transverse_pressure}{560}{561}{633}{51}{analytic}
\LeanRow{046}{SquareXXZ.tangential_pressure}{568}{575}{643}{52}{analytic}
\LeanRow{047}{SquareXXZ.center_neutral}{577}{589}{654}{53}{agreement}
\LeanRow{048}{SquareXXZ.center_cooling}{581}{598}{660}{54}{agreement}
\LeanRow{049}{SquareXXZ.center_circle}{585}{607}{666}{55}{circle}
\LeanRow{050}{SquareXXZ.center_optical}{591}{623}{674}{56}{weight}
\LeanRow{051}{SquareXXZ.center_strip_optical}{596}{634}{680}{57}{early}
\LeanRow{052}{SquareXXZ.field_support}{599}{648}{685}{58}{source}
\LeanRow{053}{SquareXXZ.plane_neutral}{604}{656}{692}{59}{agreement}
\LeanRow{054}{SquareXXZ.plane_cooling}{608}{665}{698}{60}{agreement}
\LeanRow{055}{SquareXXZ.plane_circle}{612}{674}{704}{61}{circle}
\LeanRow{056}{SquareXXZ.plane_optical}{616}{684}{710}{62}{weight}
\LeanRow{057}{SquareXXZ.plane_coherence}{620}{692}{715}{63}{circle}
\LeanRow{058}{SquareXXZ.plane_local}{623}{696}{719}{64}{density}
\LeanRow{059}{SquareXXZ.plane_equation}{626}{701}{724}{65}{density}
\LeanRow{060}{SquareXXZ.boundary_equation}{631}{708}{730}{66}{density}
\LeanRow{061}{SquareXXZ.boundary_filling}{634}{713}{735}{67}{density}
\LeanRow{062}{SquareXXZ.isotropic_neutral}{637}{718}{740}{68}{agreement}
\LeanRow{063}{SquareXXZ.isotropic_cooling}{641}{727}{746}{69}{agreement}
\LeanRow{064}{SquareXXZ.isotropic_circle}{645}{736}{752}{70}{circle}
\LeanRow{065}{SquareXXZ.isotropic_optical}{649}{746}{758}{71}{weight}
\LeanRow{066}{SquareXXZ.isotropic_coherence}{653}{754}{763}{72}{circle}
\end{leantable}
\clearpage
\noindent\textbf{Public theorems 067--099}\hfill\textit{Index continued}
\begin{leantable}
\LeanRow{067}{SquareXXZ.phase_law}{656}{758}{767}{73}{circle}
\LeanRow{068}{SquareXXZ.maximal_clustering}{661}{765}{774}{74}{aligned}
\LeanRow{069}{SquareXXZ.periodic_rigidity}{664}{769}{778}{75}{circle}
\LeanRow{070}{SquareXXZ.neel_sphere}{667}{773}{782}{76}{sphere}
\LeanRow{071}{SquareXXZ.euclidean_unique}{675}{783}{792}{77}{aligned}
\LeanRow{072}{SquareXXZ.maximal_time_cluster}{678}{787}{796}{78}{aligned}
\LeanRow{073}{SquareXXZ.neel_time_cluster}{681}{791}{800}{79}{sphere}
\LeanRow{074}{SquareXXZ.thermal_pressure}{684}{796}{805}{80}{heat}
\LeanRow{075}{SquareXXZ.thermal_slopes}{689}{804}{812}{81}{heat}
\LeanRow{076}{SquareXXZ.axis_magnitude}{694}{812}{819}{82}{partition}
\LeanRow{077}{SquareXXZ.axis_continuity}{697}{817}{824}{83}{partition}
\LeanRow{078}{SquareXXZ.tilt_bound}{700}{821}{828}{84}{tilt}
\LeanRow{079}{SquareXXZ.explicit_center}{705}{828}{835}{85}{early}
\LeanRow{080}{SquareXXZ.explicit_axis}{709}{834}{841}{86}{early}
\LeanRow{081}{SquareXXZ.center_power}{711}{838}{845}{87}{special}
\LeanRow{082}{SquareXXZ.center_decay}{716}{849}{851}{88}{special}
\LeanRow{083}{SquareXXZ.neel_sum_rule}{721}{855}{857}{89}{partition}
\LeanRow{084}{SquareXXZ.center_endpoint}{724}{862}{861}{90}{partition}
\LeanRow{085}{SquareXXZ.axis_disjoint}{727}{867}{866}{91}{partition}
\LeanRow{086}{SquareXXZ.checker_absence}{730}{872}{871}{92}{circle}
\LeanRow{087}{SquareXXZ.repulsive_intensity}{733}{876}{875}{93}{partition}
\LeanRow{088}{SquareXXZ.strong_plateau}{737}{882}{881}{94}{strong}
\LeanRow{089}{SquareXXZ.strong_thermal}{740}{888}{886}{95}{strong}
\LeanRow{090}{SquareXXZ.strong_tangent}{743}{893}{891}{96}{strong}
\LeanRow{091}{SquareXXZ.edge_charge}{747}{899}{897}{97}{moving}
\LeanRow{092}{SquareXXZ.edge_limit}{750}{904}{902}{98}{moving}
\LeanRow{093}{SquareXXZ.rotated_trial}{753}{909}{907}{99}{trials}
\LeanRow{094}{SquareXXZ.cluster_pressure}{757}{915}{913}{100}{trials}
\LeanRow{095}{SquareXXZ.cluster_center}{759}{923}{917}{101}{early}
\LeanRow{096}{SquareXXZ.cluster_axis}{763}{929}{923}{102}{early}
\LeanRow{097}{SquareXXZ.time_distance}{765}{933}{927}{103}{bridge}
\LeanRow{098}{SquareXXZ.xy_power}{769}{939}{933}{104}{special}
\LeanRow{099}{SquareXXZ.xy_decay}{774}{945}{939}{105}{special}
\end{leantable}
\clearpage
\noindent\textbf{Public theorems 100--132}\hfill\textit{Index continued}
\begin{leantable}
\LeanRow{100}{SquareXXZ.insertion_moment}{778}{954}{944}{106}{rates}
\LeanRow{101}{SquareXXZ.exchange_tail}{783}{960}{950}{107}{swap}
\LeanRow{102}{SquareXXZ.sparse_rate}{788}{967}{957}{108}{rates}
\LeanRow{103}{SquareXXZ.transfer_test}{794}{974}{964}{109}{swap}
\LeanRow{104}{SquareXXZ.order_neighborhood}{802}{990}{973}{110}{stability}
\LeanRow{105}{SquareXXZ.local_magnetization_bound}{810}{1002}{983}{111}{pin}
\LeanRow{106}{SquareXXZ.local_magnetization_attainment}{815}{1009}{990}{112}{pin}
\LeanRow{107}{SquareXXZ.local_window_bound}{822}{1017}{998}{113}{pin}
\LeanRow{108}{SquareXXZ.local_phase_equal}{828}{1025}{1006}{114}{pin}
\LeanRow{109}{SquareXXZ.polynomial_phase_rigidity}{834}{1033}{1014}{115}{power}
\LeanRow{110}{SquareXXZ.polynomial_local_order}{842}{1043}{1024}{116}{power}
\LeanRow{111}{SquareXXZ.robust_exchange}{850}{1052}{1033}{117}{deletion}
\LeanRow{112}{SquareXXZ.ordered_current}{860}{1063}{1044}{118}{current}
\LeanRow{113}{SquareXXZ.ordered_decay}{869}{1083}{1054}{119}{decay}
\LeanRow{114}{SquareXXZ.ordered_optical}{874}{1090}{1061}{120}{positive}
\LeanRow{115}{SquareXXZ.plane_continuity}{879}{1097}{1068}{121}{stability}
\LeanRow{116}{SquareXXZ.star_pressure}{882}{1101}{1072}{122}{trials}
\LeanRow{117}{SquareXXZ.boundary_continuity}{886}{1107}{1078}{123}{stability}
\LeanRow{118}{SquareXXZ.spatial_upper}{889}{1111}{1082}{124}{trials}
\LeanRow{119}{SquareXXZ.strip_pressure}{892}{1119}{1087}{125}{strips}
\LeanRow{120}{SquareXXZ.turned_pressure}{896}{1125}{1093}{126}{strips}
\LeanRow{121}{SquareXXZ.neel_lower}{901}{1131}{1099}{127}{radius}
\LeanRow{122}{SquareXXZ.isotropic_neighborhood}{904}{1135}{1103}{128}{corner}
\LeanRow{123}{SquareXXZ.width_sqrt}{913}{1145}{1113}{129}{tilt}
\LeanRow{124}{SquareXXZ.isotropic_band}{917}{1150}{1118}{130}{intervals}
\LeanRow{125}{SquareXXZ.checkerboard_order}{922}{1156}{1124}{131}{intervals}
\LeanRow{126}{SquareXXZ.axis_endpoint}{925}{1160}{1128}{132}{partition}
\LeanRow{127}{SquareXXZ.neel_pair}{930}{1169}{1134}{133}{radius}
\LeanRow{128}{SquareXXZ.repulsive_plane}{934}{1179}{1139}{134}{intervals}
\LeanRow{129}{SquareXXZ.ordered_region}{939}{1185}{1145}{135}{corner}
\LeanRow{130}{SquareXXZ.axis_plateau}{946}{1193}{1153}{136}{positive-width}
\LeanRow{131}{SquareXXZ.hard_square_strict}{953}{1209}{1161}{137}{strict}
\LeanRow{132}{SquareXXZ.width_linear}{957}{1223}{1166}{138}{linear}
\end{leantable}

\end{document}